\documentclass{amsart}
\usepackage[T2A,OT1]{fontenc}
\usepackage{amssymb,mathrsfs,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Zp}{\Z_p}
\newcommand{\Qp}{\Q_p}
\newcommand{\GQ}{G_{\Q}}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathcal A}
\newcommand{\LL}{\mathcal L}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cTate}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cW}{\mathcal W}
\newcommand{\cB}{\mathscr B}
\newcommand{\cX}{\mathscr X}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\Sha}{\mbox{\usefont{T2A}{cmr}{m}{n}\CYRSH}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\tr}{tr}

\begin{document}
\pagestyle{plain}
\raggedbottom

\title{Prescribing the relative structure of Tate--Shafarevich groups\\
over locally isomorphic number fields}
\author{Haoyang Yuan}

\email{zgqyhy@163.com}
\begin{abstract}
Let $E/\Q$ be an elliptic curve and $p$ an odd prime.
Fix nonconjugate subgroups $H_1,H_2$ of a finite $p$-group $G$
such that $G/H_1$ and $G/H_2$ have the same permutation character.
Given finite abelian $p$-groups $B_1,B_2$ of equal order admitting
perfect alternating pairings, we construct infinitely many
$G$-extensions $L/\Q$ with $E(L)=E(\Q)$ for which
\[
       \Sha(E/F_i)[p^\infty]\simeq B_i\perp C_L,\qquad
       F_i=L^{H_i}\quad(i=1,2).
\]
The fields $F_1,F_2$ are nonisomorphic and everywhere locally
isomorphic. Both decompositions are orthogonal for the
Cassels--Tate pairings and have the same finite summand $C_L$.

For fixed $E,p,G,H_1,H_2$, every such pair $(B_1,B_2)$ can be
realized with isomorphic ideal class groups if and only if
$E[p]\not\simeq\F_p\oplus\mu_p$ as Galois modules. This condition
holds for every $E$ when $p\ge7$. If $E[p]\simeq\F_p\oplus\mu_p$
and the class groups have equal $p$-rank, the $p$-ranks of the
Tate--Shafarevich groups differ by at most a constant depending
only on $E$, $p$ and $[F_i:\Q]$. In this case every pair
$(B_1,B_2)$ as above with equal $p$-ranks remains realizable
with isomorphic class groups.

In both cases we can prescribe a single height $h\ge1$
at which the orders of $\Sha(E/F_i)[p^h]$ differ by a factor
of $p^2$, while the class groups are isomorphic and the orders
of $\Sha(E/F_i)[p^j]$ agree for all $j\ge1$ with $j\ne h$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}
Let $E/\Q$ be an elliptic curve and $p$ an odd prime.
Two number fields $F_1,F_2$ are \emph{everywhere locally isomorphic}
if
\[
       F_1\otimes_\Q\Q_v\simeq F_2\otimes_\Q\Q_v
                    \qquad\text{for every place $v$ of $\Q$}.
\]
Over such fields $E$ has the same Euler factors and the same
local terms in the Birch and Swinnerton-Dyer formula. When
$E(F_1)=E(F_2)=E(\Q)$, the regulators and torsion subgroups
also agree. The $p$-primary Tate--Shafarevich groups then have
the same order whenever both are finite
(Proposition~\ref{pr:order}).

How can their cyclic summands differ? For a fixed Gassmann
pair in a finite $p$-group we determine which differences in
multiplicity can occur and when the full range is still
attainable with isomorphic ideal class groups. The obstruction
arises from the local conditions defining the $p$-Selmer group.

Fix a finite $p$-group $G$ and put $k=\F_p$. A $G$-extension
$L/\Q$ is a Galois extension equipped with an identification
$\Gal(L/\Q)=G$. A sequence of extensions is \emph{linearly disjoint}
if each extension is linearly disjoint over $\Q$ from the
compositum of its predecessors. We consider
transitive left $G$-sets up to isomorphism. For each such $X$
choose a presentation $G/H$ and put
\[
  F_X=L^H,\qquad A_X=\Sha(E/F_X)[p^\infty],\qquad
  a_j(X)=\log_p|A_X[p^j]|\quad(j\ge0).
\]
Here $\Sha(E/F)$ is the kernel of the localization map
$H^1(F,E)\to\prod_w H^1(F_w,E)$ over all places $w$ of $F$.
The finiteness of the $p^j$-Selmer group gives $a_j(X)<\infty$,
and $a_0(X)=0$. We call $j$ the height of the truncation
$A_X[p^j]$. Write $r_p(B)=\dim_k B[p]$ for the $p$-rank of an
abelian group $B$. For a finite abelian $p$-group $B$ write
$\ell B=\log_p|B|$ and let $m_j(B)$ denote the multiplicity
of $C_{p^j}$ in $B$. Here $C_m$ is cyclic of order $m$, with
$C_1=0$.

Two $G$-sets are \emph{Gassmann equivalent}, written $X\sim Y$,
if their permutation characters agree, or equivalently if their
rational permutation modules are isomorphic. Distinct transitive
sets in one class have nonconjugate stabilizers. We call a family
$(B_X)$ of finite abelian $p$-groups \emph{admissible} if the
orders agree within each Gassmann class and every $m_j(B_X)$ is
even. The parity condition is equivalent to the existence of a
perfect alternating pairing on each $B_X$ with values in $\Qp/\Zp$.

\subsection{Realization up to a common summand}
Fix distinct Gassmann equivalent sets $X_i=G/H_i$ and write
$F_i=F_{X_i}$ and $A_i=A_{X_i}$. We vary the $G$-extension $L/\Q$
while keeping $E,p,G,H_1,H_2$ fixed.

\begin{thm}[Realization for a pair]\label{th:relative}
For finite abelian $p$-groups $B_1,B_2$ the following are equivalent.
\begin{enumerate}
\item $|B_1|=|B_2|$ and $m_j(B_i)$ is even for each $i$ and $j$.
\item For every finite set of rational primes there are infinitely
many linearly disjoint $G$-extensions $L/\Q$ in
which the specified primes split completely, all decomposition
groups are cyclic and $E(L)=E(\Q)$. For each $L$ the fields
$F_1,F_2$ are nonisomorphic and everywhere locally isomorphic.
There is a finite abelian $p$-group $C_L$ admitting a perfect
alternating pairing such that
\[
                  A_i\simeq B_i\oplus C_L\qquad(i=1,2).
\]
\end{enumerate}
For every prime $q\ne p$ the groups $\Sha(E/F_i)[q^\infty]$
are isomorphic. For any perfect alternating pairings on the $B_i$,
one can choose a pairing on $C_L$ such that both isomorphisms
are isometries
\[
       (A_i,\langle\, ,\,\rangle_{\mathrm{CT}})\simeq B_i\perp C_L
       \qquad(i=1,2).
\]
Here the Cassels--Tate pairing and the given pairings take values
in $\Qp/\Zp$.
\end{thm}

A single extension can realize the prescribed groups up to a
common summand in each Gassmann class of $G$ (Corollary~\ref{co:simrel}). If we also
require isomorphic class groups, the answer depends on the
Galois action on $E[p]$.

\begin{thm}[Simultaneous realization with isomorphic class groups]\label{th:main}
Let $G\ne1$ and let $(B_X)_{|X|>1}$ be an admissible family.
If $E[p]\simeq k\oplus\mu_p$ as Galois modules, assume also
that $r_p(B_X)$ is constant in each Gassmann class.

For every finite set $S$ of rational primes there are infinitely
many linearly disjoint $G$-extensions $L/\Q$ in
which every prime in $S$ splits completely, every decomposition
group is cyclic and $E(L)=E(\Q)$. For each $L$ the following hold
simultaneously in every Gassmann class $\cX$ of sets $X$ with $|X|>1$.
\begin{enumerate}
\item The fields $F_X$ for $X\in\cX$ are pairwise nonisomorphic
and everywhere locally isomorphic. Their ad\`ele rings are isomorphic
as topological rings. Their ideal class groups are isomorphic,
and so are their narrow class groups.
\item Equip each $B_X$ with any perfect alternating pairing into
$\Qp/\Zp$. There is a finite abelian $p$-group $C_{\cX,L}$ with
a perfect alternating pairing and isometries
\[
                A_X\simeq B_X\perp C_{\cX,L}\qquad (X\in\cX)
\]
for the Cassels--Tate pairing on $A_X$.
\item For every prime $q\ne p$ the groups
$\Sha(E/F_X)[q^\infty]$ are isomorphic.
\end{enumerate}
\end{thm}

We call $E[p]\simeq k\oplus\mu_p$ the \emph{split case}. It
occurs only for $p=3,5$ (Lemma~\ref{le:order}). Theorem~\ref{th:main}
applies without a rank restriction to every other Galois module
$E[p]$, including nonsplit extensions of these characters.
In the split case we compare the Kummer condition with the
direct sum of the unramified condition on $k$ and the unit
condition on $\mu_p$.

\begin{thm}[Bounds on the $p$-ranks]\label{th:first}
Assume the split case and fix a Gassmann class $\cX$ with at
least two members. For any $G$-extension $L/\Q$ with $E(L)=E(\Q)$
in which the $\Cl(F_X)$ have equal $p$-rank, the differences
$r_p(A_X)-r_p(A_{X'})$ are bounded in absolute value in terms
of $E$, $p$ and $|X|$ alone.

The conclusions of Theorem~\ref{th:main} hold for every admissible
family on $\cX$ satisfying
\[
  \max_{X\in\cX}r_p(B_X)-\min_{X\in\cX}r_p(B_X)\le 2b_E m_0 ,
\]
where
\[
   m_0=\dim_k G/(H\Phi(G)),\qquad
   b_E=\sum_{v\mid p\ \mathrm{or\ bad}}
    \dim_k\big(\cTate_v/(\cTate_v\cap\cK_v)\big).
\]
Here $X=G/H$ is any member of $\cX$ and $\Phi(G)$ is the
Frattini subgroup. The maximal subgroups containing $H$ are
the same for every member, since they are normal and the unions
of conjugates of the stabilizers agree. In $H^1(\Q_v,E[p])$,
$\cK_v$ is the Kummer image and $\cTate_v$ is the direct sum of
the unramified and unit subgroups just described. Both $m_0$ and $b_E$ are positive.
\end{thm}

For each fixed Gassmann pair, the condition
$E[p]\not\simeq k\oplus\mu_p$ is therefore necessary and
sufficient for realizing every admissible pair with isomorphic
class groups. Indeed, $C_p^{2t}$ and $C_{p^t}^2$ have equal
order and their $p$-ranks differ by $2t-2$. A common summand
preserves the difference, which exceeds the bound in
Theorem~\ref{th:first} for large $t$ in the split case.

For every $E$ the orders of the $p^j$-torsion subgroups can
differ at a single prescribed height.

\begin{cor}\label{co:one}
For every $h\ge1$ and every nonconjugate Gassmann pair, one can require
$a_h(X)-a_h(X')=2$ and $a_j(X)=a_j(X')$ for all other $j\ge1$,
with all the field and class group conditions of Theorem~\ref{th:main}.
\end{cor}
\begin{proof}
Use $B_X=C_{p^h}^4$ and
$B_{X'}=C_{p^{h-1}}^2\oplus C_{p^{h+1}}^2$. Give any other
member of their class the group $B_X$ and take the zero group
in all other classes.
The two values of $\log_p|B[p^j]|$ are $4\min(j,h)$ and
$2\min(j,h-1)+2\min(j,h+1)$. For $h>1$ the groups have equal
$p$-rank, so Theorem~\ref{th:main} applies. For $h=1$ their $p$-ranks
differ by two, which is at most
$2b_E m_0$ in the split case. Apply Theorem~\ref{th:first} in
that case and Theorem~\ref{th:main} otherwise.
\end{proof}

\subsection{Torsion subgroups and quantitative bounds}
For the fixed pair $X_1,X_2$, without a condition on the class
groups, we can prescribe the differences at all heights.

\begin{thm}[Prescribed differences]\label{th:layers}
For every finitely supported integer sequence $d=(d_j)_{j\ge1}$
and every finite set of rational primes there are infinitely
many linearly disjoint $G$-extensions $L/\Q$ with
the following properties.
\begin{enumerate}
\item The specified primes split completely. Every decomposition group
is cyclic and $E(L)=E(\Q)$.
\item $F_1,F_2$ are nonisomorphic and everywhere locally isomorphic.
\item $|A_1|=|A_2|<\infty$, and
\begin{equation}\label{eq:target}
 a_j(X_1)-a_j(X_2)=2d_j\qquad(j\ge1).
\end{equation}
For every prime $q\ne p$ the $q$-primary Tate--Shafarevich groups are
isomorphic.
\end{enumerate}
\end{thm}

More generally, let $G\ne1$ and assign a finitely supported
integer sequence $d_j(X)$ to each transitive $G$-set up to
isomorphism. Theorem~\ref{th:simultaneous} gives the same
conclusions with
\[
  a_j(X)-a_j(Y)=2\big(d_j(X)-d_j(Y)\big)
                           \qquad(X\sim Y,\ j\ge1)
\]
simultaneously in all classes.

In a finite abelian $p$-group $A$, each cyclic summand of
order $p^t$ contributes $\min(j,t)$ to $\ell A[p^j]$. Thus
\[
 s_j(A)=\ell A[p^j]-\ell A[p^{j-1}]=\sum_{t\ge j}m_t(A)
\]
counts the summands of order at least $p^j$. In particular,
$s_1(A)=r_p(A)$. Taking second differences in
\eqref{eq:target} with $d_0=0$ gives
\begin{equation}\label{eq:second}
 m_j(A_1)-m_j(A_2)=2(2d_j-d_{j-1}-d_{j+1}).
\end{equation}
The numbers $s_1(A),\ldots,s_h(A)$ determine $A[p^h]$.
Thus $d=0$ gives isomorphic Tate--Shafarevich groups. If
$d_h=D\ne0$ is the only nonzero term, $A_1[p^h]$ and $A_2[p^h]$
are the first nonisomorphic truncations. For $h=1$ this gives
an arbitrary even difference of $p$-ranks. To make the
multiplicities $m_j$ first differ at $j=h$, take $d$ supported
at $h+1$.

For example, $d_1=1$ and $d_j=0$ for $j>1$ replace two summands
of order $p^2$ by four of order $p$. Equation~\eqref{eq:second}
determines the differences of multiplicities.
Theorem~\ref{th:relative} also prescribes lower bounds for the
multiplicities common to both groups.

Put $h=\max(\{0\}\cup\operatorname{supp} d)$ and
\[
 M(d)=\sum_{j\ge1}|d_j-d_{j-1}|,\qquad
 C(d)=\sum_{j\ge1}j|d_j-d_{j-1}|.
\]
Both sums include the term at $j=h+1$. Write $\ell_0=\ell A_i$,
$b=\max_i v_p(\exp A_i)$, and let $R$ count rational primes
ramified in $L/\Q$. We take the exponent of the trivial group to be one.

\begin{thm}\label{th:cost}
There are constants depending only on $E,p,G,H_1,H_2$, including
integers $a\ge1$ and $B$, with the following properties. For any
$G$-extension with $|A_1|=|A_2|<\infty$, define $d$ by
\eqref{eq:target}. If $d\ne0$ then
\begin{equation}\label{eq:lower}
 \ell_0\ge\max\left\{C(d)/a,\sum_{j\ge1}j|2d_j-d_{j-1}-d_{j+1}|\right\},
 \quad b\ge h+1,\quad M(d)\ll1+R .
\end{equation}
For every $d$, including $d=0$, the extensions of
Theorem~\ref{th:layers} can be chosen to satisfy
\begin{equation}\label{eq:upper}
 \ell_0\ll 1+C(d),\qquad b\le\max(B,h+1),\qquad R\ll1+h+M(d).
\end{equation}
In Theorem~\ref{th:relative} put $n=\ell B_i$,
$b'=\max_i v_p(\exp B_i)$ and
$2d_j=\ell B_1[p^j]-\ell B_2[p^j]$. One can attain
\begin{equation}\label{eq:pairedcost}
 \max(n,C(d)/a)\le\ell_0\ll1+n+C(d),\qquad b\le\max(B,b').
\end{equation}
\end{thm}
The implied constants are independent of the prescribed primes
and of $d,B_1,B_2$. For a sequence supported only at $h$ with
$d_h=D\ne0$ this gives $4h|D|\le\ell_0\ll h|D|$ and
the optimal exponent $p^{h+1}$ for sufficiently large $h$.

For $B_1=(\Z/p^t)^2$ and $B_2=(\Z/p)^{2t}$ we have
$\ell B_1=\ell B_2=2t$. Corollary~\ref{co:quadratic} shows that the minimum
of $\ell C_L$ is of order $t^2$ as $t$ grows. The lower bound
comes from the maps in both directions induced by an integral
multiple of a rational permutation isomorphism.

\subsection{Sharp bounds and applications}
For $X=G/H$ let $K=\langle{}^gH:g\in G\rangle$ be the normal
closure of $H$. Gassmann equivalent subgroups have the same
union of conjugates and hence the same normal closure. Every fibre of
$X\to G/K$ has $[K:H]$ points.
We say a family is \emph{realizable with prescribed splitting}
if the conclusions of Theorem~\ref{th:main} hold for this family
for every finite set $S$.

\begin{thm}[Sharp bounds]\label{th:sharp}
Suppose $[K:H]=p^2$ and the Gassmann class $\cX$ has at least
two members. In the split case an admissible family $(B_X)$
indexed by any nonempty subset of $\cX$ is realizable with
prescribed splitting if and only if the difference between its
largest and smallest $p$-ranks is at most
\[
  2b_E[G:K]\begin{cases}
    p^2-((p+1)/2)^2 & H\triangleleft K,\\
    p(p-1)/2 & H\not\triangleleft K .
  \end{cases}
\]
The least degree of a nonconjugate Gassmann pair in a finite
$p$-group is $p^3$. At this degree
the bound is $b_E p^2(p-1)$ and each such class has either
two or $p$ members. For the $p^2$ Heisenberg fields of
degree $p^4$ in Section~\ref{sec:heis}, the first line applies
with $[G:K]=p^2$.
\end{thm}

Take $p=3$ and $E_1:Y^2=X^3-432$. For the three fields
of degree $27$ in Section~\ref{sec:examples}, the bound is $18$
even for arbitrary decomposition groups (Theorem~\ref{th:wild}).
With isomorphic class groups the pair $(C_3^{20},C_{3^{10}}^2)$
occurs up to a common summand. The rank difference of $20$
excludes $(C_3^{22},C_{3^{11}}^2)$. For $E_1$ every even difference in
this range occurs with
isomorphic ray class groups for all integer moduli supported on
a prescribed finite set of primes.
For the isogenous curve $E_0:y^2+y=x^3$, equality of the
$3$-ranks of the ray class groups modulo $9$ forces equality
of the $3$-ranks of the Tate--Shafarevich groups when $3$ splits
completely and $E_0(F_X)=E_0(\Q)$ (Proposition~\ref{pr:nine}).

For any Gassmann pair in a finite $3$-group,
Corollary~\ref{co:e1} characterizes the possible differences
of $3$-ranks for $E_1$ with prescribed splitting and cyclic
decomposition groups in terms of $k[G]$-modules. For a general
curve in the split case, Theorem~\ref{th:dir} bounds the largest
attainable rank difference in each direction. Under a local
hypothesis, Proposition~\ref{pr:mixed} gives a sufficient condition
for the two bounds to coincide.

Theorem~\ref{th:rays} constructs topological isomorphisms of id\`ele
class groups inducing compatible isomorphisms of ray class groups.
Proposition~\ref{pr:abstract} compares the underlying abstract
groups. In the range of Theorem~\ref{th:sharp} the logarithmic
unit lattices can also be made isometric (Theorem~\ref{th:units}).
Under the rank hypothesis of Theorem~\ref{th:main} the isomorphisms
of class groups can be chosen to commute with extension and norm
along a central series (Theorem~\ref{th:arrows}).

For the Heisenberg group over $\F_9$ we obtain nine
nonisomorphic degree-$81$ fields with the same local algebras
and isomorphic ordinary and narrow class groups.
Given any $h\ge1$, we can make the nine orders of
$\Sel_{3^h}(E/F)$ proportional to
$1,3^2,\ldots,3^{16}$ while keeping the orders of
$\Sel_{3^j}(E/F)$ equal for every other $j\ge1$
(Corollary~\ref{co:nine}).

The Weil restrictions $V_i=\Res_{F_i/\Q}E_{F_i}$ are isogenous
and nonisomorphic over $\Q$. Over each $\Q_v$ they are isomorphic
as principally polarized abelian varieties. They have the same
$L$-function, conductor, local Tamagawa numbers, Mordell--Weil
group and regulator. Shapiro's lemma identifies
$\Sha(V_i/\Q)[p^\infty]$ with $A_i$ (Corollary~\ref{co:weil}).
Taking $d=0$ gives such varieties with isomorphic
Tate--Shafarevich groups.

\subsection{Background and method}
By the Gassmann criterion, equality of permutation characters is
equivalent to equality of Dedekind zeta functions
\cite{Perlis,Suth}. Local isomorphism everywhere is equivalent to
isomorphism of the ad\`ele rings \cite[Theorem 2.16]{Suth}.
De Smit and Perlis \cite{dSP} exhibited locally isomorphic
fields with different class numbers. Integral permutation
isomorphisms give isomorphisms of class groups
\cite{Prasad,Suth}. For the relation with Selmer groups see
\cite{SelCl}. Bell \cite{Bell} and Shiga \cite{Shiga} construct
abelian varieties with matching arithmetic invariants, including
isomorphic Tate--Shafarevich groups. For Diophantine stability
in cyclic extensions see Mazur and Rubin \cite{MR}.

The permutation character determines the number of fixed points
of each cyclic subgroup. To distinguish $X_1$ and $X_2$ we use
their stabilizers. Each $H_i$ fixes a point of $X_i=G/H_i$ and
no point of the other set. For $K\le G$ put
\[
                    I_K(X)=\ind_{X^K\ne\varnothing}.
\]
Lemma~\ref{le:detect} expresses $I_K(X)$, up to a term common
to the class, as the length of the image of an integral matrix.
As $K$ runs through the stabilizers, nonnegative integer
combinations of $-I_K$ realize all integer-valued differences
within classes (Lemma~\ref{le:triangular}).

We realize the matrices one central extension of degree $p$
at a time. Two filtrations enter the proof. Powers of $p$ record
the orders of the torsion subgroups. Powers of $w=z-1$, for a
central generator $z$ of order $p$, record how the matrix of
localizations changes on lifting the Galois extension.
Sections~\ref{sec:arithmetic}--\ref{sec:directions} express
this change in terms of auxiliary characters.
Proposition~\ref{pr:interpolation} gives sufficient conditions
on the coefficients of $w$ and $w^2$ for a self-adjoint change
to be realizable. Any further self-adjoint change divisible by
$w^3$ is allowed. On the quotient by $1+z+\cdots+z^{p-1}$,
$w$ acts as $\zeta_p-1$, whose $(p-1)$st power is a unit times $p$.
Sections~\ref{sec:precision} and~\ref{sec:transport} give a
uniform precision bound and compatible coordinates throughout
the tower. In Section~\ref{sec:blocks} we use the relation
between $w$ and $p$ to construct a matrix whose contribution
to $(a_j(X)-a_j(Y))/2$ is
\[
            -\big(I_K(X)-I_K(Y)\big)\ind_{u\le j\le v}.
\]
At $p=3$ we construct the contribution at height one separately.
In Sections~\ref{sec:assembly}--\ref{sec:simultaneous} we combine
intervals and supply the common cyclic factors required by
Lemma~\ref{le:paired}.

To control class groups as well, we include the trivial and
cyclotomic characters alongside $T_pE$
(Sections~\ref{sec:count} and~\ref{sec:change}). First we equalize the orders of the
$p^j$-torsion in the class groups. To keep them equal, we use
coefficients whose two character projections vanish. The entries
of their elliptic projections generate the ideal $p^\lambda\Zp$,
where $\lambda=1$ in the split case and $0$ otherwise. Thus the
same construction controls all heights $j>\lambda$. For the
remaining height $j=1$ in the split case, the difference of the
Selmer ranks is determined by a localization image and the
class group ranks. Sections~\ref{sec:mark} and~\ref{sec:marked}
show how to prescribe this image and use it to control the
$p$-ranks. Section~\ref{sec:sharp} gives a sharp bound when
$[K:H]=p^2$.

The construction starts from the finiteness of
$\Sha(E/\Q)[p^\infty]$ in \eqref{eq:fin}, a consequence of
\cite{OAI}. Over the fields we construct, equality of two
consecutive torsion orders gives finiteness of the $p$-primary
subgroup (Corollary~\ref{co:stop}).

\section{Permutation lattices and relative group structure}\label{sec:comparison}
We first compare permutation lattices after inverting $p$.
The same integral models give the denominator estimate used
to control Selmer groups in Section~\ref{sec:precision}.

\begin{lem}\label{le:invert}
Let $R=\Z[1/p]$. For each irreducible complex representation of $G$ with
character $\chi$ there is a monomial model over $K_\chi=\Q(\chi)$
whose nonzero entries are roots of unity. Taking one character
per Galois orbit gives
\begin{equation}\label{eq:global-order}
 R[G]\simeq\prod_\chi M_{\chi(1)}(\OO_{K_\chi}[1/p]).
\end{equation}
If $X\sim Y$, then $R[X]\simeq R[Y]$ over $R[G]$.
\end{lem}
\begin{proof}
We construct the monomial model by induction on $|G|$. Pass to the
quotient by the kernel of the representation, so its centre is
cyclic by Schur's lemma. For cyclic $G$ a generator acts by a root of unity.
For a noncyclic group take a maximal abelian normal subgroup $A$.
It is self-centralizing, since otherwise its centralizer modulo
$A$ meets the centre of $G/A$ and we can enlarge $A$. If $A$ is
noncyclic its $p$-torsion contains a stable plane by the invariant
flag of a $p$-group. If $A=\langle a\rangle$ has order $p^e$,
$G/A$ embeds in the cyclic $p$-part of $\Aut A$. Take $xA$ of
order $p$. Its action is $1+up^{e-1}$ with $p\nmid u$, $e\ge2$.
Thus $x^p\in A^p$, and the sum of the first $p$ powers of the
action is $p\bmod p^e$. Adjust $x$ so $x^p=1$. The elements
killed by $p$ in $\langle A,x\rangle$ form the characteristic
plane $\langle a^{p^{e-1}},x\rangle$.

In either case there is a normal elementary abelian plane $D$.
The action on $D$ is a nontrivial unipotent action in dimension
two since the centre is cyclic. Thus $[G,D]=D^G$ is a line.
Faithfulness and Schur's lemma imply that every weight occurring
on $D$ is nontrivial on this line, hence has proper stabilizer. Its weight
space affords an irreducible representation of that stabilizer
inducing the original one. The character field contains $\mu_p$
by the central action. Every Galois automorphism fixing the
character therefore fixes the weight. It fixes the character on
the weight space as well, by applying the weight idempotent in
$\Q(\mu_p)[D]$ before taking traces. Induction of characters gives
the converse inclusion of fields. Inducing the monomial basis
from the stabilizer now gives the required basis.

Take one model per Galois orbit with character field $K_\chi$.
The map in
\eqref{eq:global-order} becomes an isomorphism over $\Q$,
as is seen after extending scalars to $\mathbb C$. The
coefficient of $g$ in the inverse image of a tuple $(X_\chi)$
is the regular trace of multiplication by $g^{-1}$ times that
tuple, divided by $|G|$. It equals
\begin{equation}\label{eq:reg-trace}
 |G|^{-1}\sum_\chi \chi(1)
        \Tr_{K_\chi/\Q}\tr(X_\chi\rho_\chi(g^{-1})).
\end{equation}
It belongs to $R$ for every integral tuple, proving
\eqref{eq:global-order}. For $X=G/H_X$ and the column module
$V_\chi$ of the $\chi$-factor the multiplicity module is
$\Hom_{R[G]}(V_\chi,R[X])=\Hom_{R[H_X]}(V_\chi,R)$.
The trace pairing is perfect after inverting $p$, since the
character fields are subfields of $p$-power cyclotomic fields.
In the monomial dual each basis orbit contributes a free rank-one
module or zero according as the stabilizing scalars are trivial
or not. Thus the multiplicity modules are free of ranks determined
over $\Q$, which proves the lemma by Morita equivalence.
\end{proof}

\begin{prop}\label{pr:compare}
Fix a pair $X_1,X_2$ as in Theorem~\ref{th:relative}.
The fields $F_1,F_2$ are nonisomorphic. At a place $v$ with
decomposition group $D$, their local algebras
are isomorphic exactly when $X_1|_D\simeq X_2|_D$. This holds for
cyclic $D$. For each prime $q$, isomorphism of the permutation
modules over $\Z_q$ is equivalent to isomorphism over $\F_q$ and implies
isomorphism of the $q$-primary Tate--Shafarevich groups, of all
$q^j$-Selmer groups and of the $q$-primary parts of the ordinary
and narrow class groups.
For our nonconjugate pair these modules are isomorphic exactly
when $q\ne p$.
\end{prop}
\begin{proof}
Fix $w\mid v$ in $L$ and take $D=D_w$. With one representative
$x$ per orbit and $D_x$ its stabilizer, we have
\[
          F_i\otimes_\Q\Q_v\simeq\prod_{x\in D\backslash X_i} L_w^{D_x}.
\]
Finite \'etale algebras split by $L_w$ are
classified by their $D$-sets. For cyclic $D$, fixed point counts for
all subgroups are character values and determine the orbit numbers by
descending induction. A global field isomorphism would extend to an
automorphism of $L$ and conjugate the stabilizers.

The entries of an equivariant matrix are constant on the $G$-orbits in $X_2\times X_1$.
Lift its coefficients orbit by orbit from $\F_q$ to $\Z$. An invertible
reduction gives determinant $D_0$ prime to $q$, hence an isomorphism
over $\Z_q$. Reduction gives the converse. Over $L$ the integral matrix and
its adjugate act between powers of $E$ and descend to maps between
$V_i=\Res_{F_i/\Q}E_{F_i}$ with both composites $[D_0]$.
Global and local Shapiro isomorphisms commute with localization and
Kummer maps, identifying the corresponding groups for $V_i$ with those
for $E/F_i$. Multiplication by $D_0$ is invertible on the indicated
groups. The same matrices act by integer powers on the tori
$\Res_{F_i/\Q}\mathbb G_m$. On id\`eles they preserve principal
id\`eles, local units and positivity at real places. Passing to
ordinary or narrow class groups gives the same two composites
and proves the assertion at $q$.

For $q\ne p$ extend scalars in Lemma~\ref{le:invert}
from $\Z[1/p]$ to $\Z_q$.
For $q=p$, an isomorphism modulo $p$ would induce an isomorphism
on the one-dimensional coinvariants. The image of the first distinguished
coset would be $H_1$-invariant with nonzero augmentation. Every
nonsingleton orbit has size divisible by $p$, so $H_1$ fixes a coset
of $H_2$. Equal orders imply conjugacy.
\end{proof}

At $q=p$ the augmentation of the $H_1$-invariants distinguishes
the two permutation modules. We compute the corresponding
image after passage to a quotient by a central norm. Let $H$ be a finite $p$-group
and $z$ a central element of order $p$.
On a transitive $H$-set, $z$ acts trivially or freely. This alternative
is constant on each Gassmann class. In the free case put
\[
 P_X=\Zp[X],\quad L_X=P_X/\nu P_X,\quad
 \OO=\Zp[\zeta_p],\quad \varpi=\zeta_p-1,\quad e=p-1 .
\]
Here $\nu=\sum_{a=0}^{p-1}z^a$ and $z$ acts on $L_X$ by $\zeta_p$.
Each $z$-orbit contributes one copy of $\OO$, so $L_X$ is free of
rank $|X|/p$ over $\OO$. Write
$I_K(X)=\ind_{X^K\ne\varnothing}$ for $K\le H$. Choose generating
sets $\mathcal T_K$ of $K$ and $S_H$ of $H$. Define the rectangular matrix
\[
           T_K=\big((t^{-1}-1)(s-1)\big)_{t\in\mathcal T_K,\ s\in S_H}.
\]

\begin{lem}\label{le:detect}
Let $X,Y$ be transitive, $z$-free and Gassmann equivalent. For
every $K\le H$ and $r\ge2$,
\[
 \ell\im(T_K\mid L_X/\varpi^r)-\ell\im(T_K\mid L_Y/\varpi^r)
                       =I_K(X)-I_K(Y).
\]
Here $T_K$ acts from $|S_H|$ copies to $|\mathcal T_K|$ copies.
\end{lem}
\begin{proof}
Put $L=L_X/\varpi^r$. The augmentation of $P_X$ modulo $p$
descends to $L$ since both $\nu$ and $z-1$ have zero augmentation
modulo $p$. The image of $(x_s)\mapsto\sum(s-1)x_s$
is the augmentation submodule, with quotient $k$ since $z-1$
is in the augmentation ideal and $X/\langle z\rangle$ is transitive.
The second map $x\mapsto((t^{-1}-1)x)_t$ has kernel $L^K$.
On each $K$-orbit on $X/\langle z\rangle$ the stabilizer of a
representative translates its fibre either trivially or through
all of $\langle z\rangle$. The corresponding invariant contribution
has length $r$ or one, since in the latter case it is killed by
$\varpi$. If the numbers of these two kinds of orbits are $a,b$, then
\[
 a+b=|\langle K,z\rangle\backslash X|,\qquad
 pa+b=|K\backslash X|,\qquad \ell L^K=ra+b .
\]
Both orbit counts are character averages. Thus $a,b$ and $\ell L^K$
agree for $X$ and $Y$.
It remains to compute the image of $L^K$ in the augmentation quotient.
A nonsingleton orbit has length divisible by $p$, and a translated
fibre gives only elements divisible by $\varpi$ when $r\ge2$.
A singleton with trivial translation gives a generator precisely
when $X^K$ is nonempty. Thus the image length of the composite
is $\ell L-1-\ell L^K+I_K(X)$. Subtracting the formula for
$Y$ gives the result.
\end{proof}

\begin{lem}\label{le:triangular}
Let $X_i=H/K_i$ run through a nonempty union of Gassmann
classes of transitive $H$-sets, up to isomorphism. Given integers
$c_i$, there are nonnegative integers $n_i$ such that
\[
 -\sum_i n_i I_{K_i}(X_j)=c_j+\gamma_{\cX}
          \quad(X_j\in\cX),\qquad
 \sum_i n_i\ll_H\max_{X_i\sim X_j}|c_i-c_j|.
\]
The integer $\gamma_{\cX}$ may depend on the class.
\end{lem}
\begin{proof}
Order the classes by increasing stabilizer order.
A point of $H/K_j$ is fixed by $K_i$ precisely when its
stabilizer contains $K_i$. Thus $I_{K_i}(X_j)=0$ if
$|K_j|<|K_i|$, and for equal orders it is $\ind_{i=j}$.
In the current class let $r_j$ be $c_j$ minus the contribution
already chosen. Take $n_j=\max_{X_i\in\cX}r_i-r_j$ there.
This gives the required differences and preserves the earlier
ones. Each new multiplicity is bounded by the initial maximum
difference plus the sum of the earlier multiplicities. The number
of sets is bounded in terms of $H$.
\end{proof}

\begin{prop}\label{pr:order}
Suppose the fields are locally isomorphic everywhere,
$E(F_i)=E(\Q)$ and the $A_i$ are finite. Their orders are equal.
Each $A_i$ is an orthogonal sum of hyperbolic planes on pairs of cyclic
groups of the same order.
\end{prop}
\begin{proof}
The torsion orders and height regulators agree, including the common
degree factor in relative heights. For one rational differential the
periods, local differential corrections, Tamagawa numbers and discriminants
agree by the local isomorphisms. Euler factors agree as well.
Apply the $p$-part of \cite[Theorem 2.3]{DD} to the equal induced
trivial representations. All factors of its quotient except the two
orders cancel, so their $p$-adic valuations agree.

The Cassels--Tate pairing on an elliptic
curve is alternating with divisible radical \cite[Introduction]{PS}.
On the finite primary part it is perfect. Pair an element of maximum
order with one on which it takes a value of that order, rescale to a
standard value and split off this nondegenerate plane. Induction proves
the assertion and uniqueness up to isometry for each list of multiplicities.
\end{proof}

For each $j$, the differences of multiplicities determine the
multiplicities up to an additive constant. The minimum in the
family determines this constant.

\begin{lem}\label{le:paired}
Let $(A_X)$ and $(B_X)$ be two families of finite abelian
$p$-groups on the same nonempty finite index set, all equipped
with perfect alternating pairings. Suppose
\[
 \ell A_X[p^j]-\ell A_Y[p^j]
       =\ell B_X[p^j]-\ell B_Y[p^j]\qquad(X,Y,\ j\ge1).
\]
There exists a finite abelian $p$-group $C$ with a perfect
alternating pairing such that $A_X\simeq B_X\perp C$ isometrically
for every $X$ if and only if
$\min_X m_j(A_X)\ge\min_X m_j(B_X)$ for every $j$.
\end{lem}
\begin{proof}
By the second difference in \eqref{eq:second},
$m_j(A_X)-m_j(B_X)$ is independent of $X$. It equals the
difference of the two minima and is even. If $C$ exists, this
difference is $m_j(C)$. Conversely, for each $j$ take half the
nonnegative difference as the number of hyperbolic planes of
length $j$ in $C$. Uniqueness of the
alternating form up to isometry, as in Proposition~\ref{pr:order},
gives the isometries.
\end{proof}

\begin{lem}\label{le:lower}
The bounds \eqref{eq:lower} hold. For some admissible pairs
in Theorem~\ref{th:relative}, every realization has $C_L\ne0$.
\end{lem}
\begin{proof}
Let $T$ be the integral matrix obtained by clearing denominators
in a rational permutation isomorphism. By Proposition~\ref{pr:compare},
$a=v_p(\det T)\ge1$. The adjugate argument gives $p^a A_1$
as a subquotient of $A_2$, and conversely. Put
$s_{i,j}=s_j(A_i)=\dim_k (p^{j-1}A_i)[p]$.
This dimension is nonincreasing under passage to subgroups
and, by duality, to quotients.
Thus $s_{1,j+a}\le s_{2,j}$ and $s_{2,j+a}\le s_{1,j}$. Consequently
\[
 2|d_j-d_{j-1}|=|s_{1,j}-s_{2,j}|
 \le\sum_i(s_{i,j}-s_{i,j+a}).
\]
For each $i$ we have
\[
 \sum_{j\ge1} j(s_{i,j}-s_{i,j+a})
   =\sum_{j\ge1}\min(j,a)s_{i,j}\le a\ell_0 .
\]
Thus $2C(d)\le2a\ell_0$. Summing without weights leaves only the first
$a$ terms of each sequence, so $M(d)\le a\max_i s_{i,1}$.
Equation~\eqref{eq:second} and the triangle
inequality give the other order bound. If $b\le h$, then $A_i[p^h]=A_i$,
contradicting $d_h\ne0$.

Let $S_0$ consist of the bad primes of $E$, $p$ and infinity, and put
$S=S_0\cup\mathrm{Ram}(L/\Q)$.
Write $G_S$ for the Galois group of the maximal extension of $\Q$
unramified outside $S$. The Kummer sequence, Shapiro's lemma and a composition series of
$\F_p[X_i]$ with trivial factors give
\[
 s_{i,1}\le\dim H^1(G_S,E[p]\otimes\F_p[X_i])
 \le |X_i|\dim H^1(G_S,E[p]).
\]
The kernel of restriction to the inertia groups at $S\setminus S_0$
in $H^1(G_S,E[p])$ is the inflation of $H^1(G_{S_0},E[p])$.
At each such prime inertia acts trivially on $E[p]$, and its maximal
pro-$p$ quotient is procyclic. The image of each restriction therefore
has dimension at most
two, and $\dim H^1(G_{S_0},E[p])$ is fixed. This
proves the ramification bound.

For an explicit obstruction take $t=a+2$ and
$B_1=(\Z/p^t)^2$, $B_2=(\Z/p)^{2t}$. Then $p^a B_1$ has exponent
$p^2$ whereas every subquotient of $B_2$ has exponent at most $p$.
Thus $C_L\ne0$ for this pair. Corollary~\ref{co:quadratic} determines the
order of growth of the minimum as $t$ varies.
\end{proof}

\paragraph{Finiteness over $\Q$.}
The finiteness theorem for elliptic curves over $\Q$
\cite{OAI} (see also \cite{check}) gives
\begin{equation}\label{eq:fin}
                    \Sha(E/\Q)[p^\infty]\ \text{is finite}.
\end{equation}
The restriction maps in \cite{OAI} have coefficients in
$E(\overline\Q)$. To compare kernels, represent a global
class by a torsor $V$. At a point of $V(\Q_v)$ choose an affine open and
an \'etale coordinate map defined over $\Q$ by taking a basis of
differentials from its coordinates. Its local image contains an open
neighbourhood and hence a rational coordinate value. The fibre there is
zero-dimensional, so the point obtained over $\Q_v$ has algebraic
coordinates. It gives a point of $V(\overline\Q)$ fixed by the local
Galois group. Extension of scalars gives the converse, including
at the real place.

If $\Sha(E/F)[p^\infty]$ is finite for some number field $F$,
then \eqref{eq:fin} also follows by restriction and corestriction.
Indeed, corestriction shows that $[F:\Q]$ kills the kernel of
restriction on the $p$-primary subgroup. This kernel is finite
by the finiteness of the $p^j$-Selmer groups.

\section{The obstruction from the class group}\label{sec:obstruction}

Throughout this section fix an isomorphism $E[p]\simeq k\oplus\mu_p$,
with the two
summands paired by the Weil pairing. Every subfield $F$ of $L$ is
totally real since $|G|$ is odd. Put $n=[F:\Q]$, $c(F)=r_p\Cl(F)$ and
$r(F)=r_p\Sha(E/F)$. The exact sequence
\[
 0\longrightarrow E(F)/pE(F)\longrightarrow\Sel_p(E/F)
      \longrightarrow\Sha(E/F)[p]\longrightarrow0
\]
reduces a comparison of ranks to a comparison of local conditions.
On the constant summand impose the unramified
condition at each finite place and on the multiplicative summand
the unit condition. The resulting group is
\[
 T(F)=\Hom(\Cl(F),k)\oplus
 \{x\in F^\times/F^{\times p}:\ v(x)\equiv0\bmod p
                                  \text{ for every finite }v\}.
\]
The divisor of $x$ divided by $p$ maps the second summand onto
$\Cl(F)[p]$ with kernel $\OO_F^\times/\OO_F^{\times p}$. Hence
\begin{equation}\label{eq:basic}
                       \dim T(F)=2c(F)+n-1 .
\end{equation}
Write $\cTate_v$ for this local condition, $\cK_v$ for the Kummer
image of $E$. They agree at good places away from $p$. At a finite
place both have dimension
\[
     d_v=1+\dim_k\mu_p(F_v)+\ind_{v\mid p}[F_v:\Q_p],
\]
where the last term is understood to be zero away from $p$.
For $\cK_v$ this follows from the open formal subgroup of $E(F_v)$
and the split torsion. At infinity the cohomology in degree one
vanishes. Let $S$ be a finite set of rational places containing infinity,
$p$ and the primes of bad reduction. Write $\cK_X,\cTate_X$
for the sums of these local conditions over the places of $F_X$
above $S$. Let $\cW_X$ be the image in the same local spaces of
the global classes satisfying the common conditions outside $S$.
The kernels of localization for $\Sel_p(E/F_X)$ and $T(F_X)$
coincide. Subtracting dimensions and using \eqref{eq:basic} gives
\begin{equation}\label{eq:local-difference}
 \dim\Sel_p(E/F_X)-2c(F_X)-|X|+1
 =\dim(\cW_X\cap\cK_X)-\dim(\cW_X\cap\cTate_X).
\end{equation}
Over $\Q$, $T(\Q)=0$ whereas $E(\Q)/pE(\Q)\ne0$ since
$E(\Q)[p]\ne0$. Hence $b_E>0$. Also $m_0>0$ since every
proper subgroup of $G$ lies in a maximal subgroup.

Each intersection on the right, modulo the common intersection,
injects into its local condition modulo $\cK_X\cap\cTate_X$.
Taking $F_X=F$ yields
\begin{equation}\label{eq:rough}
   \big|\dim\Sel_p(E/F)-2c(F)-n+1\big|
                       \le\sum_{v\mid p\ {\mathrm{or\ bad}}}d_v .
\end{equation}
When $E(F)=E(\Q)$, the term $\dim_k(E(F)/pE(F))$ is independent
of $F$. Since the right side of \eqref{eq:rough} is bounded
in terms of $E,p,n$, this proves the first assertion of
Theorem~\ref{th:first}.

For example, $E_1:Y^2=X^3-432$ has integral model
$y^2+y=x^3-7$ of discriminant $-3^9$. The $3$-division polynomial
$3X(X^3-1728)$ shows that $(12,36)$ and $(0,12\sqrt{-3})$
form a basis of $E_1[3]$. Since every completion above $3$ has odd degree over
$\Q_3$, it contains no primitive cube root of unity. Hence
$|r(F)-r(F')|\le4n$ whenever $c(F)=c(F')$ and
$E_1(F)=E_1(F')=E_1(\Q)$. In degree $27$ the groups
$C_3^{220}$ and $C_9^{110}$ violate this bound.

We refine \eqref{eq:rough} using the action of homomorphisms
between permutation modules. For a Gassmann class put
\[
  M_X=k[X],\quad M=\bigoplus_X M_X,\quad
  \cE=\End_{k[G]}M,\quad \cH_{XY}=\Hom_{k[G]}(M_X,M_Y).
\]
Let $e_X\in\cE$ be the projection onto $M_X$. For an
$\cE$-module $T$ write $T_X=e_XT$. Equip $M$ with the pairing
for which the points form an orthonormal basis and $\cE$ with
the transpose involution. For a $k$-subspace $T\subset M_X$
let $\cH_{XY}T$ be the sum of its images under all maps in
$\cH_{XY}$. Define
\begin{equation}\label{eq:defdelta}
 \delta_{XY}=\max_{T\subset M_X}(\dim T-\dim\cH_{XY}T).
\end{equation}
The maximum runs over all $k$-subspaces. Taking the perpendicular
of the image and transposing gives $\delta_{XY}=\delta_{YX}$.
This number is at most the corank of any single map in $\cH_{XY}$.

\begin{lem}\label{le:lag}
Every simple $\cE$-module is one-dimensional, with exactly one
$e_X$ acting as the identity. Let $T$ be a finite $\cE$-module
with a perfect alternating pairing for which transpose gives the
adjoint action. Then $T$ contains an $\cE$-stable Lagrangian
$B$, and $2\dim B_X=\dim T_X$ for every $X$.
\end{lem}
\begin{proof}
Every nonzero $k[G]$-module has a fixed vector, so $\dim M_X^G=1$
implies indecomposability. An endomorphism acting nontrivially on
the augmentation quotient is invertible by Nakayama's lemma. For $X\ne Y$
every map $M_X\to M_Y$ has zero augmentation, since a point
stabilizer of $X$ has no fixed point on $Y$. The ideal of matrices
with zero augmentation on each diagonal block therefore raises the
augmentation filtration, and its quotient is a product of copies
of $k$. A simple submodule of $T$ is an isotropic line.
Apply induction to its orthogonal complement modulo the line
and take the inverse image of the resulting Lagrangian.
The dimension formula follows from $e_X^*=e_X$.
\end{proof}

\begin{prop}\label{pr:upper}
Suppose $E(L)=E(\Q)$ and that $p$ and all primes of bad
reduction split completely in $L$. There exist $b_E$ submodules
$T^\alpha\subset M$ for $\cE$ such that for all $X,Y$ in the class
\begin{align}
 \frac{r(F_X)-r(F_Y)}2-c(F_X)+c(F_Y)
     &=\sum_{\alpha=1}^{b_E}
          (\dim T^\alpha_X-\dim T^\alpha_Y). \label{eq:vector}
\end{align}
In particular the absolute value of the left side is at most
$b_E\delta_{XY}$.
\end{prop}
\begin{proof}
Take $S$ to consist of the indicated places and infinity.
In \eqref{eq:local-difference} the two components of $\cW_X$
are exact annihilators by local Tate duality and Poitou--Tate
duality \cite[Theorem 6.2]{Ces}. The modules are finite \'etale away from $S$ and the
unramified conditions outside it are dual. In the symmetric form
induced by cup product and the Weil pairing, $\cW_X$ is therefore
maximal isotropic. So are the two local conditions, by local
duality for the principal polarization \cite[Proposition 4.11]{PR}
and by the unit criterion in local reciprocity. These spaces
are natural for $\cE$. Indeed Shapiro identifies the coefficients
with $E[p]\otimes M_X$, and unramified restriction is functorial.
At split places the local conditions are obtained by
tensoring with $M_X$.

Over the rational places let $A=\cK\cap\cTate$ and put
$P=\cK/A$, so $\cTate/A=P^*$ and $\dim P=b_E$. Intersect $\cW_X$
with $A^\perp\otimes M_X$ and project modulo $A\otimes M_X$.
The image $Z_X$ equals its perpendicular in
$(P\oplus P^*)\otimes M_X$, by $(B\cap C)^\perp=B^\perp+C^\perp$.
Its intersections $K'_X,T'_X$ with the two summands satisfy
\[
      \dim K'_X-\dim T'_X=\dim\Sel_p(E/F_X)-\dim T(F_X).
\]
Indeed, passing from \eqref{eq:local-difference} to the quotient
subtracts $\dim(\cW_X\cap(A\otimes M_X))$ from both dimensions.

Let $D_X$ be the projection of $Z_X$ onto $P\otimes M_X$.
Then $D_X=(T'_X)^\perp$. For $(x,y),(x',y')\in Z_X$ the rule
$(x,x')\mapsto y'(x)$ defines an alternating form on $D_X$
with radical $K'_X$. Indeed the choice of $y'$ is unique modulo
$T'_X$ and isotropy gives skew symmetry. On the direct sum of the
quotients $D_X/K'_X$ the adjoint is transpose. Take the inverse
image $B$ in $\bigoplus_X D_X$ of a Lagrangian from
Lemma~\ref{le:lag}. Thus
\[
                2\dim B_X=b_E n+\dim K'_X-\dim T'_X.
\]
Filter $B\subset M^{b_E}$ by successive coordinates. The graded
pieces are submodules of $M$. Subtract the equalities for two
sets $X,Y$ and use \eqref{eq:basic} and the Kummer sequence.
\end{proof}

For everywhere locally isomorphic fields the comparison also
works at places that do not split. At a rational place $v$ take
the direct sum of the local conditions over all places of $F_X$
above $v$ and put
\[
  N_{Xv}=\cK_{Xv}/(\cK_{Xv}\cap\cTate_{Xv}),\qquad
  U_{Xv}=(M_X^{I_v})_{\phi_v}
\]
with $I_v$ inertia and $\phi_v$ Frobenius. The space $U_{Xv}$ is the
unramified cohomology
of $M_X$ at $v$. Both local conditions are functorial in $M_X$. A
homomorphism of permutation modules lifts to an integral
one by lifting its entries on the orbits of pairs of points. It therefore
acts on the local Kummer sequences by the corresponding maps of
restrictions of scalars. Indeed an orbit of pairs gives restriction to the corresponding
compositum followed by norm, which preserves unramified classes
on the constant summand. Transposition gives the assertion
for the unit condition.
Filtering by places in the preceding proof expresses the left
side of \eqref{eq:vector} as a sum of differences of dimensions
of components of submodules of $N_v=\bigoplus_X N_{Xv}$.
Since $\dim N_{Xv}$ is independent of $X$, taking annihilators
in $N_v^*$ reverses the sign of each difference.

\begin{cor}\label{co:semi}
If $E$ is semistable at $p$, \eqref{eq:vector} holds without
prescribed splitting, and $b_E$ is the number of rational primes
of split multiplicative reduction. For arbitrary reduction at $p$,
complete splitting of $p$
alone suffices for \eqref{eq:vector}.
\end{cor}
\begin{proof}
Away from $p$ the torsion is unramified. For potentially good
reduction the finite inertia image in $1+pM_2(\Zp)$ is trivial,
and in the potentially multiplicative case a ramified quadratic
twist would give an eigenvalue $-1$. Thus the curve is semistable
there. At a good place over $p$ the isomorphism with
$k\oplus\mu_p$ extends over $\Zp$ by full faithfulness for absolute
ramification index $1<p-1$ \cite{Ray}. Base change and the flat
Kummer description \cite[Proposition 2.5(d)]{flat} give the
auxiliary condition over every completion. Good places away from
$p$ also contribute zero.

At multiplicative reduction let $\eta$ be the unramified splitting
character. The toric line has character $\omega\eta$ and the quotient
has character $\eta$, where $\omega$ is the mod $p$ cyclotomic
character. Taking a $p$th root of a Tate parameter representing a
point shows that the Kummer image lies on the toric line. This
descends from the quadratic splitting field by restriction and
corestriction. If $\eta\ne1$, comparison of the two characters gives
$\eta=\omega\ne1$ and $v\ne p$. Over any of the odd-degree completions the toric line
is then constant and its cohomology is the unramified line.
The local dimensions give equality with $\cTate_{Xv}$.
If $\eta=1$, dimension gives the full cohomology of the toric
line. Its intersection with the auxiliary condition consists of
units, also when $\omega$ is locally trivial since in that case
both auxiliary lines are unramified. Hence $N_v\simeq U_v^*$
naturally, by local duality. The dimension of $M_X^{I_v}$ equals the number of
inertia orbits. The image of $\phi_v-1$ on it has dimension that
number minus the number of decomposition orbits. Both numbers are
independent of $X$. Take the annihilator of the
chosen submodule of $N_v$ in $U_v$, then its inverse image
in $M_X^{I_v}$ and its perpendicular in $M_X$. This preserves
the original dimension differences, giving one summand of
\eqref{eq:vector} for each such place. If $p$ splits completely, the
tensor product argument applies there.
\end{proof}

\section{Coefficient orders and central extensions}\label{sec:arithmetic}
To construct $L/\Q$ we solve a Galois embedding problem at
each step of a central series of $G$ and twist the solution by
characters. We use one coefficient ring to study Selmer groups
alone and a second to control class groups at the same time. Write
$\GQ=\Gal(\overline\Q/\Q)$,
$T=T_pE$, $\rho_E:\GQ\to\Aut(T)$ and $\chi=\det\rho_E$. Its
reduction is the cyclotomic character $\omega$ modulo $p$.
Use either of the following representations $\rho$ and orders $\A$,
where $C$ denotes the constant character.
\begin{equation}\label{eq:orders}
\begin{array}{c|c}
 \rho&\A=\Zp[\rho(\GQ)]\\ \hline
 \rho_E&\A_E\subset\End_{\Zp}(T)\\
 (\rho_E,1,\chi)&\A_{E,C}\subset\A_E\times\Zp\times\Zp .
\end{array}
\end{equation}
On $\A_E$ let $*$ denote the adjoint for the Weil pairing.
On $\A_{E,C}$ it also interchanges the two character factors.
In both cases it
preserves the order since $\rho(g)^*=\chi(g)\rho(g)^{-1}$.
Fix complex conjugation $c$ and put $e_\pm=(1\pm\rho(c))/2$.
We extend $*$ by inversion on groups and write $\dagger$ for
the resulting adjoint followed by matrix transpose.

Write $\exp G=p^{a_G}$ and fix a precision $m\ge 2$. For a
finite $p$-group $J$ put
\[
 O=\Z/p^m,\quad A=\A/p^m\A,\quad
 \Lambda_J=A[J],\qquad\bar\Lambda_J=(A/pA)[J].
\]
The natural map from $A$ to the product of endomorphism rings
modulo $p^m$ need not be injective.
Let $\Delta_m$ be the joint image under $\rho$ in $A^\times$
and $\chi$ modulo $p^{m+a_G}$. Splitting in $\Delta_m$ means
complete splitting in the field cut out by this quotient.
Write $G_S$ for the Galois group over $\Q$ unramified outside $S$.

\begin{lem}\label{le:coeff}
In the eigenbasis of $c$ the order $\A_E$ has diagonal entries $\Zp$ and
off-diagonal ideals $p^u\Zp,p^v\Zp$ with finite $u,v\ge0$.
For $\A=\A_E$ the simple $\Lambda_J$-modules are either
$W=E[p]$ alone or two distinct characters whose product is the
cyclotomic character $\omega$ modulo $p$. For $\A_{E,C}$ include $k$ and
$k(1)$, counting
each isomorphism class once. Each simple module has endomorphism field $k$
and trivial $J$-action. Tate duality permutes their isomorphism
classes.
There is a finite set $\Sigma$ of places containing infinity,
$p$ and the bad primes such that for every such simple module $B$
and every finite $S\supseteq\Sigma$,
\begin{equation}\label{eq:strict}
 H^i(G_S,B)\longrightarrow\bigoplus_{v\in S} H^i(\Q_v,B)
 \quad\text{is injective for }i=1,2 .
\end{equation}
Any $J$-extension split at $\Sigma$ is disjoint from the field of $\Delta_m$.
\end{lem}
\begin{proof}
The projections $e_\pm$ give the asserted ideals. The action on
a rational invariant differential gives $\End_\Q E=\Z$. By
semisimplicity and Faltings's homomorphism theorem
\cite[Ch.~IV, Theorems 1.2 and 1.3]{MilneAV}, $T\otimes\Qp$
is irreducible. Hence both off-diagonal ideals are nonzero. In dimension two the Weil
adjoint is $x^*=\tr(x)-x$. If $u+v=0$ the residual algebra is full,
otherwise its semisimple quotient is $k\times k$, with distinct
characters by $c$. In the joint order the two off-diagonal
corners project isomorphically onto the Tate corners. The positive
diagonal corner contains the diagonal copy of $\Zp$ in $\Zp^2$
and the pair $(p^{u+v},0)$, hence is given by a congruence
modulo $p^b$ for some $0\le b\le u+v$. The negative corner
is its adjoint. For $b=0$ this gives a product. Otherwise the two
diagonal residues give the semisimple quotient, since the product
of opposite off-diagonal corners has zero diagonal residues.
This proves the assertion about the extra characters. The augmentation
ideal of $k[J]$ is nilpotent.

For a simple module $B$ the image $\Delta$ of $\GQ$ satisfies $H^1(\Delta,B)=0$.
Averaging suffices unless $B=W$ and $p\mid|\Delta|$. A nontrivial
unipotent generates the full transvection subgroup on its fixed line.
A conjugate with another fixed line exists by irreducibility and the two
generate $\mathrm{SL}_2(k)$. The central element $-1$ acts on cohomology
both trivially and by negation.

Start $\Sigma$ with infinity, $p$, the bad primes, two distinct good
primes away from $p$ and all prime factors of the product of the two
reduction orders. For the quantitative bounds keep the additional primes required
to split separate from $\Sigma$. For the class group construction one may
include it in $\Sigma$ before choosing the detecting primes.
By inflation--restriction, every nonzero class in $H^1(G_\Sigma,B)$
is nonzero on some element of the kernel of the action on $B$.
A cocycle representing the class and the action factor together
through a finite quotient. At a new prime with this Frobenius
representative the local class is nonzero, since all coboundaries
vanish on this element. Chebotarev and finiteness of $H^1(G_\Sigma,B)$
therefore allow us to detect all such classes at finitely many
additional primes. A strict class after enlargement is unramified at
the added primes and descends. This proves the first assertion of
\eqref{eq:strict}, also for the duals. Poitou--Tate gives the second.
The field of $\Delta_m$ is unramified outside $\Sigma$ by good
reduction away from $p$. Its intersection with a $J$-field split
at $\Sigma$ is therefore unramified at all finite places and
trivial by Minkowski.
\end{proof}

\begin{lem}\label{le:order}
There are nonnegative integers $b,u,v$ such that $\A_{E,C}$
consists of the triples
\[
 \left(\begin{pmatrix}a&p^u x\\p^v y&d\end{pmatrix},s,t\right),
 \qquad a\equiv s,\quad d\equiv t\pmod {p^b}.
\]
The entries of the elliptic components of triples $(T',0,0)$
in this order generate the ideal $p^\lambda\Zp$, where
$\lambda=\min(b,u,v)$. Then $\lambda\in\{0,1\}$, with
$\lambda=1$ exactly in the split case, which requires $p=3$ or $5$.
\end{lem}
\begin{proof}
The corner calculation in Lemma~\ref{le:coeff} gives the description.
Setting $s=t=0$ leaves the matrices
\[
 \begin{pmatrix}p^b\Zp&p^u\Zp\\p^v\Zp&p^b\Zp\end{pmatrix},
\]
which gives the ideal of entries.
Since $c$ separates the two lines, the congruence
$E[p^a]\simeq\Z/p^a\oplus\mu_{p^a}$ holds precisely for $a\le\lambda$.
Two independent rational cyclic subgroups $C,D$ of order $p^a$ give
a rational cyclic $p^{2a}$-isogeny $E/C\to E\to E/D$, the first
map being the dual isogeny. Indeed a $p^a$-division point of a
generator of $D$ maps to a point of order $p^{2a}$ in its kernel.
The classification of degrees of rational cyclic isogenies
\cite[Theorem 2.1]{DG} gives the stated restrictions on $p$ and $a$.
\end{proof}

For a $J$-extension split at $\Sigma$ with quotient map
$\psi_J:\GQ\to J$, a finite left $\Lambda_J$-module $N$ has the action
$\rho_J(\sigma)=\rho(\sigma)\psi_J(\sigma)$. We normalize cocycles on
each factor of the coefficient order.
When $\A_{E,C}$ is a product, we treat $\A_E$ and the pair of
characters separately. For $b>0$ we treat $\A_{E,C}$ as a single
factor with simple modules $k,k(1)$.
On a factor admitting the trivial module impose $x(c)=0$ and write
$\gamma=c$.
The normalized coboundaries are parametrized by $e_+N$ with
kernel $H^0(\Q,N)$. On a factor without the trivial module choose $\gamma$ of
pro-order prime to $p$ with no nonzero fixed vector on any
simple module.
For characters use the complement of the union of the two kernels.
In the irreducible case use $-1$ if available, or a nonidentity
determinant-one element of the prime-to-$p$ image. The determinant
kernel cannot be trivial since a cyclic image would commute with $c$.
Take the prime-to-$p$ part in the procyclic closure of a lift.
Then $\gamma-1$ is invertible. Averaging over the procyclic
group gives the normalization $x(\gamma)=0$.
For a simple module it gives a unique cocycle in each class.
Conditions involving $\gamma$ apply to the corresponding
factor. Throughout, $\delta=1$ if $k$ is a composition factor
of $E[p]$, and $\delta=0$ otherwise. Thus a nonsplit extension
of $k$ and $k(1)$ has $\delta=1$ and $\lambda=0$.

\begin{lem}\label{le:lift}
Fix a central step $1\to Z=\langle z\rangle\to H\to P\to1$ with $|z|=p$
and $H$ a quotient of $G$.
Suppose the $P$-field splits at $\Sigma$ and the extra prescribed primes.
At all old ramified primes $l$ assume $l\equiv1\bmod p^{m+a_G}$,
with decomposition generated by inertia. At any such place prescribe
a lift $g$ of its tame generator and the same power of $g$ lifting
its marked arithmetic Frobenius. Allow also such markings over split
good primes satisfying this congruence, and preserve any finite list
of required splittings disjoint from nontrivial markings. At finitely
many unramified places one may also specify unramified lifts of their
Frobenius values, consistently with these requirements. An $H$-lift
exists with one additional compensating prime.
One may further add a prime $*$ split in $\Delta_m$ at which
the chosen tame generator maps to $z$ and the Frobenius lift
maps to $1$. Both new
primes satisfy the congruence. At the compensating prime Frobenius acts trivially on
$k,k(1)$. On the simple constituents of $E[p]$ it either acts
trivially on all of them or has no nonzero fixed vector on any
of them.
\end{lem}
\begin{proof}
Fix all embeddings used for restriction before choosing any cochains.
Enumerate, with infinite repetition, all finite Galois subextensions
of a fixed algebraic closure and all elements of their groups.
For each entry Chebotarev gives a new unramified prime.
Choose a place above it with the specified Frobenius element
and extend the place to $\overline\Q$. Choose the remaining
places arbitrarily. Every element of every finite quotient of
$\GQ$ then occurs infinitely often as a Frobenius element for
these fixed embeddings. At a ramified prime the choice of a
Frobenius lift still permits multiplication by inertia.

At each marked place $g^l=g$, since $\operatorname{ord}(g)\mid p^{a_G}$. Thus
the prescribed power of $g$ satisfies the tame relation. Elsewhere one can lift
unramified maps. The central obstruction in $H^2(\Q,k)$ vanishes
locally, hence globally by restriction to $\Q(\mu_p)$, Brauer
reciprocity \cite[Example 2.14(e)]{MilneCFT} and corestriction, since
$[\Q(\mu_p):\Q]=p-1$. Start with a weak lift. Differences
from prescribed local lifts are characters. Correct all inertia
discrepancies, including the extra ramification of the weak lift,
by rational cyclotomic characters of conductor $l$ for $l\equiv1\bmod p$
and $p^2$ at $p$. Local class field theory gives all possible inertia
differences in this way. At infinity there is none.

Let $\mathcal S$ be the finite list of rational primes at which
unramified values remain to be corrected. Write $K=\Q(\mu_p)$,
let $K_P$ be the given $P$-field and put
\[
 U=K(\sqrt[p]{l}:l\in\mathcal S),\qquad
 M=K_P\Q(\mu_{p^{m+a_G}}).
\]
The classes of these primes in $K^\times/K^{\times p}$ are independent
by valuations, including at $p$ where the valuation is $p-1$.
Conjugation on $\Gal(U/K)$ acts through $\omega$.
The field $K_P$ is disjoint from the cyclotomic field by
Lemma~\ref{le:coeff}. Hence $\Gal(K/\Q)$ admits a central lift in
$\Gal(M/\Q)$ and acts trivially on every abelian quotient of
$\Gal(M/K)$. Applying this to $\Gal(U\cap M/K)$ gives $U\cap M=K$
since $\omega$ is nontrivial. At a new prime $q$ of good reduction
unramified in the corrected
weak lift, we can therefore prescribe arbitrary power residue
symbols on $U$ together with trivial Frobenius on $M$.
Include in $\mathcal S$ all places with prescribed local maps,
including those requiring zero correction. Under the chosen
identification
$\mu_p(\F_q)\simeq k$, the order-$p$ character of conductor $q$ sends
a listed prime $l$ to the value of $l^{(q-1)/p}$, which is the action
of Frobenius on $\sqrt[p]{l}$. The character has nontrivial inertia at $q$ also when all
prescribed values are zero.

It remains to prescribe Frobenius on the simple modules at $q$.
The intersection of $UM$ with the field cut out by these modules
over $K$ has $p$-power degree since $UM/K$ is a $p$-extension.
For prime-to-$p$ images this intersection is $K$. In the irreducible prime-to-$p$
case choose the determinant-one element above. In the other irreducible
case lift the required common quotient value to $\mathrm{SL}_2(k)$,
take its $p$-part and multiply by $-1$. The quotient is a $p$-group,
so this leaves its value unchanged and both eigenvalues are $-1$,
also for $p=3$. For characters inverse on the determinant kernel
choose both nontrivial there if possible, otherwise both are trivial.
Chebotarev now gives $q$. Its new inertia guarantees surjectivity,
and a Frobenius lift can be chosen to have image one, since the
decomposition group is contained in $\langle z\rangle$. Add $q$
to the list of places to be preserved. A second single-prime
character, at a prime split in the current field,
$\Delta_m$ and the required radical fields, with zero values on the
entire old list, gives the prime $*$. Normalize a tame generator and
scale this character to have value one on it.
\end{proof}

Extra splitting requirements enter only the finite lists in
the prime selection. The set of cohomology coordinates is unchanged. On
a factor with no nonzero fixed vector on its
simple modules a prime contributes neither $H^0$ nor $H^1$, by the tame sequence,
$q\equiv1\bmod p$ and induction on length.

\begin{lem}\label{le:points}
In such a tower, equality of ranks at the ends implies $E(L)=E(\Q)$.
Repeating the construction with all previous ramification split
gives successive linear disjointness.
\end{lem}
\begin{proof}
At each of the two split primes of good reduction the reduction
map is injective on torsion of order prime to the residue
characteristic. Thus $|E(L)_{\mathrm{tors}}|$ divides the product
in Lemma~\ref{le:coeff}. Thus reduction at each ramified prime is injective on
torsion. For an inertia element $\sigma$ and a point $P$, the difference
$\sigma P-P$ is torsion by rank equality and reduces to zero.
Hence every inertia group fixes $P$. These groups generate $G$
by Minkowski's theorem. The intersection with the preceding
compositum is unramified at every finite prime, so the same
theorem gives linear disjointness.
\end{proof}

\section{Local coordinates for normalized global cocycles}\label{sec:coordinates}
A single self-adjoint matrix describes localization for every
permutation module. Its graph contains the local values of
global cocycles. Linear equations on the graph cut out these
values, and the Kummer and unramified conditions then yield
the Selmer groups and the groups of unramified characters,
respectively.

All cochains are continuous and normalized at the identity.
At a central step $H\to P$ we take $J=H$ or $P$, possibly
with additional direct factors of order $p$. The places of
$\Sigma$ split completely in the corresponding extension. Take $S$ to be
$\Sigma$ together with the places
used for coordinates and ramification. Every place $l\in S\setminus
\Sigma$ is a good prime satisfying $l\equiv1\bmod p^{m+a_G}$.
For each factor used in the normalization, Frobenius at $l$
either acts trivially on every simple module or has no nonzero
fixed vector on any of them. The images of tame inertia and
Frobenius in $J$ commute, including in the independent cyclic
factors. Lemma~\ref{le:lift} gives these properties at the
compensating prime. Sections~\ref{sec:directions}
and~\ref{sec:transport} use primes split in $\Delta_m$, and
Section~\ref{sec:mark} also uses primes at which Frobenius acts
trivially on both simple characters.
For a finite left $\Lambda=\Lambda_J$-module $N$ put
$H^i_v(N)=H^i(\Q_v,N)$. The $O$-dual $N^D$ is
a left module via $*$, with the Tate twist in the evaluation pairing,
since $\rho(g)^*\rho(g)=\chi(g)$. A projective coordinate
is a functor $Y(N)=\Hom_\Lambda(Y_*,N)$ for a finite projective left
module $Y_*$. We use sums of $N$ and $e_\pm N$. Write
$Y^\dagger(N)=Y(N^D)^\vee$, where $\vee$ denotes the $O$-dual.
Use $\dagger$ for transpose with $*$ on entries. All evaluations in
local pairings include the chosen orientation of the invariant map.

We call a linear combination of cochain evaluations a coordinate.
At a tame place write $a(g)=g^{1/2}-g^{-1/2}$ for an element of
odd order, taking the square root in its cyclic subgroup.

\begin{lem}\label{le:tensor}
The normalized cocycle functors below, including those with specified
zero coordinates, have finite representing modules. A bilinear contraction
natural on $N^D,N$ for two represented functors with modules $M_1,M_2$
is an element of $M_1^\iota\otimes_\Lambda M_2$, where $x\cdot a=a^*x$
on the first module. A contraction vanishing after imposing relations
on both arguments is a sum of terms containing a relation on one side.
\end{lem}
\begin{proof}
On the kernel of the action through $\Delta_m\times J$ every cocycle
is a homomorphism.
Its maximal abelian quotient of exponent dividing $p^m$ is finite.
Indeed the elementary quotient is finite by finiteness of degree-$p$
extensions with the prescribed ramification over a fixed number field
(or by local class field theory locally), and the successive multiples
by $p$ give the claim. This quotient is characteristic in the kernel.
Use one generator per element of the resulting finite group with the
cocycle and normalization equations as relations. Additional coordinates
give additional relations. An injection into a projective coordinate
corresponds to a surjection on representing modules, as one sees by
testing against the cokernel.

Naturality means that moving a module map from the second argument
to the first applies its dual. A pure tensor $v^\iota\otimes w$ acts
on $(x,y)$ by $\langle x(v),y(w)\rangle$. The balancing identity
is precisely the adjoint identity for evaluation.
Evaluate the second argument at $\mathrm{id}_{M_2}$. Naturality then determines
the contraction by a linear functional on $\Hom_\Lambda(M_1,M_2^D)$.
This Hom is the $O$-dual of the indicated tensor. Finite $O$-modules
are reflexive, since $O$ identifies with the $p^m$-torsion of
$\Qp/\Zp$. Right exactness of tensor products now proves the last
assertion, including for noncommutative $\Lambda$.
\end{proof}

\begin{lem}\label{le:local}
At each finite place of $S$ there are projective coordinates $D_v,Q_v$,
a nonsingular skew-adjoint pairing $J_v$ on $D_v$ and a map
$d_v:Q_v\to D_v$ with radical entries, such that normalized local
cocycles and coboundaries have images
\[
          Z_v=(d_v Q_v)^\perp,\qquad d_v Q_v
\]
respectively. The kernel of $d_v$ identifies with $H_v^0$ and $J_v$
induces local duality. On a factor with trivial action on simple modules at a new place
we can take $D_v=N\oplus N$, $Q_v=N$, and, with inertia $\tau$ and
Frobenius $\phi$ acting by $g,s$,
\begin{align*}
 t&=g^{-1/2}x(\tau), &u&=s^{-1/2}x(\phi),\\
 a_v&=g^{1/2}-g^{-1/2}, & b_v&=s^{1/2}-s^{-1/2},\\
 d_v&=(a_v,b_v), & Z_v&=\{b_vt=a_vu\}.
\end{align*}
The form is $\langle t',u\rangle-\langle u',t\rangle$.
The unramified condition on classes pulls back to $t\in a_vN$ in $Z_v$.
\end{lem}
\begin{proof}
At $v\in\Sigma$ split the coboundary parameters as $Q_v\oplus Q'_v=N$
so that on each simple module, $Q'_v$ maps bijectively onto the coboundaries.
For characters use the locally nontrivial summands, one projection
for each such character. For a full matrix
algebra lift a complement to the invariants on $W$ using a basis.
Choose linear combinations of evaluations which read these parameters
invertibly on the coboundaries of simple modules. This is possible
separately on each simple module since the semisimple quotient is a
product of full matrix
algebras over $k$. After lifting, invertibility holds on every module
by its composition series. Subtract the unique such coboundary to
make the coordinate zero. Normalize the remaining coboundaries in the
same way. Their kernel is the projection of the invariants to $Q_v$,
isomorphic to the invariants since no invariant parameter lies in $Q'_v$.

Choose $D_v$ of dimension $\dim H_v^1(B)$ on each simple module $B$. The same
evaluation argument embeds normalized cocycles in $D_v$, bijectively
on simple modules and injectively in general by left exactness. Lift the local
cup pairing by Lemma~\ref{le:tensor} and take its skew-adjoint part.
This agrees on cocycles by graded commutativity and is nonsingular
on simple modules, hence everywhere. Coboundaries are orthogonal to cocycles.
Local Euler characteristic and duality give
\[
 \ell Z_v(N)=\ind_{v=p}\ell N+\ell H_v^0(N^D)+\ell Q_v(N),\quad
 \ell D_v(N)=\ind_{v=p}\ell N+\ell Q_v(N^D)+\ell Q_v(N).
\]
Indeed the Euler characteristic computes $\ell H^1_v(N)$, to which
one adds $\ell Q_v(N)-\ell H^0_v(N)$ for the surviving boundaries.
For the second equality both sides are additive and agree on simple modules.
Subtracting the length of the dual coboundary image proves equality
with the annihilator. The real place can be omitted by oddness.
At a new place with no cohomology take $Q'_v=N$, $D_v=Q_v=0$.

At the remaining new places $s,g$ commute and are $p$-elements.
Their square roots in the cyclic groups they generate are unitary
since the cyclotomic action is trivial modulo $p^m$.
If the residue cardinality is $l$ and $d$ is the order of $g$, then
$p^m\mid(l-1)/d$. Thus $\sum_{i=0}^{l-1}g^i=1$ in $\Lambda$.
The tame relation therefore gives $(s-1)x(\tau)=(g-1)x(\phi)$,
which is the asserted equation. Wild inertia and the prime-to-$p$
inertia kernel contribute no cocycle values. For the pairing one can
evaluate the cup extension on $\phi\tau=\tau^l\phi$. Its product
has central term $\langle x(\sigma),\sigma y(\sigma')\rangle$
for consecutive lifts of $\sigma,\sigma'$. The consecutive inertia
terms sum over $0\le i<j<l$ with entries
$\langle g^ix(\tau),g^jy(\tau)\rangle$. Splitting into $(l-1)/d$
complete periods and one last entry gives factors $(l-1)/d$ or
$\binom{(l-1)/d}2$, zero in $O$. This leaves, up to orientation,
\[
 \langle x(\phi),s y(\tau)\rangle-\langle x(\tau),g y(\phi)\rangle .
\]
Evaluation of this central relation identifies $H^2_v(O(1))$ with $O$,
as is also seen on an unramified character cupped with a tame one.
Choose the tame generator to normalize its sign and unit. This is
done once per place using scalar coefficients. With the square
roots inserted, the second argument has an extra common factor
$s^{1/2}g^{1/2}$. For a cocycle $(t,u)$ we have
$a_v(t,u)=d_v(t)$ and $b_v(t,u)=d_v(u)$. Thus $g-1$ and $s-1$
act by zero on classes, as do $g^{1/2}-1$ and $s^{1/2}-1$ since
the half powers are powers of $g,s$. This proves
the claimed form. Killing the restriction to inertia by a boundary
is exactly the displayed unramified condition.
\end{proof}

\begin{prop}\label{pr:graph}
One may choose combined coordinates $Y\oplus Y^\dagger$ on
$\bigoplus D_v$ with standard form
$J((t',u'),(t,u))=\langle t',u\rangle-\langle u',t\rangle$.
Writing $d=(a,b)$ for the combined boundary map, normalized global
cocycles are identified by their $t$ coordinates with
\begin{equation}\label{eq:graph}
       \ker R_F,\qquad R_F=a^\dagger F-b^\dagger,\qquad u=Ft
\end{equation}
for a self-adjoint matrix $F:Y\to Y^\dagger$. We call $t$ a
\emph{cocycle input} if $R_Ft=0$. The graph itself is defined on all
of $Y(N)$.
\end{prop}
\begin{proof}
First consider the local spaces at $\Sigma$ for simple modules. By
\eqref{eq:strict} and Poitou--Tate the global images for
dual simple modules are exact annihilators. For distinct duals take a
complement on one side and its annihilator on the other.
For $k$ take the unramified local subspaces as complement.
Indeed inertia evaluations at $p$ and at the primes
$l\equiv1\bmod p$ in $\Sigma$ give independent coordinates on
global characters by the single-prime cyclotomic characters.
Their common kernel is zero by class field theory over $\Q$.
Use these inertia values as inputs and the unramified values
as outputs on the constant factor, with dual coordinates on
$k(1)$. Over the integral order the local equations impose the
relations on inertia values at $l\ne p$. Identify $W$ with
its dual via the Weil pairing. The resulting form is symmetric and
the image is isotropic of
half the ambient dimension. From a dual basis of
a complement subtract half its Gram matrix times the original basis.
The complement is then isotropic, and the image projects
isomorphically onto the input space. Lift the basis over $A$.
If the form has matrix $J+E'$ with $E'$ in a matrix ideal
$\mathfrak a$, the change of basis $1-J^{-1}E'/2$ gives $J$
modulo $\mathfrak a^2$.
Nilpotence of the radical gives $J$ after finitely many steps.
Since this basis can mix places of $\Sigma$, we impose the
local conditions in the original decomposition.

Adjoin the new tame coordinates. On simple modules the global map to $Y$
is bijective. Indeed, relaxing unramified conditions at the new places
maps onto all their tame coordinates by the comparison sequence of
Poitou--Tate \cite[Theorem 6.2]{Ces}. The dual obstruction is strict at
$\Sigma$ and unramified elsewhere, hence zero by \eqref{eq:strict}.
The kernel before reading $t$ at $\Sigma$ is precisely the old group.
Here $S$ contains $p$, infinity and every ramified place, coefficients
are finite \'etale outside it and the local subgroups are open and
closed. The normalization on simple modules was checked above.

By left exactness the map to $Y$ is injective on every module, by
induction on length. Thus $Y_*$ surjects onto the module representing
normalized cocycles. Lift the projective generators for the $u$
coordinates through this surjection to obtain an extension $F_0$
of the output map. We first show that the image in $Y$ is
$\ker R_{F_0}$ for any such extension.

Take $t\in\ker R_{F_0}(N)$, a simple submodule $B\subset N$ and
$\bar N=N/B$. By induction the reduction of $t$ comes from a
normalized cocycle $\bar x$ over $\bar N$. The equation
$R_{F_0}t=0$ says precisely that $(t,F_0t)$ is orthogonal to the
local boundaries. By Lemma~\ref{le:local} it therefore lifts the
normalized local restrictions of $\bar x$ to local cocycles.
Lifting the discarded $Q'_v$ parameters as well gives lifts of
the local restrictions before normalization. The obstruction to lifting $[\bar x]$ in
$H^2(G_S,B)$ is locally zero and hence zero by \eqref{eq:strict}.
Choose a lift and adjust it by a coboundary to reduce to $\bar x$
as a cocycle. Its restriction to the closure of $\langle\gamma\rangle$
now takes values in $B$. Averaging there normalizes the lift without
changing its reduction. The remaining discrepancy in $t$ lies in
$Y(B)$ and is removed by the bijection on $B$.

It follows that the module of cocycle inputs is represented by $Y_*$
modulo the rows of $R_{F_0}$. Global reciprocity makes
$F_0-F_0^\dagger$ vanish on two inputs arising from cocycles. By
Lemma~\ref{le:tensor} and skew symmetrization,
\[
 F_0-F_0^\dagger=L R_{F_0}-R_{F_0}^\dagger L^\dagger
\]
for some $L$. Since $R_{F_0}$ vanishes on cocycle inputs, the self-adjoint
matrix $F=F_0-L R_{F_0}$ extends the output map on cocycles.
Applying the preceding kernel calculation to $F$ finishes the proof.
\end{proof}

\begin{lem}\label{le:changes}
At the new prime $*$ of Lemma~\ref{le:lift}, on each
factor normalized at $c$ admitting the trivial module, one may impose
$e_+t_*=0$ and omit the paired $e_-u_*$ row. Thus the constant
input is always deleted when present, the constant output is
retained and the Tate coordinates are reduced exactly if $\delta=1$. On
the reduced space use
the remaining boundary parameters. In either space a matrix $T_0$
from the local coordinates to the boundary parameters gives a change
\begin{equation}\label{eq:cayley}
 U=dT_0-(dT_0)^{\dagger_J},\qquad
 C_{T_0}=(1+U/2)(1-U/2)^{-1}.
\end{equation}
Here $B^{\dagger_J}=J^{-1}B^\dagger J$ for an endomorphism of
the local space. The map $C_{T_0}$ is an isometry, preserves local
classes on cocycles and takes graphs
to graphs. To first order in a parameter with adjoint sign $\sigma$,
it allows any change $L R_F+\sigma R_F^\dagger L^\dagger$ in the
corresponding coefficient of the graph matrix.
\end{lem}
\begin{proof}
At the place $*$ we have $b_*=0$. Pair a full graph vector with all
normalized global boundaries from $e_+N^D$. This gives zero by
self-adjointness. Every other local contribution is zero when the retained equations
hold. In the original coordinates at $*$ the remaining term, for
$n'\in e_+N^D$, is
\[
 \langle a_*n',e_-u_*\rangle
   =-\langle n',a_*e_-u_*\rangle .
\]
As $e_+^*=e_-$, testing against all $n'$ gives precisely the missing
equation $a_*e_-u_*=0$.
The unramified condition uses no further value of that row. This
argument concerns cocycles with the indicated coordinate zero. The count
for arbitrary inputs is restored in Proposition~\ref{pr:count}
and Lemma~\ref{le:count}.

The entries of $U$ lie in the radical. On $d^\perp$ the adjoint
term vanishes and $U$ lands in $\im d\subset d^\perp$. Hence the
Cayley transform and its inverse preserve the classes. Skew adjointness
for $J$ proves isometry and reduction modulo the radical proves
invertibility of the new input projection. As $C_{T_0}$ carries
$d^\perp$ onto itself, its new graph still intersects $d^\perp$
exactly in the transported cocycle inputs. Write $M_F=(1,F)^t$ in
block column notation. Then $d^\dagger JM_F=R_F$ and
$M_F^\dagger Jd=-R_F^\dagger$. If the parameter has square zero and its
adjoint is $\sigma$ times
itself, the coefficient of the graph variation is
\[
 M_F^\dagger J\bigl(dT_0-\sigma(dT_0)^{\dagger_J}\bigr)M_F
    =-R_F^\dagger T_0M_F-\sigma(T_0M_F)^\dagger R_F .
\]
Indeed a change of input parametrization pairs to zero against the
old graph. Since $T_0M_F$ is arbitrary this gives the asserted range. By
Lemma~\ref{le:tensor}, averaging with the
indicated adjoint sign gives all missing relation terms.
\end{proof}

\section{Reciprocity before passing to cohomology}\label{sec:cochains}
Equation~\eqref{eq:graph} fixes the values of $F$ on $\ker R_F$.
To compute how $F$ varies after adjoining a character, we choose
its values on the full input module compatibly with specialization.
A reciprocity formula for cochains gives this choice.

\begin{lem}\label{le:cochain}
The matrix of Proposition~\ref{pr:graph} can be chosen by a cochain
formula compatible with adjoining a central variable and a new tame
place. On specializing the variable to one and setting the new tame
input to zero the old principal submatrix is recovered entry by entry.
\end{lem}
\begin{proof}
Use the fixed restrictions of Lemma~\ref{le:lift}. On absolute local
two-cochains with coefficients $O(1)$ extend the invariant on cocycles
to an $O$-linear map $I_v$ with values in $O$, zero on unramified
cochains away from $p$ and
zero at infinity. These prescriptions agree by cohomological dimension
one of the residue field. An extension exists since $O$ is injective
over itself, by extending a character into $\Qp/\Zp$ and taking
$p^m$-torsion. On absolute global three-cochains choose a linear map $I$
with
\begin{equation}\label{eq:trace}
                     I(\dd h)=\sum_v I_v(h|_v).
\end{equation}
The sum is finite since continuous cochains with finite values factor
through finite quotients, and is zero for closed $h$ by reciprocity.
Extend again by injectivity. These choices remain fixed as $S$ grows.

Let $l_v$ denote the local normalization and coordinates, extended
linearly to one-cochains. We pair cochains $x$ in $N^D$ with
cochains $y$ in $N$. In both orders of the cup product we evaluate
the dual coefficient on the original one, with values in $O(1)$. Put
$B_v(x,y)=I_v(x\smile y-y\smile x)/2$.
We construct $L_v$ with
\begin{equation}\label{eq:localcor}
 J_v(l_vx,l_vy)-B_v(x,y)=L_v(x,y)-L_v(y,x),\qquad
 L_v(x,y)=0\quad\text{if }\dd y=0 .
\end{equation}
Include the discarded $Q'_v$ parameter as a free coordinate and denote
the enlarged coordinate map by $\tilde l_v$. Lift the universal normalized
local cocycle value by value to the projective coordinate module,
and add back the discarded boundary. This gives a trial cochain
$Px$ from $\tilde l_v x$ with $Px=x$ on cocycles. The choices can
be made on a common finite quotient. At tame places use ordered
powers $\tau^i\phi^j$, assigning the value
\[
  (1+\cdots+g^{i-1})x(\tau)+g^i(1+\cdots+s^{j-1})x(\phi)
\]
using large enough periods, and inflate through wild inertia. This
formula is defined without imposing the cocycle equation. It preserves
unramified inputs when the action is unramified.

Put $D=1-P$. On the enlarged coordinate maps the skew form
$J_v-B_v(P-,P-)$ vanishes on two inputs arising from cocycles. Their only relations
are $R_v=d_v^\dagger J_v$ on the main coordinates. By
Lemma~\ref{le:tensor} the difference is $U R_v-(U R_v)^\dagger$
for some $U$, by skew symmetrization. Take
\[
 L_v(x,y)=\langle\tilde l_v x,U R_v l_v y\rangle
             -B_v(Px,Dy)-\tfrac12 B_v(Dx,Dy).
\]
Expansion proves \eqref{eq:localcor}. In the unramified situation
$t=0$, $a_v=0$, so the expression vanishes. At a place with no
coordinates use the unique boundary obtained by inverting the
Frobenius difference, with the same vanishing on unramified inputs.
To ensure compatibility at each new tame place, make these choices
once over $A[C_{p^{a_G}}\times C_{p^{a_G}}]$ with formal group inertia and
Frobenius, the latter multiplied by the fixed Frobenius on the coefficients.
The congruence $l\equiv1\bmod p^{m+a_G}$ gives the tame
relation. Specializing the two generators to the commuting
images of inertia and Frobenius gives the choices at each new
place, including those without coordinates. At $\Sigma$ we
work over $A$.

For global one-cochains unramified outside $S$ put
\[
 K(x,y)=\sum_{v\in S}L_v(x,y)
       -\tfrac12 I(x\smile\dd y+\dd y\smile x).
\]
The differential of $x\smile y-y\smile x$ is
$\dd x\smile y+y\smile\dd x-x\smile\dd y-\dd y\smile x$.
Thus
\begin{equation}\label{eq:globalcor}
 \sum_{v\in S} J_v(l_vx,l_vy)=K(x,y)-K(y,x),\qquad K(x,y)=0
                                      \quad(\dd y=0).
\end{equation}
Here the terms of \eqref{eq:trace} outside $S$ vanish on the
unramified cup products.

Lift the universal global cocycle to a trial one-cochain $x_t$
on the projective module $Y_*$, with $x_t(1)=x_t(\gamma)=0$. Its input
map is the identity on simple modules, so is invertible. Precompose with its
inverse to have $t(x_t)=t$ exactly. This preserves all cocycle inputs.
Define
\begin{equation}\label{eq:matrix}
       \langle t',Ft\rangle=\langle t',u(x_t)\rangle-K(x_{t'},x_t).
\end{equation}
Naturality gives a matrix by Lemma~\ref{le:tensor}. Equation
\eqref{eq:globalcor} makes it self-adjoint and it extends the coordinates of cocycles.

For compatibility let $Y_{\mathrm{new,*}}$ have quotients the module
representing the new cocycles and $Y_{\mathrm{old,*}}$, the latter obtained by
killing the new variable minus one and the new tame generators.
Their common quotient is the old representing module. Indeed, at trivial
inertia a cocycle with zero tame value is unramified. At a new
place without coordinates this is automatic. The map from a module
to the fibre product of two quotients over the quotient by the sum
of their kernels is surjective. Indeed, for kernels $I_1,I_2$, two
lifts whose difference is $i_1+i_2$ with $i_j\in I_j$ become equal
after subtracting $i_1$ from the first and adding $i_2$ to the second.
Lift the new universal cocycle and
the old trial cochain together on a common finite quotient, with
zero at $1$ and $\gamma$. The input correction preserves this specialization
because the specialized coordinates were already $(t,0)$. The new $L_v$
vanishes there, proving exact compatibility. The same argument works
for several new places and a central quotient $H\to P$.
\end{proof}

For a character $\eta:\GQ\to k$ introduce a cyclic group
$\langle d\rangle$ of order $p$ and the homomorphism
$\sigma\mapsto d^{\eta(\sigma)}$. We call this extra cyclic
factor a \emph{direction}. The coefficient of $d-1$ modulo
$(p,(d-1)^2)$ is the derivative in that direction.

\begin{lem}\label{le:derivative}
Work on the parent group $J=P\times D$, where $D$ is a product of
previously adjoined independent cyclic directions. Use the reduction at
$*$ of Lemma~\ref{le:changes}. Let $V$ represent the cocycle inputs over
$\bar\Lambda_J$ and $X$ their universal cocycle. Set
\[
 \mathcal T=V^\iota\otimes_{\bar\Lambda_J} V,\qquad
 \varrho:\mathcal T\longrightarrow
          \mathcal T/\langle L(v):v\in S\rangle ,
\]
where $L(v)$ is the invariant of the contracted $X\smile X$ at $v$.
We quotient by the span of one tensor per place, with all
components taken together. The same change of local coordinates
will act on all the components.
There is a one-cochain $h$ on $G_S$ with
$\dd h=\varrho(X\smile X)$, with cyclotomic action on the values.
Suppose a new prime $q$ splits in the parent action field cut out by
$\Delta_m\times J$, and the integral universal parent cocycle has
Frobenius value zero there. Let $\eta$ be a conductor-$q$ character
with values in $k$, trivial on all old local groups and normalized by
$\eta(\tau_q)=1$. Introduce the cyclic direction $d^\eta$ and reduce
the old principal matrix modulo $p$. Write $\dot F$ for the coefficient
of $\varepsilon$ after setting $d=1+\varepsilon$ over $k[\varepsilon]/(\varepsilon^2)$.
Write $\dot F|_{V,V}$ for the tensor obtained by projecting both
factors from the projective input module to $V$. Then
\begin{equation}\label{eq:derivative}
                  \varrho(\dot F|_{V,V})=\pm h(\phi_q).
\end{equation}
The overall sign depends only on the orientation of cups and inertia.
Every skew-adjoint representative with this image can be attained
by coordinate changes specializing to the identity at $d=1$.
\end{lem}
\begin{proof}
The balanced tensor has cyclotomic action since
$\rho(g)^*\rho(g)=\omega(g)$ modulo $p$ and the group actions cancel.
More explicitly, the contracted two-cocycle has value
$X(g)^\iota\otimes gX(g')$ at $(g,g')$. Interchanging tensor
factors acts by negation on its cohomology class. Indeed the sum
with its interchange is the negative differential of
$g\mapsto X(g)^\iota\otimes X(g)$. This cochain vanishes at the
chosen Frobenius, so either consistent order gives the same
evaluation up to sign. The local span is stable under interchange. By local duality the
class becomes locally zero after applying $\varrho$. Localization is
injective for $H^2(G_S,\mu_p)$ by
Poitou--Tate, since a strict degree-one character of $\Q$ would be
everywhere unramified. This proves existence of $h$.

Put $R=k[\varepsilon]/(\varepsilon^2)$. For a mod-$p$ test module $N$ use
$N^D\otimes_k R$ and $N\otimes_k R$ with contraction
\[
  (x\otimes r,y\otimes s)\longmapsto
  p^{m-1}[\varepsilon]\,r(-\varepsilon)s(\varepsilon)\langle x,y\rangle_k\quad\text{in }O.
\]
This pairing is perfect and invariant under simultaneous
multiplication by $1+\varepsilon$. The factor $p^{m-1}$ identifies
$k$ with $O[p]$. On constant inputs the pairing extracts the
derivative. Evaluate \eqref{eq:matrix} on old cocycles
$x,y$. At the new place both restrictions vanish pointwise on the
parent, so the bilinear local correction has zero first variation.
At old places $\eta$ is zero. If $\dot y$ denotes the derivative of the
trial cochain in the
second argument, the derivative of its differential is
$\dd\dot y+Z$ with $Z=\eta\smile y$. Terms from the variation of
the first argument vanish since $\dd y=0$. Thus for the old inputs
$t'=t(x)$ and $t=t(y)$ we obtain
\[
 \langle t',\dot Ft\rangle
  =\langle t',u(\dot y)\rangle-K(x,\dot y)
                +\tfrac12 I(x\smile Z+Z\smile x).
\]
Since $\dot y$ can ramify at $q$, we apply
\eqref{eq:globalcor} at $d=1$ over $G_{S\cup\{q\}}$.
The inflated cochain $x$ is closed and vanishes on the entire local
group at $q$, so the new local terms vanish. The old input is fixed
and $\eta$ is locally zero there, whence $t_{\mathrm{old}}(\dot y)=0$.
After reduction at $*$ the omitted output pairs with a zero input.
Consequently
\[
 K(x,\dot y)=\sum_{v\in S\cup\{q\}}J_v(l_vx,l_v\dot y)
             =\langle t',u(\dot y)\rangle ,
\]
which cancels the first two terms.

In inhomogeneous notation $b(g,g')=\langle x(gg'),Z(g,g')\rangle$
satisfies
\[
 \dd b(g,g',g'')=\langle gg'x(g''),Z(g,g')\rangle
                    -\langle x(g),gZ(g',g'')\rangle .
\]
This follows by substituting the two cocycle equations. At every
listed place $Z=0$, and elsewhere $b$ is unramified. Equation
\eqref{eq:trace} therefore identifies the two terms under $I$.
We may therefore keep just the term $Z\smile x$. On the universal
tensor, up to the interchange above, its projection is
$\eta\smile\dd h=-\dd(\eta\smile h)$. By \eqref{eq:trace} only
$q$ contributes, where $h$ is unramified and $\eta(\tau_q)=1$.
The tame cup formula of Lemma~\ref{le:local} gives $\pm h(\phi_q)$.
Changing the primitive by a cocycle leaves this value unchanged.
Indeed applying \eqref{eq:trace} to the cup of that cocycle
with $\eta$ shows that its Frobenius value is zero, since all
other local terms vanish. This proves
\eqref{eq:derivative} by the tensor test of Lemma~\ref{le:tensor},
using the identity in one argument and all functionals annihilating
the local span.

Multiply the two coordinates at an old place by the same $d^{e_v}$.
This is an isometry. At $\Sigma$ perform it before the combined basis
change. Its derivative on cocycle inputs adds $e_v L(v)$ up to the common
orientation, because input reparametrization adds an old graph vector.
This removes the local span error. The derivative is skew-adjoint
since $\varepsilon^*=-\varepsilon$. Remove the remaining relation terms using
Lemma~\ref{le:changes} with parameter $d-1$. All changes lift to
the whole group ring. To justify the calculation in previously transformed coordinates,
extend the old isometry $C$ by the identity at $q$ and keep it
constant in $d$ on the parent. This is possible because $\eta$
is locally zero at the old places. Write
$CM_F=M_{F'}B$ for the resulting change of graph, with $B$ the
invertible input projection. Differentiating and pairing with
$CM_F$ gives
\[
 M_F^\dagger J\dot M_F=B^\dagger M_{F'}^\dagger J\dot M_{F'}B,
\]
since $M_{F'}^\dagger JM_{F'}=0$ kills the term containing $\dot B$.
Thus the derivative on cocycle inputs is evaluated on the
cocycles corresponding to the transformed coordinates. After reduction
at $*$ restrict the computation to the zero input on
the deleted axis. A reduced Cayley transform extends by the identity
on the omitted plane, and a local multiplier preserves both its
axes. Neither changes this restriction.
\end{proof}

\begin{lem}\label{le:row}
At $d=1$ over the parent we can clear the off-diagonal entries
of the new row and column integrally while preserving the old
principal matrix throughout the lift. On the simple constituents
of $E[p]$ the new diagonal acts by a common scalar
$\lambda_q\in k$. On $k$ and $k(1)$ it is zero when $\eta(\phi_q)=0$.
\end{lem}
\begin{proof}
For $t_q=0$ the new row vanishes on old inputs arising from cocycles by the integral
Frobenius assumption. Thus it is $U R_F$ by the presenting relations.
In \eqref{eq:cayley} use $T_0$ only from $t_q$ to the old boundary
parameters. The operator adds an old boundary times $t_q$ and adds
a linear combination of old relations to $u_q$, leaving $t_q$
unchanged. On $t_q=0$ the square of the operator is zero, so choosing
the sign to subtract $U R_F$ clears the row exactly. Self-adjointness
clears the column. The same calculation over the lifted ring fixes the old
coordinates at $t_q=0$. A matrix in $M_2(k)$ self-adjoint
for the Weil pairing is scalar, and in $k\times k$ the adjoint exchanges
the factors. For the trivial module the character $\eta$ itself
has tame input one at $q$, zero inputs at all old places and
$\eta(\phi_q)=0$ by the choice of Frobenius lift. Its value at $c$ is
zero. Thus the constant
diagonal is zero, and the same holds on the dual by adjunction.
The coordinate changes used above are the identity on simple modules
at the trivial new direction.
\end{proof}

\section{Choosing and eliminating auxiliary primes}\label{sec:directions}
Fix the lift of Lemma~\ref{le:lift} with the prime $*$.
Write $F^0$ for the graph after the reduction of
Lemma~\ref{le:changes} and before any auxiliary characters are added.
Retain all old places in $S$, including those at which we will
set the tame input to zero. Let $D$ be the product of the
independent cyclic factors already adjoined.
After choosing the directions we compose with the homomorphism
sending each generator to a power of $z$ and restricting to the
identity on $H$. The current upper group
is $H\times D$ and the parent is $P\times D$.

\begin{lem}\label{le:prime}
One can adjoin a prime $q$ with Frobenius $z$ in the initial $H$-field,
split in $\Delta_m$ and all previous directions, and a new order-$p$
character $\eta_q$ ramified only at $q$, zero on all old local groups.
In the parent the old integral universal cocycle vanishes at $q$.
The derivative on all previous coordinates can be any skew-adjoint
matrix representing a sum of tensors
\begin{equation}\label{eq:wedge}
 X(s)^\iota\otimes X(t)-X(t)^\iota\otimes X(s),\qquad
 s,t\in\ker(\GQ\longrightarrow\Delta_m\times P\times D).
\end{equation}
The zero derivative is allowed. The same choice of $q$ permits
the row and column operations of Lemma~\ref{le:row}.
\end{lem}
\begin{proof}
Include all primes required to split in the list of radicals
below, also those outside $S$. Let $\tau_*$ be the inertia generator at
$*$. It acts trivially in the parent
including all previous directions and $\Delta_m$. Use for $\gamma$ the
Tate normalizing element,
or $c$ for the joint order with $b>0$. Let $r$ be its order
on the finite action group, choose $rv\equiv1\bmod p$
and form the ordered product
\[
 \theta=\prod_{i=0}^{r-1}\gamma^i\tau_*^v\gamma^{-i}.
\]
It maps to $z$ in $H$ and to one in the parent and $\Delta_m$.
Write $X_m$ for the integral universal parent cocycle of the
reduced graph and $X$ for its mod-$p$ counterpart. On the Tate factor,
or on the whole order when $b>0$,
the equality $X_m(\gamma)=0$ and triviality of the action of
$\tau_*$ give
\[
 X_m(\theta)=v\sum_{i=0}^{r-1}\gamma^i X_m(\tau_*)=0 .
\] Indeed either $\gamma-1$ is invertible or $\gamma=c$
and the surviving value lies in $e_-$. For the product order
the constant coordinate of $X_m(\tau_*)$ is zero by the deletion,
hence so is that of $X_m(\theta)$. The multiplicative component
may remain. In this case replace $\theta$ by
$\theta^d c\theta^d c^{-1}$, $2d\equiv1\bmod p$.
On the kernel of the action the cocycle is additive, and
conjugation by $c$ negates its multiplicative value. This gives
$X_m(\theta)=0$ on every component and preserves the image $z$.
We evaluate the cocycles after undoing the coordinate changes,
which preserve the zero input on the deleted axis.

Choose $2u\equiv1\bmod p$ and put
$\theta_0=\theta^u c\theta^u c^{-1}$. This keeps all the preceding
properties and kills the action on the $p$th roots of every listed
rational prime, since $c$ inverts $\mu_p$. It also kills the primitive
$h$ of Lemma~\ref{le:derivative}. Indeed in the multiplication rule
from $\dd h=\varrho(X\smile X)$ all cross terms involving $X(\theta^u)$
vanish and those involving $c,c^{-1}$ cancel as in $cc^{-1}$.
Thus $h(c\theta^u c^{-1})=-u h(\theta)$, also when
$\delta=0$ and $X(c)$ may be nonzero.

Multiply $\theta_0$ by commutators $[s,t]=sts^{-1}t^{-1}$ as in
\eqref{eq:wedge}. On this kernel the cocycles are additive, the
images in $H$ are central, and the action on the radical fields is
abelian. Thus none of the constraints changes. On this kernel
$h(st)=h(s)+h(t)-\varrho(X(s)^\iota\otimes X(t))$. Comparing
$st$ with $[s,t]ts$ gives
\[
 h([s,t])=\varrho\bigl(X(t)^\iota\otimes X(s)
                         -X(s)^\iota\otimes X(t)\bigr).
\]
Interchanging $s,t$ reverses the sign, and products of commutators
add the prescribed values since $X$ vanishes on them. Values on the action
kernel form a submodule since conjugation realizes the action, whose
span is the whole group ring by Lemma~\ref{le:coeff}. Consequently
one may put arbitrary ring coefficients on an endpoint.

Take a common finite quotient for these actions, integral cocycles,
radicals and $h$. Apply the fixed-embedding version of Chebotarev
once to the resulting element. The radical conditions give local
vanishing of the conductor-$q$ character at all old places. Scale
it at the normalized inertia to give $\eta_q(\tau_q)=1$ and adjust
the Frobenius lift so $\eta_q(\phi_q)=0$. This preserves the old
unramified values. Its new ramification makes the direction
independent. Apply Lemmas~\ref{le:cochain}--\ref{le:row}.
Clearing the row leaves the entire old principal matrix unchanged
and therefore preserves its derivative.
\end{proof}

All three operations retain the variables in $D$. The old
principal matrix specializes over $A[H\times D]$, the new
off-diagonal entries vanish at $d=1$ over $A[P\times D]$, and
the derivative is prescribed over $\bar\Lambda_{P\times D}$.

\begin{lem}\label{le:eliminate}
Set $w=z-1$. Specialize each $d_q$ to $z^{l_q}$, with
$l_q\in k$ and $l_q\lambda_q\ne1$ on the Tate factor. For
$C=\{q:l_q\ne0\}$ put
\[
 U_l=\sum_{i=0}^{l-1} z^{(l-1-2i)/2},\qquad
 D_C=\diag(U_{l_q}^{-1})_{q\in C}.
\]
Use representatives $1\le l\le p-1$ and halve exponents modulo $p$.
In the formulas below the index $0$ denotes the old coordinates.
Unused direction inputs are set to zero.
After specialization the effective old matrix and the eliminated
inputs are
\begin{equation}\label{eq:schur}
 T_C=(D_C-F_{CC})^{-1}F_{C0},\quad
 f=F_{00}+F_{0C}T_C,\quad
 t_C=T_Ct_0+\xi,\qquad \xi\in(wN\cap N^z)^C .
\end{equation}
The old output is $ft_0$. Each solution for $t_0$ has precisely
$|wN\cap N^z|^{|C|}$ lifts to the full set of inputs.
\end{lem}
\begin{proof}
All these specializations give surjections onto $H$ by central
twisting, because the map at $*$ is unchanged and the quotient is still
$P$. At a used prime the new inertia is $z^l$ and Frobenius $z$ is
its power. Since
$z^{l/2}-z^{-l/2}=(z^{1/2}-z^{-1/2})U_l$, the local condition is
$t_q\in wN$ and $w(U_lu_q-t_q)=0$. The unit $U_l$ is central
self-adjoint with augmentation $l$. At an unused prime only $t_q=0$
is required. Cross terms between different new primes and between
them and the old coordinates lie in $(w)$ by row clearing and specialization.
Consequently the conditions on the active coordinates are
\[
 t_C\in(wN)^C,\qquad
 (D_C-F_{CC})t_C-F_{C0}t_0\in (N^z)^C .
\]
The matrix $D_C-F_{CC}$ has nonzero diagonal entries
$l_q^{-1}-\lambda_q$ on the simple constituents of $E[p]$ and
$l_q^{-1}$ on the character factors. The off-diagonal entries
vanish modulo the radical.
It is therefore invertible. Both the matrix and its inverse preserve
the two submodules in the displayed conditions.
As $F_{C0}$ has entries in $(w)$, the particular solution $T_Ct_0$
already belongs to $(wN)^C$. All other solutions differ by $\xi$
as in \eqref{eq:schur}. The entries of $F_{0C}$ kill $\xi$, giving
the stated old output. Self-adjointness follows from
$F_{0C}=F_{C0}^\dagger$ and $D_C^\dagger=D_C$.
\end{proof}

\paragraph{Specialization of the module of cocycle inputs.}
To omit a set $I$ of directions over the parent, set $d_i=1$ and $t_i=0$ for $i\in I$.
Keep the other variables, including those introduced later. Then
the local inertia at a prime indexed by $I$ is trivial. The vanishing
of its tame coordinate on a cocycle is equivalent to being unramified
there. Indeed a local multiplier is invertible, and a change by a
boundary does not affect a tame value at trivial inertia. The new
direction characters are zero at all earlier places. Thus the
specialized cocycles are exactly the cocycles with the places indexed by
$I$ removed, in the induced coordinates. If we reduced at $*$, the
zero condition on its deleted input is preserved
as well.

More explicitly, let $\widetilde Y_*$ represent the enlarged input,
let $R$ generate its relation submodule and let $I_*$ be the kernel
of the projection to the retained projective input $Y_*$. Here
$I_*$ includes both the coefficient ideal and the omitted input
generators. A map out of $\widetilde Y_* /(I_*+\langle R\rangle)$
is exactly a cocycle input with these specializations. Consequently,
with $\widetilde V$ and $V$ the two quotients representing cocycles, the natural map
\[
             \widetilde Y_*\longrightarrow
                   Y_*\times_V\widetilde V
\]
is surjective by the two-quotient argument of Lemma~\ref{le:cochain}.
In particular relations project onto relations. Given a kernel value
$X(s)$ in the quotient, multiply $s$ by
powers of the omitted tame inertia generators to make its
action trivial in those directions. This changes
neither the retained action nor the retained cocycle value. One may
therefore lift a kernel value together with any chosen projective
representative. This argument works over $A$ and over $A/pA$.

\begin{lem}\label{le:pair}
Any derivative allowed by Lemma~\ref{le:prime} can be used with
total coefficient one in the first $w$-layer, by introducing a pair
of auxiliary primes. Setting both variables to one recovers
the original matrix.
\end{lem}
\begin{proof}
Prescribe the derivative $M$ at the first prime. Keeping its variable
independent, prescribe at the second a derivative restricting to $M$
at $d_1=1,t_1=0$. Write $M$ as a sum of skew tensors of kernel endpoints
and skew relation terms, using Lemma~\ref{le:tensor}.
Lift each endpoint and each relation separately by the preceding
specialization argument, then take skew parts. The new matrix
is allowed by Lemma~\ref{le:prime} and has the required restriction. For
the resulting scalars $\lambda_1,\lambda_2$ on the
Tate module, put $l_2=1-l_1$. The conditions
$l_i\lambda_i\ne1$ exclude at most two values of $l_1\in k$,
so a choice exists for every odd $p$. The character factors
impose no further constraint. The Schur complement term
$F_{0C}T_C$ lies in $(w^2)$, so the first coefficient changes
by $(l_1+l_2)M=M$. Setting $l_1=l_2=0$ instead recovers the
original matrix.
\end{proof}

\section{Interpolation in powers of \texorpdfstring{$z-1$}{z - 1}}\label{sec:interpolation}
Put $w=z-1$, $\nu=\sum_{a=0}^{p-1}z^a$, $e=p-1$ and $n_{\max}=me$. Let
$\cB_n$ denote the additive group of
self-adjoint matrices on the old coordinates with entries in
$w^n A[H]$, for $n\ge1$. Then $\cB_{n_{\max}+1}=0$ and
\begin{equation}\label{eq:graded}
 W_n=\cB_n/\cB_{n+1}
   =\{M\text{ over }\bar\Lambda_P:M^\dagger=(-1)^n M\}
                 \qquad(1\le n\le n_{\max}).
\end{equation}
Indeed on each coset of $\langle z\rangle$ multiplication by $w$
identifies the quotient of the integral cyclic group ring by the
norm $\nu$ with the augmentation ideal. The quotient is $\Zp[\zeta_p]$,
with uniformizer $\zeta_p-1$ of ramification degree $e$.
The augmentation ideal is saturated and reduction modulo $p^m$
gives $me$ successive quotients. In the associated graded ring the group
coefficients multiply
in $\bar\Lambda_P$, and $w^*=-z^{-1}w$. Each order corner is free over $\Zp$.
For a diagonal corner of $\A_{E,C}$ use an integral basis of
two elements, including when its projections agree modulo $p$.
Taking the signed part is exact by averaging.
In \eqref{eq:graded} the coefficient of $w^n\widetilde M$ is the
reduction $M$ of $\widetilde M$ over $\bar\Lambda_P$. We write $[B]_n$
for this coefficient of a matrix $B$ with entries in $(w^n)$,
including rectangular matrices. In particular $(B)_1=[B]_1$
for $B\in\cB_1$. Multiplication by $p$ raises the filtration
degree by at least $e$, since
$pw^n\in(w^{n+e})$ for $n\ge1$.

Use $Y_*$ now for the reduced projective input module over
$\bar\Lambda_P$ and $\pi_0:Y_*\twoheadrightarrow V$ for the quotient
representing cocycles. Let $X$ denote the corresponding universal
cocycle. Put
\[
 \Omega=\ker(\GQ\to\Delta_m\times P),\qquad
 V'=X(\Omega),\quad U_0=V/V',\quad Y'_*=\pi_0^{-1}(V').
\]
All tensors in this section are over $\bar\Lambda_P$ unless specified.
Write $W_1^0$ for the inverse image in $W_1$ of the image of
$(V')^\iota\otimes V'$ in $V^\iota\otimes V$. Put
\[
 D_1=\im\big((Y'_*)^\iota\otimes Y'_*\to Y_*^\iota\otimes Y_*\big)^-,
 \quad W_2^0=\ker(W_2\to U_0^\iota\otimes U_0),\quad Q_2=W_2/W_2^0 .
\]
Here the superscript minus denotes the skew-adjoint part. The maps
to tensors on the cocycle quotient and to $U_0^\iota\otimes U_0$ are
induced on both factors
by $\pi_0$ and by $Y_*\twoheadrightarrow V\twoheadrightarrow U_0$,
respectively.
Fix a $k$-linear section $s:W_1\to\cB_1/\cB_3$, by lifting group
elements coefficientwise, taking skew parts and multiplying by
$(z-z^{-1})/2$. It is well defined on coefficients modulo $p$ since
$pw\in(w^3)$. It acts separately on entries before taking adjoints.

\begin{lem}\label{le:codim}
The dimensions of $U_0$ and $Q_2$ are bounded solely in terms of
$E,p,G$, independently of $m$ and all coordinate multiplicities.
\end{lem}
\begin{proof}
In $\rho(\GQ)\cap(1+p^n\A)$, $n\ge1$, the leading coefficients
modulo $p$ give increasing $k$-subspaces of $\A/p\A$, since taking
$p$th powers carries each leading coefficient to the next level.
Lift a basis adapted to this flag at first occurrence. Together
with generators modulo $p\A$ the lifts generate densely by successive
approximation. The determinant on the Tate projection recovers the cyclotomic character,
so $\Delta_m\times P$ has bounded generator number. The cocycle
modulo $V'$ factors through this group. Its values generate $U_0$,
since a nonzero quotient on which the universal cocycle vanishes
would represent the zero input. Its generator values suffice and
$\dim_k\bar\Lambda_P$ is fixed. Now $\dim Q_2\le(\dim U_0)^2$.
\end{proof}

\begin{prop}\label{pr:interpolation}
Given $A_0\in W_1^0$, there are a subspace $D'_1\subset D_1$ of
codimension at most $2|Q_2|^2$ and a fixed $c_2\in Q_2$ such that
every self-adjoint $f$ satisfying
\begin{equation}\label{eq:affine}
 \begin{aligned}
 f-F^0&\in\cB_1,\qquad (f-F^0)_1=A_0+A,\quad A\in D'_1,\\
 \pr_{Q_2}\big((f-F^0)-s(A_0+A)\bmod\cB_3\big)&=c_2
 \end{aligned}
\end{equation}
is the effective matrix \eqref{eq:schur} of an $H$-extension
above the given parent, with the old local prescriptions and cyclic
decomposition groups. The same matrix works for all transitive
$H$-sets. Different target matrices may use different specializations
of the auxiliary directions.
At most $4p+n_{\max}+3$ new auxiliary primes ramify.
In particular one may add any element of $\cB_3$ to a solution
of \eqref{eq:affine}.
If $A_0=0$ we can in addition take $c_2=0$, with at most
$6p+p\lceil(n_{\max}-1)/p\rceil$ auxiliary primes of nonzero inertia.
\end{prop}

We vary the subset of auxiliary primes at which the twisting
character is nontrivial. A mixed difference in $r$ primes lies
in $\cB_{r+1}$ (Lemma~\ref{le:degree}). A final pair of primes
lets us prescribe its image in $W_{r+1}$ (Lemma~\ref{le:support}).
A colouring argument then realizes every matrix satisfying
\eqref{eq:affine}, independently of the lifts of these images
(Lemma~\ref{le:color}).

For a function $f$ on the subsets of a finite set, define
\[
 \partial_A f=\sum_{D\subseteq A}(-1)^{|A|-|D|}f(D).
\]

\begin{lem}\label{le:degree}
Adjoin a sequence of auxiliary primes indexed by $I$, each
with zero derivative, and fix an allowed $l_i\ne0$ at each.
Call these primes the candidates. Adjoin a final pair with
derivative $M$ on all preceding directions. Let $f(D)$ be the
effective matrix obtained using the candidates in $D\subseteq I$
and the final pair. For nonempty $A\subseteq I$,
\[
                     \partial_A f\in\cB_{|A|+1}.
\]
Let $F_{\mathrm{pre}}$ be the graph with all candidate variables present,
just before adjoining the final pair. To calculate
$[\partial_A f]_{|A|+1}$ for $|A|<n_{\max}$ and
$[f(\varnothing)-F^0]_1$, omit the final pair from elimination and use
\begin{equation}\label{eq:formal}
               F_{\mathrm{pre}}+\tfrac12(z-z^{-1})\widetilde M
\end{equation}
in place of the preceding matrix. Here $\widetilde M$ is any
skew-adjoint lift, retaining the candidate group variables.
\end{lem}
\begin{proof}
Expand in powers of $d_i-1$ of degree less than $p$ in each variable,
including the two variables of the final pair, which we call
the terminal variables. Specializing $d_i$ to $z^{l_i}$ makes
$d_i-1$ divisible by $w$. Separate the diagonal units
$D_C-\diag(\tilde\lambda_q)$, with lifts of the residual
diagonals on each factor, from the radical remainder in the inverse
in \eqref{eq:schur}. Expand by a finite geometric series with a common
nilpotence bound for the finitely many subsets. Each product corresponds
to a path from the old coordinates
through new indices and back. Each new index on the path
belongs to the set $C$ in \eqref{eq:schur}.

An entry joining two distinct blocks and involving $l$
different candidate variables outside its endpoints has degree at
least $l+1$ in $w$. A terminal variable, an endpoint variable or
a repetition supplies the extra degree. Otherwise consider the last
index adjoined among the
endpoints and variables. If
it is an endpoint, the off-diagonal entries of its row vanish
integrally over the parent when its variable is set to one,
with all earlier variables retained.
If it is an external candidate, its first derivative on the preceding
matrix was zero modulo $(p,w)$. The monomial already contains a factor of $w$, so the
inclusion $pw\in(w^{1+e})$ gives the extra degree. For a constant term
use the same integral vanishing. For the direct term on the old
coordinates with nonempty support the last external variable gives the
same estimate. A diagonal factor needs only the $l$ external degrees.

A path visiting $r$ distinct candidates and $s'$ primes of the final pair
has at least $r+s'+1$ crossings if it visits a new block.
Adding external degrees gives at least the number of distinct
candidate indices involved plus one, with one further degree for
a terminal visit. Inclusion--exclusion retains exactly the terms
involving all of $A$ and no others. In leading degree no terminal
is visited and no factor contains two terminal variables counted
with repetition. A factor containing one terminal variable uses its derivative
on the parent modulo $p$ and contributes the combined coefficient
$(l_1+l_2)M$. A lift error in $(p,w)$ increases degree. Indeed an extra $w$
does so directly, and an extra $p$ multiplies an already positive
degree and increases it by $e$. These are
exactly the terms of \eqref{eq:formal}, with the same conclusion
for $[f(\varnothing)-F^0]_1$. Several factors in a single product may
each contribute one
derivative. The full Schur complement of \eqref{eq:formal}
includes all such products in their original order, since
$w$ is central.
\end{proof}

\begin{lem}\label{le:support}
Before choosing the final pair, we may jointly prescribe
$[f(\varnothing)-F^0]_1$ in $W_1^0$, each $[\partial_{\{i\}}f]_2$
in a coset of $W_2^0$, and $[\partial_A f]_{1+|A|}$ arbitrarily
in $W_{1+|A|}$ for every $2\le |A|\le n_{\max}-1$.
The candidate data determine the singleton cosets modulo
$W_2^0$ before the final pair is chosen.
\end{lem}
\begin{proof}
In the parent with all candidate directions let $\mathsf X$ be the
universal cocycle. Correct an absolute element $g$ by powers
of the candidate inertias to make all its new directions trivial.
Its original action and old cocycle values do not change.
For a candidate inertia $\tau_i$ use the kernel evaluation
\begin{equation}\label{eq:inertiarow}
 R_i(g)=\mathsf X([\tau_i,g])
       =(d_i-1)\mathsf X(g)-(\rho_J(g)-1)\mathsf X(\tau_i),
\end{equation}
where $\rho_J$ includes the group action. This identity follows
from the cocycle rule and centrality of $d_i$. Fix one projective
representative of $\mathsf X(\tau_i)$ for all $g$. It is a unit
times $t_i$ plus $d_i-1$ times a row, since undoing the local
normalization adds only a boundary and the square root and local
multipliers are units reducing to one at trivial directions.
Thus the lifted row vanishes at $d_i=1,t_i=0$. Old kernel endpoints
can likewise be lifted separately with any prescribed representatives
over the old module, by Lemma~\ref{le:pair}.

Compare two choices $F_0,F_1$ in \eqref{eq:formal} on the same
subset $C$ of chosen primes. Write $T_j$ for their respective elimination
maps and $N_j=\binom{1}{T_j}$. Since
$F_jN_j=\binom{f_j}{D_C T_j}$, self-adjointness gives
\begin{equation}\label{eq:schurdiff}
                 f_1-f_0=N_0^\dagger(F_1-F_0)N_1 .
\end{equation}
Fix one of the two choices, write $F$ for its matrix, and let
$T_{C,i}$ denote the $i$th block row of the elimination map,
$i\in C$. Use a superscript $(0)$ for the constant parent coefficient
over $\bar\Lambda_P$ with all candidate variables set equal to one.
The inverse in \eqref{eq:schur} is block diagonal at degree zero,
so
\[
 [T_{C,i}]_1=(l_i^{-1}-F_{ii}^{(0)})^{-1}[F_{i0}]_1 .
\]
This inverse exists by reduction on simple modules, even when
$F_{ii}^{(0)}$ is nonscalar. Write the fixed representative of
$\mathsf X(\tau_i)$ as $u_i t_i+(d_i-1)B_i$ with $u_i^{(0)}=1$,
and let $B_{i0}^{(0)}$ be its auxiliary row $B_i$ restricted to
the old columns at degree zero. Define
\[
 P_i=\pi_0\bigl([T_{C,i}]_1+l_i B_{i0}^{(0)}\bigr)\in V.
\]
After substitution $t_C=T_Ct_0$ the row in \eqref{eq:inertiarow}
has entries in $(w)$. Taking its degree-one coefficient and projecting
to $V$ gives
\begin{equation}\label{eq:span}
                      l_i X(g)-(\rho_P(g)-1)P_i .
\end{equation}
In particular $P_i$ depends on the matrix but is independent of $g$.
The values in \eqref{eq:span} span $V$ for every $P_i$.
Indeed they are cocycle values, so their span is a submodule. On
a simple quotient killing this span, $X$ would become a
normalized coboundary. Such a coboundary vanishes by the choice
of $\gamma$, including on the trivial module. This contradicts the
nonzero quotient map representing
a cocycle input.

For $A=\varnothing$ use two old kernel endpoints in
\eqref{eq:wedge} and then lift the relation terms as described below.
For singletons the relevant kernel is
\[
 \ker(V^\iota\otimes V\longrightarrow U_0^\iota\otimes U_0)
   =\im\big((V')^\iota\otimes V\big)+\im\big(V^\iota\otimes V'\big)
\]
by right exactness, with both images taken in $V^\iota\otimes V$.
To obtain the symmetric part, pair one $R_i(g)$ with one old
kernel endpoint. This changes $[F_{i0}]_1$ on the old side through
$V'$ and leaves $F_{ii}^{(0)}$ unchanged. Hence the possible change
of $P_i$ lies in $V'$. In \eqref{eq:schurdiff} we may therefore
use the same $P_i$ on either side modulo the image of
$(V')^\iota\otimes V'$. Formula~\eqref{eq:span} now gives all
mixed tensors modulo this image. To fill the image itself use two
old endpoints and an extra factor $d_i-1$, which leaves $P_i$
unchanged. Skew symmetrizing the terminal derivative gives the
symmetric part at degree two because $w^*\equiv-w\bmod w^2$.

The tensor chosen for $A=\varnothing$ has both factors on
old coordinates. It changes each singleton coefficient only in
the displayed kernel, since one factor still lies in $V'$ at
this degree. To correct the relations for $A=\varnothing$,
use a multiplier supported on old coordinates. For an old relation the
coefficients on the old columns are
$a^\dagger F_{00}-b^\dagger$, and on the candidate columns
they are $a^\dagger F_{0C}$, using the old boundary parameters.
The first derivative of $F_{00}$ at a candidate is zero and
$F_{0C}$ has zero constant term over the parent. The contribution
of the latter after substitution has an additional factor $T_C$
of positive degree. Thus the lifted relation correction has zero
singleton image in $U_0^\iota\otimes U_0$.

Proceed by increasing cardinality. For $|A|\ge2$ take two distinct
$i,j\in A$, use $R_i(g),R_j(g')$ and multiply one endpoint by
$\prod_{\alpha\in A\setminus\{i,j\}}(d_\alpha-1)$. Keep these
factors in the lift. Missing any index makes the term zero.
No constant $i,0$ or $j,0$ term is changed, so both $P_i,P_j$ stay
fixed. The two endpoints give one $w$ each, the product gives
$|A|-2$ more and the terminal derivative gives one. Write $v_i(g)$
for \eqref{eq:span} and $\tau$ for interchange of tensor factors.
By \eqref{eq:schurdiff} the resulting coefficient on cocycle inputs
is, up to a nonzero scalar,
\[
       (1+(-1)^{|A|+1}\tau)
            \bigl(v_i(g)^\iota\otimes v_j(g')\bigr).
\]
Indeed each leading $w$ changes sign under the adjoint, and each
extra variable supplies the nonzero scalar $l_\alpha$. The $v_i(g)$
and $v_j(g')$ independently span $V$, so these coefficients span
the required signed part, including at $p=3$.

At every stage lift old relation rows by the corresponding current
local relations and multiply by $\prod_{i\in A}(d_i-1)$, including
the empty product. The first variation in Lemma~\ref{le:changes}
gives their signed parts, after dividing by the nonzero product of
the $l_i$. By Lemma~\ref{le:tensor} these terms span the kernel of the
map from tensors on the projective input module to tensors on
the cocycle quotient. For $A\ne\varnothing$ they leave the
$P_i$ unchanged. Distinct supports of the same size are
incomparable under inclusion, so the prescriptions at that
size are independent. They determine a single derivative $M$
for the final pair of primes.
\end{proof}

\begin{lem}\label{le:color}
Let $B=B_1\supseteq\cdots\supseteq B_{t+1}=0$ be a filtration of
a finite abelian group. On a sufficiently large finite set $I$ one
can colour every subset $A$ of size $1\le j\le t$ by an element of
$B_j/B_{j+1}$ so that for any lifts $b_A\in B_j$ of the colours,
the sums $\sum_{\varnothing\ne A\subseteq T} b_A$, $|T|=t$, cover $B$.
\end{lem}
\begin{proof}
Choose independent uniform colours and put $u=|I|$, $s_j=|B_j/B_{j+1}|$.
At step $j$ fix a target and arbitrary values for all smaller subsets.
If a fraction at least $\delta_{j-1}$ of $t$-sets already match
modulo $B_j$, the expected number matching modulo $B_{j+1}$ is
at least $\delta_{j-1}\binom ut/s_j$. Changing the colour of one
$j$-element subset changes the
count by at most $\binom{u-j}{t-j}$. Exposing colours in order,
the conditional expectation martingale has increments in intervals
of this length. The exponential moment bound $\exp(\lambda^2 L^2/8)$
for a centred variable in an interval of length $L$ and optimization
in $\lambda$ bound the probability of less than half the stated mean by
\[
 \exp\left(-c\,\frac{\binom ut^2}
 {\binom uj\binom{u-j}{t-j}^{\,2}}\right)\le\exp(-c' u^j).
\]
There are at most $\exp(O(u^{j-1}))$ choices of the target
and of the lifts for smaller subsets. Set $\delta_0=1$ and
$\delta_j=\delta_{j-1}/(2s_j)$. By the union bound the probability
that any of these choices fails at any step tends to zero as
$u\to\infty$. Thus one colouring works for all lifts.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:interpolation}]
Choose an initial pair for $A_0$. For each $A\in D_1$ choose
$2p|Q_2|$ optional pairs, always keeping preceding directions
independent. Express $A$ with both endpoints in $Y'_*$ and lift them
separately by Lemma~\ref{le:pair} through all preceding
directions before taking skew parts. An endpoint that is a relation
may start with a zero evaluation.

Compute the coefficient of $w^2$ after subtracting the lift
under $s$ of the coefficient of $w$.
In $Q_2$ the contributions of distinct early pairs add. Indeed in
the direct block a cross term uses one variable from each of two
pairs. It is the coefficient of the earlier variable in the
later derivative. At most one lifted endpoint changes, leaving the other
in $Y'_*$, so its image in $U_0^\iota\otimes U_0$ vanishes. In the Schur
term the two cross factors already have degree one and the inverse
is used only at degree zero, diagonal by primes. Clearing the row over
the ring of all earlier variables makes
its leading off-diagonal coefficient independent of their
specializations. In a later derivative of an earlier row the
endpoint on the old coordinates still lies in $Y'_*$.
This proves additivity, allowing arbitrary internal terms of each
pair and an arbitrary offset from the initial pair.

For each $A$ retain $2p$ optional pairs with the same
image in $Q_2$. By the pigeonhole principle this image is
constant on some $B\subset D_1$ of density $\alpha\ge1/|Q_2|$. In
normalized Fourier notation put $g=1_B$.
The annihilator $D'_1$ of all characters with
$|\widehat g|\ge\alpha^{3/2}/\sqrt2$ has codimension at most
$2/\alpha^2$ by Parseval. On it the large coefficients in the
Fourier inversion of $g*g*\check g*\check g$, $\check g(x)=g(-x)$,
are nonnegative and the trivial one is $\alpha^4$. The remaining
absolute sum is at most $\alpha^3\sum|\widehat g|^2/2=\alpha^4/2$.
Thus $D'_1\subset B+B-B-B$. Use $p-1$ copies for each minus sign.
Exactly $2p$ pairs suffice, including repetitions, and their offsets
sum to zero.

Adjoin the candidates of Lemma~\ref{le:degree} and make
the final derivative zero on the whole earlier matrix when all
ordinary candidates are absent. Every nonempty-support term of
Lemma~\ref{le:support} has this property. With no candidates selected
the final pair contributes a
constant term in $Q_2$. Its single
derivative against any earlier direction vanishes there, and a product
involving both final variables and an earlier
one has degree at least three. In the degree-two term of the Schur complement only the
leading off-diagonal entries of the two final rows occur.

For nonempty differences first keep the early directions as variables
and include their coordinates among the old ones. Lemma~\ref{le:degree} applies
over that full ring. On substitution only their constant terms can
enter the lowest allowed degree. Eliminating the used early coordinates
afterwards gives the same answer as simultaneous elimination by
block substitution. A nonempty difference in this further Schur
term either has another cross factor of positive degree or comes
from several nonempty differences, each contributing an extra
power of $w$. Thus the leading coefficients of the differences
on the old principal block are independent of the earlier choices.
Compute them with the early variables set to one
and their inputs zero. To lift this derivative with the candidate variables present,
apply the specialization argument before Lemma~\ref{le:pair}
to the earlier indices alone.
In a term supported on $A\ne\varnothing$ retain the explicit
factors $d_i-1$ and lift each $R_i(g)$ by the commutator formula
\eqref{eq:inertiarow}, correcting $g$ by early inertias. Use an
inertia representative of the form $u_i t_i+(d_i-1)B_i$ before
specialization and its projection afterwards. These lifts vanish
when $d_i=1,t_i=0$ even with the early variables still present.
Relation terms retain their full product of $d_i-1$. This proves
the asserted vanishing of the final derivative on the entire early
matrix when the ordinary candidates are absent.

Put $t=n_{\max}-1$. Since $Q_2$ is fixed before the candidates are
adjoined, we can take enough candidates to find a subset as large
as required below with a common singleton offset $\beta\in Q_2$.
Restrict to that subset. Apply Lemma~\ref{le:color} to the subgroup of $\cB_2$
with zero $Q_2$ image, filtered with successive quotients
$W_2^0,W_3,\ldots,W_{n_{\max}}$. Subtract the same lift of the singleton
offset from each singleton difference. Prescribe the resulting colours
by Lemma~\ref{le:support} and choose the final pair. For $|T|=t$,
\[
 f(T)=f(\varnothing)+\sum_{\varnothing\ne A\subseteq T}\partial_A f .
\]
Write $c_{\mathrm{comp}}$ and $c_{\mathrm{term}}$ for the offsets of the
initial and final pairs in the absence of candidates. The optional
offsets sum to zero and the section $s$ is linear, so every sum has
second projection
\[
                        c_2=c_{\mathrm{comp}}+c_{\mathrm{term}}+t\beta .
\]
For any fixed choice of early pairs realizing $A_0+A$, subtract
$f(\varnothing)$ and $t$ times the chosen lift of $\beta$ from a
target in \eqref{eq:affine}. The remainder belongs to the filtered
subgroup just used. The colouring lemma realizes that remainder for
every lift of the prescribed colours.
This proves \eqref{eq:affine} with a single system
of primes. The initial pair, at most $2p$ optional pairs, $t$
candidates and the final pair use at most $4p+n_{\max}+3$ primes.

\paragraph{The case $A_0=c_2=0$.}
For $A_0=0$ omit the initial pair.
The remaining $2p$ pairs have total image zero in $Q_2$.
In the final selection use subsets of size
$t=p\lceil(n_{\max}-1)/p\rceil$, continuing the filtration by zero
quotients as necessary. Choose $(p-1)|Q_2|+1$ disjoint sets of
auxiliary primes successively. For each set choose a further pair
of primes as in Lemma~\ref{le:support}, treating all preceding
characters as independent variables. When the coefficients of
the set are zero, the first variation for the first prime of
the pair vanishes on the entire preceding matrix. The same
holds for the second prime when the first has coefficient zero.

For each pair let $\gamma\in Q_2$ be its second-order
contribution when all other coefficients are zero. These
contributions add. Indeed a mixed term of degree two in $F_{00}$
is the linear term in an earlier variable of the later derivative,
which vanishes by the preceding construction. In the Schur
complement the inverse is diagonal modulo $w$, and both
off-diagonal blocks vanish modulo $w$. The vanishing of the
later derivative on the earlier rows therefore excludes mixed
terms here as well.

Choose $p$ pairs with the same $\gamma$ and vary the auxiliary
coefficients only in the last of their associated sets. The
constant contribution in $Q_2$ is $p\gamma=0$. Each nonempty
finite difference has the same leading term as when the earlier
coefficients vanish, since any dependence on them introduces
another factor of $w$. In each set we use the pigeonhole principle before choosing
the final pair to retain sufficiently many candidates with a
common singleton contribution $\beta$ in $Q_2$. Thus
$t\beta=0$ for the selected set. In the filtered
group subtract the value at the empty subset and $t$ times a lift of
$\beta$ before applying Lemma~\ref{le:color}. It then gives every
prescribed higher coefficient. The $2p$ optional pairs, the $p$ final pairs and the $t$
selected primes use at most $6p+t$ ramified primes.
\end{proof}

\paragraph{Reduction to the two characters.}
We will also apply this proposition with the coefficient image
$k\times k$ of $(1,\omega)$ at precision one. In this application
use the action group $\im\omega\times P$ in the definition of
$\Omega$. All preceding arguments apply with the paired characters
alone. In Lemma~\ref{le:prime} use $\gamma=c$ and in
Lemma~\ref{le:eliminate} every $l_q\in k^\times$ is allowed.
The element used in Chebotarev's theorem is a product of
conjugates of inertia at $*$ and commutators. Each acts
trivially on the higher cyclotomic field, so the primes satisfy
the congruence at the original precision. The filtration
has $e$ nonzero quotients, so for $p=3$ the selection with
$t=e-1$ uses only singletons. This version will be used in
Lemma~\ref{le:small}, before lifting to the full order.

\section{Selmer groups and a uniform bound on the precision}\label{sec:precision}
For either order in \eqref{eq:orders} project the graph of
\eqref{eq:schur} to $\A_E$. Throughout this section $A,\A$
refer to the Tate projection. Coordinates absent on this factor
are omitted. In particular the reduction at $*$ occurs exactly
when $\delta=1$. Let $L'$ be the resulting
$H$-field and $K=(L')^{\langle z\rangle}$ the parent $P$-field.
For a transitive $H$-set $X$ and $1\le j\le m$ put
$N_j=E[p^j]\otimes_{\Z/p^j}(\Z/p^j)[X]$, with diagonal Galois action.
Use $\LL_X$ for the inverse image of local Kummer conditions in
the old coordinates. At $\Sigma$ take it in the original local
decomposition and then change basis. Elsewhere at good primes away
from $p$ use the unramified condition of Lemma~\ref{le:local}.
Under the local Shapiro isomorphism the double coset
decomposition identifies restriction to inertia with the
restrictions to the inertia subgroups at the places above
the prime. Good reduction identifies the local Kummer image
with unramified cohomology there. After reduction at $*$ keep
$t_-\in w e_-N_j$, $u_+\in(e_+N_j)^z$. These are the surviving components of the
conditions $t\in wN_j$ and $u\in N_j^z$. Write $o_z(X)$ for the
number of $z$-orbits and $n_z(X)$ for the number of length-$p$ orbits.

\begin{prop}\label{pr:count}
At level $j$ write $D_X^E(f)\bmod p^j$ for
$t\mapsto(t,ft)\bmod\LL_X$ on the retained input space over
$N_j$, using the local conditions at that level. Let $d_{\mathrm{act}}$ be the
number of auxiliary primes with
$l_q\ne0$ in \eqref{eq:schur}. For every $1\le j\le m$,
\begin{equation}\label{eq:count}
 j\rk E(F_X)+a_j(X)=
 \ell\ker(D_X^E(f)\bmod p^j)-\delta j o_z(X)+2d_{\mathrm{act}}n_z(X).
\end{equation}
Here the maps for all $j$ are reductions of one square integral
matrix $D_X^E(f)$ on free $\Zp$-lattices. We call this the
Selmer matrix and omit $f$ when it is fixed.
For the regular set $X=H$ its local ambient lattice is
symmetric hyperbolic, and the condition lattice is a right
$H$-stable self-orthogonal direct summand of half rank.
\end{prop}
\begin{proof}
By Shapiro's lemma and the Kummer sequence,
\[
 \ell\Sel_{p^j}(E/F_X)=j\rk E(F_X)+\ell H^0(G_S,N_j)+a_j(X).
\]
Indeed $H^0(G_S,N_j)\simeq E(F_X)[p^j]$ accounts for the torsion
in $E(F_X)/p^j E(F_X)$. The local Kummer inverse images lie in the
local cocycle spaces, so they impose all the equations of
\eqref{eq:graph}.
If $\delta=1$, to pass from normalized global cocycles to classes
multiply their number by $|H^0|/|e_+N_j|$. The restriction to zero input
at $*$ is undone by multiplying by $|a_*e_+N_j|$, since
normalized global boundaries realize exactly those shifts. Since
$a_*$ is a unit times $z-1$, the ratio after cancelling
$H^0$ is
\[
 \frac{|a_*e_+N_j|}{|e_+N_j|}
   =\frac{1}{|(e_+N_j)^z|}=p^{-j o_z(X)} .
\] If $\delta=0$ there are
neither surviving boundaries nor invariants. On a length-$p$ orbit
the intersection of the augmentation lattice modulo $p^j$ with
invariants consists of constant vectors killed by $p$. Indeed the
sum of the coordinates of a constant vector with entry
$x$ is $px$. Each Tate direction on such an orbit contributes $p$ choices
of $\xi$, while a fixed point contributes one. This
accounts for the last term by \eqref{eq:schur}.

For the lattice assertion use the Weil pairing to identify the
coefficient dual. The two alternating signs of the cross pairing and
the coefficient pairing give a symmetric hyperbolic form. At $\Sigma$
the Kummer inverse image equals its annihilator by local duality for
$[p^j]$ and the canonical polarization \cite[Proposition 4.11]{PR},
using the symmetric line bundle $\OO(p^j[0])$.
The annihilator lies in $Z_v$ since the inverse image
contains boundaries, and on $Z_v$ this is the assertion for classes.
Reduction onto lower conditions is surjective by lifting local points
with the same point and lifting boundary parameters. A basis of the
half-dimensional reduction modulo $p$ lifts to independent primitive
columns. Their length at $m$ already equals that of the condition,
so it is a free direct summand. Lift to $\Zp$ isotropically by choosing
dual columns with cross Gram matrix one, then subtracting half the
current Gram error times these dual columns. The error order doubles.
Repeat on one split copy and duplicate over all permutation points.

At a tame place choose a determinant-one lift of the Tate Frobenius
by multiplying the original one by $l^{-1/2}\equiv1\bmod p^m$. When
the finite Tate action is trivial one may take the identity. Half
powers exist in the pro-$p$ closure for the actions trivial on simple modules.
Write $a',b'$ for the lifted half-power differences. The lattice is
\[
                 t=a'x,\qquad u=b'x+y,\qquad y\in\ker a'.
\]
The image and kernel of $a'$ are saturated and commute with reduction
by the permutation cycles of inertia. These equations follow by
substitution in $b't=a'u$. They give a primitive half-rank lattice
since projection to $t$ has primitive image and the vertical kernel
is primitive. Commutation and skew adjointness of $a',b'$ give
isotropy. The space at $*$ is reduced by the indicated two
projections. Each map on permutation lattices commuting with the labels sends
the displayed equations into their counterparts, since it carries
$\ker a'$ into the corresponding kernel. In particular right
translations, coset sum, projection and $p-\nu$ preserve the
conditions. Choose the lattices for $X=H$ and $X=P$ using the same lifts at
$\Sigma$ and of each Tate Frobenius. Lift the entries of $f$ in
their order corners and average with the adjoint. Use this one
matrix on every permutation lattice, in particular its projection
on $\Zp[P]$. This gives the claimed simultaneous integral maps.
Only the reductions modulo $p^m$ enter the choice of primes.
\end{proof}

Write $k_j^E(X)=\ell\ker(D_X^E\bmod p^j)$ and $k_0^E(X)=0$.
For $X\sim X'$ both $o_z$ and $n_z$ agree. If the two fields
have equal Mordell--Weil rank, \eqref{eq:count} gives
\begin{equation}\label{eq:relative-count}
             a_j(X)-a_j(X')=k_j^E(X)-k_j^E(X')
                              \qquad(1\le j\le m).
\end{equation}
The contribution of $d_{\mathrm{act}}$ cancels within each Gassmann
class. To bound the ranks and exponents themselves we compare
two consecutive heights on the regular $H$-set.

\begin{lem}\label{le:split}
Let $r=v_p(|H|)$ and use a minus sign to denote the rational part
on which the central element $z$ has no fixed vectors. Then
\[
 \Qp[H]^-\simeq\prod_\chi M_{n_\chi}(K_\chi)
\]
with $K_\chi$ a local character field containing $\zeta_p$ and
inversion inducing the nontrivial cyclotomic involution.
In stable integral representation bases, with projection $\Theta$
and $\mathcal R=\prod_\chi M_{n_\chi}(\OO_{K_\chi})$, one has
\begin{equation}\label{eq:order}
 p^r\mathcal R\subset
 \Theta(\Zp[H]\cap\Qp[H]^-)\subset\Theta(\Zp[H])\subset\mathcal R .
\end{equation}
\end{lem}
\begin{proof}
Apply Lemma~\ref{le:invert} to $H$. For an irreducible
character $\chi$ with $\chi(z)\ne\chi(1)$, the scalar
$\chi(z)/\chi(1)$ is a primitive $p$th root of unity. Its
character field lies in a $p$-power cyclotomic field. Total
ramification gives a unique place above $p$ and identifies
the global and local character orbits. Completing the rational
decomposition from \eqref{eq:global-order} at $p$ gives the
claimed product, with $K_\chi$ now denoting the completed
field. Inversion induces complex conjugation on the centre
and is nontrivial on $\chi(z)/\chi(1)$.

The monomial models give stable lattices over the local integer
rings. In any stable bases the images of the group elements
are integral. For the reverse inclusion extend a tuple by zero
on the other components and use \eqref{eq:reg-trace} over $\Qp$.
Every trace is integral on an integral tuple, so multiplication
by $p^r$ clears the denominators. This proves \eqref{eq:order}.
\end{proof}

For any lattice $M$ write $M^-=M\cap(M\otimes\Qp)^-$.
We say that an inverse has denominator at most $p^C$ if multiplication
by $p^C$ carries the image of the target lattice under the inverse
into the source lattice.

The next bound lets us fix $m$ before choosing the number of
copies of each local matrix.

\begin{prop}\label{pr:uniform}
Let $s_0$ be least with $p^{s_0}\End_{\Zp}(T)\subset\A$.
For $b_0\ge1$ a self-adjoint correction in
$p^{b_0}w^3\A[H]$ in the appropriate corners makes the regular
map $D_H^E$ invertible on the minus part with inverse denominator
at most $p^{C_*}$ on the intersection lattices, where
\begin{equation}\label{eq:constant}
 C_*=3r+2+s_0+b_0+\lceil3/e\rceil .
\end{equation}
This bound is independent of the given graph, the local condition
lattice and all multiplicities.
\end{prop}
\begin{proof}
Identify $u$ with the dual of $t$ by signed rearrangement in a
symplectic Tate basis. The shear $u\mapsto u-ft$ is integral and
isometric. Applying it to the condition lattice reduces the problem to
perturbing the zero graph. Work in one component of Lemma~\ref{le:split}.
Inversion is $X^*=h^{-1}\bar X^{\,t}h$ for a nonsingular Hermitian
matrix $h$. Indeed the conjugate representation is the dual by
the character identity. Take the Hermitian or skew-Hermitian part
of an invariant pairing, multiplying the latter by
$\zeta_p-\zeta_p^{-1}$ if needed. A nonzero part is nonsingular by
simplicity. By \eqref{eq:order}, $\mathcal R^*\subset p^{-r}\mathcal R$.
Smith reduction of $h$ with integral invertible left and right
factors, and testing all matrix units, shows its largest and smallest
elementary divisor valuations differ by at most $r$ with $v_p(p)=1$.
Scale by a power of $p$ so the smallest is in $[0,1)$. Then $h$ and
$p^{r+1}h^{-1}$ are integral.

By the local form of \eqref{eq:reg-trace} in Lemma~\ref{le:split} the regular
pairing on this component is
\[
 \frac{n_\chi}{|H|}\Tr_{K/\Qp}\tr(Xh^{-1}\bar Y^{\,t}h).
\]
Use $X$ on the input side and $Y'=hY$ on the output side.
The rows carry the simple pairing $x h^{-1}\bar y^{\,t}$ and
the multiplicity coordinates carry the standard hyperbolic Hermitian
form $(t,u),(t',u')\mapsto t^*u'+u^*t'$. Right multiplication
by all matrix units shows that a stable rational subspace is
determined by its multiplicity subspace. Nondegeneracy of the trace
and the simple pairing identifies orthogonal complements. Hence the
condition subspace on multiplicities is its own perpendicular.
Graph corrections here are skew-Hermitian.

Intersect that subspace with the standard multiplicity lattice.
This intersection is saturated and reduces to a half-dimensional
isotropic subspace over the residue field. If the projection to $t$
has residual rank $a'$, use an integral basis and its inverse adjoint
to make the image the first $a'$ coordinates. Write $t=(t_1,t_2)$,
$u=(u_1,u_2)$. The coordinates $(t_1,u_2)$ are an integral basis
of parameters on the condition lattice. Modulo the uniformizer,
$t_1=0$ implies $t=0$, and orthogonality to all first projections
then forces $u_1=0$. This proves injectivity and hence bijectivity
for the parameter projection modulo the uniformizer. Therefore
\[
 u_1=A't_1+B'u_2,\quad t_2=C't_1+D'u_2,\quad (A')^*=-A'.
\]
Put $R_*=2r+1+s_0+b_0+\lceil3/e\rceil$. Use integral congruences
to split $A'$ into blocks. At the smallest entry valuation take a
one-dimensional diagonal pivot if possible. Otherwise take the
two-dimensional principal block of a minimal off-diagonal entry.
After removing the common valuation the determinant of that block
is a unit. Its inverse times the remaining cross entries is integral,
so a congruence clears them. Iterate, allowing a final zero block.
Keep the blocks of valuation less than $R_*$. Replace all others
by $p^{R_*}(\zeta_p-\zeta_p^{-1})$ times the identity.
Call the resulting matrix in the original basis $A'-D''$.
Then $D''$ is skew-Hermitian with entries in $p^{R_*}\OO_K$.
The inverse of $A'-D''$ has denominator at most $p^{R_*+1}$,
since $v_p(\zeta_p-\zeta_p^{-1})=1/e$ and the congruences and
their inverses are integral regardless of their number.
With graph correction $D''$ on the first coordinates the condition
modulo the graph is
\[
          (t_1,u_2)\longmapsto ((A'-D'')t_1+B'u_2,u_2).
\]
The inverse has the same bound. To project any integral ambient
vector onto the graph along the condition, first solve this system
and then subtract the resulting condition vector.

Passing from $Y'$ to $Y$ lowers the valuation by at most
$r+1$. Division by $w^3$ lowers it by at most $\lceil3/e\rceil$
on each minus component. Extend by zero on the trivial part
and apply \eqref{eq:order}. The resulting valuation is at least
$R_*-(r+1)-\lceil3/e\rceil-r=s_0+b_0$. Thus the correction
lies in the required corners of $p^{b_0} w^3\A[H]$ and is
self-adjoint under the pairing identification.

For the inverse bound take any integral representative in the
ambient lattice of a vector in the minus part of the quotient
lattice. Its projection to the minus components has integral
coordinates $X,Y'$ by \eqref{eq:order} and the integrality of
$h$. Solving the preceding system requires a denominator of
at most $p^{R_*+1}$. Returning to the input lattice by
\eqref{eq:order} gives the bound $p^{R_*+1+r}=p^{C_*}$.
\end{proof}

\begin{cor}\label{co:stop}
Suppose $p^u$ kills $\Sha(E/K)[p^\infty]$. Start with a matrix in
the family \eqref{eq:affine}, apply Proposition~\ref{pr:uniform} with
any $b_0\ge1$ for $\A_E$ alone, or $b_0\ge\max(1,b)$
for the joint order, and realize the corrected matrix by
Proposition~\ref{pr:interpolation}. For the resulting $H$-field $L'$,
\[
 \rk E(L')=\rk E(K),\qquad p^{u_*}\Sha(E/L')[p^\infty]=0,\qquad
 u_*=\max(u,C_*)+1,
\]
provided $m\ge u_*+1$. One may omit independent integral direct
blocks from the correction if their regular maps are nonsingular
with Smith exponents at most $c'$ and their projections are the
corresponding direct blocks over the parent. In that case use
$\max(u_*,c')$ in place of $u_*$ throughout.
For any intermediate field add $v_p(|H|)$ to the exponent bound.
\end{cor}
\begin{proof}
In the joint order Lemma~\ref{le:order} lifts the correction with
both character projections zero, since $b_0\ge b$.
The correction belongs to $\cB_3$ and vanishes over the parent,
so it preserves \eqref{eq:affine}. Each Smith exponent
$s$, possibly infinite, contributes $\min(s,j)$ to $k_j^E(X)$.
On the inflated regular $P$-set, $n_z(P)=0$ and $o_z(P)=|P|$, so
\[
 k_j^E(P)-k_{j-1}^E(P)=\rk E(K)+\delta |P|+a_j(P)-a_{j-1}(P).
\]
The last difference is zero for $u<j\le m$. Thus exactly
$\rk E(K)+\delta |P|$ exponents of $D_P^E$ are at least $m$,
and all others are at most $u$.

For both the source and the target of $D_H^E$ use maps
$i$ from the sum of the parent lattice and the minus lattice,
and $r'$ in the opposite direction. Write $D_-^E$ for the
restriction to the minus lattices. Writing $\iota$ for coset sum and
$\pi$ for projection, we have
$\iota\pi=\nu$ and $\pi\iota=p$. Both $\pi$ and $\nu$ kill the minus part. Put
$i(x,y)=\iota x+y$ and $r'(t)=(\pi t,(p-\nu)t)$. The maps
are integral since $\nu(p-\nu)=0$, and both composites are
multiplication by $p$. By Proposition~\ref{pr:count} they
descend to the target quotients, where the minus lattice is
the intersection of the quotient lattice with its rational
minus subspace. The simultaneous lifts make these maps commute
with the graph and local condition maps. Thus
\[
                r'D_H^E i=p(D_P^E\oplus D_-^E).
\]
After inverting $p$, $i$ identifies the two source spaces, and
likewise the targets. Except for the $\rk E(K)+\delta |P|$
persistent parent exponents, the exponents on the right are at
most $\max(u,C_*)+1=u_*$. Hence modulo $p^{u_*+1}$ its image
requires at least the full source rank minus $\rk E(K)+\delta|P|$
generators. Taking a subquotient cannot increase the generator number
of a finite abelian $p$-group. Hence at most $\rk E(K)+\delta|P|$
exponents of $D_H^E$ exceed $u_*$. For an omitted direct block the
projection on ambient coordinates
is surjective, hence so is the induced projection on target quotients.
The parent cokernel is therefore a quotient of the regular cokernel
and is killed by $p^{c'}$. Thus the omitted blocks have no persistent
parent kernel. Remove them on both sides in the preceding argument,
then restore them by taking the maximum of the bounds.

Write $u'$ for $u_*$ or the enlarged bound. Subtract
\eqref{eq:count} at the two positive heights $u'+1$ and $u'$.
The term $2d_{\mathrm{act}}n_z(H)$ cancels and $o_z(H)=|P|$, so
\[
 \rk E(L')+a_{u'+1}(H)-a_{u'}(H)
  =k_{u'+1}^E(H)-k_{u'}^E(H)-\delta|P|\le \rk E(K).
\]
Since $\rk E(L')\ge\rk E(K)$ and $a_{u'+1}(H)\ge a_{u'}(H)$,
both inequalities are equalities. Hence there is no element
of order $p^{u'+1}$, and the $p$-primary group equals its finite
subgroup killed by $p^{u'}$.
Restriction followed by corestriction gives the intermediate bound.
\end{proof}

\section{Prescribed local coordinates in a tower of fields}\label{sec:transport}
We choose a single set of primes over $\Q$ before lifting
through the central series. Each prime splits in $\Delta_m$.
We prescribe the final images $g,1$ of a tame inertia generator
and a Frobenius lift in $G$ and project them to every quotient.
Group these primes by their intended use and the element $g$.
We allow arbitrarily many copies of each of finitely many
types. For the Tate order the reference block for one copy is
\begin{equation}\label{eq:baseline}
              B_g=p\{e_+(g-1)^3+e_-(g^{-1}-1)^3\}.
\end{equation}
For the joint order fix an integer $B_0>\max(b,u,v)+\lambda+2$
using Lemma~\ref{le:order}. Use instead
\begin{equation}\label{eq:jointbase}
 S_g=s_g+p^{B_0}\{e_+(g-1)^3+e_-(g^{-1}-1)^3\}.
\end{equation}
The scalar $s_g$ is self-adjoint with projections
$(s_E I,s_C,s_C)$. For each label we will use two families,
one with $s_E=0$ and one with $s_C=0$. The subscript records
the type, so the same scalar is used in every quotient for
that type. We have fixed $m$ before choosing the copies.
Write $\mathcal B$ for the direct sum of the chosen reference
blocks, extended by zero elsewhere.

To keep track of how many copies can be separated, expand each
matrix block of a fixed coordinate type in a fixed integral basis
of its coefficient ring, reduced modulo $p^m$. This gives scalar
matrices over $O$. For a matrix $F$ let $\kappa(F)$ be the
sum, over these scalar matrices, of the minimum numbers of
generators of their images. Equivalently this is the total
number of nonzero Smith entries. It bounds
the number of outer products of scalar columns and rows, since Smith reduction
gives such a decomposition. Conversely a sum of $b$ products has at
most $b$ nonzero Smith entries by the generator bound for subquotients.
For products through $b$ coordinates we have $\kappa=O(b)$, with constant
depending only on the fixed ring ranks. Passing to a quotient, lifting
by a fixed coefficient section, multiplying by arbitrary matrices
on either side and taking adjoints increase $\kappa$ by at
most a fixed factor, as follows by expanding the products in
the chosen bases.

\begin{lem}\label{le:reserve}
Over $\Q$ we can choose these primes with
$\kappa(F-\mathcal B)=O(1)$, independently of $m$ and the
list size. In every quotient $B_g$ is self-adjoint and has no
rational kernel in the Selmer matrix on any permutation lattice.
Its Smith exponents there are at most $1+4a_G$.
For \eqref{eq:jointbase} both families exist, and the maps on
the Tate and constant components have finite cokernel of exponent
dividing $p^{C_{\mathrm{list}}}$, where $C_{\mathrm{list}}=p^{a_G}(B_0+3)$.
Each reference block contributes equally to the kernel lengths
on equivalent sets. The bound for $\kappa$ in the joint order may
depend on the fixed data at $\Sigma$.
\end{lem}
\begin{proof}
Choose the primes successively. At each choice require splitting
in $\Delta_m$ and in a finite quotient through which the universal
cocycle for $\Sigma$ and the individual cocycles of all earlier
choices factor. At this stage no nontrivial group labels are imposed.
With just the new place $v$ adjoined to $\Sigma$, write $B$ for the
old principal matrix. The row $F_{v0}$ is zero on old inputs arising from cocycles,
so is $L R_B$, with reverse column $R_B^\dagger L^\dagger$.
For any new input $t_v$ take
\[
          t_0=-a_{\mathrm{loc}} L^\dagger t_v,\qquad
          u_0=-b_{\mathrm{loc}} L^\dagger t_v ,
\]
where $(a_{\mathrm{loc}},b_{\mathrm{loc}})$ is the old boundary map.
Indeed the output of the graph at the old places is
\[
 -B a_{\mathrm{loc}} L^\dagger t_v+R_B^\dagger L^\dagger t_v
   =-b_{\mathrm{loc}}L^\dagger t_v .
\]
Thus the old coordinates form a boundary. The two local operators
$a_v,b_v$ are zero, so the graph gives
a cocycle $\gamma_v(t_v)$ ramified only within $\Sigma\cup\{v\}$.
Its self-evaluation $u_v$ is independent of the choice of a lift
of $t_v$, since the difference is an old cocycle and has Frobenius
value zero at $v$. Global reciprocity with two such
inputs makes the evaluation self-adjoint. On the Tate factor it is scalar by
$x+x^*=\tr(x)$ and oddness. The two character projections agree.
Replacing $\phi_v$ by $\tau_v^a\phi_v$ adds $a t_v$ to $u_v$.
Choose $a$ to kill the required scalar before prescribing
Frobenius in the tower. In the joint case choose this adjustment
integrally using a self-adjoint lift in the order. There are
only finitely many elements of $A$ at the fixed precision, so
we can take as many places as needed with the same residue
$s_g$ and use a common lift with the designated projection zero.

At each subsequent choice also kill all earlier $\gamma_v$ values.
Reverse evaluations are zero by reciprocity applied to the two
individual cocycles, whose old restrictions are boundaries.
In the full graph their columns therefore give
$F_{RR}+F_{R0}T_0=\diag(s_g)$ (with $s_g=0$ for the Tate
order alone), where $R$ is the whole list and $T_0$ gives
the accompanying inputs at $\Sigma$. There are only boundedly many
$\Sigma$ coordinates. The displayed factorization therefore bounds
$\kappa(F_{RR}-\diag(s_g))$
independently of the list size. All other blocks have a bounded
number of rows or columns, and both cubic terms vanish at the identity label.

At any stage the unramified conditions at such a prime are
$t\in(g-1)N$ and $u\in N^g$. Split off the input quotient by
$(g-1)N$ as a unit block in $D_X^E$. On a cycle of length $d$ write
$M$ for its permutation lattice. The remaining map is from
$(g-1)M$ to $M/M^g$. Via $g-1:M/M^g\to(g-1)M$ it is, on either
Tate direction, $p(g-1)^4$ times a unit. On the quotient,
\[
          (g-1)\sum_{i=0}^{d-1}i g^i=d-\sum_{i=0}^{d-1} g^i=d .
\]
Thus the inverse has the asserted denominator. Fixed points have
only the unit block. For \eqref{eq:jointbase} use the same map on each
component. On a cycle of length $d$, every nontrivial eigenvalue
of $g$ has order $p^i$ for some $i>0$. The valuation of the
cubic term is $B_0+3/\varphi(p^i)$, which is not integral.
Adding a scalar in $\Zp$ can only decrease or preserve this
valuation. Including the input factor $g-1$ gives valuation
at most $B_0+4/\varphi(p^i)\le B_0+2$ per eigenvalue.
The determinant on the quotient therefore gives the stated
bound. The calculation depends only on cyclic orbit lengths,
which agree within a Gassmann class.
\end{proof}

\begin{lem}\label{le:carry}
Keep the entire graph before deletion and elimination as data for
the next step. Prior unused directions may be omitted from the
principal matrix used for the local conditions and the estimates below.
Suppose that $\kappa(F-\mathcal B)=b$ on the retained
principal matrix. At the next step one can choose the affine
family \eqref{eq:affine} to contain a matrix $f_0$ satisfying
$\kappa(f_0-\mathcal B)=O(1+b)$ there. For a further change
$\Delta$ with $\kappa(\Delta)=b'$, restoring the coordinates
at $*$ and the used primes gives the bound $O(1+b+b'+m)$ for
the next step. The constants are independent of unused primes.
\end{lem}
\begin{proof}
An unused direction prime remains formally in $S$ at all later
steps, with inertia one and an unramified lift of its old Frobenius.
Such a local prescription is allowed by the same unramified-value
correction in Lemma~\ref{le:lift}. Its $\Delta_m$-action is trivial.
Since $a_v=0$, putting $t_v=0$ imposes the unramified condition,
with unrestricted $u_v$. The corresponding row of the Selmer matrix is $t_v$.
Its unit pivot clears the other entries in the column without
changing the retained submatrix. Removing this row and column
commutes with projection to the parent and with the coset maps.

We first lift the cochains. After specializing
independent directions to powers of $z$, the full cocycle functor
on the complete $S$ is exactly restriction to modules for the
specialized ring. Its representing module is obtained by the same
quotient, directly from the cocycle equations. Thus the earlier
trial cochain remains valid and Lemma~\ref{le:cochain} lifts it
through the next central quotient. Trial cochains have value zero
at the identity as well as at $\gamma$, so the old trial at a new
place has zero inertia coordinate. This gives exact compatibility
also for $*$ and the compensating place added at a new step.

We next lift the changes of coordinates. Record at each place a
group element $h_v$ multiplying both original local coordinates on the
left. The new inertia and Frobenius elements are the conjugates
of the original ones by $h_v$.
At $\Sigma$ work in the original separate spaces. These maps preserve
the form and transport boundaries, cocycle equations and Kummer
conditions to the new labels. Modulo the radical they are the identity.
Lift $h_v$ arbitrarily and prescribe the original local images in
Lemma~\ref{le:lift} by inverse conjugation from the desired coordinate
labels. This leaves the absolute embeddings unchanged. For a local
multiplication $M$ satisfying $Md=d'M_Q$ one has
$M C_{T_0}M^{-1}=C_{M_QT_0M^{-1}}$ with boundary map $d'$.
Thus put all local multiplications first and lift the remaining
Cayley parameters entry by entry. On a plane formerly deleted at $*$
extend a reduced Cayley transform by the identity. Its surviving
boundary parameters have image in the complementary plane since
$b_*=0$. Local multipliers preserve both axes of the deleted
plane. All old transformations extend by the identity at new places.
Consequently the new graph projects exactly to the earlier full
principal matrix, including all old transformations.

We specify the projection of the entire reference matrix.
Work after the current reduction at $*$, and write $\mathrm{pr}$
for coefficient projection from $H$ to $P$. Let $R$ consist of
the previously retained positions, including the restored coordinates at
the preceding $*$ and used directions. Then $\mathrm{pr}(F^0_{RR})$ is the
preceding retained matrix. Subtract the reference matrix on the parent,
lift the difference
as a sum of outer products, add the new reference matrix on $R$
and average with the adjoint. This defines
$F^{\mathrm{ref}}_{RR}$ with projection $\mathrm{pr}(F^0_{RR})$, since
the reference matrices commute with projection. On every entry outside
$R\times R$ take $F^{\mathrm{ref}}=F^0$. This includes the rows and columns
for $*$ and the compensating prime and all entries involving unused
positions. The new coordinates add $O(1)$ to $\kappa$
on the retained part. The unused ones are omitted there. Now
\[
 \mathrm{pr}(F^{\mathrm{ref}}-F^0)=0,\qquad F^{\mathrm{ref}}-F^0\in\cB_1
\]
on the full reduced input space. Represent its coefficient of $w$ by a
skew tensor over $k$
before taking the balanced quotient. Project both endpoints onto
$Y'_*$ by a $k$-linear projection. The projected part is in $D_1$
and we use it for $A_0$ in Proposition~\ref{pr:interpolation}.
In the discarded part at least one endpoint lies in a complement
of dimension $\dim U_0$. Expanding just that endpoint in a basis
expresses the discarded part as at most $2\dim U_0$ pure tensors
before skew symmetrization.
Lift their endpoints separately, multiply by $w$ and average,
with the sign chosen to cancel that part, obtaining $E_1$.
Proposition~\ref{pr:interpolation} now fixes $D'_1$ and $c_2$
for this $A_0$. Correct the second projection with $E_2$
by lifting a bounded number of tensors in $U_0^\iota\otimes U_0$
and using $w^2$. Hence
\[
                       f_0=F^{\mathrm{ref}}+E_1+E_2
\]
satisfies \eqref{eq:affine} with $A=0$. Both errors have $\kappa=O(1)$
by Lemma~\ref{le:codim}, even on the full matrix. This proves the
required bound on its retained part.

For the variant with $A_0=c_2=0$ fix the corresponding
subspace $D'_1$ in Proposition~\ref{pr:interpolation}.
The projected first coefficient belongs to $D_1$. Subtract
a linear combination of at most $2|Q_2|^2$ skew pure tensors
spanning its class modulo $D'_1$, using the section $s$.
Then correct the second projection as above. Both additional terms have
bounded $\kappa$.

Finally the difference between the old principal block and its
Schur complement factors through the used coordinates. Restoring
them and the plane omitted at $*$ increases $\kappa$ by $O(m)$ by
Proposition~\ref{pr:interpolation}. The unused coordinates enter the
cochain data and $U_0$.
The estimate for $\kappa$ concerns the retained submatrix.
\end{proof}

\begin{lem}\label{le:free}
In a type with $N$ copies, if $\kappa(f_0-\mathcal B)=b$ on the retained
part, at least $N-O(1+b)$ copies can be
separated integrally at precision $m$ as individual unit multiples of
$B_g$ or $S_g$, with both dual coordinate rows reducing into $Y'_*$.
For changes on these positions in $\cB_1$ the second projection
relative to $s$ is zero. Let $c_*$ be a uniform integer upper bound
for $2|Q_2|^2$. If the coefficient of $w$ in a specified self-adjoint change
depends linearly and homogeneously on an $n\times n$ scalar matrix
$K\bmod p$, then any rank $0\le k_0\le n-c_*$ can be used with
$K$ integrally equivalent to $\diag(I_{k_0},0)$ while
respecting \eqref{eq:affine}. Disjoint changes may be chosen separately.
For a bounded list of vectors over the residual group ring
we may also require their selected input components to vanish,
by excluding at most a bounded number of additional copies.
\end{lem}
\begin{proof}
For the difference from $\mathcal B$ take common kernels in the
multiplicity space for both rows and columns, for every scalar
coefficient and both signs. A row functional has a primitive free
direct summand of codimension at most one in its kernel, by Smith
reduction. Taking these successively for the rank-one terms in the Smith
decompositions loses $O(b)$ dimensions. In its reduction also impose
that the rows corresponding by the dot product to a vector give
zero in $U_0$ for each sign. These are at most $2\dim U_0$ conditions
on the full input module. Each additional vector
imposes at most $\dim_k\bar\Lambda_P$ equations by expanding its
coordinates in a basis. If the resulting codimension is
$c$, the restricted dot product has radical of dimension at most
$c$. Choose a nondegenerate complement to that radical of dimension
at least $N-2c$. Diagonalize over $k$ and lift the orthogonal
basis into the common integral kernel. Orthogonalize there using
the unit norms and complete with the orthogonal complement. For
basis matrix $P_0$ use $t=P_0t'$, $u=P_0^{-t}u'$. Then the reference
matrix is $(P_0^tP_0)\otimes B_g$ or $(P_0^tP_0)\otimes S_g$ and each
chosen dual row is its vector's
transpose times a unit. All positions of one type have the same
local condition, so these changes preserve it. Use them only to
describe targets, conjugating back to the original coordinates.

To apply Corollary~\ref{co:stop}, lift $P_0$ to an invertible
matrix over $\Zp$ and use its inverse transpose on the output side.
On these identical positions the local condition is the product
$t\in(g-1)N$, $u\in N^g$, preserved by both scalar basis changes.
In the separated basis lift the unit multiples of the reference blocks and the
prescribed blocks by their displayed integral formulas, set the
other entries in their rows and columns to zero and lift the
remaining block by
self-adjoint averaging. This lifts the retained matrix modulo $p^m$.
Projection to $P$ preserves the direct sum, since the basis changes
are scalar. A correction on the remainder can now be extended by
zero and returned to the original basis. Congruence by the scalar basis change preserves
$p^{b_0}w^3\A[H]$ and the adjoint condition at every depth $b_0$.

Returning a change $\Delta$ in the separated basis to the old
basis gives $P_0^{-t}\Delta P_0^{-1}$. Thus both tensor endpoints
are dual rows in the original coordinates and the leading tensor
lies in $D_1$. The section
$s$ preserves the same support since it is coefficientwise and
$pw\in(w^3)$. Scalar multiplicity changes act modulo $p$ on
$\cB_1/\cB_3$. Hence the second residual tensor also has endpoints
in $Y'_*$ and vanishes in $Q_2$. It remains to impose at most $c_*$ homogeneous linear
conditions defining $D'_1$. In each of the first $k_0$ rows of
$K$ impose all the conditions with the other rows set to zero.
The solution space for each row has dimension at least $n-c_*$.
Choose independent rows successively, lift integrally, and leave
the remaining rows zero. A unit minor of size $k_0$ proves the
claimed integral equivalence. Adding the changes respects the same
linear constraints. Any element of $\cB_3$ can be added to these changes.
\end{proof}

\section{Prescribing torsion orders on an interval of heights}\label{sec:blocks}
At a central step $H\to P$ with kernel $\langle z\rangle$ we
consider the transitive $H$-sets on which $z$ acts freely. Recall
$w=z-1$, $\nu=\sum_{a=0}^{p-1}z^a$ and the notation of
Lemma~\ref{le:detect},
\[
 L_X=\Zp[X]/\nu\Zp[X],\qquad
 \OO=\Zp[\zeta_p],\qquad \varpi=\zeta_p-1,\qquad e=p-1 .
\]
For two such sets $X\sim Y$ and a subgroup $K\le H$ we use
$T_K$ to change the difference of kernel lengths on an interval
$[u,v]$. We first work over $\A_E$. Section~\ref{sec:change}
uses one of the two adjoint maps below on the constant component
of $\A_{E,C}$.

At a prime with inertia generator $z$ and Frobenius lift
mapping to $1$, the Selmer condition, after splitting off unit factors,
is the restriction
$wP_X\to P_X/P_X^z$. Since $P_X^z=\nu P_X=\ker w$,
multiplication by $w$ identifies $L_X$ with the domain. The
orthogonal complement of $wP_X$ for the dot product is $P_X^z$,
so its integral dual is the target $P_X/P_X^z=L_X$. Thus a group ring
matrix $Q$ on these coordinates induces
$\varpi Q$ on $L_X$. If $Q$ is placed on the positive
Tate direction, add its adjoint on the negative direction. The
two maps are transposes up to sign under these integral
dualities, so they have the same Smith exponents. We will measure
changes in the half-difference
$b_j(X,Y)=(a_j(X)-a_j(Y))/2$. By \eqref{eq:relative-count} we can
compute $b_j$ from the two
kernel lengths whenever the Mordell--Weil ranks agree.

\begin{lem}\label{le:interval}
Let $k_0\ge1$, $1\le u\le v$ and $eu-3\ge1$. On separated $z$-positions
one can change the half-difference by
\[
       -k_0(I_K(X)-I_K(Y))\ind_{u\le j\le v}
\]
at all computed heights, with no effect on the parent. The number of
positions is $O(k_0+c_*)$. The Selmer matrix for the regular set on the
new block has finite Smith exponents at most $v+1$.
\end{lem}
\begin{proof}
Set $c=2+e(v-u)/2$, $n=k_0+c_*$ and write $t=|\mathcal T_K|$, $s=|S_H|$.
On $n(t+s)$ positions replace the reference blocks by
$e_+Q+e_-Q^\dagger$, where
\begin{equation}\label{eq:interval}
 Q=w^{eu-3}
 \begin{pmatrix}K_0\otimes T_K&w^c I_{nt}\\
                          w^c I_{ns}&0\end{pmatrix}.
\end{equation}
The two column sizes are $ns,nt$.
The reference blocks lie in $\cB_3$, so their removal preserves
\eqref{eq:affine}.
The off-diagonal blocks contain $w^{eu-3+c}$ with $eu-3+c\ge3$.
If $(p,u)=(3,2)$ or $(5,1)$ then $eu-3=1$. The coefficient of $w$ in the
self-adjoint matrix is linear
in $K_0\bmod p$, so Lemma~\ref{le:free} applies. In all other allowed cases $eu-3\ge3$.
In either case take $K_0$ integrally equivalent to
$\diag(I_{k_0},0)$. Row and column changes on this
matrix can be undone on the complementary blocks by inverse changes,
leaving $k_0$ copies of the test and zero upper left entries elsewhere.
The zero entries leave copies of the off-diagonal powers
with the same multiplicities for both sets. All displayed powers vanish on the
parent, where the condition $t_{\mathrm{input}}=0$ gives a unit map.

For one copy the map on $L_X$ has a common factor
$\varpi^{eu-2}$, including the input factor $\varpi$.
After removing it, reduce $T_K$ to Smith form and compensate
on the complementary blocks as above. Each Smith exponent $s'$
of $T_K$ gives two exponents
\[
                   \min(s',c),\qquad 2c-\min(s',c),
\]
by the smallest entry and the determinant of the corresponding
two-by-two block. Each excess row or column gives exponent $c$.

The symmetry about $c$ determines where the fixed points
contribute. Let $\Delta(r)$ be the difference for $X,Y$ of
the image lengths of the reduced blocks modulo $\varpi^r$,
extended by zero for $r\le0$. If the exponents are $\alpha$,
the image length is $\sum_\alpha(r-\alpha)_+$ for $r>0$.
The sums of the exponents agree for $X,Y$. Using
$(r-\alpha)_+=r-\alpha+(\alpha-r)_+$ and pairing $\alpha$
with $2c-\alpha$ gives
\[
                  \Delta(r)=\Delta(2c-r).
\]
For $0<r\le c$ the off-diagonal blocks vanish modulo
$\varpi^r$, so only $T_K$ contributes. Restoring the common
factor and using $p^j\OO=\varpi^{ej}\OO$ gives
\[
         r=e(j-u)+2,\qquad 2c-r=e(v-j)+2.
\]
Both integers are at least two precisely on $[u,v]$. Outside
this interval one is nonpositive. Lemma~\ref{le:detect} now
gives the image length difference on the interval, and passing
to kernel lengths reverses its sign. The largest possible
$\varpi$-exponent is $eu-2+2c=ev+2$, giving the bound $v+1$,
also on the regular set.
\end{proof}

\begin{lem}\label{le:three}
When $p=3$, on separate positions labelled by the individual elements
of $\mathcal T_K,S_H$ one can change $b_1(X,Y)$ by
$-k_0(I_K(X)-I_K(Y))$. These positions may then be included in the
part corrected by Proposition~\ref{pr:uniform}.
\end{lem}
\begin{proof}
Reserve disjoint row positions $(i,t)$ and column positions $(j,s)$
with the indicated inertia generators and Frobenius lifts
mapping to $1$, using
$n=k_0+c_*$ copies for a nonzero change. Split off the unit pivots from
the quotients of the input
coordinates by their inertia augmentation images, as in
Lemma~\ref{le:reserve}. Their ranks agree for $X$ and $Y$ because the cyclic orbit
counts agree. The remaining reference maps vanish modulo
three. Add $e_+w(K_0)_{ij}$ for each such row and column,
and add the adjoint. Use Lemma~\ref{le:free} for rank $k_0$.
Modulo three the inputs at $s$ range through $(s-1)P_X$ reduced
modulo three. Testing the output modulo $P_X^t$ amounts to applying
$t^{-1}-1$, since its kernel is exactly the reduced invariant
lattice of the cycles. Thus the increase in positive rank is $k_0$ times
the rank of $wT_K$ on $P_X/3$. Multiplication by $w$ has kernel
the reduction of $\nu P_X$, by the length-three cycles and the
freeness of $z$ on $X$. Consequently $w$ induces an injection
$L_X/\varpi^2=L_X/3L_X\hookrightarrow P_X/3P_X$. As the inputs
surject onto the quotient, the rank increase is $k_0$ times the
image length of $T_K$ on $L_X/\varpi^2$. The adjoint has the same rank.
Indeed on each permutation lattice
the annihilator of $(s-1)P_X$ is $P_X^s$, so the negative test is
dual to the positive test with input and output interchanged.
Lemma~\ref{le:detect} gives the claim. Since $w^3=-3w-3w^2$, every
correction in $w^3\A[H]$
preserves this rank modulo three. After the correction of
Proposition~\ref{pr:uniform} we recompute the kernel lengths
at heights $j>1$.
\end{proof}

\begin{lem}\label{le:intervalsum}
A finitely supported integral sequence $d$ is a sum of $M(d)/2$
signed indicators of closed positive integer intervals $[u,v]$.
One can arrange $\sum(u+v+1)=C(d)$, with repetition counted.
\end{lem}
\begin{proof}
Write each $d_j-d_{j-1}$ as a sum of units of the same sign.
The sum of the differences is zero, so we can pair the positive
units with the negative ones. A pair at $u$ and $v+1$, with
$u\le v$, contributes $\ind_{[u,v]}$ times the sign at $u$.
Summing recovers $d$. Each unit contributes its index once to
$\sum(u+v+1)$.
\end{proof}

\section{Realization for a pair and quantitative upper bounds}\label{sec:assembly}
\begin{proof}[Proof of Theorem~\ref{th:layers} and \eqref{eq:upper}]
The elements on which the common permutation character takes
the value $|X_i|$ form the kernel $C_0$ of both actions. In $H=G/C_0$ a
central element $z$ of order $p$
acts freely by faithfulness and transitivity. Choose a chain
of quotients from $1$ to $G$ with central kernels of order $p$,
including the step $H\to P=H/\langle z\rangle$. Such a chain
exists since every nontrivial normal subgroup of a finite
$p$-group meets its centre nontrivially. At this distinguished
step write $H_i$ for the image of the stabilizer in $H$.
Then $I_{H_i}(X_j)=\ind_{i=j}$ by nonconjugacy and equal orders.

\paragraph{Precision and number of auxiliary primes.}
Start with an exponent bound $u$ in \eqref{eq:fin}. Enlarge the
constants $C_*$ from \eqref{eq:constant} to include $1+4a_G$
and two. At each step up to and including the distinguished step
use the recursion $u_*=\max(u,C_*)+1$ for the realization before
inserting interval blocks. Put $B_{\mathrm{init}}=\max(1,u_*+v_p(|H|))$ there
and $J=\max(B_{\mathrm{init}},h)$. Allow $\max(u_*,J+1)$ at that step after
insertion, then continue the same recursion up to $G$. Take $m$
larger than all stopping levels and all resulting intermediate-field
bounds plus two. This recursion depends on $d$ only through $h$ and precedes
the choice of auxiliary primes. Thus $m=h+O(1)$, with the
constant depending only on the fixed data.

Reserve $N$ primes of each type by Lemma~\ref{le:reserve},
lifting the inertia labels arbitrarily to $G$. The types are
$z$ and, for $p=3$, the generators in Lemma~\ref{le:three} for
both stabilizers. We show below that $N=O(m+M(d))$ suffices.

At each preceding step apply Lemmas~\ref{le:lift} and \ref{le:carry},
including the prime $*$ for Lemma~\ref{le:prime} in both cases
$\delta=0,1$.
Inductively $\kappa(F-\mathcal B)=O(m)$ on the retained part and only
$O(m)$ retained positions lie outside the reserved set.
Lemma~\ref{le:reserve} starts the induction. Lemma~\ref{le:free} leaves all but
$O(m)$ positions per type as separate reference blocks. Use
Proposition~\ref{pr:uniform} on the remainder, where the
correction has $\kappa=O(m)$ and belongs to $\cB_3$.
The separated blocks have the bound of Lemma~\ref{le:reserve}.
Realize the matrix by Proposition~\ref{pr:interpolation} and apply
Corollary~\ref{co:stop}. By Lemma~\ref{le:carry} restoring the graph increases both
bounds by $O(m)$ at each of the finitely many steps, independently
of $N$.

\paragraph{Realizing the differences.}
At the distinguished step the same procedure preserves the rank and
hence the Mordell--Weil group by Lemma~\ref{le:points}. The initial
$b_1$ is integral by Propositions~\ref{pr:compare} and
\ref{pr:order}. It is $O(m)$ since the reference blocks cancel
in \eqref{eq:relative-count}, leaving only $O(m)$ positions.

If $p=3$ and $b_1\ne d_1$, take $k_0=|d_1-b_1|$ in
Lemma~\ref{le:three}. Use $K=H_1$ to decrease $b_1$ or $K=H_2$
to increase it. This uses $O(m+|d_1|)$ copies. Move the selected
positions into the remainder and apply Proposition~\ref{pr:uniform}
there again. The new correction is divisible by $p$, so the two kernel
lengths at height one are unchanged. Equation~\eqref{eq:relative-count}
therefore preserves $b_1=d_1$.
All these matrices belong to the same family \eqref{eq:affine}, by Lemma~\ref{le:free}.
For $p\ge5$ the interval construction already covers height one.

Write $b^0_j$ for the resulting half-difference at height $j$.
Corollary~\ref{co:stop} and
Proposition~\ref{pr:order} show that $b^0_j=0$ for $j>B_{\mathrm{init}}$.
For $j\le B_{\mathrm{init}}$, equation \eqref{eq:count} gives
$|b^0_j|\ll m+|d_1|$, again discarding the separate reference blocks in
this comparison. In particular
\[
 M(d-b^0)\ll M(d)+m,\qquad C(d-b^0)\ll C(d)+m .
\]
Indeed $B_{\mathrm{init}}$ is independent of the prescribed sequence, and
$|d_1|\le M(d)\le C(d)$. When $p=3$ the residual first term is zero.

Decompose $d-b^0$ by Lemma~\ref{le:intervalsum}.
Every interval starts at $u$ with $eu-3\ge1$ and ends at $v\le J$.
Use Lemma~\ref{le:interval}, choosing the stabilizer for each sign
and combining identical signed intervals. This uses $O(M(d)+m)$
coordinates, including $c_*$ extra
coordinates for each distinct signed interval. Weighting each
coordinate by $v+1$ gives a total of $O(C(d)+m)$. Both bounds
are independent of $N$. We can therefore fix $N$ in advance
as a sufficiently large multiple of $m+M(d)$ and assign the
intervals after computing $b^0$.

The interval blocks are integral direct summands, with invertible Selmer
matrices on the parent and regular exponents at most $J+1$.
The coefficients of $w$ and $w^2$ satisfy \eqref{eq:affine}
simultaneously. Proposition~\ref{pr:interpolation} realizes the final matrix
in one specialization, so among the candidate primes only
those selected in this step ramify.
Corollary~\ref{co:stop} gives
rank stability and finiteness. The half-difference is $d$ through
$m$ by \eqref{eq:count} and the block calculations. Since the
intermediate exponents are below $m$, this holds at every height.

\paragraph{Order, exponent and ramification.}
Before inserting the interval blocks, the logarithmic order of
either group is $O(m+M(d))$ by \eqref{eq:count} at the fixed level $B_{\mathrm{init}}$, now
counting all reserved positions. For a fixed $X_i$ the resulting change
in $a_j(X_i)$ equals
the change in the sum of the kernel lengths of the blocks plus
\[
                2(d_{\mathrm{act}}^{\mathrm{new}}-d_{\mathrm{act}}^{\mathrm{old}})n_z(X_i).
\]
This contribution is $O(m)$ and independent of $j\ge1$. Each new block on $N'$
positions ending at $v$ has bounded
dimension per position and exponents at most $v+1$.
Its kernel length is therefore $O(N'(v+1))$ at every height.
Summing gives $O(C(d)+m)$.
The choice $B_{\mathrm{init}}\ge 1+4a_G$ also covers the removed blocks,
so all terms are constant from height $\max(B_{\mathrm{init}},J+1)$ onwards.
This gives $b\le\max(B_{\mathrm{init}}+1,h+1)$ and
$\ell_0\ll 1+C(d)$ since $m\ll1+h\ll1+C(d)$.
Ramification is confined to the reserved primes, the compensating
primes, the primes $*$ and the selected auxiliary primes. This gives $R\ll1+h+M(d)$.

At each subsequent step the kernel lies in both stabilizers,
so the fields $F_i$ remain fixed. Repeat the construction with
corrections in $\cB_3$ on the full retained matrix.
Lemmas~\ref{le:lift} and \ref{le:points} give the prescribed
splitting, cyclic decomposition groups, $E(L)=E(\Q)$ and
successive linear disjointness.
Proposition~\ref{pr:compare} gives the local and prime-to-$p$
comparisons.
\end{proof}

\section{Prescribing a pair up to a common summand}\label{sec:relative}
Once the differences in \eqref{eq:target} are prescribed,
Lemma~\ref{le:paired} reduces the construction to providing
at least $\min_i m_j(B_i)$ common cyclic summands of order
$p^j$ for every $j$. We use separate coordinates for these
summands.

\begin{lem}\label{le:common}
Fix a length $j\ge1$, a precision $m>j+1$ and an integer $k_0>0$.
One may use
$n_j=k_0+c_*$ further separated positions labelled by $z$ at the
distinguished step so as to contribute at least
$2k_0e|X|/p$ cyclic factors of exact length $j$ to the resulting
$A_X$ for every transitive $z$-free $X$. Their contribution to every
pairwise difference within a Gassmann class is zero. The Smith exponents
of the replacement in $D_H^E$ are at most $\max(j,2)$.
\end{lem}
\begin{proof}
Remove the unit multiples of \eqref{eq:baseline} on these positions,
which is a change in $\cB_3$. On the positive Tate direction insert
\begin{equation}\label{eq:common}
                          w^{ej-1}K+w^3 L
\end{equation}
and its adjoint on the negative direction.

For $p=3$ and $j=1$ we have $ej-1=1$. Since $w^*=-w+w^2\bmod w^3$, the
full self-adjoint insertion is
\[
      w(e_+K-e_-K^t)+w^2 e_-K^t\pmod{w^3}.
\]
Its first coefficient over the parent is the skew-adjoint matrix
$e_+K-e_-K^t$, expressed using the dual rows of the separated
positions. Both endpoints land in $Y'_*$ by Lemma~\ref{le:free}. The
rank construction of that lemma applies to this linear map
of $K\bmod 3$. On each of the first $k_0$ rows the equations
defining $D'_1$ leave dimension at least $n_j-c_*=k_0$.
Choose independent rows successively, lift them and set the
remaining rows to zero. The displayed quadratic
term and the quadratic term of the section $s$ are both supported
on these dual rows. Their difference therefore
projects to zero in $Q_2$. On the disjoint coordinates used here and in
Lemma~\ref{le:three} the first coefficients add in $D'_1$. For every other $p,j$
one has $ej-1\ge3$ and one can take the diagonal rank-$k_0$ matrix
directly.

In either case choose $P,Q\in\mathrm{GL}_{n_j}(\Zp)$ with
$PKQ=\diag(I_{k_0},0)$. Now put
$L=P^{-1}\diag(0,I_{n_j-k_0})Q^{-1}$.
The term $w^3L$ and its adjoint lie in $\cB_3$.
The same two integral operations separate the positive map on $L_X$ into
$k_0$ entries $\varpi^{ej}$ and $n_j-k_0$ entries
$\varpi^4$, each repeated $|X|/p$ times. The negative map has the
same Smith form. Since $(\varpi^{ej})=p^j\OO$, each selected entry
gives $e$ cyclic factors of exact length $j$ over $\Zp$. This also
proves the exponent bound on the regular set and equality of all
block contributions within a class. The removed reference blocks also
contribute equally.
If $z$ acts trivially, the map is invertible.

Extend both sides of \eqref{eq:count} by zero at height zero and
apply $f\mapsto 2f(j)-f(j-1)-f(j+1)$. A Smith exponent $t$
contributes $\ind_{t=j}$, since its kernel length at height $s$
is $\min(s,t)$, also for $t=\infty$. The rank term and the correction at $*$
are linear in the height. The constant term $2d_{\mathrm{act}}n_z(X)$
at positive heights contributes only at $j=1$.
Writing $s_\alpha$ for the Smith exponents of $D_X^E$ gives
\[
 m_j(A_X)=\#\{\alpha:s_\alpha=j\}
             +2d_{\mathrm{act}}n_z(X)\ind_{j=1}\ \ge\ 2k_0 e|X|/p .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:relative} and \eqref{eq:pairedcost}]
If $A_i\simeq B_i\oplus C_L$, the orders of the $B_i$ agree
by Proposition~\ref{pr:order}. The same proposition gives even
multiplicities for $A_i$, and the pairing on $C_L$ gives even
multiplicities there. Subtraction proves necessity.

Conversely put $2d_j=\ell B_1[p^j]-\ell B_2[p^j]$. Even
multiplicities give $d_j\in\Z$, and equality of orders gives
$d_j=0$ for $j\ge b'$. If $b'=0$, both prescribed groups are
trivial and Theorem~\ref{th:layers} with $d=0$ suffices, using
Proposition~\ref{pr:order} for the pairings and \eqref{eq:upper}
for the bounds.
For each $j$ with $m'_j=\min_i m_j(B_i)>0$ use
\[
                k_0=\left\lceil\frac{p\,m'_j}{2e|X_1|}\right\rceil
\]
in Lemma~\ref{le:common}. Reserve these additional positions before
any arithmetic choices. Keep them as separated reference blocks until
the difference corrections have been determined. Then insert all
of \eqref{eq:common} at once with the other changes. The constraints
are homogeneous on the deviations from $f_0$, and no difference
is changed. The extra $c_*$ positions occur only for $m'_j>0$. Thus the
weighted number of new positions satisfies
\[
 \sum_{j:m'_j>0} j n_j\ll\sum_{j:m'_j>0} j m'_j\le n .
\]
Take $m=b'+O(1)$, increasing the regular bound at the
distinguished step to include $\max(2,b')$ and propagating it
through the remaining steps. The added reference blocks cancel
in the relative counts, so the same number of positions suffices
to correct the differences.

At every length the smaller multiplicity is at least $m'_j$
by Lemma~\ref{le:common}. Apply Lemma~\ref{le:paired} with
the given pairings on the $B_i$ and the Cassels--Tate pairings
on the $A_i$ to obtain the common orthogonal summand.

The common blocks add $O(n)$ to the weighted count.
Since $b'\le n$, Section~\ref{sec:assembly} gives
$\ell_0\ll 1+n+C(d)$.
By Lemma~\ref{le:common} their kernel lengths stabilize by height
$\max(2,b')$.
The interval blocks correct $d-b^0$. As $d_j=0$ for $j\ge b'$
and $b^0_j=0$ for $j>B_{\mathrm{init}}$, their right endpoints satisfy
$v\le\max(B_{\mathrm{init}},b'-1)$. Lemma~\ref{le:interval} gives
stabilization by height $v+1$ for each such block. Including
the initial and removed blocks as in Section~\ref{sec:assembly} gives
$b\le\max(B_{\mathrm{init}}+1,2,b')\le\max(B,b')$ after enlarging
the fixed $B$. The lower bounds follow by inclusion and
Lemma~\ref{le:lower}. This proves \eqref{eq:pairedcost} and
completes Theorem~\ref{th:cost}.
\end{proof}

\begin{cor}[Quadratic growth of the common summand]\label{co:quadratic}
Fix $E,p,G,H_1,H_2$ as in Theorem~\ref{th:layers}. For $t\ge2$ put
\[
 B_1(t)=(\Z/p^t)^2,\qquad B_2(t)=(\Z/p)^{2t}.
\]
For a finite set $S$ of primes required to split let $\mu_S(t)$ be the minimum of
$\ell C_L$ over all realizations of this pair in
Theorem~\ref{th:relative} satisfying the list. As $t\to\infty$,
\[
                   \mu_S(t)\asymp t^2
\]
uniformly in $S$. The same holds for isometries with prescribed
perfect alternating pairings. In particular the common summand
can have minimum logarithmic order quadratic in the logarithmic
order of either prescribed group.
\end{cor}
\begin{proof}
The admissible set is nonempty by Theorem~\ref{th:relative}, and
$\ell C_L$ is a nonnegative integer. Both prescribed groups have
length $2t$. Their half-difference is
$d_j=\min(j,t)-t$ for $j\ge1$, with $d_0=0$. The jump at $1$ has
size $t-1$, and each jump at $2,\ldots,t$ has size one. Thus
\[
 C(d)=t-1+\sum_{j=2}^t j=\frac{t^2+3t-4}{2},
 \qquad \ell C_L=\ell_0-2t .
\]
For every realization \eqref{eq:lower} gives
$\ell C_L\ge (t^2+3t-4)/(2a)-2t$. Conversely, \eqref{eq:pairedcost}
gives realizations with the
prescribed pairings and $\ell C_L\ll 1+2t+C(d)$.
Both constants and the threshold for the quadratic lower bound
are independent of $S$.
\end{proof}

\section{Simultaneous realization in a single Galois extension}\label{sec:simultaneous}
For each Gassmann class we prescribe the differences at the
first step where its actions factor through the current quotient.
Lemma~\ref{le:triangular} handles all classes that first occur at
the same step.

\begin{thm}\label{th:simultaneous}
Let $E/\Q$ be an elliptic curve, $p$ an odd prime and $G$ a
nontrivial finite $p$-group. For each transitive $G$-set $X$
up to isomorphism prescribe a finitely supported integer sequence
$(d_j(X))_{j\ge1}$. For every finite set $S$ of rational primes
there are infinitely many
linearly disjoint $G$-extensions $L/\Q$ in which
the primes of $S$ split completely, every decomposition group
is cyclic, $E(L)=E(\Q)$, all $A_X$ are finite and
\[
       a_j(X)-a_j(Y)=2(d_j(X)-d_j(Y))\qquad(j\ge1)
\]
whenever $X,Y$ have the same permutation character. Within each class
the fields are pairwise nonisomorphic and
everywhere locally isomorphic. The orders $|A_X|$ agree and
the groups $\Sha(E/F_X)[q^\infty]$ are isomorphic for every
$q\ne p$.
\end{thm}
\begin{proof}
Use a central chain from $1$ up to $G$. At a step $H\to P$ identify
transitive $H$-sets with their inflations to $G$. The sets on which $z$
acts trivially descend to $P$ and
retain their fields. The remaining sets are $z$-free and form
a union of Gassmann classes.

Take $h_0\ge1$ covering all supports and use
the recursion $u_*=\max(u,C_*)+1$ of
Section~\ref{sec:assembly} including the bound of
Lemma~\ref{le:reserve}. At this step put
$J_H=\max(h_0,u_*+v_p(|H|))$ and pass
$\max(u_*,J_H+1)$ to the next step. Fix $m$ larger than all the
resulting intermediate and stopping bounds plus two.
Reserve a separate set of primes for each step, with labels
lifted to $G$. Each step needs one type for $z$ and, at $p=3$,
the generator positions for the finitely many subgroup tests.
All types can have a common multiplicity $N$ to be chosen below.

Suppose inductively that $\kappa(F-\mathcal B)$ on the
retained part and the number of retained positions outside
the list are bounded independently of $N$. Lemma~\ref{le:reserve} starts
this induction. Lemmas~\ref{le:carry} and \ref{le:free} leave only a
bounded number of exceptional positions per type. Apply
Proposition~\ref{pr:uniform} there and use Corollary~\ref{co:stop} to
keep the rank unchanged.
The resulting half-differences are bounded independently of $N$
through $J_H$ by \eqref{eq:relative-count}, since the separate
blocks cancel. They are integers by
Proposition~\ref{pr:order} and vanish beyond $J_H$ by the initial exponent bound.

At height $r$ choose a reference member $X_1$ in each class.
For $X_i=H/K_i$ in that class write $\beta_{i1}$ for the current
half-difference relative to $X_1$. Apply Lemma~\ref{le:triangular}
to all the $z$-free sets with
\[
                 c_i=d_r(X_i)-d_r(X_1)-\beta_{i1}.
\]
The resulting multiplicities of the changes $-I_{K_i}$ give
the prescribed differences. Their sum is bounded independently
of $N$.

For $p=3$ perform this procedure for height one by
Lemma~\ref{le:three}, move the used positions into the exceptional
part and stabilize it again with $pw^3$ corrections. Recompute the
differences at higher levels. They remain bounded
independently of $N$ since we moved only a bounded number of
coordinates. Now use Lemma~\ref{le:interval}
with $u=v$ for each remaining height through $J_H$, or for every
height starting at one when $p\ge5$. Each block changes the differences
at its prescribed height
alone. The multiplicity matrices chosen separately by
Lemma~\ref{le:free} satisfy the same constraints \eqref{eq:affine}.
The regular block bound is $J_H+1$, as allowed in the recursion.
Proposition~\ref{pr:interpolation} and Corollary~\ref{co:stop}
give the extension at this step. Compare
\eqref{eq:relative-count} with its value just before inserting
the interval blocks. Only the new interval
blocks affect the differences, and their contributions vanish
outside the designated heights, including $J_H<j\le m$.
The exponent bound for intermediate fields is less than $m$,
so the differences vanish for $j>m$ as well.
Lemma~\ref{le:points} gives equality of Mordell--Weil groups
for both the initial and the final extension.

Only a bounded number of reference blocks change.
Lemma~\ref{le:carry} preserves the bound in the induction.
These bounds can be computed successively from the previous bounds,
the fixed $m$, the finite number of classes and the prescribed targets,
without using $N$. Choose $N$ to dominate the total number of coordinates of each
type required by the construction, including the exceptional
coordinates. Each nonsingleton transitive set is $z$-free at
its first step and inflates at every later step. The singleton
corresponds to $\Q$. Lemma~\ref{le:points} and Propositions~\ref{pr:compare}
and \ref{pr:order} finish the proof.
\end{proof}

\begin{cor}\label{co:simrel}
Keep $E,p,G$ and the set $S$ of Theorem~\ref{th:simultaneous}.
In place of the sequences, prescribe for each nonsingleton transitive
$X$ a finite abelian $p$-group $B_X$
with a perfect alternating pairing. Assume their orders agree within
each Gassmann class. There are infinitely many linearly disjoint
extensions as in that theorem with
$A_X\simeq B_X\perp C_{\cX,L}$ by isometries for the Cassels--Tate
pairing, with a common
orthogonal summand for each class $\cX$.
\end{cor}
\begin{proof}
In each class with representative $X_0$ set
$2d_j(X)=\ell B_X[p^j]-\ell B_{X_0}[p^j]$. The pairings give
integrality, and equal orders give finite support. Use the zero
sequence for the singleton. Include the maximum prescribed length in the
precision recursion.
At each step reserve the extra $z$-positions of Lemma~\ref{le:common}
for each length, with $k_0$ large enough for every free set at that
step. These finitely many additions preserve the inductive bound on $\kappa$,
give equal contributions within classes and are units on the parent.
Apply Lemma~\ref{le:paired} in each class.
\end{proof}

\section{Counting unramified characters}\label{sec:count}
We now impose the class group condition in
Theorem~\ref{th:main}. We work over $\A_{E,C}$ and include
in $\Sigma$ every prime required to split.
At a central step $H\to P$ write $g_i,g_i^{b_i}$ for the
images of the tame inertia generator and the Frobenius lift at
a ramified tame prime. The exponent $b_i$ stays fixed at subsequent steps.
At the distinguished prime $*$ the two images are $z,1$.
By class field theory $|\Cl(F_X)[p^j]|$ counts unramified
characters of $F_X$ with values in $\Z/p^j$. We compute it
from the constant component of \eqref{eq:graph}. Removing
the input at $*$ leaves one more equation than variable.
We choose the matrix so that one equation vanishes identically.

Write $P_X=\Zp[X]$, $M_X=P_X/pP_X$,
$Y=X/Z$, and $c_j(X)=\ell\Cl(F_X)[p^j]$. Suppose $Z$ acts freely
on $X$. Otherwise $X=Y$ and the field is already defined.
For each tame prime remaining after \eqref{eq:schur}, put
\[
 W_g(X)=P_X/P_X^g,\qquad a(g_i^{b_i})=R_i a(g_i)
\]
with $R_i$ the symmetric Laurent sum (zero for $b_i=0$).
Consider the constant component of $f$ in \eqref{eq:schur}.
The unramified condition is
\[
        t_i=a(g_i)x_i,\qquad
        u_i-R_it_i=0\bmod P_X^{g_i},\qquad x_i\in W_{g_i}(X).
\]
Indeed subtract a local coboundary with inertia coordinate
$a(g_i)x_i$. Decomposition into cycles shows that taking invariants
and forming the image of $a(g_i)$ both commute with reduction.
At each place of $\Sigma$, including $p$, impose zero inertia.
In arbitrary projective coordinates the block of these equations
on the inputs at $\Sigma$ is square by the count of rational
inertia parameters. After augmentation and reduction modulo $p$,
its kernel is the group of everywhere unramified rational
characters, which is zero. The block is therefore invertible
over the local ring $(\Z/p^m)[H]$. Eliminating it preserves
any perturbation confined to the tame rows and columns.

The equation at $*$ remains. Take a separated copy $\circ$ of
\eqref{eq:jointbase} with $g_\circ=z$, $b_\circ=0$ and
$s_C=0$ by Lemmas~\ref{le:reserve} and~\ref{le:free}.
Subtract the term $p^{B_0}(z-1)^3$ on the constant
projection
with its unit multiplier and the adjoint term on the
multiplicative factor. By Lemma~\ref{le:order} this is a
change in $\cB_3$ with zero Tate projection. The constant
output at $\circ$ is now zero. Omit this zero row
and index the row at $*$ by $\circ$. Both row quotients are
$W_z(X)$, so this gives a square matrix
\[
          D_X:\cW_X\to\cW_X,\qquad
          \cW_X=\bigoplus_{i\ne *} W_{g_i}(X).
\]
It acts by $\diag(a(g_i))$, a group ring matrix including the
subtractions $-R_i$, and the row quotients, in that order.
Take any integral lift of this description, using the same lift
on all $X$. Write $k_j(X)=\ell\ker(D_X\bmod p^j)$.

\begin{lem}\label{le:count}
Let $d$ count the auxiliary primes with nonzero twisting
coefficient in \eqref{eq:schur}. For $1\le j\le m$,
\begin{align}
 c_j(X)&=k_j(X)-j(|Y|-1)+d|Y|,\label{eq:cx}\\
 c_j(Y)&=k_j(Y)-j(|Y|-1).\nonumber
\end{align}
Write $\pi$ for projection to $Y$. We call $\ker\pi$ the
\emph{minus lattice} and denote the restriction of $D_X$
to this lattice by $D_X^-$. If $p^C(D_X^-)^{-1}$ is
integral, then for $C<j\le m$,
\begin{equation}\label{eq:stop}
 c_j(X)=c_{j-1}(Y)+v_p(\det D_X^-)-(|Y|-1)+d|Y| .
\end{equation}
\end{lem}
\begin{proof}
By Shapiro's lemma and class field theory the unramified
characters correspond to solutions modulo global coboundaries.
The latter form a group of length $j(|X|-1)$ and act
transitively on the possible inputs $wP_X\bmod p^j$ at $*$.
The subgroup preserving the zero input has length $j(|Y|-1)$.
For each of the $d$ primes and each $Z$-orbit there are $p$
choices for the corresponding component of $\xi$ in
\eqref{eq:schur}. Indeed a constant vector on an orbit of
length $p$ has sum zero precisely when its entry is killed by
$p$. On $Y$ the spaces at $*$ and the space of choices for
$\xi$ vanish. This gives \eqref{eq:cx}.

Let $\iota$ send a point of $Y$ to the sum of its fibre in $X$.
The maps $\pi,\iota$ intertwine $D_X,D_Y$ and satisfy
$\pi\iota=p$, $\iota\pi=\nu$. On the lattices $\cW$, $\pi$ is
surjective and $\iota$ is injective modulo $p$, as one sees by
identifying $W_g$ with the image of $a(g)$. If $x$ belongs to
$\ker(D_X\bmod p^j)$, then $(p-\nu)x$ belongs to
$\ker(D_X^-\bmod p^j)$ and is divisible by $p^{j-C}$.
Thus $\iota\pi x\equiv0\bmod p$, so $p\mid\pi x$.

Conversely, lift $y_1\in\ker(D_Y\bmod p^{j-1})$ to precision
$j$ and put $x_0=\iota y_1$. Then $D_Xx_0$ lies in $\ker\pi$
modulo $p^j$ and is divisible there by $p^{j-1}$ by saturation.
Applying $(D_X^-)^{-1}$ gives an integral correction in $\ker\pi$.
Hence projection gives an exact sequence
\[
 0\to\ker(D_X^-\bmod p^j)\to\ker(D_X\bmod p^j)
   \xrightarrow{\ \pi\ }p\ker(D_Y\bmod p^{j-1})\to0 ,
\]
where the last term is the image of $\ker(D_Y\bmod p^{j-1})$
under multiplication by $p$ from $\cW_Y/p^{j-1}\cW_Y$ to
$\cW_Y/p^j\cW_Y$. The left term has length $v_p(\det D_X^-)$
by Smith normal form. Substitution gives \eqref{eq:stop}.
\end{proof}

If $X$ and $X'$ are equivalent, so are $Y$ and $Y'$ by passage
to $Z$-coinvariants. A rational intertwiner conjugates $D_X^-$
to $D_{X'}^-$, since the same inertia generators index the rows
and columns. In particular the determinants agree. If the
$p$-primary class groups over $Y,Y'$ are isomorphic and killed
by $p^{u_C}$, formula \eqref{eq:stop} gives $c_j(X)=c_j(X')$
for $j>C$. Comparing $u'=\max(u_C,C)+1$ and $u'+1\le m$
also shows that $p^{u'}$ annihilates the two new groups.
We call $u$ an exponent bound for a group killed by $p^u$.
The next lemma gives a choice of $C$ uniform in the size of
the matrix.

\begin{lem}\label{le:inverse}
Fix $B_0>\max(b,u,v)+\lambda+2$. By adding entries in
$p^{B_0}w^3\Zp[H]$ to the group ring matrix defining $D_X$
one can make $p^C(D_X^-)^{-1}$ integral simultaneously for
all $X$, with
\[
 r=v_p(|H|),\qquad R=B_0+r+a_G+\lceil3/e\rceil,\qquad C=R+r.
\]
For a direct sum one can perturb just the summands which
require it and take the maximum of the individual bounds.
\end{lem}
\begin{proof}
Use the local character fields and stable lattices $V_\chi$
of Lemma~\ref{le:split} for the irreducibles on which $z$ acts
nontrivially. By \eqref{eq:reg-trace} and \eqref{eq:order} arbitrary
integral endomorphisms
on these lattices multiplied by $p^r$ lift simultaneously to
the integral group ring, acting by zero on the $Z$-invariants.
This applies entry by entry. Form the matrices on
$\bigoplus_i V_\chi/V_\chi^{g_i}$. The row quotients have integral
sections. On a column, the inverse on the image of $a(g)$ extends
to the ambient space with denominator at most $p^{a_G}$ since,
for $d_g=|g|$,
\[
              (g-1)\sum_{j=0}^{d_g-1} jg^j
                    =d_g-\sum_{j=0}^{d_g-1}g^j .
\]
Replace all Smith entries of valuation at least $R$, including
zeros, by $p^R$ and undo the basis changes. Lift the change to the
ambient spaces using these extensions and sections. Division by
$p^{B_0}w^3$ still leaves valuation at least $r$, so it comes from
one group ring matrix. For the inverse, compose the inverse on
quotients with the column projections and row sections. Multiplying
by $p^{R+r}$ makes these maps lift in the same way. They descend
to $p^{R+r}$ times the inverse on every rational minus summand,
and act integrally on the quotient lattices. Finally, the change
in the constant factor has a joint lift with zero elliptic
component and the adjoint in the multiplicative factor by
Lemma~\ref{le:order}. Thus the constant component can vary
arbitrarily in the stated ideal.
\end{proof}

For the Tate projection use the Selmer matrix $D_X^E$ of
Proposition~\ref{pr:count}. Since $d=d_{\mathrm{act}}$ and
$o_z(X)=n_z(X)=|Y|$ on a $Z$-free set, \eqref{eq:count} reads
\begin{equation}\label{eq:ell}
 j\rk E(F_X)+a_j(X)=\ell\ker(D^E_X\bmod p^j)
                  -\delta j |Y|+2d|Y|.
\end{equation}
Take $b_0=B_0$ in Proposition~\ref{pr:uniform} and write $C_E=C_*$
for the inverse bound. By Corollary~\ref{co:stop} this correction
has zero character projections. If $u_E$ bounds the exponent
over the parent field, at the next step we can take
$v_E=\max(C_E,u_E)+1$ over the $H$-extension, provided $m>v_E$.
For an omitted direct summand take the maximum with the exponent
bound of its regular cokernel. For an intermediate field add $r$.
Thus both inverse estimates are independent of the number of
coordinates, and either correction leaves the other projection
unchanged.

\section{Isomorphic class groups and prescribed torsion orders}\label{sec:change}

We first use $T_K$ on the constant component to make
$|\Cl(F_X)[p^j]|$ independent of $X$ in each Gassmann class
for every $j$. We then use $T_K$ on the elliptic component
with coefficients whose two character projections vanish.
The factor $p^\lambda$ in Lemma~\ref{le:order} shifts the
height of this second change by $\lambda$.

\begin{prop}\label{pr:lift}
Let $G\ne1$ and assume \eqref{eq:fin}. For each transitive
$G$-set $X$ with $|X|>1$, prescribe a finitely supported sequence
of integers $d_j(X)$ for $j>\lambda$. There exist infinitely
many linearly disjoint $G$-extensions satisfying
\[
       a_j(X)-a_j(X')=2(d_j(X)-d_j(X'))\qquad (X\sim X',\ j>\lambda)
\]
and all the field, point and class group conclusions of
Theorem~\ref{th:main}. One may impose arbitrary lower bounds on finitely many
multiplicities $m_i(A_X)$, including $i=1$.
\end{prop}

\subsection{Block decomposition and the class groups}
Fix the precision $m$. At each step we choose primes with inertia
generator $z$ and, if $p=3$, primes whose inertia generators are
specified generators of subgroups of $H$. We fix the lifts of
these generators along the central series in advance and take
the image of each chosen Frobenius lift to be $1$.
For each choice of inertia data we start with $N$ primes.
The bounds in this subsection are uniform in $N$ for fixed
$m$, $G$ and prescribed groups.

\begin{lem}\label{le:copies}
Suppose that the number of exceptional coordinates and
$\kappa(F-\mathcal B)$ on the retained part are bounded
independently of $N$. For each type we can separate all but a bounded number of copies
of \eqref{eq:jointbase}, up to unit multiples. We can impose
vanishing of any bounded list of specified input vectors on
these copies modulo $p$. For changes supported there, a scalar
multiplicity matrix $A$ entering the first coefficient linearly
can be taken integrally equivalent to $\diag(I_a,0)$ on
$a+2|Q_2|^2$ copies. The same choice of the affine family
\eqref{eq:affine} works for all these changes.
\end{lem}
\begin{proof}
Lemma~\ref{le:reserve} supplies both initial families.
Lemma~\ref{le:carry} preserves the two bounds since $m$ is fixed.
Lemma~\ref{le:free} gives the separation and the rank choice,
with $2|Q_2|^2$ in place of its uniform upper bound $c_*$.
When the first offset must vanish, use the variant of
Lemma~\ref{le:carry} with $A_0=c_2=0$. Each additional change
on a bounded number of copies has bounded $\kappa$.
\end{proof}

Use the zero row at $\circ$ from Section~\ref{sec:count}.
Apply Lemma~\ref{le:inverse} to the complementary matrix,
including the column at $\circ$ and the row at $*$.

We next use the matrix $T_D$ and the indicator $I_D(X)$ of
Lemma~\ref{le:detect} for $D\le H$. Recall that
$L_X=P_X/\nu P_X$ and $w$ acts on $L_X$ by $\varpi=\zeta_p-1$.

If $ej-3\ge1$, put
\begin{equation}\label{eq:q}
 Q_j=w^{ej-3}
 \begin{pmatrix} A\otimes T_D&w^2 I\\ w^2 I&0\end{pmatrix}.
\end{equation}
The identity blocks have sizes equal to the row and column
counts of $A\otimes T_D$, respectively. Thus $Q_j$ is square.
Take $A$ of rank $a$ as in Lemma~\ref{le:copies}. On the
blocks with $g=z$ and $s_C=0$, replace the terms of $S_z-s_z$
by $e_+Q_j$ and its adjoint. The resulting constant component
is $Q_j$. Since $P_X^z=\nu P_X$, the constant
map is $Q_j$ on $L_X$ with the additional input factor $a(z)$,
a unit times $\varpi$. This is precisely one of the two adjoint
maps in Lemma~\ref{le:interval} with $u=v=j$. Its calculation
of Smith exponents gives the change
\[
           -a(I_D(X)-I_D(X'))\ind_{l=j}
\]
in $c_l(X)-c_l(X')$, with exponent bound $j+1$. The original diagonal blocks
contribute equally to both lengths.

For $p=3$ and $j=1$, index disjoint sets of row and column
coordinates by the generators $t$ of $D$ and $s$ of $H$,
respectively. Leave $S_g$ on the diagonal and add $e_+wA$ to
each $(t,s)$ block, together with its adjoint. The diagonal
entries in the constant component vanish modulo three.
The calculation in Lemma~\ref{le:three} applies to the
constant projection alone. The input at $s$ ranges over
$(s-1)M_X$, and the output at $t$ is tested by $t^{-1}-1$.
Thus the image has length $a$ times that of $T_D$ on
$L_X/\varpi^2$. Include these coordinates
in the complementary matrix, apply Lemma~\ref{le:inverse} again
and compute the lengths for $l>1$ with that matrix. The new
perturbations vanish modulo three.

Apply Lemma~\ref{le:triangular} at each height $j$ with target
$-c_j(X_i)$ on $X_i=H/K_i$. Since the change for $K_i$ is
$-I_{K_i}$ up to a common term, the new $c_j$ is constant in
each class.

\subsection{Varying the Tate--Shafarevich groups}
On the elliptic component include all coordinates used in the
class group construction in the complementary matrix. Apply the
inverse bound of Section~\ref{sec:count} with perturbations in
$p^{B_0}w^3\A_E[H]$ whose character components vanish.
Proposition~\ref{pr:order} makes the differences
$a_j(X)-a_j(X')$ even. We vary half these differences using
blocks with $s_E=0$.

For $j>\lambda$ put $l=j-\lambda$. If $\lambda=b$, take
$D_0=E_{11}$. If $\lambda<b$, choose $D_0=E_{12}$ when
$u=\lambda$ and $D_0=E_{21}$ otherwise, and denote the other
off-diagonal matrix unit by $D_1^0$.

Suppose first that $el-3\ge1$. Remove the elliptic terms of
$S_z$. For $\lambda=b$ insert $p^\lambda D_0 Q_l$ and its
adjoint in this component. For $\lambda<b$ use two groups
of copies and insert
\[
 p^\lambda D_0
 \begin{pmatrix}0&Q_l\\-Q_l^\dagger&0\end{pmatrix}
 +p^{B_0}D_1^0
 \begin{pmatrix}0&w^3I\\-(w^*)^3 I&0\end{pmatrix}.
\]
Each matrix unit in this formula is skew for the Weil adjoint.
Interchanging the two output coordinates separates the two
summands. The second contributes the same factors to both
groups, with exponent bound $B_0+\lceil4/e\rceil$. In either
case the remaining two matrices are transposes of one another
and their Smith exponents increase by $\lambda$. The resulting
change in $(a_i(X)-a_i(X'))/2$ is
$-a(I_D(X)-I_D(X'))\ind_{i=j}$. By Lemma~\ref{le:order} both
character projections can be kept zero. In applying
Lemma~\ref{le:copies} we reduce the triple
$(p^\lambda D_0,0,0)$ modulo $p\A_{E,C}$. Its class in the
order can be nonzero even when its entries vanish modulo $p$.

If $p=3$ and $j=\lambda+1$, use the disjoint row and column
sets indexed by generators as above. Insert $p^\lambda w A$
times the chosen matrix unit and add its adjoint. The original
elliptic blocks vanish modulo $p^j$. For an off-diagonal matrix
unit the two maps use disjoint sets of coordinates on the same
line. The image length at $j$ is twice that for the constant
component at $1$, and all lower lengths are unchanged. Apply
the elliptic inverse bound again to the enlarged complementary
matrix and recompute the higher lengths. For each remaining height use
\eqref{eq:q} with multiplicities
given by Lemma~\ref{le:triangular} applied to the required
corrections of the half-differences. In the split case these
changes preserve $a_1(X)-a_1(X')$ by \eqref{eq:relative-count}.
Any change in the term $2d|Y|$ of \eqref{eq:ell} contributes
equally to $a_1(X)$ and $a_1(X')$.

To ensure that each $B_X$ occurs as a summand we also prescribe
lower bounds on individual multiplicities. On additional blocks
with $g=z$ and $s_E=0$, replace $S_z-s_z$ by
\begin{equation}\label{eq:pairedcommon}
          e_+(w^{ej-1} A+w^3 A')+\text{its adjoint}.
\end{equation}
For $UAV=\diag(I_a,0)$ take $UA'V=\diag(0,I)$.
On the Tate projection this is exactly \eqref{eq:common}.
For $p=3$ and $j=1$, Lemma~\ref{le:copies} gives a choice
of $A$ for which $wA$ and its adjoint satisfy the first
constraint of \eqref{eq:affine}. After subtracting the image
under $s$ of the first coefficient, the second coefficient has
both tensor factors in $Y'_*$, as in Lemma~\ref{le:common}.
Applying the same second difference to \eqref{eq:ell} gives at
least $2ae|X|/p$ factors of order $p^j$. The term $2d|Y|$
contributes a nonnegative amount at $j=1$. The
constant projection, including
$s_C$, lies in the group ring of $\langle z\rangle$, so its
contribution is the same on equivalent sets. Apply
Lemma~\ref{le:inverse} on this block over $\langle z\rangle$ alone,
with zero elliptic projection, to bound its exponent.

\begin{proof}[Proof of Proposition~\ref{pr:lift}]
Choose $h\ge1$ bounding the indices of the nonzero prescribed
differences and multiplicities. Treat each transitive set at the
first step at which it occurs, when $Z$ acts freely.
Start with $u_C=0$ and with $u_E$ given by \eqref{eq:fin}.
At each step let $C_{\mathrm{aux}}$ dominate $C_{\mathrm{list}}$ and both applications
of Lemma~\ref{le:inverse}. First $u_C^0=\max(u_C,C_{\mathrm{aux}})+1$ suffices
by \eqref{eq:stop}, also after repeating the inverse
construction at $p=3$.
Make the corrections for individual indices up to $u_C^0$. Pass
$u'_C=\max(u_C,C_{\mathrm{aux}},u_C^0+1)+1$ to the next step.
Indeed the new blocks have exponent bound $u_C^0+1$ and
contribute equal lengths beyond their designated heights.
Formula~\eqref{eq:stop} applies to the full matrix with the
enlarged bound. For the curve enlarge
$C_E$ to include $C_{\mathrm{list}},B_0+\lceil4/e\rceil,2$. Put
\[
 v_E=\max(u_E,C_E)+1,\quad J=\max(h,v_E+r),\quad
 u'_E=\max(v_E,J+1).
\]
The exponent bounds over the $H$-extension are $v_E$ before
the corrections at individual indices and $u'_E$ afterwards.
Use the latter at the next step. Choose $m$ to exceed every bound by at
least three, including the increase by $r$ at
intermediate fields, before choosing $N$.

At this precision Lemma~\ref{le:reserve} gives the initial
bounds of Lemma~\ref{le:copies}. At each step the differences in \eqref{eq:cx} and
\eqref{eq:ell} before correction come from the complementary
matrix, whose size is bounded independently of $N$.
Lemma~\ref{le:triangular} therefore uses a bounded number of
coordinates, and the prescribed multiplicities require only
a bounded number more. Changes on these coordinates increase
$\kappa(F-\mathcal B)$ by a bounded amount. At $p=3$ adjoining the coordinates for $j=1$
or $j=\lambda+1$ to this matrix preserves the bound. Induction
along the central series gives a single sufficiently large $N$.
At each step all the matrices considered belong to the family
of Proposition~\ref{pr:interpolation}. We use the last choice to pass
to the next step. The contribution of $d$ cancels in every difference.
After the last correction the groups at every intermediate
field have exponent less than $p^m$. Hence agreement of the
prescribed differences through $m$ gives agreement at all
heights. The finiteness of the class groups and equality of
$c_j$ for all $j$ give the isomorphisms at $p$.

Rank stability from Corollary~\ref{co:stop} and
Lemma~\ref{le:points} give $E(L)=E(\Q)$ and successive
linear disjointness. Proposition~\ref{pr:compare}
gives the local comparisons, the nonisomorphism of distinct
fields in each class and all prime-to-$p$ comparisons.
The kernel from the narrow to the ordinary class group is a
$2$-group, so the comparison at $p$ also holds for narrow
class groups.
\end{proof}

For prescribed groups put
\[
       2d_j(X)=\ell B_X[p^j]-\ell B_X
             \qquad (j>\lambda,\ |X|>1).
\]
These integers have finite support. Since $\ell B_X$ is constant
in each class, the prescribed length differences are unchanged.
Impose the lower bounds $m_j(A_X)\ge m_j(B_X)$ by
\eqref{eq:pairedcommon}. Lemma~\ref{le:paired} now proves
Theorem~\ref{th:main} for $\lambda=0$. For $\lambda=1$ the only
remaining requirement is equality of
$a_1(X)$ within each class. We obtain it in Section~\ref{sec:mark}
by prescribing a localization image.

\section{Prescribing the image of localization}\label{sec:mark}

In this section and Section~\ref{sec:marked} assume $G\ne1$
and $\lambda=1$.
The trivial character occurs in both $E[p]$ and the constant
component. The calculation of $a_1(X)$ therefore requires the
image of localization for the constant component as well as
the order of its kernel.
In the rest of the paper $W_X$ denotes a localization image.
For each finite $v\in\Sigma$ put $D_v=H^1(\Q_v,k)$,
$U_v=H^1_{\mathrm{nr}}(\Q_v,k)$ and $J_v=\cK_v\cap D_v$. Set
\[
 D=\bigoplus_v H^1(\Q_v,k),\qquad
 U=\bigoplus_v H^1_{\mathrm{nr}}(\Q_v,k),\qquad
 W_1=\mathrm{loc}_\Sigma H^1(\Q_\Sigma/\Q,k).
\]
Here $\Q_\Sigma$ is the maximal extension unramified outside
$\Sigma$. For each $v$ with nonzero inertia quotient, take
a character $\Theta_v$ of $\Q$ of conductor $v$ (of conductor
$p^2$ for $v=p$) with inertia coordinate one. Their localizations,
also denoted by $\Theta_v$, form a basis of $W_1$, and
$D=W_1\oplus U$. Fix local embeddings at the split places
and write $W_X\subset D\otimes M_X$ for the image of characters
of $F_X$ unramified away from $\Sigma$. Write $\varepsilon$ for augmentation
on a permutation module or a group ring.

\begin{thm}\label{th:equations}
Let $R:D\to k^d$ be a surjection vanishing on $W_1$, with
$d\ge0$. Choose $J_0:k^d\to U$ with $RJ_0=1$ and put
$x^\circ=x-J_0Rx$. Take finite matrices $L,A,B$ over $k[G]$
of compatible sizes, with $B$ acting on $\ker R$ and
$\varepsilon(B)\Theta_p=0$. Fix $h_l,g_i\in G$. The extensions of
Proposition~\ref{pr:lift} can be chosen with all the prescribed
differences for $j>1$ and multiplicity bounds so that, simultaneously
for every $X$, the space $W_X$ consists of the $x$ satisfying
\begin{equation}\label{eq:system}
 \begin{gathered}
  \varepsilon x\in W_1,\qquad \exists\,y_l\in(h_l-1)M_X,\qquad Rx=Ly,\\
                     (Ay+Bx^\circ)_i\in M_X^{g_i}\quad\text{for all }i .
 \end{gathered}
\end{equation}
Here $R$ and $J_0$ act on the $D$ and $k^d$ factors, respectively,
and $Rx=Ly$ is an equality in $M_X^d$.
\end{thm}

When $d=0$ and $A,B$ have no rows, the image is the full
inverse image of $W_1$ under augmentation. In general the
equation $Rx=Ly$ holds in $M_X^d$, whereas the $i$th row of
$Ay+Bx^\circ$ vanishes in $M_X/M_X^{g_i}$. These two target
spaces determine the dual equations in Section~\ref{sec:flag}.

We lift \eqref{eq:system} along the central series. At each step
we prescribe a matrix on the graph with the input at $*$ omitted,
then restore that input for the next step.

\subsection{Local coordinates and the equations to be lifted}
At the tame primes set $v_i=u_i-R_it_i$ in the constant
component. Keep the exponent $b_i$ of Frobenius fixed throughout
the lifts. The unramified condition is
$t_i\in(g_i-1)M_X$ and $v_i\in M_X^{g_i}$.
We use the triangular changes of coordinates
\[
             t_i\longmapsto t_i+a(g_i)C t_j,\qquad
             v_i\longmapsto v_i+C(g_j-1)v_j .
\]
In the second formula we may also add the indicated term to an
unramified coordinate at $\Sigma$. At each lift retain the factor
$a(g_i)$ on the left of $C$ and $g_j-1$ on the right, respectively.
The first change preserves the inertia condition and the second
adds zero when $v_j$ is fixed by $g_j$. We may also change scalar
bases among copies with the same inertia and Frobenius data.
Before interpolation we return to the original coordinates.
At $\Sigma$ the local action permutes the points of $X$ in both
coordinates.

\begin{lem}[A sufficient condition for lifting the constant component]\label{le:small}
On the constant component modulo $p$, let $\beta_P$ be the
input column of the coboundary with parameter $1\in k[P]$.
Omit the new input at $*$. Any lift of the graph over $P$ can
be realized if the coefficient of $w$ in its difference from
the initial lift annihilates $\beta_P$. Here $\beta_P$ undergoes
the same changes of coordinates as the inputs. If the error
from the prescribed diagonal blocks has bounded $\kappa$ as in
Section~\ref{sec:transport}, we can choose a simultaneous
lift with this reduction on the constant component before
splitting off the blocks of Section~\ref{sec:change}.
\end{lem}
\begin{proof}
First take the coefficient ring $k\times k$ with characters
$1,\omega$ and action through $\im\omega\times P$.
For this first application of Proposition~\ref{pr:interpolation},
$U_0$ represents
normalized cocycles factoring through this product. Its
$k(1)$-component vanishes since $c$ is central, acts by $-1$
and has cocycle value zero. On the constant component cocycles
vanish on $\im\omega$ since its order is prime to $p$. Thus
$U_0$ is the augmentation ideal $\mathfrak a_P$ of $k[P]$,
with universal cocycle $g\mapsto g-1$. Its input at $*$ is
zero since inertia there maps to $1$ in $P$.

Write $Y_\pm=e_\pm Y_*$ and let $q:Y_+\to\mathfrak a_P$
be the quotient map. Let $(y_j)$ and $(b_i)$ be the coordinate
bases of $Y_+$ and $Y_-$, respectively, with $(b_i)$ dual to
the constant outputs. Under $\mathfrak a_P\subset k[P]$ we have
$q(y_j)=(\beta_P)_j$. Let $M$ be the coefficient of $w$ in the
prescribed change of the constant block. By Lemma~\ref{le:tensor}
its tensor is $\sum_i b_i^\iota\otimes m_i$ in
$Y_-^\iota\otimes_{k[P]}Y_+$, where $m_i=\sum_j M_{ij}y_j$.
The hypothesis gives $q(m_i)=(M\beta_P)_i=0$ for every $i$,
so each $m_i$ lies in $Y'_*$. Also $Y_-\subset Y'_*$ since
$U_0$ has only a constant component. Hence the skew-adjoint
coefficient $A_0$ with blocks $M,-M^\dagger$ belongs to $D_1$.
Since $Y'_*$ maps onto $V'$, the image of $A_0$ in
$V^\iota\otimes V$ comes from $(V')^\iota\otimes V'$ as
required by Proposition~\ref{pr:interpolation}. The involution
exchanges the idempotents, so $U_0^\iota\otimes U_0=0$ and
$Q_2=0$. Apply the version of Proposition~\ref{pr:interpolation}
for the two characters modulo $p$ with $A=0$ in
\eqref{eq:affine}. For $p=3$ its filtration has two nonzero
quotients, so only singleton differences occur.

Use the reductions of the cochains of Section~\ref{sec:cochains}
and lift the coordinate parameters to the joint order. For this
first interpolation it suffices that Frobenius act trivially on
the simple constituents. Products of conjugates of inertia
at $*$ and the commutators used there satisfy the congruence
modulo $p^{m+a_G}$.
Restore the inputs indexed by $C$ in \eqref{eq:schur}, still
omitting the input at $*$. This increases $\kappa$ by a bounded amount.

For the second interpolation take the restored matrix as $F^0$.
The primes used in the first interpolation now count as old
primes. Their labels project to trivial inertia over $P$.
Take the reference lift of the matrix over $P$ constructed
in Lemma~\ref{le:carry}, before correcting its first and second
coefficients. On the two character components modulo $p$ its differences
from $F^0$ have bounded $\kappa$ and entries in $(w)$. Expand
these differences in a $k$-basis of $wk[H]$. Lift each resulting
scalar rank-one term with its coefficient in $(w)$, then average
with the adjoint. Subtracting the lift from the reference matrix
makes both character projections agree with those of $F^0$
modulo $p$.

Let $\mathfrak j$ be the kernel of the map from the coefficient
algebra modulo $p$ to the two character components. The remaining
first coefficient is a sum of skew tensors with one factor in
$\mathfrak jY_*$. Expand it in coordinate tensors with the
coefficient in $\mathfrak j$ on that factor. Choose a $k$-linear
projection onto $Y'_*$ preserving $\mathfrak jY_*$ by taking
bases adapted to both subspaces. Apply it to both factors of
each term in this expansion and take the skew part. The discarded terms
have bounded $\kappa$ since one factor lies in a complement
of bounded dimension. Subtract a linear combination of at most
$2|Q_2|^2$ of the resulting tensors to put the first coefficient
in $D'_1$. All discarded terms and all these subtractions still have one
factor in $\mathfrak jY_*$. Lift the changes using the section
$s$ and representatives of $\mathfrak j$ in the kernel of both
character projections. Thus the change of the graph and the chosen
representative of $s([f-F^0]_1)$ vanish on both simple modules.
After subtracting this representative the second coefficient
lies in the symmetric matrices with entries in $\mathfrak j[P]$.
Their image in $Q_2$ has a basis drawn from the symmetrized
matrix units with such coefficients. Subtract lifts of a linear
combination of these units times $w^2$, averaging with the
adjoint. This cancels the second projection, preserves the
two simple components and adds only bounded $\kappa$.
Proposition~\ref{pr:interpolation} with $A_0=c_2=0$, now for the full
group $\Delta_m$, gives the required matrix.
\end{proof}

For \eqref{eq:system} choose three sets of coordinates, indexed
together by $a$. For each column of $L$ take a variable with
inertia generator $h_l$. For each row of $A$ take a coordinate
with inertia generator $g_i$ for the equation and an extra
variable with trivial inertia. For each coordinate choose two
primes with the same inertia generator and trivial Frobenius.
For both inputs and outputs use the half-difference as the
$a$-coordinate and the half-sum as a $b$-coordinate. Thus, for
each pair,
\[
        t'_a=(t_+-t_-)/2,\qquad t'_b=(t_++t_-)/2,
\]
and likewise for $v$. Include all remaining coordinates in $b$.
Extend $L$ by zeros and $A$ by the identity from the extra
variables to the equations. Set the columns corresponding to
the equations, and the rows of $A,B$ outside the equations,
equal to zero. In the new coordinates, denoted by primes,
we require
\begin{equation}\label{eq:whole}
   Rx'=Lt'_a,\qquad v'_a=At'_a+B(x')^\circ,\qquad
                  ((x')^\circ,v'_b)\text{ independent of }t'_a .
\end{equation}
These identities will hold on the full graph, including the input at $*$
and the coordinates indexed by $C$. Set the inputs at
unused auxiliary primes to zero. The inertia coordinates at
$\Sigma$ belong to $b$. On the coboundary with parameter $1$
in the regular module, write each $a$-input as $a(g_i)d_i$.
We keep track of the parameter $d_i$ and require $d_i=0$ even
when $g_i=1$.

On the $b$-coordinates we also lift the following columns with
$v'_b=0$. Choose a column for each $\Theta_v$ with its inertia
coordinates at $\Sigma$. For each basis vector of
$U'_0=U\cap\ker R$ and each generator $s$ of $G$, choose a
column $\eta$ with zero inertia at $\Sigma$ and augmentation
equal to that basis vector there. Its tame inputs lie in
$(g_i-1)k[G]$ except at one coordinate reserved for $\eta$,
where $g_i=s$ and the input is a unit. Reserve a further
coordinate for each generator to adjust coboundaries.
On all these columns set the variables corresponding to $L$
and the inputs corresponding to equations equal to zero.
During the lifting process choose the extra variables to
cancel $B(x')^\circ$. The resulting columns are cocycles since
$v'=0$ and the coordinates at $\Sigma$ are in the constant
component. The unramified condition will force the extra
variables to vanish.

At the trivial group first choose the primes for the equations,
then those for the variables and extra variables, then the primes
reserved for $\eta$ and for adjusting coboundaries, and finally
the families of Lemma~\ref{le:copies}. Normalize the character
of each new prime to have inertia coordinate one there.
For variable pair $l$ let $L_l$ be the corresponding column
of $L$, zero for an extra variable. Prescribe the unramified
values of the two characters at $\Sigma$ and at equation pair
$i$, respectively, by the columns of
\[
 \left(\tfrac12 J_0\varepsilon(L_l),\ -\tfrac12 J_0\varepsilon(L_l)\right),
 \qquad
 \frac{\varepsilon(A_{il})}{2}\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
For arbitrary inputs $t_+,t_-$ at pair $l$ the contribution
to $x'$ is $J_0\varepsilon(L_l)t'_{a,l}$. Since $RJ_0=1$, this adds
$\varepsilon(L_l)t'_{a,l}$ to $Rx'$ and zero to $(x')^\circ$.
The two output rows are opposite, so they add
$\varepsilon(A_{il})t'_{a,l}$ to $v'_{a,i}$ and zero to $v'_{b,i}$.

For a single character reserved for $\eta$ let $\xi$ be its
prescribed basis vector at $\Sigma$. For $\Theta_v$ put
$\xi=\Theta_v$. In both cases $\xi\in\ker R$. Prescribe the
values at equation pair $i$ to be $\alpha_i,-\alpha_i$,
where $\alpha_i=(\varepsilon(B)\xi)_i$. Their half-difference is
$\alpha_i$. Set the other unspecified values between distinct
primes to zero and choose the Frobenius lifts to give zero at
each new character's own prime.

For each new prime, the values of the earlier characters at
Frobenius impose cyclotomic conditions at distinct conductors.
The congruence modulo $p^{m+a_G}$ requires precisely
$\varepsilon(B)\Theta_p=0$. The values of the new character at the
earlier primes prescribe Frobenius on their $p$th roots.
Valuations give independence of these Kummer classes, and
complex conjugation separates them from the cyclotomic
conditions. These rational characters realize every input at
the trivial group. The preceding column calculations therefore give
\eqref{eq:whole} on the full graph modulo $p$. The initial
parameters $d_i$ vanish since the coefficients in each
difference sum to zero.

\subsection{The central lift modulo \texorpdfstring{$p^2$}{p squared}}\label{sec:digit}
Write $\mathfrak a_J$ for the augmentation ideal of $k[J]$.
The first-order lifting condition in Lemma~\ref{le:small}
involves a coboundary column. To restore the omitted input at
$*$ we will need one more power of $p$ in this column. At the
step $H\to P$ fix the old inertia lifts before choosing the
correcting prime. Let $\mathscr D$
denote the matrix of the two differences
$Rx'-Lt'_a$ and $v'_a-At'_a-B(x')^\circ$ in \eqref{eq:whole},
expressed in the original inputs. Work on the graph modulo $p^2$, with
arbitrary lifts of the
formulas preserving the indicated factors, and initial difference
rows of sum exactly zero.

Start with the local multiplier giving the parameter of the
coboundary in the regular module. Each addition of a local
coboundary adds a linear combination of the current local
coordinates to this parameter, even for trivial inertia. These
expressions project to those at the preceding step, since row
elimination adds multiples of new inputs whose coboundary
values project to zero. Each original parameter has augmentation
one. Taking half-differences therefore gives
$d_i\in p\mathfrak a_{(\Z/p^2)[P]}$. Add multiples of the inputs
reserved for generators, with
coefficients divisible by $p$, to make the $d_i$ zero modulo
$p^2$. Indeed their
coboundary values generate the left augmentation ideal, as
their images modulo its square and $p$ times the ideal are
the generators $s-1$. Thus
\[
       \mathscr D_P=pD_P^0,\qquad D_P^0\beta_P=0\quad\bmod p.
\]
Use the $k[P]$-module
$N=\mathfrak a_H/w\mathfrak a_H$. Its map to $\mathfrak a_P$
has kernel $k\cdot[w]$ with trivial action.
Indeed $w=wc$ with $\varepsilon c=0$ would imply $w=0$ by invertibility
of $1-c$. Applying the lifted coboundary parameters in $N$ gives
a known column $\beta_N^{\mathrm{old}}$ and
\begin{equation}\label{eq:digit}
              D_P^0\beta_N^{\mathrm{old}}=\lambda_0[w].
\end{equation}
Here $[w]$ is the class in $N$. Since $w\mathfrak a_H=0$ in $N$, the product is
independent of the lifts of the coefficients of $D_P^0$. The
chosen inertia lifts determine $\beta_N^{\mathrm{old}}$.

First choose a candidate for the correcting prime $q$ in
the central embedding problem, split also in the field of the
universal constant cocycle over $P$. For the resulting map
$\psi_H:\GQ\to H$ the cocycle $\gamma\mapsto[\psi_H(\gamma)-1]$
in $N$ has new input $[w]$. Its old $a$-inputs vanish by the condition on $d_i$,
as do its outputs at $\Sigma$ and its tame difference outputs.
Subtracting the old identities on the old inputs shows that
the new column of $\mathscr D_P$ has augmentation zero modulo
$p$. Keeping the other $b$-outputs and $(x')^\circ$ fixed,
prescribe $Rx'=0$ and $v'_a=B(x')^\circ$ on the new column.
These changes have augmentation zero.

Over $P$ the adjoint of this column is a Frobenius row
on the multiplicative component.
On the kernel of the map to $P\times\Gal(\Q(\mu_{p^{m+a_G}})/\Q)$
the universal multiplicative cocycle surjects onto its representing
module.
Indeed the quotient represents normalized cocycles on the product
and vanishes by the central action of $c$. For a chosen element
$s$ use $s^d c s^{-d}c^{-1}$ with $2d=1\bmod p$ to preserve its
multiplicative value and kill its constant
value. Augmentation shows that the values on rational Kummer
cocycles agree with those for the initial choice. Thus the
new prime still corrects the weak lift at every old place.
Eliminating terms from the relations as in Lemma~\ref{le:derivative}
lifts the rows on $V$ to the specified rows on the graph
while preserving the old principal block.

For this same column we impose the stronger congruence
\begin{equation}\label{eq:qdigit}
              \varepsilon\mathscr D_{P,q}=-p\lambda_0\pmod {p^2}.
\end{equation}
After augmentation this column is the character of conductor
$q$ with unit inertia. First prescribe its values modulo $p^2$
at $\Sigma$, lifting the given residues modulo $p$ by surjectivity
of $R|_U$. Then do the same at the primes defining the
$a$-coordinates, subtracting the known $B(x')^\circ$. The
difference rows are independent and all triangular output
corrections vanish after augmentation. Multiply the chosen
Frobenius by $s^p$, where $s$ acts trivially on $P$ and on
$\mu_{p^{m+a_G}}$, prescribing its values on the
$p$th roots of the indicated rational primes. These include $p$
itself, of valuation $p-1$ over $\Q(\mu_p)$. Complex conjugation acts by
$-1$ on the Kummer quotient
and trivially on the $p$-group quotients, giving independence. The
change on $p^2$th roots is exactly $p$
times the specified values. It preserves the cocycle values on simple modules
and the original local conditions. Chebotarev now gives $q$.

Require Frobenius at the other new primes to act trivially on
the same $p^2$th roots. Choose $*$ split in all these fields.
The products of conjugates and commutators in the joint
interpolation already act trivially there. In the first
interpolation correct any remaining multiple of $p$ by the same
power $s^p$, choosing $s$ also in the kernels of the earlier
auxiliary characters. The primitive vanishes on $s^p$ since $p$ is odd and both
$p$ and $\binom p2$ vanish in $k$.

In this subsection $*$ denotes the prime of the current step. To eliminate
the remaining error in its column we construct rows with inertia
generator $z$ whose left span after projection to $P$ contains
\begin{equation}\label{eq:chain}
                    (s-1)t_*\qquad (s\in S_P)
\end{equation}
for a generating set $S_P$ of $P$. For $P=1$ the set of rows is
empty. Before starting the tower choose families of primes
$\ell_j,r_{sj}$ with trivial inertia until the current step.
On the constant component prescribe the block
$v_{r_{sj}}=(s-1)t_{\ell_j}$ with other entries zero, taking
its projection at each preceding step. The block vanishes after
augmentation. At higher steps we lift it together with its
multiplicative adjoint by the construction of Lemma~\ref{le:carry}.
While inertia is trivial the unramified
condition forces the corresponding inputs to vanish. In the
simultaneous lift add $e_+(s-1)$ and its adjoint to the scalar
blocks.

Before lifting to $H$, choose a nonzero scalar combination of
the copies annihilating the row errors for every $s$. Normalize
one coefficient $c_{j_0}$ to one. On the graph over $P$ we have
\[
 V_s=\sum_j c_jv_{r_{sj}}=(s-1)t_\ell,\qquad
                       t_\ell=\sum_j c_jt_{\ell_j}.
\]
Before \eqref{eq:digit} assign inertia generator $z$ to
$\ell_{j_0}$ and all $r_{sj}$, keeping trivial inertia at the
other $\ell_j$. Prescribe zero in $V_s$ for the column of $q$.
Its initial augmentation vanishes since $t_\ell=[w]$ is
$P$-fixed. We may adjust the coefficient at $r_{sj_0}$ independently
of the two differences on the $a$-rows and at $\Sigma$.
Choose $*$ split in the cocycle fields over $P$ and eliminate
both off-diagonal blocks involving $*$ over $P$.

Next, on the resulting $H$-extension add primes $q_j$ successively
with inertia generator mapping to $z$ and Frobenius lift
mapping to $1$, for $1\le j\le d_0$ where
$\mathfrak a_P^{d_0}=0$. Over $P$ prescribe
\[
     v_{q_j}=t_{q_{j-1}}-t_\ell+D_jt_{q_j},\qquad
              q_0=*,\quad D_j\in\mathfrak a_P
\]
and set the opposite columns to zero off the diagonal.
Indeed, restrict the universal constant cocycle over $P$ to
the kernel of the action through $H$ and on $\mu_{p^{m+a_G}}$.
Its image is the common kernel of the maps corresponding to
cocycles factoring through these actions, by the universal
property of the quotient by that image. For every such cocycle
the value at $z$ is $P$-fixed by centrality. Thus both input
expressions give that value, even after local multiplication.
Choose their difference as the Frobenius value and use
$s^d c s^d c^{-1}$, $2d=1\bmod p$, to make the opposite
column and the Kummer values zero. Twist by a character of
conductor $q_j$ trivial at the old places and eliminate the
relation terms as above. The rational character of conductor
$q_j$ gives zero augmentation on the diagonal. Set the new
inputs of the chosen columns to zero over $P$.

Modulo these rows one has $\mathfrak a_Pt_\ell=0$ and
$t_{q_{j-1}}-t_\ell=-D_j(t_{q_j}-t_\ell)$. Substitution from the
last row gives $t_*=t_\ell$, proving \eqref{eq:chain} as a row
identity. The identity persists when we restore the inputs
indexed by $C$, since the new off-diagonal columns project
to zero. The number of copies needed at each step depends only
on the preceding error bounds. Choose these numbers successively,
counting each family as exceptional after use. Families still
unused contribute a bounded error independent of their lengths.
Choose the families of Lemma~\ref{le:copies} last.

\subsection{Lifting the equations and restoring the full graph}
The initial lifts of $d_i$ on the $a$-coordinates lie in
$wk[H]$. Multiply the local multiplier at each prime $v$ in
a pair by $z^{n_v}$. This preserves the inertia generator
and adds $n_vw$ to the parameter modulo $w\mathfrak a_H$.
The coboundary coordinates are unchanged modulo this ideal
since their augmentations vanish. Subsequent additions to the
parameters are linear combinations of those coordinates.
Independence of the difference rows thus allows us to put every
$d_i$ in $w\mathfrak a_H$. Eliminate the remainder by adding
$a(g_i)w\sum_j c_{ij}t_j$ from the coordinates reserved for
generators. These changes project to the identity. At later
steps we lift the individual local multipliers, retaining the
order of the factors.

Omit the input at $*$. Lift the $b$-block over $P$ giving
$(x')^\circ,v'_b$ independently of $t'_a$, with bounded error
from the prescribed blocks. Each row of the first coefficient
of the change takes $\beta_P$ into $\mathfrak a_P$. Subtract
this value using the columns reserved for generators.
Lift the chosen $b$-columns by lifting preimages under $a(g_i)$
where the inertia condition holds, keeping the inertia values
at $\Sigma$ and the unit entries reserved for $\eta$. The
errors in their tame outputs lie in $(w)$.

The functionals on $b$ annihilating $\beta_P$ still surject
onto the tuples of values on the chosen columns over $P$.
Start with the inertia rows at $\Sigma$ and those reserved
for $\eta$. Correct their values on $\beta_P$ with the rows
reserved for generators. The latter vanish on the chosen
columns after augmentation. Thus the evaluation matrix reduces
to the identity under augmentation and is invertible over
$k[P]$. Use this left inverse to cancel the first-order errors
and any lift of it to cancel the errors in $(w^2)$. This
requires a bounded number of columns.

Set $x'=(x')^\circ+J_0Lt'_a$ and prescribe the $a$ outputs by
\eqref{eq:whole}. On the coboundary with parameter $1$, omitting
the input at $*$ changes the old $a$-coordinates and those at
$\Sigma$ by elements of $(w^2)$, since the corresponding column
over $P$ was zero and $t_*$ is divisible by $w$. The first-order
corrections on $b$ annihilate $\beta_P$, and the $a$-parameters
are zero. Thus the first coefficients of the two prescribed
differences also annihilate $\beta_P$. The row for $q_1$ involves
$t_*$ but lies outside these outputs. Returning to the original
coordinates transforms the coboundary column and takes linear
combinations of rows, preserving the vanishing. Now apply
Lemma~\ref{le:small} and fill the extra inputs on the chosen
columns as above.

When splitting off blocks in Section~\ref{sec:change}, impose
vanishing on these columns, the designated rows and columns,
and the off-diagonal parts of the triangular changes. This adds
a bounded number of conditions. Perturbations divisible by $p$
preserve the constant component modulo $p$. All other changes in
Section~\ref{sec:change} are supported
on the separated blocks, including the change in the constant
projection of \eqref{eq:pairedcommon} modulo $3$ when $p=3$
and $j=1$. The vanishing conditions on the rows and columns
therefore preserve \eqref{eq:whole} and the chosen solutions. For the primes indexed
by $C$ take the particular solution of \eqref{eq:schur}, which
satisfies the inertia condition and has $v=0$.

Restore the sets of inputs indexed by $C$ in reverse order
of elimination. Write $v_C=V_Ct_C+F_{C0}t_0$ with $V_C$ invertible.
Subtract $F_{0C}V_C^{-1}v_C$ from the old outputs and replace
$t_C$ by $t_C+V_C^{-1}F_{Ca}t'_a$, with $F_{Ca}$ expressed
in the current coordinates. The off-diagonal entries vanish
over $P$ and hence lie in $(w)$. Since $g_j=z^{l_j}$ for
$j\in C$, the two changes have the required right and left
factors, respectively. The old rows are the rows obtained by
elimination and the new $b$-rows are independent of $t'_a$.
These triangular changes lift with the same factorizations.

In the full graph the $a$ parameters again project to zero.
Work modulo $p^2$ as in Section~\ref{sec:digit}. Since
$t_*(\beta_H)$ is $w$ times a unit, subtract $a(g_i)C_it_*$
from the respective inputs to kill the parameters exactly.
This leaves the reduced graph unchanged and changes the
projected column at $*$ by terms of zero augmentation. Thus modulo
$p$ the sole error in the identities is a column times $t_*$.
On the coboundary $\beta_H$ its coefficient annihilates $w$, so it is
$\nu C$ for $C$ over $k[P]$. Choose any lift $\widetilde C$.
Modulo $p^2$ write
\[
               \mathscr D_H=\nu\widetilde C\,t_*+pD_H^0 .
\]
The exact parameter condition gives $D_H^0\beta_H=0\bmod p$
since $\nu w=0$ integrally. Evaluate this equality in $N$.
On projection the old columns of $\mathscr D_H$ are the original
ones, since every new triangular output correction has a factor projecting to
zero. New inputs with inertia $z^l$ give $l[w]$ in $N$, so only
the augmentations of their coefficients matter. By
\eqref{eq:digit}, \eqref{eq:qdigit} and projection of $\nu$ to
$p$, the resulting equality is
\[
               0=(\lambda_0-\lambda_0-\varepsilon C)[w].
\]
Consequently $C$ is a sum of left multiples of $s-1$. Use
\eqref{eq:chain} to express $Ct_*$ over $P$ and lift the
combination multiplied by $\nu$. Since $\nu w=0$, it equals
the error on the full graph modulo $p$. Subtract it from
the specified outputs. The rows used have inertia generator
$z$, and $\nu=w^{p-1}$ modulo $p$ supplies the right factor
$z-1$. At the next step lift this factorization. This restores
\eqref{eq:whole} and the induction hypotheses.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:equations}]
For a solution unramified at the tame primes the extra inputs
vanish. Thus \eqref{eq:whole} and corestriction give
\eqref{eq:system}. Conversely, work first over $k[G]$. On the
$\Theta_v$ columns the inertia matrix at $\Sigma$ is invertible
by augmentation. After matching the inertia coordinates of
$x^\circ$, the difference lies in $U_0'\otimes\mathfrak a_G$.
Multiply each $\eta$ column with reserved unit input $t_s$ on
the right by $t_s^{-1}a(s)$. Its tame inputs now satisfy the
inertia condition. Modulo $\mathfrak a_G^2$ its coordinates
at $\Sigma$ give the chosen basis vector times $s-1$.
Nakayama's lemma for right modules gives the entire remaining
space. Projection to $M_X$ is surjective, including on the
augmentation kernels. Retain the $b$-components of these
solutions, insert the $y_l$ of \eqref{eq:system} and set the
other $a$-inputs to zero. Equation \eqref{eq:whole} recovers $x$
and gives the unramified conditions, which are invariant under
the triangular changes of coordinates. This proves both
inclusions in \eqref{eq:system} without changing any of the
prescriptions of Proposition~\ref{pr:lift}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} in the split case]
Take $d=0$ and no auxiliary variables or equations in
Theorem~\ref{th:equations}. Then
\[
     W_X=(1\otimes\varepsilon)^{-1}(W_1),\qquad
     \cW_X=W_X\oplus W_X^\perp
\]
by Poitou--Tate duality at $\Sigma$. Since $\Sigma$ splits
completely, $\cK_X$ and $\cTate_X$ are obtained by tensoring the
rational local conditions with $M_X$. Any bijection $X\to X'$
preserves the dot product and augmentation, so it identifies
all three spaces. The right side of \eqref{eq:local-difference}
is therefore constant in each class. The class groups are
isomorphic and $E(F_X)=E(\Q)$, so the Kummer sequence gives
equal $a_1(X)$.

Since the $r_p(B_X)$ agree within the class, this gives the
prescribed differences at height one. Use the data at the end
of Section~\ref{sec:change} for higher heights and impose
$m_j(A_X)\ge m_j(B_X)$ at every height.
Lemma~\ref{le:paired} gives the common orthogonal summand.
\end{proof}

\section{Permutation modules and \texorpdfstring{$p$}{p}-Selmer ranks}\label{sec:marked}

We realize the rank differences in Theorem~\ref{th:first}
by imposing linear conditions on the localization image
$W_X$ of Section~\ref{sec:mark}. Retain the notation $D,U$
of that section. Local duality pairs $D$ with the
corresponding space $D^*$ for the multiplicative characters. Write
$\cK=\bigoplus_v\cK_v$, $\cTate=U\oplus U^\perp$ and
$J=\cK\cap D$. For $n=|X|>1$ put
\[
 I_X=\ker(\varepsilon:M_X\to k),\qquad \Delta_X=k\ind_X,\qquad
 Q_X=I_X/\Delta_X,\qquad S_X=Q_X^G .
\]
Here $\ind_X$ is the constant function with value one. At each
place extend a basis of $U_v\cap J_v$ separately to bases of
$U_v$ and $J_v$, and complete their union to a basis of $D_v$.
Let $R_\alpha$ be the dual coordinates corresponding to the
vectors added in $J_v$ and $U_v$. Give them signs
$\epsilon_\alpha=+1$ and $-1$, respectively.
These coordinates occur only at $p$ and the bad places,
and their number is $b_E$. Indeed $\cK_v$ is the graph modulo
$J_v$ of an alternating map $J_v^\perp\to D_v/J_v$. Its restriction
as a form to $(U_v+J_v)^\perp$ is zero since this space has
dimension at most one. Hence $\cK_v\cap\cTate_v$ projects onto
$(U_v+J_v)^\perp$ with kernel $U_v\cap J_v$. This gives the
count.

\begin{lem}\label{le:signed}
Let $X,Y$ belong to the same Gassmann class of nonsingleton
sets. For $Z=X,Y$ suppose that $\Delta_Z\subset B_{\alpha Z}\subset I_Z$ and
\[
 W_Z=\{x:\varepsilon x\in W_1,\ R_\alpha x\in B_{\alpha Z}\ \forall\alpha\}.
\]
If $E(L)=E(\Q)$ and $\Cl(F_X)$ and $\Cl(F_Y)$ have the same
$p$-rank, then
\begin{equation}\label{eq:signed}
 \frac{a_1(X)-a_1(Y)}{2}
   =\sum_\alpha\epsilon_\alpha
           (\dim B_{\alpha X}-\dim B_{\alpha Y}).
\end{equation}
\end{lem}
\begin{proof}
The relaxed local image is $W_X\oplus W_X^\perp$, where
\[
 W_X^\perp=W_1^\perp\otimes\Delta_X+
             \sum_\alpha kR_\alpha\otimes B_{\alpha X}^\perp .
\]
Intersect with $\mathcal A\otimes M_X$ for
$\mathcal A=\cK,\cTate$ and project to the second coordinate.
In the kernel each coordinate nonzero on $J_{\mathcal A}=
\mathcal A\cap D$ contributes $\dim B_{\alpha X}$ up to a
constant independent of $X$. Indeed these coordinates are
independent on $J_{\mathcal A}$ and can be prescribed independently
on $J_{\mathcal A}\otimes I_X$. Diagonal second coordinates have
a fixed dimension and lift with diagonal first coordinates.
Modulo diagonals only the coordinates killing $J_{\mathcal A}$
can occur. Each contributes $n-1-\dim B_{\alpha X}$. For
$\cTate$ lift with zero first coordinate. For $\cK$ lift
$R_\alpha$ by $(d_\alpha,R_\alpha)$ in the same place.
Isotropy gives $R_\alpha(d_\alpha)=0$. If two coordinates occur
there, $J_v$ is a line and the alternating map is zero, so take
$d_\alpha=0$. These lifts work simultaneously. Subtracting the two
intersection dimensions in
\eqref{eq:local-difference} and applying the Kummer sequence
gives \eqref{eq:signed}.
\end{proof}

To construct the spaces $B_{\alpha X}$, fix a Gassmann class
with at least two members $X_i=G/H_i$. We may pass to the
common faithful quotient, since the permutation character
determines the kernel of the action and equations over the
quotient lift to $k[G]$ preserving augmentation. The standard
pairing on $M_i$ induces a nondegenerate pairing on $Q_i$.
For $g\in G$ set
\[
 P_{ig}=((g-1)M_i+\Delta_i)/\Delta_i,\qquad
 O_{ig}=(M_i^g\cap I_i)/\Delta_i=P_{ig}^\perp .
\]
Let $\cF_{ij}$ consist of the $k[G]$-maps $Q_i\to Q_j$ carrying
$P_{ig}$ into $P_{jg}$ and $O_{ig}$ into $O_{jg}$ for every $g$.
These spaces form a matrix algebra $\cF$ on $\bigoplus_i Q_i$.
It is closed under transpose.

\begin{lem}\label{le:marked}
The inverse images in $I_i$ of the components of any
$\cF$-submodule of $\bigoplus_i Q_i/S_i$ can be realized as
$B_{\alpha i}$ in Lemma~\ref{le:signed}. The choices for
different $\alpha$ are independent. If
$R_\alpha(\Theta_p)=0$ one may use $Q_i$
in place of $Q_i/S_i$.
\end{lem}
\begin{proof}
For an $\cF$-submodule $C\subset\bigoplus_i Q_i^l$, we
express membership in its $i$th component by linear equations. Choose a basis $v_a$ of
$C$. A tuple belongs to $C_i$ precisely when it has the form
$\sum_a f_a(v_a)$, where each $f_a:\bigoplus Q_j\to Q_i$
has components in $\cF_{ji}$ and acts coordinatewise. This
follows from the projection onto $Q_i$ and stability under
$\cF$. Take images of basis vectors as unknowns. Impose
commutation with generators of $G$ and require the images of
basis vectors of $P_{jg},O_{jg}$ to belong to $P_{ig},O_{ig}$,
respectively. An unknown in $Q_i$ is a sum of variables in
$(s-1)M_i$ for generators $s$, taken modulo $\Delta_i$.
For $P_{ig}$ one variable in $(g-1)M_i$ suffices. Membership
in $O_{ig}$ is the row condition of \eqref{eq:system}
on a representative. Equality modulo $\Delta_i$ means that
the difference belongs to $M_i^s$ for every generator $s$.

For $m=R_\alpha x$ first impose $m\in I_i$. Write
$\mathfrak a=\mathfrak a_G$. Choose a character $\chi:G\to k$
zero on all stabilizers and $\chi(s)=1$. Such a character exists
since a proper subgroup lies in a normal maximal subgroup and
the unions of conjugates agree. Require
\[
          (s-1)m+\sum_{r,g}(r-1)y_{rg}\in\Delta_i,\qquad
                         y_{rg}\in(g-1)M_i .
\]
The sum ranges over $\mathfrak a^2 M_i$. Moreover
$\Delta_i\subset\mathfrak a^2 M_i$, since a central element
$z$ of order $p$ in the faithful quotient acts freely and its
orbit sums are in $(z-1)^{p-1}M_i$. Pairing with the function
$hH_i\mapsto\chi(h)$ gives exactly $\varepsilon m=0$, which conversely
allows cancellation. Require the tuple $([(g-1)m])_g$ to
belong to the image of the given submodule under this map.
The kernel on $Q_i$ is $S_i$. All coefficients of the local
coordinates have augmentation zero. If $R_\alpha(\Theta_p)=0$
we may impose membership directly on $[m]$.
Apply Theorem~\ref{th:equations} with $d=0$ and separate sets
of unknowns.
\end{proof}

\begin{lem}\label{le:top}
The quotient $Q_i/\mathfrak a Q_i$ is canonically
$G/(H_i\Phi(G))$, of dimension $m_0$, and $S_i$ is its dual.
Every element of $\cF_{ii}$ acts by a scalar on this quotient.
For $i\ne j$ every element of $\cF_{ij}$ induces the zero map
on the corresponding quotients.
\end{lem}
\begin{proof}
Send $g$ to $(g-1)[H_i]$ modulo $\mathfrak a^2M_i$.
This is onto and the character functions above prove injectivity
on the indicated quotient. The annihilator of $\mathfrak a Q_i$
is $S_i$, represented by those character functions. Their sums
are zero since $p$ is odd. The image of $P_{ig}$ is the line
through the class of $g$ or zero. Consequently every induced map on the
quotient is scalar.
A nonzero scalar gives an isomorphism by Nakayama's lemma.

To exclude such an isomorphism take a central element $z$ of
order $p$ in the derived group of the faithful quotient. It exists
since a nontrivial class requires a nonabelian group. Put $w=z-1$,
$N_i=M_i/w^2M_i$. For $D=H_i$ compare the common kernels on
$Q_i$ and $Q_j$ of $w^{p-2}(t-1)$ for $t\in D$. Any constant
value vanishes on the entire $z$-orbit of a point fixed by $t$,
and such a point exists in each set. Since
$\ker w^{p-2}=w^2M$, the dimension of this kernel on $Q_j$ is
\[
          (p-2)|X_j|/p+\dim N_j^D-I_D(X_j)-1 .
\]
Indeed $N_j=L_{X_j}/\varpi^2$ and the invariant dimension is
constant across the class, while the invariant image under
augmentation has dimension $I_D(X_j)$, by the orbit calculation
in Lemma~\ref{le:detect}. The dimensions differ by one.
\end{proof}

Thus the simple $\cF$-modules are one-dimensional, one for
each $i$. The ideal acting trivially on all $Q_i/\mathfrak a Q_i$
raises the augmentation filtration. Also $S_i\subset\mathfrak a Q_i$
since the character functions are constant on the $z$-orbits.
We may therefore choose subspaces between $\mathfrak a Q_i$
and $Q_i$ independently for all $i$. By Lemmas~\ref{le:marked}
and \ref{le:signed} each coordinate contributes an interval of
width $m_0$ to the right side of \eqref{eq:signed}. For negative
signs take dimensions in decreasing order. Each integer
$(r_p(B_{X_i})-\min_j r_p(B_{X_j}))/2$ in Theorem~\ref{th:first}
is a sum of $b_E$ integers in $[0,m_0]$. Theorem~\ref{th:equations}
retains the differences at
$j>1$ and the lower bounds of Proposition~\ref{pr:lift}.
Apply Lemma~\ref{le:paired} to obtain the common summand. This proves
Theorem~\ref{th:first}.

For a fixed pair, allowing all $\cF$-submodules gives a
potentially larger interval. For $N=Q$ or $Q/S$ put
\begin{equation}\label{eq:pair}
 d_{ij}(N)=\max_{T\subset N_i}(\dim T-\dim\cF_{ij}T),
 \qquad d^0_{ij}=d_{ij}(Q),\qquad d^+_{ij}=d_{ij}(Q/S).
\end{equation}
This maximum equals the largest difference between the dimensions
of the $i$th and $j$th components of a submodule. Indeed the
submodule generated by $T$ has $j$th component $\cF_{ij}T$.
Composition series give every intermediate integer
between zero and either extremum. Transposition gives
$d^0_{ij}=d^0_{ji}$. We have
\begin{equation}\label{eq:loss}
 d^0_{ij}-m_0\le d^+_{ij}\le d^0_{ij},\qquad
                     \max(d^+_{ij},d^+_{ji})=d^0_{ij}.
\end{equation}
Adjoining the invariant subspaces $S_i,S_j$ gives the lower
bound, and taking inverse images gives the upper bound. For the
equality, transposing Lemma~\ref{le:top}
shows that $\cF_{ij}S_i=0$ for $i\ne j$. A maximizing subspace
$T$ thus contains $S_i$. If $V=\cF_{ij}T$ contains $S_j$, pass
to the quotients by $S_i$ and $S_j$. Otherwise $V^\perp$
attains the reverse maximum and has nonzero image in
$Q_j/\mathfrak a Q_j$. Every map from this quotient to $S_i$
induces an element of $\cF_{ji}$.
Indeed, when $g$ has a fixed point, $P_{jg}$ has zero
image in $Q_j/\mathfrak a Q_j$ and $S_i\subset O_{ig}$.
When $g$ acts without fixed points, the orbit sums show that
$O_{jg}$ has zero image in that quotient. Also $S_i\subset P_{ig}$
since the character functions sum to zero on each orbit.
It follows that $\cF_{ji}V^\perp$ contains $S_i$, while
$S_j\subset V^\perp$ by transposition. Passing to the quotients
now gives $d^+_{ji}=d^0_{ij}$.

\begin{cor}\label{co:loss}
For $X_i,X_j$, the difference $(a_1(X_i)-a_1(X_j))/2$ can be
any integer of absolute value at most
$(b_E-1)d^0_{ij}+\min(d^+_{ij},d^+_{ji})$.
\end{cor}
\begin{proof}
Change bases separately among positive and negative coordinates,
so that at most one in each group is nonzero on $\Theta_p$.
Lemma~\ref{le:signed} still applies. The negative coordinates
are mutually orthogonal for the alternating graph of $\cK$
since there was at most one per place. Their lifts may be
adjusted by $J$ to kill all positive coordinates. The positive
coordinates lift with zero first coordinate in $\cTate$.
Thus at most one coordinate of each sign requires $Q/S$.
If both signs occur, \eqref{eq:loss} gives the full contribution
$d^0_{ij}$ for at least one of them in the chosen direction.
\end{proof}

\section{Sharp bounds for fibres of size \texorpdfstring{$p^2$}{p squared}}\label{sec:sharp}
Assume that $[K:H]=p^2$, with $K$ as in Theorem~\ref{th:sharp}.
We prove sharpness by comparing two terms of the augmentation
filtration. Their dimensions differ by the upper bound for
$\delta_{ij}$, and for $i\ne j$ every map in $\cF_{ij}$ sends
the larger term for $X_i$ into the smaller term for $X_j$.
We can thus choose the intermediate dimensions independently
for all members of the class.

Work in the common faithful quotient and put
$r=[G:K]$. The fibres over $G/K$ are transitive $K$-sets. Write
$A,B$ for their stabilizers, which range over the conjugates of
the given subgroups. Write $J_K$ for the augmentation ideal of
$k[K]$.

\subsection{Maps on fibres and the two types of stabilizers}
\begin{lem}\label{le:fibre}
A maximizing pair $T,V=\cH_{ij}T$ in \eqref{eq:defdelta} can be
taken $G$-stable and a direct sum over the fibres. Its difference
of dimensions is divisible by $r$.
\end{lem}
\begin{proof}
Among pairs with $\cH_{ij}T\subset V$, maximizers are closed under
sum and intersection by the dimension formula. The largest is
therefore $G$-stable. If operators $D_i,D_j$ satisfy
$(D_jf-fD_i)T\subset V$ for every $f\in\cH_{ij}$, both
\[
 (T+D_iT,V+D_jV),\qquad
 (T\cap D_i^{-1}T,V\cap D_j^{-1}V)
\]
are allowed and their differences sum to twice the maximum.
Thus the largest pair is stable under the operators.
Descend a normal series from $G$ to $K$ with successive central
quotients $N/N'$ of order $p$. Given the decomposition over
$G/N$, number the subfibres in each fibre by $N/N'=k$ and
multiply coordinates by these numbers. Each block of $f$ is
an $N$-map, and the commutator block is also an $N$-map because
both numberings shift by the same amount. Every such map occurs
as a block of a $G$-map, by translating it on the orbit of the
fibre pair. The operator criterion applies and the eigenspaces
give the next decomposition. Transitivity proves divisibility.
\end{proof}

\begin{lem}\label{le:central}
Each $f\in\cF_{ij}$ has a representing matrix $D$ and a
central extension of $G$ by $k$ with specified lifts $s(g)$ of
the elements fixing a point. On every point stabilizer the lifts
form a homomorphism, compatible with conjugation by arbitrary
lifts. On a pair of fibres, if the extension splits over $K$
agreeing with the specified lifts on both stabilizers, the
corresponding block of $D$ on the fibre augmentation kernel
modulo target fibre constants agrees with a $K$-map.
\end{lem}
\begin{proof}
Lift the map from $I_i$ to $I_j$ and extend to a matrix on $M_i$.
Commutation modulo constants gives
\[
                D_{gy,gx}-D_{y,x}=b_g(y)+a_g(x).
\]
Preservation of $P_g$ means we may normalize $b_g$ to have sum
zero on every $g$-orbit, by applying the matrix to $(g-1)[x]$.
Sum the identity along two equal-length cycles to see that $a_g$
has the same property. Such cycles exist by equivalence.
Form the group of transformations indexed by $(g,c)$ acting by
\[
     (y,t)\mapsto(gy,t+b_g(y)+c),\qquad
     (x,t)\mapsto(gx,t-a_g(x)+c),\qquad c\in k .
\]
Composition adds the same constant error on both sets, by the
matrix identity. For $g$ fixing a point, $c=0$ gives the unique
lift fixing the fibres over its fixed points. This proves the
two compatibility assertions. Under a splitting as in the lemma,
choose origins in the two sets of $k$-torsors by translating one
origin on each orbit. The matrix then becomes $K$-invariant after
addition of a row function and a column function, which has
the stated effect on augmentation kernels.
\end{proof}

\begin{lem}\label{le:types}
If $[K:A]=p^2$, precisely one of the following holds throughout
the class.
\begin{enumerate}
\item $K$ is elementary abelian and $K/A\simeq C_p^2$.
\item $A$ is not normal in $K$. With $C_A=\operatorname{core}_K A$ and
$B_A=A[K,K]$, the quotient $K/C_A$ is the Heisenberg group
of order $p^3$ and exponent $p$, with $A/C_A$ a noncentral
line. The $C_A$ form one $G$-orbit, as do the $B_A$.
\end{enumerate}
\end{lem}
\begin{proof}
Restrict the complex permutation representations to $K$.
The number of linear constituents per fibre is $[K:A[K,K]]$,
equal to $p^2$ in the normal case and $p$ otherwise. In the
normal case a cyclic quotient is impossible. A faithful character
of that quotient would also occur in $\mathbb C[X_j]|_K$ and force an
equal stabilizer. Thus $K$ embeds
in a product of elementary
abelian quotients.

Otherwise $B_A=N_K(A)$ since $[B_A:A]=p$. Nontrivial linear
constituents have kernel $B_A$. The remaining constituents are
induced from nontrivial characters of $B_A/A$. Their inertia group
in $K$ is $B_A$, so they are irreducible with kernel $C_A$.
Matching a constituent for $X_i$ and $X_j$ gives
$C_A=C_{A'}$ after conjugation.
Then $B_A\ne B_{A'}$, since restriction to the same inducing
group would conjugate the kernels there. In $P=K/C_A$ both
maximal subgroups $B_A/C_A,B_{A'}/C_A$ are elementary abelian
by the embeddings into products of conjugate quotients of order
$p$. Their intersection is central. The centre acts freely on
$p^2$ points and cannot be regular, since its centralizer would
then be itself. Hence $|P|=p^3$. The two subgroups generate $P$,
so it has exponent $p$ by class two and oddness. In particular $K$
itself has class two and exponent
$p$ in this case.
\end{proof}

\subsection{Computing the sharp bounds and the least degree}
Suppose first that the stabilizers are normal in $K$.
Put $h=(p-1)/2$. For each $i$ consider
\[
            J_K^{3h}M_i\ \subset\ J_K^h M_i .
\]
On a fibre the algebra is $k[u,v]/(u^p,v^p)$ with its ordinary
degree filtration. In Lemma~\ref{le:central} the inverse image
of $K$ is abelian, since the specified lifts of point stabilizers
commute with it and generate it together with the kernel.
It is elementary abelian since the generators have order $p$.
For a pair of stabilizers the sections agree on their intersection,
so extend together to a splitting on $K$. Each $K$-linear block
from a fibre of $X_i$ to one of $X_j$ sends a base point to a
linear combination of nontrivial stabilizer orbit sums. These
sums have degree at least $p-1$. Thus every map in $\cF_{ij}$
sends the image of $J_K^hM_i$ into that of $J_K^{3h}M_j$
modulo constants.
The difference per fibre is
\[
                       d=p^2-((p+1)/2)^2
\]
by summing the dimensions in degrees $h$ through $3h-1$.

We show $\delta_{ij}\le rd$. Use Lemma~\ref{le:fibre} and choose
a source fibre with stabilizer $A$ and a target with stabilizer
$B$. In the planes $A^\perp,B^\perp\subset K^*$ the projective
lines can be matched in $G$-orbits. Indeed the multiplicity of a
linear character on restriction to $K$ counts fibres on which it
is trivial on the stabilizer. Summing over any orbit of lines
gives equal counts in the two planes.

For a nonzero source ideal let $a$ be its lowest degree, and $F$
a nonzero leading form of that degree. For $a\le p-1$ it is
nonzero on at least $p+1-a$ lines. Move the source separately
for each such match so the lines coincide. The new stabilizer
$A'$ differs from $B$, so the common line is exactly
$(A'+B)^\perp$. Project to $K/(A'+B)$ and sum over the fibres
to $K/B$. This $K$-map occurs as a block of a $G$-map.
In degree $a+p-1$ the leading image pairs with forms of degree
$p-1-a$ by a nonzero multiple of evaluation on that target line,
under multiplication to the top degree. Indeed with the projection
$v=0$ the transfer multiplies by $v^{p-1}$, giving a nonzero
multiple of $u^a v^{p-1}$. Any $p-a$ such evaluations span the
dual by the root bound. The target ideal therefore contains
$J_K^{a+p-1}$ on this fibre, by multiplication and descending
through the filtration. For $a>p-1$ this inclusion is automatic.
The dimension difference is bounded by that between degrees
$a$ and $a+p-1$, maximal at $a=h$ by symmetry and unimodality.
This proves the upper bound.

We turn to the second case of Lemma~\ref{le:types}.
On a fibre use the presentation $K/C_A=\langle x,y,z\rangle$,
$x$ generating $A/C_A$, $z=[x,y]$. Write points as $y^sz^tA$.
In $k[u,v]/(u^p,v^p)$ with $u=z-1,v=y-1$ the $J_K$ filtration
is by weight $2\deg_u+\deg_v$. Indeed $u\in J_K^2$ on this
quotient, and $x$ replaces $v$ by $v+u+uv$. The two filtration terms are
\[
            J_K^{2p-3}M_i\ \subset\ J_K^{p-2}M_i .
\]
For each $v^j$ exactly $(p-1)/2$ exponents $i$ satisfy
$p-2\le 2i+j\le 2p-4$, giving $d=p(p-1)/2$.

Consider a source and target with different cores. A vector
supported on the source fibre with augmentation zero belongs,
modulo $\Delta_i$, to every $O_{ig}$ for $g\in C_A$.
Every representative of its image is thus fixed by $C_A$.
In the target quotient the image of $C_A$ is nontrivial normal
and contains the centre. The image on this fibre is divisible
by $u^{p-1}$ and is in $J_K^{2p-3}M_j$.

For equal cores $C$, the images of the two stabilizers give
different directions $x,y$ in the Heisenberg quotient. In the
extension of Lemma~\ref{le:central} divide the inverse image of
$K$ by $s(C)$, normal by compatibility. The specified lifts of
$x,y$ have order $p$. Any lift of the central generator commutes
with these lifts since conjugation changed their representatives
only by elements of $C$ and the section is multiplicative on
each stabilizer. Thus their commutator is central of order dividing
$p$. The Heisenberg presentation gives a splitting agreeing on
both lines. It pulls back to $K$ since the original extension
over $K$ is the pullback, by inspecting the kernel and orders.
Thus the blocks are induced by $K$-linear maps modulo fibre constants.

The basic map, up to reversing the central coordinate, is
\begin{equation}\label{eq:line}
       [y^s z^t]\longmapsto \sum_{a\in k}[x^a z^{t-as}] .
\end{equation}
Its central translates span all maps by the stabilizer orbits.
At coordinate $x^a$ the image of $u^i v^j$ is
$u^i((1+u)^{-a}-1)^j$. With $v'=x-1$, the coefficient of
$u^{i+l}(v')^m$ vanishes for $l<j$ and also for $l+m<p-1$,
being in the latter case a sum over $k$ of a polynomial in $a$
of degree at most $l+m$, including the factor $\binom am$.
The weight therefore increases by at least $p-1$, giving
the required inclusion. In the basis $(v^j)_{0\le j<p}$ over $k[u]/(u^p)$, the
$j$th column is divisible by $u^j$. After dividing each column
by this factor and reducing modulo $u$, we obtain the
Vandermonde matrix with columns $((-a)^j)_a$. Thus the rank
is $\sum_j(p-j)=p(p+1)/2$. Translating this block on a matched
pair of fibres by $G/K$ gives a $G$-map of corank $rd$,
proving $\delta_{ij}\le rd$.

In both cases the two filtration terms contain all functions
constant on fibres, hence the inverse image of $S_i$, since characters
vanishing on a stabilizer
vanish on $K$. They are preserved by $\cF_{ii}$. Indeed
the images of $(g-1)M_i$ for $g\in K$ generate the image of
$J_KM_i$ modulo constants, and equivariance gives the higher
powers. For each $i$ a composition series modulo $S_i$ gives
all intermediate dimensions. The inclusions for $i\ne j$ make
these choices independent. By Lemmas~\ref{le:marked} and
\ref{le:signed} we can realize any admissible family for which
the largest and smallest $p$-ranks differ by at most $2b_Erd$.
Proposition~\ref{pr:upper} gives necessity when $p$ and all
bad primes split completely.

To determine the least degree, consider an arbitrary nontrivial
Gassmann class.
A stabilizer $H$ lies in a normal maximal subgroup of $G$,
so $r=[G:K]\ge p$. The equality $H=K$ would make $H$ normal
in $G$, and the faithful character argument excludes $[K:H]=p$.
In the first case of Lemma~\ref{le:types}, choose $z$ central
of order $p$ in $K\cap Z(G)$. Conjugate the planes so their
intersections with $z^\perp$ agree, by the line matching above.
Their slices of value one at $z$ are disjoint parallel affine
lines. For every point of the first line, some element of $G/K$ sends
it to the second line. An element doing this for two points
would send the first plane onto the second. Thus the $p$ points
require distinct nonidentity elements, so $r-1\ge p$ and
$r\ge p^2$.

At degree $p^3$ only the second case remains, with $r=p$.
Fix a core $C$ and a normalizer $B$. Let
$U_C=(C[K,K])^\perp\subset\Hom(K,k)$ and $\ell_B=B^\perp$.
The complete class is parametrized by
\begin{equation}\label{eq:orbits}
         N_G(C)\backslash(\mathbb P U_C\cap G\ell_B).
\end{equation}
For each line in the intersection, take the inverse image in
$K$ of a noncentral line in the corresponding maximal abelian
subgroup of $K/C$. The choices are conjugate in $K$. The linear
constituents depend only on
$B$, and the nonlinear ones only on $C$, since they are the
$p-1$ degree-$p$ representations with distinct nontrivial
central characters. Induction to $G$ proves the converse.
The orbit of $C$ has length $p$, since otherwise \eqref{eq:orbits}
is a singleton. Write $1+T$ for the action of a generator of
$G/K$ on the dual. The orbit of $\ell_B=k\lambda$ has $p$
points. Put $a=\min\{j\ge1:T^j\lambda=0\}$.
For $a=2$ the orbit lies in a plane. For $a\ge3$ any three
points are independent, by the coefficients $1,t,\binom t2$
of $(1+T)^t\lambda$.
Hence the class has $p$ members for $a=2$ and two for $a\ge3$. The
examples in Section~\ref{sec:examples} attain the least degree
and complete the proof of Theorem~\ref{th:sharp}.

\section{Fields of least degree and cyclic base change}\label{sec:examples}
For every odd prime $p$, an affine action gives a Gassmann
class of $p$ transitive sets of degree $p^3$.
Take $V=k^3$, with $J e_3=e_2$, $J e_2=e_1$, $Je_1=0$, and set
\[
 z=e_1,\quad \sigma=1+J,\quad\tau=1+J^2,\qquad
 G=V\rtimes\langle\sigma,\tau\rangle,\quad
 H_a=\langle\sigma,z^a\tau\rangle\quad (a\in k).
\]
We use multiplicative notation for central translations.
Here $\sigma^r\tau^s=1+rJ+(\binom r2+s)J^2$ so $|G|=p^5$.
For each nonidentity linear part $g$ we have $z\in(g-1)V$.
Thus corresponding elements of $H_a$ and $H_b$ are conjugate
by translations. The linear part of $G$ normalizes every $H_a$. A translation
conjugating $H_a$ to $H_b$ fixes $\sigma$, hence lies in
$\ker J$ and fixes $\tau$ as well. Thus $a=b$.
Conversely an equivalent subgroup meets $V$ trivially, so it
projects isomorphically to the linear part. Its lifts of
$\sigma,\tau$ have translations in $JV,J^2V$, respectively,
by the conjugacy classes they meet. Conjugating by a translation
eliminates the first of these and leaves the second in $J^2V$. This gives
precisely the $p$ subgroups above up to conjugacy. Each has index $p^3$.
For $p=3$ the group $G$ contains
elements of order nine.

Put $F_a=L^{H_a}$ and $F=L^{\langle z,\sigma,\tau\rangle}$.
Then $[F:\Q]=p^2$ and each $F_a/F$ is cyclic of degree $p$.
The field $T_0=L^{V\rtimes\langle\sigma\rangle}$ is cyclic of
degree $p$ over $\Q$. Since $H_a\cap(V\rtimes\langle\sigma\rangle)
=\langle\sigma\rangle$, we have $F_aT_0=L^{\langle\sigma\rangle}$
for every $a$. In the split
case the sharp bound on the difference of $p$-ranks with
prescribed splitting is $b_Ep^2(p-1)$.

The orbit calculation \eqref{eq:orbits} determines when such
a base change exists in degree $p^3$. If $T^2\lambda=0$, with
$1+T$ denoting the action on the dual, choose representatives
with the same core $C$.
The invariant character $T\lambda$ of $K$ vanishes on $C$
and is nonzero on every $A/C$. It extends across a lift $s$
of the generator of $G/K$ since $(T\lambda)(s^p)=0$.
The corresponding cyclic base change makes all fields equal
to $L^C$.

If $T^2\lambda\ne0$, the plane spanned by two orbit points
has no nonzero invariant vector, by the first two coefficients
of their expansions. The $p$ conjugate planes are distinct,
since a stable plane would contain the whole orbit. If an abelian
extension $T_0/\Q$ made two composita equal, put
$N=\Gal(L/(L\cap T_0))$. Then $[G,G]\subset N$ and
$A\cap N=A'\cap N$. In particular the intersections with
$K'=[K,K]$ coincide. They determine the plane since
\[
              C_A K'=\{x\in K:[x,K]\subset A\cap K'\},
\]
as follows in the Heisenberg quotient. Thus the cores agree,
say with $C$, and $A\cap A'=C$. Now the image of $A$ strictly
contains that of $C$ in $K/(K\cap N)$. A character separating
them would give a nonzero invariant vector in $U_C$.
This contradiction also rules out isomorphism over $T_0$, by
conjugating one embedding first.

For an example let $V=k^3$ and give $K=V\oplus\bigwedge^2 V$
the product $(x,z)(y,t)=(x+y,z+t+\tfrac12 x\wedge y)$.
Let $s$ have order $p$ and act on $V^*$ by
$\lambda_i=(1,i,\binom i2)\mapsto\lambda_{i+1}$, and on
the other spaces by the induced actions. In $G=K\rtimes\langle s\rangle$
put $\omega_i=\lambda_i\wedge\lambda_{i+1}$ and take
\[
           H_j=\{(x,z):\lambda_j(x)=\omega_0(z)=0\},
                             \qquad j=0,1 .
\]
The alternating form vanishes on each indicated hyperplane,
so these are subgroups. Their common $K$-core is cut out by
$\lambda_0,\lambda_1,\omega_0$ and the quotient is Heisenberg.
The conjugate hyperplanes generate $V$, hence the conjugates
generate $K$. Both $\lambda_i$ and $\omega_i$ span their respective
dual spaces as $i$ varies, by their three quadratic coordinates.
Thus the common $G$-core is trivial. Formula \eqref{eq:orbits}
gives two nonisomorphic Gassmann equivalent $G$-sets with
$T^3\lambda_0=0$ and $T^2\lambda_0\ne0$.

\section{Heisenberg fields and Weil restriction}\label{sec:heis}
Let $G$ be the Heisenberg group over $D=\F_{p^2}$, written
as $D^3$ with multiplication
\[
 (x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy').
\]
A full set of representatives for the Gassmann class of the
subgroup $\{(x,0,0):x\in D\}$ is
\[
           K_b=\{(x,0,bx^p):x\in D\},\qquad b\in D .
\]
Conjugation adds $cx$ to the third coordinate for some $c\in D$.
For each fixed $x\ne0$ these values exhaust $D$, so the
subgroups are Gassmann equivalent. Conversely, an equivalent
subgroup is the graph of a $k$-linear map $x\mapsto ax+bx^p$.
Conjugation removes $ax$ and preserves $b$. The normal closure is the plane $y=0$,
so $[G:K]=p^2$ and the first case of Theorem~\ref{th:sharp} applies.
At $p=3$ the split bound is $90b_E$.
For explicit comparisons, representatives $(0,Y,Z)$ for the
cosets of the graph of an additive map $f$ give the action
\[
              (a,b,c)(Y,Z)=(Y+b,Z+c+aY-f(a)).
\]
It is faithful, since fixing all points forces $b=0$ and
$c+aY=f(a)$ for every $Y$, hence $a=c=0$.

\begin{cor}[Nine fields distinguished at one Selmer level]\label{co:nine}
Let $E/\Q$ be any elliptic curve, let $h\ge1$ and take any nine
distinct integers $n_a$ indexed by $a\in D=\F_9$. For any finite
list of rational primes there are infinitely many linearly disjoint
Galois extensions $L/\Q$ with group the Heisenberg
group over $D$, cyclic decomposition groups, complete
splitting at the listed primes and $E(L)=E(\Q)$, each containing
nine pairwise nonisomorphic, everywhere locally isomorphic fields
$F_a$ of degree $81$ with common Galois closure $L$. For all $a,b$
and all $j\ge1$,
\[
 \frac{|\Sel_{3^j}(E/F_a)|}{|\Sel_{3^j}(E/F_b)|}
    =3^{\,2(n_a-n_b)\ind_{j=h}} .
\]
In particular the nine orders are pairwise distinct at height $h$
and equal at every other height. The $3$-primary Tate--Shafarevich
groups are finite of the same order. For every prime $q\ne3$ the
$q$-primary Tate--Shafarevich groups are isomorphic, as are the
$q^j$-Selmer groups at each $j$.
We can also require the ordinary and narrow class groups to be
isomorphic if $h>1$ or $E[3]\not\simeq\F_3\oplus\mu_3$.
When $h=1$ and $E[3]$ is split, the additional requirement is
possible with arbitrary prescribed splitting exactly when
$\max n_a-\min n_a\le45b_E$. In particular the values
$0,1,\ldots,8$ are always possible.
\end{cor}
\begin{proof}
Take $p=3$ and $X_a=G/K_a$ as above. Each $K_a$ has order nine and index $81$ in $G$.
The common permutation character takes the value $81$
at the identity, $9$ on the $72$ elements with $y=0$ and $x\ne0$,
and zero elsewhere. Faithfulness gives the common Galois closure.

In Theorem~\ref{th:simultaneous} set $d_j(X_a)=n_a\ind_{j=h}$
and use zero for all other isomorphism classes of transitive sets.
Put $F_a=L^{K_a}$. Nonconjugacy and Proposition~\ref{pr:compare}
give the field comparisons and the assertions for primes $q\ne3$.
The exact sequence
\[
 0\longrightarrow E(\Q)/3^j E(\Q)
 \longrightarrow \Sel_{3^j}(E/F_a)
 \longrightarrow \Sha(E/F_a)[3^j]\longrightarrow0
\]
has the same left term for all $a$, since $E(F_a)=E(\Q)$.
Taking orders gives the stated ratio.

For the class group assertion put $r_a=n_a-\min n_b$ and
$R=\max r_a$. Take
\[
 B_{X_a}=(C_{3^h}^4)^{r_a}\oplus
      (C_{3^{h-1}}^2\oplus C_{3^{h+1}}^2)^{R-r_a}.
\]
The computation in the proof of Corollary~\ref{co:one}
gives the prescribed differences. The largest and smallest
$3$-ranks differ by $2R$ for $h=1$ and agree for $h>1$.
Theorem~\ref{th:main} applies unless $h=1$ and $E[3]$ is
split. In that case Theorem~\ref{th:sharp} gives sufficiency
when $2R\le90b_E$. Conversely, the Selmer ratios at $h=1$
force the same rank difference $2R$, so the upper bound in
that theorem gives necessity.
\end{proof}

\begin{example}\label{ex:81}
Write $D=\F_9=\F_3(\alpha)$ with $\alpha^2=2$.
Take $H_i=\{(x,0,f_i(x)):x\in D\}$ with $f_1(x)=x$ and
$f_2(x)=x^3$, and put $X_i=G/H_i$. Thus $H_1$ is conjugate to
$K_0$ and $H_2=K_1$.
To compute the rank in Lemma~\ref{le:three}, take $z=(0,0,1)$
and $K=\{(x,0,0)\}$, conjugate to $H_1$. In $X_i/\langle z\rangle$
the coordinate $Y$ is fixed by $K$ and $Z$ is taken modulo $\F_3$.
A quotient point is fixed by $K$ when $aY-f_i(a)\in\F_3$ for all $a$.
For $i=1$ this means $Y=1$. For $i=2$ take $a=1$ to obtain $Y\in\F_3$,
then take $a=\alpha$
to obtain $Y=-1$. Conversely $-a-a^3$ is minus the trace of $a$,
so $Y=-1$ satisfies the condition. In the first case the
translation action on the fibre is trivial and in the second
it is transitive. Each quotient $X_i/\langle z\rangle$ has
three singleton orbits and eight orbits of length three.
For each orbit of length three in the first quotient, the
stabilizer is the kernel of a surjective linear map
$a\mapsto a(Y-1)\bmod\F_3$ and its translation on the fibre is
nontrivial. Thus for $X_1$ there are three orbits with trivial fibre action
and eight with nontrivial action. The orbit count in
Lemma~\ref{le:detect} gives the same totals for $X_2$. At $r=2$
the invariant length is $3\cdot2+8=14$ on both sets, and
$\ell(L_{X_i}/\varpi^2)=2\cdot81/3=54$. The two image lengths are
$54-1-14+1=40$ and $54-1-14=39$. These are the ranks of $wT_K$ modulo three.

For the higher layers use \eqref{eq:interval} with $[u,v]=[2,6]$, one
copy, the two basis
elements of the $x$-axis as $\mathcal T_K$ and the four basis elements of
the $x$- and $y$-axes as $S_H$. On $L_X$ use the first two basis
vectors of each three-cycle modulo its norm. Here $eu-3=1$ and $c=6$.
Including the input factor $w$, the
positive block of the Selmer matrix has upper left block $w^2T_K$ and complementary
blocks $w^8I$. Its $6\cdot54=324$ Smith entries have the following
multiplicities.
\[
\begin{array}{crrrrrrr}
 \toprule
 v_3 &1&2&3&4&5&6&7\\ \midrule
 X_1&40&8&0&228&0&8&40\\
 X_2&39&9&0&228&0&9&39\\
 \bottomrule
\end{array}
\]
To obtain the multiplicities, eliminate the unit entries over
$\Z/3^9$, divide the remaining matrix by three and repeat
modulo the next lower power of three. Weighting each row by
$\min(j,v_3)$ gives a difference of $-1$ for $2\le j\le6$ and
zero otherwise. The file \texttt{check\_81.py} computes the
ranks and Smith exponents.

For any $E/\Q$ take $d_1=1$ and the other terms zero in
Theorem~\ref{th:layers}. By \eqref{eq:second}, removing the common
factors gives precisely
\[
 A_1\simeq C_L\oplus(\Z/3)^4,\qquad
 A_2\simeq C_L\oplus(\Z/9)^2 .
\]
After cancellation both groups have order $81$ and their
$3$-torsion orders have ratio nine. More generally, if $d_h=n>0$
is the only nonzero term, the two groups after cancellation are
$C_{3^h}^{4n}$ and $C_{3^{h-1}}^{2n}\oplus C_{3^{h+1}}^{2n}$. The same
subgroups with the zero sequence give another
family with isomorphic Tate--Shafarevich groups.
\end{example}

\begin{example}\label{ex:necessary}
For the same degree-$81$ pair we exhibit groups of order
$3^{12}$ for which the common summand is necessarily nonzero. In the rational
group ring of the additive centre $D$, put $N_U=\sum_{u\in U}[u]$
for a subgroup $U\le D$. Take the idempotents
\[
        P_0=N_D/9,\qquad P_\lambda=N_{\ker\lambda}/3-N_D/9 ,
\]
one for each of the four lines of nonzero linear forms
$\lambda:D\to\F_3$, up to scaling. They are mutually orthogonal
and sum to one. Indeed the sum of two distinct kernels is $D$,
and each nonzero central element lies in exactly one kernel.
For each $\lambda$ choose $b_\lambda\in D$ with
\[
                \lambda(a b_\lambda)=\lambda(a^3-a)
                  \qquad\text{for all }a\in D.
\]
This is possible since $b\mapsto(a\mapsto\lambda(ab))$ is an
injective map of two-dimensional spaces. Let $S_b$ send the basis
element at $(Y,Z)$ to the one at $(Y+b,Z)$. These maps commute
with central translations. On $P_\lambda$ the error in intertwining
the two actions by $S_{b_\lambda}$ is translation by
$a b_\lambda-(a^3-a)\in\ker\lambda$, which acts trivially there.
On $P_0$ all central translations act trivially. Hence
$T=P_0+\sum_\lambda S_{b_\lambda}P_\lambda$ intertwines the
actions and has inverse given by the opposite shifts.
Both $9T$ and $9T^{-1}$ are integral and both composites are multiplication by $81$.
The subquotient argument of Lemma~\ref{le:lower} gives
$3^4 A_1$ as a subquotient of $A_2$.

Now prescribe $B_1=(\Z/729)^2$ and $B_2=(\Z/3)^{12}$.
Both have order $3^{12}$ and admit perfect alternating pairings.
Since $3^4 B_1$ has exponent nine and $B_2$ has exponent three,
the subquotient relation forces $C_L\ne0$. This is the case
$t=6$ of Corollary~\ref{co:quadratic} at $p=3$.
\end{example}
\begin{cor}\label{co:weil}
For two distinct Gassmann equivalent sets in
Theorem~\ref{th:relative} or Theorem~\ref{th:main}, let
$V_i=\Res_{F_i/\Q}E_{F_i}$. The abelian varieties $V_1,V_2$
are isogenous over $\Q$ and isomorphic as principally polarized
abelian varieties over every $\Q_v$. They are nonisomorphic
as varieties over $\Q$.
We have $V_i(\Q)\simeq E(\Q)$, and the conclusions of the
corresponding theorem for the primary components of the
Tate--Shafarevich groups hold for $V_i/\Q$. Their $L$-functions,
conductors, local Tamagawa numbers and regulators for the descended
polarizations agree. In particular one may take dimension $81$
in Example~\ref{ex:81}.
\end{cor}
\begin{proof}
Over $L$ the factors form the power $E^{X_i}$. Permutations preserve
the product principal polarization, so it descends. A local set
isomorphism gives a polarized local isomorphism. Clearing denominators
in a rational permutation isomorphism gives an isogeny by descent.
Restriction of scalars identifies $V_i(\Q)$ with $E(F_i)$.
Shapiro's lemma identifies their Tate--Shafarevich groups as
in Proposition~\ref{pr:compare}. The local isomorphisms identify the
Euler factors, conductor exponents and component groups. Under
$V_i(\Q)=E(F_i)=E(\Q)$ a rational point becomes a diagonal tuple
over $L$. Its canonical height for the product polarization is
$|X_i|$ times its height on $E$, so the two height pairings and
regulators agree.

It remains to prove global nonisomorphism.
The geometric endomorphism algebra of $E$ is $\Q$ or an imaginary
quadratic field, and the action on the latter has order at most
two. The image of $G_L$ in this automorphism group is the whole
image of $\GQ$ since $[L:\Q]$ is odd. Thus every $L$-endomorphism
is rational and acts on a rational invariant differential by a
rational algebraic integer. In characteristic zero this action is
faithful, giving $\End_L(E)=\Z$. A global isomorphism, translated
to preserve the origin if necessary, would induce an integral
invertible equivariant matrix on the powers of $E$ over $L$,
contradicting Proposition~\ref{pr:compare}.
\end{proof}

\section{Two isogenous curves at \texorpdfstring{$p=3$}{p = 3}}\label{sec:curves}
Let $E_0:y^2+y=x^3$ and $E_1:Y^2=X^3-432$. Over a totally
real field in which $3$ splits completely, the $3$-rank of the
ray class group modulo $9$ determines the $3$-Selmer rank of
$E_0$. For $E_1$ the formula also involves the rank of an
alternating form.

Use the local spaces $D_v,U_v,J_v$ of Section~\ref{sec:mark}
at $p=3$. Both curves have good reduction away from $3$ and
split $3$-torsion. For $E_0$ use
$X=4x,Y=8y+4$, giving $Y^2=X^3+16$ and independent points
$(0,4),(-4,4\sqrt{-3})$. Consider the cubic $T^3-S^3=Z^3$
with origin $[1:1:0]$. The map
\[
                [S:T:Z]\longmapsto[STZ:S^3:Z^3]
\]
to $E_0$ has degree three, no base point, and kernel $\mu_3$.
Writing $u=T/Z,v=-S/Z$, the formulas $X=12/(u+v)$ and
$Y=36(u-v)/(u+v)$ identify the source with $E_1$. Denote the
isogeny by $\phi$. Its connecting map is the multiplicative
projection of the Kummer map of $E_0$ up to a unit, since the
dual kernel is the constant line. Its values are the classes
of $y$ with $y(y+1)=x^3$ and $y\ne0,-1$. The exceptional points
have rational preimages.

Over $\Q_3$ all such $y$ are cubes. If $y\equiv1\bmod3$ then
$y(y+1)\equiv2\bmod9$, impossible. If one factor has positive
valuation it has valuation divisible by three and the other
is congruent to $\pm1$ modulo $9$. If $v_3(y)<0$, the valuation
is divisible by three and $1+1/y$ is a cube. These arguments
use $(1+3\Z_3)^3=1+9\Z_3$. Thus $\cK_3(E_0)=D_3$.
The constant projection of $\cK_3(E_1)$ is all of $D_3$ by
naturality for $\phi$. The graph over $D_3$ is alternating and
nonzero. Indeed for $P=(12,36)$ the function $Y-6X+36$ has
divisor $3(P)-3(O)$ by the tangent equation. Taking its cube
root gives a connected unramified cover with a rational point
over $O$ (the leading coefficient is $-1$). It is a degree-three
isogeny with kernel $\mu_3$, so detects the multiplicative
projection as above. Its value $-72$ at $-P$ has valuation two.
Thus the alternating form is nondegenerate. In particular
$J_3(E_1)=0$ and $b_{E_0}=b_{E_1}=1$.

\begin{prop}\label{pr:nine}
Let $F$ be a totally real field in which $3$ splits completely.
Write $W$ for the image at the places above $3$ of characters
$G_F\to\F_3$ unramified elsewhere. Let
$\omega_F$ be the orthogonal sum of the alternating forms just
obtained. Then
\begin{align*}
 \dim\Sel_3(E_0/F)&=2r_3\Cl_{9\OO_F}(F)-1,\\
 \dim\Sel_3(E_1/F)&=2r_3\Cl_{9\OO_F}(F)-1-\rk(\omega_F|_W).
\end{align*}
If $E_0(F)=E_0(\Q)$ then $r_3\Sha(E_0/F)=2(r_3\Cl_{9\OO_F}(F)-1)$.
\end{prop}
\begin{proof}
Here $U$ is the sum of the unramified lines at the places over
three. Put $w=\dim W$, $w_0=\dim(W\cap U)$ and $n=[F:\Q]$.
The intersections of $W\oplus W^\perp$ with the auxiliary and
$E_0$ conditions have dimensions $n-w+2w_0$ and $w$.
The $E_1$ intersection has dimension $w-\rk(\omega_F|_W)$.

Since local cubic characters vanish on $1+9\Z_3$, $w-w_0$
is the difference between the $3$-ranks of the ray and ordinary
class groups. Substituting these dimensions in \eqref{eq:local-difference}
gives the two formulas, since the local comparison applies to
every totally real $F$. Over $\Q$ the ray class group has $3$-rank one, so
$\dim\Sel_3(E_0/\Q)=1$. The rational point of order three gives
$\dim E_0(\Q)/3E_0(\Q)=1$, and the last equality follows from
the Kummer sequence.
\end{proof}

\section{Degree 27 with arbitrary decomposition groups}\label{sec:wild}
\begin{thm}\label{th:wild}
Let $E=E_1$ as in Section~\ref{sec:curves}. Choose two or
three members of the affine family in Section~\ref{sec:examples}
at $p=3$. An admissible family $(B_X)$ on these members is
realizable under the field, Mordell--Weil and class group
conditions of Theorem~\ref{th:main} if and only if
\[
       \max_X r_3(B_X)-\min_X r_3(B_X)\le18.
\]
The upper bound holds for every realization with locally
isomorphic fields, equal $3$-ranks of the ordinary class groups
and $E_1(L)=E_1(\Q)$. In particular, $(C_3^{20},C_{3^{10}}^2)$
attains the bound and $(C_3^{22},C_{3^{11}}^2)$ exceeds it.
\end{thm}
Theorem~\ref{th:sharp} gives sufficiency. The smallest common order for
which an admissible pair can
violate the bound is $3^{22}$. Indeed, at order $3^{2t}$ with
$t\ge1$ the two ranks lie between $2$ and $2t$ and are even.
For necessity the local comparison in Section~\ref{sec:obstruction}
has a single contribution, at $3$. When inertia is nonabelian,
the ramification breaks enter the calculation of this contribution.

\subsection{The local quotient and the possible inertia groups}
Let $\LL/\Q_3$ be the local Galois extension with group $D$ and
inertia $I$. For an orbit field $K$ write $\mathfrak p_K$ for
its maximal ideal, $U_j(K)=1+\mathfrak p_K^j$, $e_K$ for its
ramification index and $l_K$ for its residue field. Denote by
$Y_0(K)$ the image of the connecting map of $\phi$ in
$K^\times/K^{\times3}$. It consists of unit classes by the
valuation of $y(y+1)$. Naturality and maximal isotropy give
\[
  \pr_k\cK(E_1,K)=\cK(E_0,K)\cap H^1(K,k)=Y_0(K)^\perp .
\]
Indeed vanishing of the other coordinate on $E_0$ means exactly
that the point lifts by $\phi$. This projection contains the
unramified line. For any Kummer vector with first entry in that
line, the second entry is a unit class, by isotropy if the first
entry is nonzero and otherwise by pairing with a lift of a
generator of the line. Consequently the dual of the local quotient
$N_{X3}$ is the sum over orbits of
\[
                 Z(K)=\overline{\OO_K^\times}/Y_0(K)
\]
with the bar denoting classes modulo cubes. This identification
is natural by restriction and norm, using transpose on the
permutation maps. By \eqref{eq:vector} and its extension to nonsplit places, we
need to bound the absolute difference of the two component
dimensions of each submodule by nine. Section~\ref{sec:obstruction}
gives two ways to do this. We can find a map of corank at most
nine in each direction, or express the module as a subquotient
$U/V$ of $M$ with $\dim U_i=\dim U_j$ and $\dim V_i=\dim V_j$.

For ramified $K$, $Z(K)$ is a quotient of
$P(K)=(\OO_K/3)^\times/((\OO_K/3)^\times)^3$.
To see this, let $F(X)\in1+X\Z_3[[X]]$ satisfy
$F(X)(F(X)-1)=X$.
For $x\in\mathfrak p_K$, put $y=F(x^3)-1$. Then $y(y+1)=x^3$,
so $F(x^3)/F(x)^3$ represents a class in $Y_0$ and is $1+3h(x)$ with $h$
integral of linear term $-X$.
This covers $U_{e_K+1}$. Cubing at depth $e_K/3$ covers the
remaining leading coefficients of $U_{e_K}$.

Scaling $V$ and replacing $\tau$ by $z^d\tau$ reduce the pair
to $0,1$. Use the map $f:M_0\to M_1$ given on the origin by
the sum of the $H_0$-orbit of $e_3$, and on other points by
translation. The orbit has three points. The matrix has rank
$18$ by \eqref{eq:line}. Use its transpose in the reverse
direction. We first classify the possible inertia groups
using the two permutation actions.

An inertia element $t$ and Frobenius lift $s$ can be chosen to
generate $D$, with $I$ the normal closure of $t$. Indeed choose
them to form a basis on the maximal elementary abelian quotient
of the local pro-$3$ group, by reciprocity. Frattini generation
then applies and killing $t$ gives a procyclic quotient still
mapping onto the unramified $\Z_3$. Local isomorphism forces the
restricted $D$-sets to agree, by the correspondence between
finite \'etale algebras and Galois sets.

For $|I|=3$, let $M_B$ be the fixed-point permutation summand
for $t$, and $M_A$ the remaining summand. Write $\bar f_B,\bar f_A$
for the diagonal blocks on
\begin{equation}\label{eq:cubic}
        (M_B)_s,\qquad (t-1)M_A/M_A^D
\end{equation}
respectively. The sum of their coranks is at most nine.
We compute it by elimination over $\F_3$. In the coordinates
of Section~\ref{sec:examples}, $g=(a,b,c,r,d)$ acts on $X_i$ by
\[
 (u,v,w)\mapsto
 (a+u+rv+(\tbinom r2+d)w-id,\ b+v+rw,\ c+w).
\]
\begin{enumerate}
\item For each $t,s\in k^5$ form $D=\langle t,s\rangle$ and
$I=\langle{}^g t:g\in D\rangle$. This gives $745$ distinct pairs
$(D,I)$ in $191$ simultaneous conjugacy classes under $G$. Compare the multisets of
$D$-conjugacy classes of point stabilizers, one per orbit.
The restricted actions are isomorphic in $183$ cases for
two sets and $179$ cases for all three.
\item For cubic inertia take as columns $L_B$ the fixed point
vectors and $L_A$ the differences $(t-1)[x]$ on the other
points. Use as target relations $R_B=(s-1)L_B$ and $R_A$ the
sums over the nonfixed $D$-orbits. For each block compute
$\rk L_{\mathrm{target}}-\rk[R_{\mathrm{target}},f_{\mathrm{block}} L_{\mathrm{source}}]$.
Over all pairs with isomorphic restricted actions and both
orientations, the maximum sum of the two coranks is $9$.
\item No inertia has order greater than $27$. For order $27$
all $36$ classes have $|D|=81$. Counting by commutativity and
maximum element order gives $9$ elementary abelian, $9$
nonabelian of exponent three and $18$ nonabelian of exponent
nine. In both nonabelian cases the centre is $\langle z\rangle$
and $D$ is transitive. For each orientation take the three
points with nonzero coefficients in the image of the origin.
In exponent three the stabilizers in $I$ of the origin and any
of these points have
order three and generate $I$. The three points form one orbit
of the first stabilizer. In exponent nine $I$ is regular and
contains $e_2,z$. In each of the $18$ classes, translating the three-point
set to contain the origin gives, for a suitable choice of
origin, $\{i e_2+d\binom i2 z:i\in k\}$ with $d=\pm1$.
\end{enumerate}
In \texttt{verify\_models.py}, the function \texttt{check\_local27}
performs this enumeration and \texttt{check\_wild27} computes
the coefficients in \eqref{eq:laurent}.

\subsection{Abelian inertia}
For unramified $K$ the quotient $Z(K)$ is $l_K$ modulo its
trace-zero space, using $U_1/U_2$. The singular residue point
$(x,y)=(-1,1)$ has no lift.
For $x\equiv-1\bmod3$, the valuation of $4x^3+1$ is one,
whereas the equation gives $4x^3+1=(2y+1)^2$. At the other unit points write
$y=[a](1+3s),\ y+1=[a+1](1+3s')$ with Teichm\"uller lifts.
Then $\bar s'=-\bar s$ and, writing $a=b^3$,
\[
  (2a+1)\bar s=([a+1]-[a]-1)/3\bmod3=b(b+1),\qquad
                   \bar s=t-t^3,\quad t=1/(1-b).
\]
The middle identity follows by cubing lifts of $b+1$.
Every smooth point lifts, and the excluded $t=0,\pm1$ contribute
only zero. Nonunit cases give cubes as over $\Q_3$.
Thus on unramified orbits we take Frobenius coinvariants, by
the normal basis of the residue field. For $I=1$ the corank is
bounded by that on $M$.

For $e_K=3$ choose $\pi$ with $\pi^3\equiv3\bmod\mathfrak p_K^5$.
Over the unramified part the cubic extension is cyclic since
index-three subgroups of a $3$-group are normal. In an Eisenstein
polynomial $T^3+3aT^2+3bT+3c$, a unit $b$ would give discriminant
valuation three. Scale the constant term by an unramified unit.
Then
\[
               Z(K)=(\mathfrak p_K/\mathfrak p_K^3)/k\pi^2 .
\]
Indeed at smooth unit points the $y$-coordinate agrees
with that of the unramified lift modulo $\mathfrak p_K^3$,
since $2y+1$ is a unit and congruent $x$-coordinates have
the same cube modulo $\mathfrak p_K^3$. The cases
of positive or negative valuation follow from the product as
before. At the singular point put $x=-1+h$. The identity
\[
                 (2y+1)^2=-3+12h-12h^2+4h^3
\]
forces $h=\pi\bmod\mathfrak p_K^2$ by parity of valuation.
The right side is then $12\pi\bmod\mathfrak p_K^5$, giving
$y=1\pm\pi^2\bmod\mathfrak p_K^3$. Taking $h=\pi$ realizes this
square root. Use the truncated logarithm $x-x^2/2$ on $1+x$.

For $|I|=3$ restriction from unramified to ramified
orbits vanishes since the principal units map into $U_3(K)$. This gives a
triangular map. To identify the ramified diagonal block put
$T=\mathfrak p_{\LL}/\mathfrak p_{\LL}^3$. For a uniformizer $\pi$ the
different formula gives
$v_{\LL}(t\pi-\pi)=2$, since the cyclic cubic extension
has ramification break one. Thus $T^D=k\pi^2$
for a normalized uniformizer, and $(t-1)^2T=0$. A functional
nonzero on the invariant line and its translates embed $T$ in
$k[D]$, since every nonzero kernel would have invariants.
By dimension and centrality of $t$ the image is $(t-1)k[D]$.
For a ramified orbit $\LL/K$ is unramified, so invariants in
$T$ give the indicated truncated space of $K$. Apply
$\Hom_D(M_A,-)$ and divide by the constant line on each orbit.
Under $\Hom_D(M_A,k[D])=M_A^*$ by the identity coefficient,
this is the second space of \eqref{eq:cubic}. The truncated
logarithm turns norms into traces. This proves naturality of
the two diagonal blocks, hence the desired bound.

We next treat abelian inertia of order at least nine.
For $|I|\ge9$ all completions ramify. Otherwise $I$ would
be a point stabilizer in both $X_i$ and $X_j$, contradicting
nonconjugacy. We use the formulas for the different, ramification
groups and reciprocity in \cite[Chs.~6 and 9]{Sharifi}.
For elementary abelian $I$, $\LL/\LL^I$ is weakly ramified,
since cubing the principal units of the unramified base gives
the second units. Put $e=|I|$, $l=l_{\LL}$. The different
exponent is $2(e-1)$. Choose a uniformizer $\pi$ with relative
Eisenstein polynomial $B$ normalized by $-B(0)/3\equiv1\bmod3$.
There is a $D$-equivariant injection
\[
 P(\LL)\xrightarrow{\,d\log\,}(l[T]/T^{e-1})\,dT
       \simeq \mathfrak p_{\LL}^2/\mathfrak p_{\LL}^{e+1},
                  \qquad dT\mapsto9/B'(\pi).
\]
The derivative kernel in $l[T]/T^e$ consists of cubes.
For $g\pi=b_g(\pi)$ over the unramified part, write
$(gB)(b_g(X))=c_g(X)B(X)$. Modulo three $b_g$ has zero constant
and linear coefficient one by normalization, so
$c_g(\pi)\equiv1\bmod\pi^e$. Differentiating gives
$b'_g(\pi)g(B'(\pi))=c_g(\pi)B'(\pi)$, proving equivariance.
The last module embeds in $\mathfrak p_{\LL}/3\mathfrak p_{\LL}
\simeq k[D]$ by \cite[Theorem 1.1]{Johnston}.

Restriction $P(K)\to P(\LL)$ is injective. First extend the
residue field, which preserves leading terms. If $h=e/e_K$
and a uniformizer of $K$ is $b(\pi)$, then
$v_{\LL}(b'(\pi))=2(h-1)$ by differentiating the two Eisenstein
polynomials and transitivity of the different. The polynomial
quotient is a unit at $\pi$ by its constant term since $3\mid b(0)$
and $e_K\ge3$. Lower ramification groups restrict to subgroups.
A nonzero differential of initial degree $i\le e_K-2$ goes to
degree $hi+2(h-1)\le e-2$. Hence the sums of $P(K)$ embed
naturally into $\Hom_D(M_X,P(\LL))\subset M_X^*$. The maps
attached to orbits of pairs of points are sums of restrictions
followed by norms and preserve
the isogeny images. The dimensions before and after quotient
are constant by local isomorphism. This gives the required
subquotient.

For cyclic inertia of order nine its order-three subgroup is
central in $G$, by cubing the affine formula, so $I$ acts freely.
All $\LL/K$ are unramified. The upper breaks are one and two,
by cubing units of the unramified base, and the lower breaks
are one and four. For a generator write
$sT=T+cT^2+dT^3+\cdots$ modulo $T^9$.
Then $c\ne0$ and $c^2-d\ne0$ since the degree-five coefficient
of $s^3T$ is $c^2(c^2-d)$. The filtration of $P(\LL)$ by
images of $U_j$ has six nonzero graded quotients, of indices
$1,2,4,5,7,8$. Between successive nonzero quotients $s-1$
acts by $jc$ for $j=1,4,7$ and by $c^2-d$ for $j=2,5$
after removing the intervening cube. Hence the inertia
invariants are the last filtration term and the $D$-invariants
have dimension one. The same embedding into $k[D]$ gives the
bound.

\subsection{Nonabelian inertia of order 27}
Write $M=\LL^I$, $l=\F_{27}$ and $Z=Z(I)$. The elementary
abelian quotient $I/Z$ is weakly ramified. Quotient compatibility
of upper numbering and commutativity of $I_1/I_2$ show that the
lower groups are $I,I$, then $Z$ through index $b$. The different
exponent is $50+2b$. We determine $b$ from the exponent of $I$
and obtain
\[
              b=4\quad(\exp I=3),\qquad b=10\quad(\exp I=9).
\]
Take an elementary abelian subgroup $J$ of order nine containing
$Z$ and put $F=\LL^J$. The second upper break for $J$ is
$1+(b-1)/3$. It is two or four, since $U_5(F)$ consists of cubes
by the logarithm and $U_3(F)\subset U_1(F)^3 U_4(F)$.
The image of $U_1(M)$ modulo cubes in $F$ is exactly the image
of $U_4(F)$. Indeed choose $\rho^3\equiv3\bmod\mathfrak p_F^5$
as in the cubic case. Dividing $1+3a$ by $(1+x\rho)^3$ for an
unramified lift $x$ of a cube root of $\bar a$ gives
$1-3x\rho\bmod\mathfrak p_F^5$. Reciprocity identifies the image
in $J$ with transfer from $I^{\mathrm{ab}}$, since principal units
map onto the totally wildly ramified abelianization. Transfer
is cubing, by multiplying the three conjugates for elements of
$J$ and using powers as representatives otherwise. Thus $U_4(F)$ has
nontrivial image precisely when
$I$ has exponent nine, giving the asserted breaks.

Normalize $\pi$ as above. The coefficients $c_g$ of $\pi^2$ in
$g\pi-\pi$ identify $I/Z$ with the trace-zero plane in $l$.
Indeed this plane is the unique invariant plane for residue
Frobenius, a single Jordan block. For $z'\in Z\setminus1$ the
coefficient $C_{z'}$ at $\pi^{b+1}$ belongs to $k^\times$ by
centrality and normalization.

Suppose first that $I$ has exponent three.
For an entry $f_{y,x}\ne0$, the stabilizers in $I$ of
$x$ and $y$ are $\langle h\rangle$
and $\langle s\rangle$. The map from
$K=\LL^{\langle h\rangle}$ to $K'=\LL^{\langle s\rangle}$
is restriction followed by the cubic norm to $K'$. Use the
differential injection above with $dT\mapsto 1/B'(\pi)$, now
into $\mathfrak p_{\LL}^{-58}/\mathfrak p_{\LL}^{-32}$.
The same derivative identity gives equivariance. For $j=1,2,4,5,7,8$ the
differential of the image of $U_j(K)$ in $P(K)$
starts in degree
$3(j-1)+4-58=3j-57$ since the relative different exponent is
four, and the coefficient ranges over $l$. The same holds for
$K'$. Norm acts here by $(s-1)^2$.

Put $\alpha=c_h,\ \beta=c_s$, independent in the trace-zero
plane, and $\theta=N_{\LL/K}\pi$. Comparing coefficients in
$h\theta=\theta$ through degree six gives
\[
 \theta=\pi^3+\alpha^2\pi^5+O(\pi^6),\qquad
 w_0=(s-1)\theta=\lambda\pi^6+O(\pi^7),\quad
                    \lambda=\beta^3-\alpha^2\beta\ne0 .
\]
Write $hs=sz'h$ and $C=C_{z'}$. Then
$(h-1)w_0=s(z'-1)\theta=-\alpha^2 C\pi^9+O(\pi^{10})$.
Subtract $\lambda\theta^2$ using an unramified lift. The
degree-seven coefficient must vanish, and the degree-eight
coefficient $a$ satisfies $2a\alpha=-\alpha^2 C$. Hence
\[
      (s-1)^2\theta=(2\lambda^2-\alpha\beta C)\pi^9+O(\pi^{10}).
\]
The coefficient of $\pi^9$ is nonzero. Indeed
$\alpha\lambda=\alpha\beta^3-\alpha^3\beta\in k^\times$
since Frobenius has determinant one on the trace-zero plane.
Vanishing would imply $\alpha^3\beta\in k^\times$. For
$\alpha\in k$ this contradicts independence. Otherwise
$\alpha^3-\alpha\in k^\times$, so the minimal polynomial gives
$\Tr(1/\alpha)=-1/N(\alpha)\ne0$, contradicting trace zero of
$\beta$.

An $h$-fixed class in the differential quotient can be expanded
through degrees below $-33$ in integral powers of $\theta$ with
unramified coefficients. After successive subtraction, a leading
degree prime to three would be detected one degree later by $h-1$.
For any integer $q$ the first and second $s$-differences of
$\theta^q$ raise degree by at least three and six, respectively,
by binomial expansion. For $q\equiv1\bmod3$ the second increase
is exactly six with the coefficient just computed, since the
cross term contains $q(q-1)$. Thus for $q=-17,-14$ we obtain surjections from the
graded quotients of indices $2,5$ onto those of indices $4,7$,
respectively.

The target contains a cyclic cubic extension of $M$ by choosing
a maximal subgroup of $I$ containing $s$. Take a uniformizer
$\rho$ there with $\rho^3\equiv3\bmod\mathfrak p_{K'}^{15}$.
At $x=-1+\rho$ the square root $t$ of $4x^3+1$ exists and has
valuation six by its leading term $12\rho$. Changing $x$ by
$r\in\mathfrak p_{K'}^5$ changes the same-sign root by
$12x^2r/(2t)\bmod\mathfrak p_{K'}^9$. Thus the ratios of the
corresponding $y$-coordinates generate the graded quotient
of index eight. Together the norm image and $Y_0$ account for
three of the six graded quotients of dimension three, giving
corank at most nine.

It remains to consider inertia of exponent nine.
Here $e_K=e_{K'}=27$ and both residue fields are $k$. The point
stabilizer in $D$ and $\langle e_2,z\rangle$ generate a subgroup
of index three, giving a cyclic cubic subfield of $K'$. Take
a uniformizer $\rho$ there as above, now with congruence to
depth $45$ in $K'$. For a uniformizer $\varpi$ of $K'$,
$\rho/\varpi^9$ has no linear term. Indeed the norm of $\varpi$
to the cubic subfield is a uniformizer, and its nine conjugates
under $\langle e_2,z\rangle$ have first correction coefficients
summing to zero. Multiplication by a cubic subfield unit preserves
this property. Thus $3/\varpi^{27}$ has no linear term either.

At $x_0=-1+\rho$ the root $t_0$ has valuation $18$ and
$t_0/\varpi^{18}$ has no linear term by the expansion above.
For $x=x_0+r$ with $v(r)\ge14$, the first change in $t$ has
valuation $9+v(r)$ and leading coefficient a fixed nonzero
multiple of that of $r$, covering the graded quotients of indices $23$ through $26$.
For $v(r)=13$,
\[
     t-t_0\equiv (4r^3+12x_0^2r)/(2t_0)\pmod{\mathfrak p_{K'}^{23}} .
\]
The terms start at $21,22$ and the first has no term at $22$.
In the ratio of the corresponding $y$ values remove the first
term by a cube from depth seven. The remaining coefficient at
$22$ is nonzero. Thus $Y_0$ contains the image of $U_{22}$.
The fourteen remaining graded quotients have indices
$1\le j\le20$ prime to three. To bound the corank by nine
it suffices to find five independent images modulo the deeper
units.

By the three-point calculation above the map on $\LL^\times$
is $u\mapsto u\,s(u)\,(z's^2)(u)$, with $s=e_2$ and
$z'=z^{\pm1}$, for a suitable embedding of the input field $K$.
Let $\gamma$ be its stabilizing Frobenius of order three.
Choose $\xi$ of valuation $-1$ with
$s\xi=\xi+1+O(\mathfrak p_{\LL}^{24})$.
Indeed the different exponent for the subgroup $\langle s\rangle$
is four. Put $F_s=\LL^{\langle s\rangle}$. Trace duality gives
$\Tr_{\LL/F_s}(\mathfrak p_{\LL}^{24})=\mathfrak p_{F_s}^9$.
Since $\Tr_{\LL/F_s}(1)=3\in\mathfrak p_{F_s}^9$, we can add
an element of $\mathfrak p_{\LL}^{24}$ to $1$ to obtain trace
zero and apply additive Hilbert 90. Remove
leading terms of degrees divisible by three by invariant elements.
For other degrees $s-1$ raises degree by one, giving degree
$-1$. The leading coefficient belongs to $k^\times$ since
$c_s$ is Frobenius invariant.

One can also require $\gamma\xi-\xi\in\mathfrak p_{\LL}^8$.
This difference has nonnegative valuation and its $s$-difference
has valuation at least nine, by $[\gamma,s]\in Z$ and $b=10$.
A leading degree $i<8$ is therefore $0,3$ or $6$ and its
coefficient has trace zero by $\gamma^3=1$. Add an unramified
multiple of $(\xi^3-\xi)^{-i/3}$ to remove it by residue Frobenius
minus one. These corrections preserve the approximate translation,
by expansion using $v_{\LL}(3)=27$. Descent of the coefficients
in a $K$-uniformizer now gives $\xi_K\in K$ agreeing through
degrees below eight. Thus $X=\xi^{-1}$ and $X_K=\xi_K^{-1}$
agree up to a relative error of depth nine.

Write $T=\xi^3-\xi$ and $w_0=z'\xi-\xi$. Its $s$-difference
has valuation at least $24$ by commutation. Removing the
successive invariant leading terms as above gives
\[
 w_0=A T^{-3}+B T^{-4}+C T^{-5}+D_0T^{-6}+O(\mathfrak p_{\LL}^{19}),
 \qquad A\in k^\times,\quad B,C,D_0\in l .
\]
The first coefficient follows from the central break. In the
required range the substitutions are $\xi,\xi+1,\xi-1+w_0$.
Write $d\log u=\sum_j a_j\xi^{-j-1}d\xi$ modulo three.
Factoring units into $1-cX^i$ shows $a_{3j}=a_j^3$, while the
indices prime to three are independent leading coordinates.
For the output coefficients $b_j$ put $P=Xw_0$. The coefficient
from $a_j$ to $b_{j+r}$ is
\begin{equation}\label{eq:laurent}
 [X^r]\big(1+(1+X)^{-j-1}
       +(1+P-XP')(1-X+P)^{-j-1}\big).
\end{equation}
Since $P$ has order ten in $X$, terms divisible by $P^2$
vanish through degree $19$. Inputs from $K$ have $a_j\in k$
through degree nine. After combining the terms of degree divisible by three, the
binomial expansion gives the following potentially nonzero rows.
\[
\begin{array}{@{}lccccc@{}}
 \toprule
 &b_8&b_{11}&b_{14}&b_{17}&b_{20}\\
 \midrule
 a_1&0&A&-A+B&1+A+B+C&A+D_0\\
 a_2&1&0&-1&A+B&1-B-C\\
 a_4&-1&0&A&-A+B&A+B+C\\
 a_5&0&0&0&0&B\\
 a_7&0&0&0&1+A&B\\
 a_{10}&0&0&1&0&A-1\\
 a_{11},a_{13}\ \text{(each)}&0&0&0&-1&0\\
 \bottomrule
\end{array}
\]
First take $a_2$ and $a_1$ in turn, setting the other
independent coefficients of low degree to zero. Next use leading degrees
$10,11$, taking $a_{13}=0$.
These give pivots in the first four columns and the fourth
pivot has last entry zero. Finally set $a_1=a_5=a_7=0$,
$a_2=a_4=1$, $a_{10}=1-A$. These choices are possible over $K$,
since when $a_1=0$ the change from $X_K$ first affects degree
eleven. The first three outputs vanish and the fifth equals
$1+A+(A-1)(1-A)=-A^2\ne0$. The unknown entries $a_{11},a_{13}$
affect only the fourth output. The five vectors are linearly independent
over $l$ and hence
over $k$, giving corank at most $14-5=9$. In all cases the local
comparison in Section~\ref{sec:obstruction} bounds the absolute
difference of the two $3$-ranks by $2\cdot9=18$. This proves
Theorem~\ref{th:wild}.

\section{Ray class groups and id\`eles}\label{sec:rays}
The class group isomorphisms in Theorems~\ref{th:main} and
\ref{th:wild} can be chosen to arise from a single isomorphism
of id\`ele class groups for each pair of fields.

\begin{thm}\label{th:rays}
Fix a finite set $S$ of rational primes. The extensions in
Theorem~\ref{th:main} can be chosen so
that Leopoldt's conjecture holds at $p$ for every $F_X$.
For each pair in the same class there is a topological
isomorphism of id\`ele class groups preserving the id\`ele modulus
and inducing compatible isomorphisms of the ordinary and narrow
ray class groups of modulus $m\OO_{F_X}$ for every positive
integer $m$ supported on $S$. These conclusions also hold
throughout the attainable range of Theorem~\ref{th:wild}.
\end{thm}

The ordinary modulus has no infinite part, and the narrow
modulus includes all real places. Section~\ref{sec:arrows} treats compatibility with
the relative norm maps on class groups. We first construct characters of
finite order which separate the local unit groups at $S$. We then
compare the Pontryagin duals of the norm-one
id\`ele class groups.

\subsection{Characters of prime power order and ray class groups}
Enlarge $S$ to contain $p$ and require every prime of $S$
to split completely. For $v\in S$ with a ramified character
coordinate set $h_v=v_p(v-1)$ if $v\ne p$, and take any
positive $h_p$ for now. We first arrange that the restriction
\begin{equation}\label{eq:extend}
 H^1(F_X,\Z/p^{h_v})_{\mathrm{nr}\ \mathrm{outside}\ v}
  \longrightarrow \bigoplus_{w\mid v}
            \Hom_{\mathrm{cont}}(\OO_w^\times,\Z/p^{h_v})
\end{equation}
is surjective. In the split case we may impose
\eqref{eq:system} simultaneously if $B\Theta_v=0$ over $k[G]$
for each such $v\in S$. This holds in particular if $B=0$.

At $\Sigma$ take as inertia coordinate the value on a generator
of $1+p\Zp$ at $p$, or of the $p$-Sylow subgroup of the residue
field units elsewhere. By representability, evaluation on an
inertia generator for inputs arising from cocycles is a linear
combination of the free local coordinates. After making this
choice modulo $p$, a change of basis congruent to the identity
gives these coordinates on the constant component modulo $p^m$.
Pair the change $A$ with its inverse dual. Lift the inverse Cayley
parameter $2(A-1)(A+1)^{-1}$ with coefficients in $p\A_{E,C}$,
take the skew part with the prescribed constant projection
and apply the Cayley transform. Transport the local conditions
by the same change of basis. For $v\ne p$ the inertia coordinate satisfies $(v-1)t_v=0$.

For each $v$ lift $\Theta_v$ to a rational character of order
$p^{h_v}$ and retain the same notation. At each step lift a
column over $(\Z/p^{h_v})[P]$ with inertia vector at $\Sigma$
equal to the $v$th coordinate vector, tame inputs in the
images of $a(g_i)$ and $v_i=0$.
Choose all starting auxiliary primes split in these characters.
In the split case the following refinements of the proof of
Theorem~\ref{th:equations} ensure that these columns persist.
\begin{enumerate}
\item At the correcting prime the constant coordinates of
$s^d c s^{-d}c^{-1}$ vanish modulo $p^{h_v}$. Apply the
same operation to $s$ before the $s^p$ adjustment. Choose $*$
split in these characters. For the rows in \eqref{eq:chain}
use the universal constant module at precision $\max_v h_v$.
The prescribed difference still annihilates the cocycles
factoring through the indicated actions, since their value at
$z$ is fixed by $P$ and killed by $p$. It also vanishes on the
$\Theta_v$ columns since the relevant inertia generators are
trivial in $P$. In $s^d c s^d c^{-1}$ take $2d=1$ at this
precision. The first interpolation uses commutators in the
kernel of the action through $P$ and conjugates of inertia
at $*$, so it vanishes on the integral columns over $P$.
The joint interpolation already imposes this condition.
\item When lifting the $b$-block modulo $p$, also prescribe
$(x')^\circ=\Theta_v$ on these columns in the regular module,
with the inertia normalization at $\Sigma$. The left inverse
used for the tame rows corrects the $U_0'$ rows as well,
starting with a first coefficient annihilating $\beta_P$.
Since $R\Theta_v=B\Theta_v=0$, all extra inputs vanish.
Retain the preimages under $a(g_i)$, reducing them modulo $p$
for the first interpolation. In the $a$-coordinates choose the
preimages to vanish modulo $p$, starting at the trivial group.
Each triangular change adds the corresponding parameter to a
preimage. Where inertia first becomes nontrivial, choose the
previous preimage accordingly. The final correction at $*$
vanishes on these columns.
\item Restore the auxiliary primes from the first interpolation
and include them among the old primes in the second. Lift
the particular solutions modulo $p$ as multiples of $a(z^l)$.
On the chosen integral inputs every tame error belongs to
$(p)\cap(w)=p(w)\subset(w^3)$ by projection and reduction.
The equality follows from saturation of the difference lattice
on each central coset. Subtract the error in the entry of this
row at input $t_v$ and make the adjoint change in the dual
component. The pair lifts to the joint order with all simple
projections unchanged since $\lambda=1$.
\end{enumerate}

When $\lambda=0$ the outputs at $\Sigma$ are free. In the
first interpolation use the first variation over $k\times k$
with action through $\im\omega\times P$ to cancel the first
tame errors on the $\Theta_v$ columns. The inertia rows at
$\Sigma$ annihilate $\beta_P$ and give a left inverse. One
auxiliary character with coefficient one suffices, since the
constant diagonal entry is zero and its contribution to the
Schur complement has degree at least two. Choose Frobenius
to act trivially or without nonzero fixed vectors on the
simple constituents of $E[p]$ as in Lemma~\ref{le:lift}. The additional finite
quotients over $\Q(\mu_p)$ are $p$-groups, as is seen by
successively restricting to the kernels of the action, the
cocycle and the primitive.

Apply \eqref{eq:schur} on the constant component modulo $p$.
The new input lies in $(w)$ and satisfies $u=t$. The tame
equations and splitting at $\Sigma$ thus give cocycles modulo
$(p,w^2)$. Express them in the joint coordinates and lift the
preimages under $a(g_i)$. Treat this prime as an old prime
in the joint interpolation. When projecting the tensor factors
to form $A_0$ in Lemma~\ref{le:carry}, impose vanishing on
the reductions of the $\Theta_v$ columns. This adds a bounded
number of linear conditions. In degree two the tensor factor
dual to each tame output can be taken in $Y'_*$. Indeed a
normalized multiplicative cocycle factoring through
$\Delta_m\times P$ vanishes on $P$ by complex conjugation
and then has $P$-fixed values. Its tame input therefore vanishes
even after adding coboundaries. Right exactness of reduction
on $Y'_*\to Y_*\to U_0\to0$ gives the required factor.
Pair it with the left inverse to cancel the second-order errors
while preserving $Q_2$. Correct the higher coefficients as
in the third step above, before the changes on the elliptic
component.

In both cases, when splitting off blocks, impose vanishing on
the chosen inputs for $\Theta_v$ modulo $p^{h_v}$. Lift the
coefficient rows integrally before taking common kernels. For a
subsequent perturbation $\Delta$ of the constant tame block
divisible by $p^{B_0}$, add $-\Delta t^{\Theta_v}_{\mathrm{tame}}$
in column $t_v$. This correction is confined to the character
components, vanishes under the unramified conditions and
preserves the zero row. The exponent bounds of
Section~\ref{sec:change} are independent of the $h_v$.
Right multiplication and projection of the resulting regular
columns give \eqref{eq:extend}.

At $p$ the character orders are unbounded. To treat all
conductors at once we add one entry to the zero row used
in the calculation of the ordinary class group.
Let $\mathcal P_F$ be the maximal abelian pro-$p$ Galois group
unramified outside $p$. Fix $C\ge B_0+2$ exceeding the bounds
on the exponents of the class groups and the denominators
of the inverses on the minus lattices in the $s$ steps.
Choose $R_s>C+2$ and $R_{i-1}=R_i+4$. At step $i$ lift the
$\Theta_p$ column to precision $R_i+3$. Finally add $p^{R_i}w^3$
in row $\circ$ of the constant component at the inertia input
at $p$, together with its adjoint in the dual component.
The ordinary class group calculation is unchanged since it
imposes zero inertia at $p$. The column retains precision
$R_i$, sufficient for the next step.

Put $R=R_i$ and write
$h_j(X)=\ell\Hom_{\mathrm{cont}}(\mathcal P_{F_X},\Z/p^j)$.
Restore the deleted row and allow the new input $y\in P_X$.
Modulo $p^{R+3}$ the resulting map is equivalent to
\[
        D_X\ \oplus\ (p^Rw^3:P_X\longrightarrow W_z(X)).
\]
Indeed, add the tame preimages for $\Theta_p$ multiplied by
$y$ to the corresponding parameters. The only entry in
row $\circ$ is the new one.
The contributions from coboundaries and the inputs indexed by
$C$ are unchanged. Thus $h_j(X)-c_j(X)$ depends only on $|X/Z|$ for
$j\le R+3$. On the minus lattices the new block is multiplication
by $p^R\varpi^4$ on each fibre, since the input is $wP_X$.
The bound $R+2$ on the denominators of the inverse persists
because the error times this inverse is divisible by $p$.
The restriction to the minus lattices is square. The kernel
calculation of Lemma~\ref{le:count}
uses only surjectivity of projection, injectivity of the input
fibre sum modulo $p$, and saturation of the target minus part.
It gives, for $R+2<j\le m$,
\[
 h_j(X)=h_{j-1}(Y)+v_p(\det D_X^-)+|Y|(eR+4)-(|Y|-1)+d|Y|.
\]

Class field theory gives
\begin{equation}\label{eq:leop}
  \overline{\OO_F^\times}\longrightarrow
  \prod_{v\mid p}(\OO_v^\times)^{\wedge p}\longrightarrow
  \mathcal P_F\longrightarrow\Cl(F)_p\longrightarrow0 .
\end{equation}
Thus $\mathcal P_F$ is finitely generated of rank at least one.
Over $\Q$ it is $\Zp$. Suppose $\mathcal P_{F_Y}$ has rank one
and its torsion is killed by $p^u$. Put $u'=\max(u+1,R+3)$.
Then $h_{u'+1}(X)-h_{u'}(X)=1$, so $\mathcal P_{F_X}$ has
rank one and its torsion is killed by $p^{u'}$. Choose $m$
in advance larger than all these indices, the $R_i+5$ and
the remaining $h_v$. This proves Leopoldt's conjecture at $p$
and gives isomorphic groups $\mathcal P_F$ throughout each class.

The inertia image $I_F$ in \eqref{eq:leop} splits off. If a
lift $x$ of a cyclic class generator of order $p^a$ had
$p^a x\notin p^a I_F$, a character of $I_F$ to $\Z/p^a$
could detect it. Pull back to the units and extend at the same
order by \eqref{eq:extend}, a contradiction. Adjust the lifts
to split. Cancellation identifies the $I_F$ within the class.
For modulus $p^a$, $a\ge1$, the ray quotient kills precisely
$p^{a-1}I_F$, and omitting $p$ kills $I_F$. The remaining
primes in $S$ contribute independent cyclic inertia summands
by \eqref{eq:extend} at their maximum lengths. The resulting
comparisons commute with all reductions of moduli.

For $E_1$ choose a functional $R_3$ on $D_3$ killing $\Theta_3$
and nonzero on $U_3$. Extend it by
\[
 R'x=R_3x_3-\sum_{v\ne3}R_3(\Theta_v|_3)t_v(x)
\]
over the other nonzero inertia coordinates. It kills $W_1$
and $J$, and is nonzero on $U$. The single negative coordinate
calculation of Lemma~\ref{le:signed} applies to it, since
isotropy gives the required lift. Using $R'$ in
Lemma~\ref{le:marked} gives $B\Theta_v=0$ for every $v$.
Thus the bound $18$ is attained with \eqref{eq:extend}.

\subsection{From ray class groups to id\`ele class groups}
Clear denominators in the permutation isomorphism of
Lemma~\ref{le:invert} and its inverse. The resulting maps on
id\`ele class groups have composites given by the same $p$-power
map. Constant column sums imply that both maps preserve the
kernel of the modulus. Locally, integer powers, restriction
and norm preserve the congruences for rational moduli. Hence
the induced maps are isomorphisms on the prime-to-$p$ parts
of the ray class groups in Theorem~\ref{th:rays}.

Write $C_F=\mathbb A_F^\times/F^\times$ and $C_F^1$ for its
norm-one subgroup. Use $\vee$ for Pontryagin duality. Within
this subsection write $X=(C_F^1)^\vee[p^\infty]$ and
$Y=\mathcal P_F^\vee\subset X$ via reciprocity. The modulus has a
continuous section, and $\mathbb R_{>0}$
has no nontrivial character of finite order. For every totally
real field in which $p$ splits completely,
\begin{equation}\label{eq:height}
                   Y=\bigcap_{j\ge1}p^j X .
\end{equation}
At each finite place away from $p$ the $p$-primary character
group of the local units has bounded exponent. Thus the
intersection on the right is contained in $Y$. For the reverse
inclusion, each class in $C_F^1[p^j]$ has a representative
consisting of local $p^j$th roots of unity. Indeed, the
$p^j$th power of any representative is a principal id\`ele
whose generator is locally a $p^j$th power everywhere. Over
$F(\mu_{p^j})$ use Kummer theory and Chebotarev,
then descend since complex conjugation is central and acts by
$-1$ on the roots, killing the inflation kernel. These local
roots are trivial above $p$, so $Y$ kills that torsion. Duality
for compact abelian groups gives divisibility by $p^j$ in $X$.
In particular at $p=3$ the $3$-rank of the ray class group
modulo nine equals $\dim Y[3]$. Thus \eqref{eq:height}
makes this rank a topological invariant without any hypothesis
on Leopoldt's conjecture. By Proposition~\ref{pr:nine},
different $3$-ranks of $\Sha(E_0/F)$ under its hypotheses
preclude a topological isomorphism of the id\`ele class groups.

For our fields Leopoldt gives an exact sequence
\[
  0\to Y\to X\to
       \bigoplus_{v\nmid p,\ v\ \mathrm{finite}}
              \Hom_{\mathrm{cont}}(\OO_v^\times,\Qp/\Zp)\to0.
\]
To prove surjectivity, cancel a finite list of local characters
on global units by characters above $p$. The completed units
embed there by Leopoldt and absence of $p$th roots of unity.
Smith normal form gives extensions of their characters. The resulting character
on id\`ele units descends and extends across the finite class
group by divisibility, with finite image. Outside $S$ there
are countably many cyclic summands of each positive length,
by choosing rational primes split in $L$ with each possible
$v_p(l-1)$, using disjointness from the cyclotomic tower.
Split off the summands over $S\setminus\{p\}$ by the chosen
extensions. Projection away from these summands in \eqref{eq:height}
shows that $Y$ lies in $p^jX^0$ for every $j$, where $X^0$
is the kernel of restriction to these unit groups.

Any specified comparison of $Y$ extends to $X^0$. Split off
its divisible part compatibly, using injectivity, leaving
$T$ finite in a group with quotient $\bigoplus_{t\ge1}C_{p^t}^{(\mathbb N)}$.
Lift the generators to $x_{ti}$ with $p^t x_{ti}=a_{ti}\in T$.
For any $b$, the $a_{ti}$ with $t\ge b$ generate $T$. Indeed if
$p^eT=0$, expand a $p^{b+e}$th root of each element of $T$.
Terms with $t<b$ vanish and each remaining term separately maps to
zero in the quotient after multiplication. Select finite generating
sets in successive disjoint intervals of lengths,
leaving infinitely many unused generators at each length. For
each unused lift change $a_{ti}$ arbitrarily by adding a finite
combination of $p^{t'-t}x_{t'i'}$ from a later set to the lift.
Keep the same generating list of $T$ at every length and put all
other unused values to zero. Then clear the reserved values using
the chosen lifts of greater order. Each triangular change is invertible.
These relations together with those of $T$ present the
group, by passing to the quotient. Thus the isomorphism on $X^0$ extends the specified
identification of $T$ and hence of $Y$.

To pass from $X$ to the full character group we construct a
retraction onto $X$ whose kernel is uniquely $p$-divisible.
Put $r=[F:\Q]-1$ and identify the totally positive units with
$\Z^r$ using a basis. The group of totally positive principal
ideals is free, so choose a multiplicative section into positive
elements. Divide the finite id\`eles by the image of this section
to get a profinite group $B$ with open subgroup the product of
the finite units, of finite index. The section is closed because
it has at most one element per valuation fibre. Subtract from
the archimedean logarithms the sum-zero part of the logarithm
of the section, extended linearly to the ideal group of finite
index over the principal subgroup. Weak approximation for signs
and the logarithmic unit basis give
\[
 C_F^1\simeq(\mathbb R^r\times B)/
                \{(u,\psi(u)):u\in\Z^r\}
\]
where $\psi$ is the finite unit image. Its dual consists of pairs
$(x,\xi)$ with $x\cdot u+\xi(\psi(u))=0\bmod\Z$.
Here $\xi$ has finite order and $x\in\Q^r$. Extend the $p$-adic
unit logarithms continuously to $B$ by multiplying and then
dividing by the index. By Leopoldt compose with a linear left
inverse to obtain $L:B\to\Qp^r$ with $L\psi(u)=u$. Put
$\sigma(x)(b)=-x\cdot L(b)\bmod\Zp$. Then
\[
                 (x,\xi)\longmapsto(0,\xi_p-\sigma(x))
\]
retracts onto $X$. Its kernel is uniquely $p$-divisible. Divide
$x$ by $p$, replace the $p$ part by $\sigma(x/p)$ and divide
the other components uniquely. Thus Lemma~\ref{le:invert}
compares the quotient by $X$, and the prime-to-$p$ characters
already lie in this kernel. Use the comparison of $Y$ from
\eqref{eq:leop} and the specified local summands on $X$.
Pontryagin duality and adjoining the modulus now prove
Theorem~\ref{th:rays}.

\begin{prop}\label{pr:abstract}
Let $F,F'$ be the fields of a Gassmann pair in a finite
$p$-extension of $\Q$. Assume they are everywhere locally
isomorphic. Any prescribed
local correspondence on the $p$-primary torsion of their id\`ele
class groups extends to an abstract group isomorphism. If
$F\not\simeq F'$, no ad\`ele ring isomorphism induces an
isomorphism of their id\`ele class groups.
\end{prop}
\begin{proof}
Let $D$ be the identity component of $C_F^1$, and $A$ its
profinite quotient. By duality $D$ is divisible and splits off
abstractly. The calculation with local roots of unity gives
$C_F^1[p^a]=\prod_{v<\infty}\mu_{p^a}(F_v)$,
since real roots are trivial and so is their principal intersection.
Hence $D$ has no $p$-torsion, because local roots have bounded
order at each place. Lemma~\ref{le:invert} compares $D$ and the
prime-to-$p$ part of $A$.

For $B=A_p$ put $T=B[p^\infty]$, identified with the specified
torsion. We give the relative version of the abstract classification
in \cite[Corollary 3.2]{Kie}. In $B/pB$ the closed spaces
$V_j=(B[p^j]+pB)/pB$ increase strictly infinitely often. Indeed
\[
 V_j/V_{j-1}\simeq B[p^j]/(B[p^{j-1}]+pB[p^{j+1}]),
\]
and local roots have unbounded exponents by Chebotarev.
Thus none is open. The dimension of $B/(T+pB)$ is the continuum.
For the lower bound construct a binary tree of shrinking clopen
sets, choosing two points in each preceding set with all differences
of distinct points at stage $j$ outside $V_j$. Finitely many
translates of $V_j$ have empty interior, and small clopen
neighborhoods preserve avoidance. Distinct branches give distinct
cosets. The upper bound follows from second countability.
Lifts of a basis indexed by $\Lambda$ give compatible isomorphisms
\[
 (T/p^a T)\oplus(\Z/p^a)^{(\Lambda)}
                       \longrightarrow B/p^a B .
\]
Surjectivity follows by iteration modulo $p$. For injectivity
use $p^aB\cap T=p^aT$ and remove the least power of $p$ from
a putative nontrivial relation, contradicting independence
modulo $T+pB$. Compactness and separation by finite quotients
give $B=\varprojlim B/p^aB$. Matching bases and passing to
the inverse limit extends the prescribed torsion isomorphism.

An ad\`ele ring isomorphism inducing an isomorphism of id\`ele
class groups carries the principal id\`eles of $F$ onto those
of $F'$. Adjoining zero then gives a field isomorphism.
\end{proof}

\section{Bounds for an ordered pair of fields}\label{sec:flag}
In the split case the bounds for $r(F_i)-r(F_j)$ can be
studied separately for each ordering of a Gassmann pair
$X_i,X_j$. Put $d^0=d^0_{ij}$ as in \eqref{eq:pair}.
In addition to inverse images of subspaces of $Q_i$, we
consider subspaces of $M_i$ with nonzero augmentation. This
gives an exact criterion for $E_1$. For general $E$, rational
Selmer classes contribute two possibly different terms to
the upper and lower bounds.
For $m\ge1$ consider pairs
\[
 \Delta_l^m\subset C_l\subset M_l^m,\qquad
             T_l=(C_l\cap I_l^m)/\Delta_l^m,\quad l=i,j,
\]
subject to the following conditions for all $l,h\in\{i,j\}$,
\begin{equation}\label{eq:flag}
      \cH_{lh} C_l\subset C_h,\qquad \cF_{lh}T_l\subset T_h.
\end{equation}
All maps act identically in each coordinate. Set
\[
 d^0+\sigma_{ij}=
 \max_{\substack{(C_i,C_j)\ {\mathrm{satisfying}}\ \eqref{eq:flag}\\m=1}}
       (\dim C_i-\dim C_j)
\]
so $\sigma_{ij}$ can be computed by considering pairs of
subspaces in a single copy of each permutation module.
For the rational local conditions of Section~\ref{sec:marked} put
\[
 \mathcal R=\cK\cap(W_1\oplus W_1^\perp),\qquad
 s=\dim\mathcal R,\qquad
 q:\mathcal R\longrightarrow D/(U+J),\quad (x,\xi)\longmapsto[x],
\]
\[
 s_*=\dim(J\cap W_1)+\dim\{\xi:(0,\xi)\in\mathcal R\}+\rk q .
\]
We have $s_*\le s=\dim\Sel_p(E/\Q)\le b_E$. Indeed the first
two spaces are disjoint in the kernel of $q$, and the rational
relaxed image has zero intersection with the auxiliary condition
by \eqref{eq:basic}. The strict kernel is zero as well.

\begin{thm}\label{th:dir}
Suppose $E[p]\simeq k\oplus\mu_p$ and $X_i,X_j$ are distinct
Gassmann equivalent $G$-sets. Then $\sigma_{ij}\in\{0,1\}$.
For any $G$-extension $L/\Q$ with cyclic decomposition groups,
$E(L)=E(\Q)$ and complete splitting of $p$ and the bad primes,
\begin{equation}\label{eq:dir}
 \tfrac12(r(F_i)-r(F_j))-c(F_i)+c(F_j)
        \le\min\{b_E\delta_{ij},\, b_Ed^0+s\sigma_{ij}\}.
\end{equation}
If $(0,t_p)\in\cK\cap\cTate$, where $t_p$ is the inertia
functional, the conclusions of Theorem~\ref{th:main} hold for
every admissible pair satisfying
\[
    0\le \tfrac12(r_p(B_i)-r_p(B_j))\le b_Ed^0+s_*\sigma_{ij}.
\]
The conclusions of Theorem~\ref{th:rays} also hold if
$(0,t_v)\in\cK\cap\cTate$ for every $v\in S$ with $t_v\ne0$.
Interchanging $i,j$ gives the range in the opposite direction.
\end{thm}

\subsection{Subspaces of permutation modules and the upper bound}
In maximizing the dimension difference we may replace $C_j$
by $C_j\cap I_j^m$, since maps in $\cH_{ij}$ have augmentation
zero. For $m=1$ inverse images from $Q$ give the lower bound
$d^0$, and the augmentation can add at most one dimension.
If $C_j\subset I_j^m$ and $a=\dim\varepsilon C_i$, then
\begin{equation}\label{eq:flagbd}
             \dim C_i-\dim C_j\le m d^0+a\sigma_{ij}.
\end{equation}
Indeed normalize the augmentation image to the first $a$
coordinates. Choose lifts $x^l\in C_i$ of their basis vectors
and write $x^l_\beta=A_{\beta l}[H_i]$ with group ring entries.
Complete the matrix by the remaining identity columns. It is
invertible by augmentation. Apply its inverse to both spaces.
This preserves \eqref{eq:flag} since the maps commute with the
group ring. Each chosen lift is now $[H_i]$ in a single
coordinate. Filter by the first $b$ coordinates for $1\le b\le m$.
The separate lifts show that taking the augmentation kernel
commutes with passage to the successive quotients.
The first $a$ pieces contribute at most $d^0+\sigma_{ij}$ each
and the others at most $d^0$. This proves \eqref{eq:flagbd}.
For one coordinate every integer from zero to the maximum occurs,
by composition series on $Q$ and then the possible last step.

To realize a pair with $m=1$ and $C_j\subset I_j$, first
let $y$ range over $C_l\cap I_l$ using the equations of
Lemma~\ref{le:marked}. If $C_i$ has
nonzero augmentation choose $A[H_i]\in C_i$ of augmentation
one. The group ring element $A$ is a unit. The condition
$m\in C_l$ is exactly the existence of such a $y$ with
\[
                         A^{-1}(m-y)\in M_l^{H_i}.
\]
Indeed the invariant vector is the value at $[H_i]$ of a
$k[G]$-map $M_i\to M_l$. Conversely cancel the augmentation
by the chosen vector at $i$ and take $y=m$ at $j$. If both
spaces have zero augmentation use $m=y$ modulo constants.
The resulting equations have inputs in $(h_l-1)M$, outputs
in $M^{g_i}$ and arbitrary coefficients on $m$.

To describe $C^\perp$, write the equations as
$Ay+Bm\in\bigoplus_i M^{g_i}$ with $y_l\in(h_l-1)M$.
Taking the annihilator of the kernel of the induced map to
$\bigoplus_i M/M^{g_i}$ gives
\[
 C^\perp=\{B^\dagger u:\ u_i\in(g_i-1)M,\
                              (A^\dagger u)_l\in M^{h_l}\}.
\]
Thus if $RW_1=0$, Theorem~\ref{th:equations} realizes the
condition $Rx\in C^\perp$ by imposing $Rx=B^\dagger u$ in the
full permutation module.

For the upper bound, take $\Sigma$ to consist of split places,
including $p$ and all bad places. Let $\bar W_i$ be the image of
$W_i\cap(D\otimes I_i)$ in
$D\otimes Q_i$. For each $f\in\cF_{ij}$ we have
$(1\otimes f)\bar W_i\subset\bar W_j$.
Indeed the augmentation of a cocycle representing such a
vector is everywhere unramified and hence zero. Apply $f$ to
its reduction. The obstruction to lifting to $I_j$ lies in
$H^2(\Q,\Delta_j)$ and vanishes locally. At split places take
a linear section, and at unramified places lift Frobenius.
At a ramified tame place take a generator $d$ of the cyclic
decomposition group and write inertia and Frobenius as powers
of $d$. Subtract the local coboundary with parameter $y$ on
the source. Both of its coordinates lift simultaneously by
preservation of $P_d$ applied to $[(d-1)y]$ and the two
geometric sums. Preservation of $O_g$ for the inertia generator
$g$ lifts the remaining unramified coordinate. The Brauer
injection after adjoining $\mu_p$ kills the global obstruction.
Correct the finitely many inertia discrepancies outside $\Sigma$
by rational characters ramified at the respective primes with
values in $\Delta_j$. This proves
naturality. The dual reduced image is $\bar W_i^\perp$ by
orthogonal complements.

Let $V=D\oplus D^*$, $d=\dim D$, $\cW=W_i\oplus W_i^\perp$
and $U'=\varepsilon\cW$, of dimension $u$. For $A=\cK$ or $\cTate$
let $w_A$ be the dimension of $\cW\cap(A\otimes M_i)$ and
$z_A$ its counterpart after reduction to $Q_i$. We claim
\begin{equation}\label{eq:reduce}
     w_A=z_A+d-u+2e_A,\qquad 0\le e_A\le t=\dim(A\cap U').
\end{equation}
Put $C=A\cap U'$ and let $Z_A$ denote the reduced intersection.
For $z\in Z_A$ lift to an element of $\cW$ of the form
$a+v\otimes\ind_{X_i}$, $a\in A\otimes I_i$. Pairing $v$ with
$C$ defines $\lambda(z)\in C^*$ since its ambiguity is
$A+(U')^\perp$. Put $l=\rk\lambda$. The intersection in $A\otimes I_i$
has dimension $z_A-l+d-u+t$ by counting
the diagonal kernel. For $c\in C$ choose a lift in $\cW$ and
subtract an element of $A\otimes M_i$ of the same augmentation.
Its reduction pairs with $Z_A$ by $-\lambda(-)(c)$ by isotropy.
Hence exactly for $c\in C_0=(\im\lambda)^\perp$ one may arrange
\[
        w_c=a_c+v_c\otimes\ind_{X_i}\in\cW,\quad
        a_c\in A\otimes M_i,\quad\varepsilon a_c=c ,
\]
since $Z_A^\perp=\overline{\cW}+A\otimes Q_i$.
On $C_0$ the form $\langle v_c,c'\rangle$ is well defined
by the ambiguity $\im\lambda$ on $C$, and alternating by
isotropy and $|X_i|=0$ in $k$. Its radical is the augmentation
of $\cW\cap(A\otimes M_i)$. Indeed one may remove a functional
in $\im\lambda$ by subtracting an augmentation-zero lift, then
remove $A+(U')^\perp$ by diagonal adjustments. If the form has
rank $2a$, the augmentation dimension is $t-l-2a$, proving
\eqref{eq:reduce} with $e_A=t-l-a$.

Now $U'\subset W_1\oplus W_1^\perp$ by corestriction, so
$e_{\cTate}=0$ and $e_i=e_{\cK}\le s$. Apply the proof of
Proposition~\ref{pr:upper} on $Q$ with $\cF$ and
keep the resulting submodule $T\subset P\otimes Q$ before
coordinate filtration, $P=\cK/(\cK\cap\cTate)$. It contains
the projection of the reduced Kummer intersection. By
\eqref{eq:reduce} the left side of \eqref{eq:dir} is
$\dim T_i-\dim T_j+e_i-e_j$. Lift both $T$ spaces to $P\otimes I$
by full inverse image. At $i$ adjoin the projections of $a_c$
for $e_i$ independent $c\in C_0$ with $A=\cK$. Their augmentations
are independent in $P$ since the rational auxiliary intersection
is zero. Every homomorphism of permutation modules of
augmentation zero, including an endomorphism minus its scalar
part, annihilates the diagonal by equality
of row and column sums. It sends $a_c$ to the image of $w_c$,
in the augmentation-zero Kummer intersection. Thus
\eqref{eq:flag} holds, and \eqref{eq:flagbd} and
Proposition~\ref{pr:upper} give \eqref{eq:dir}.

\subsection{Realization and the contribution of rational Selmer classes}
Use the placewise basis of Lemma~\ref{le:signed}, initially
$D=L\oplus V\oplus P\oplus Z_0$ with $L=U\cap J$,
$U=L\oplus V$, $J=L\oplus P$. In these coordinates the graph
of $\cK$ modulo $J$ has the form
$(\xi,\zeta)\mapsto(A_0\zeta,S\xi)$ on
$V^*\oplus Z_0^*$, $S=-A_0^*$. Indeed at each place each of
$V,Z_0$ has dimension at most one.
Choose $P_1=J\cap W_1$ and complete by $P_2$ modulo $L$.
Take in $\mathcal R$ a basis of the pure second vectors and
lifts of a basis of $\im q$, written $(d_l,R_l)$ with $d_l=0$
for the pure ones. Their restrictions $\xi_l=R_l|_V$ are
independent. A relation would vanish on $U+W_1=D$, then the
first coordinate would be in $J$, contradicting the choice
modulo $J+U$ or independence of the pure vectors.

Let $V_1^*$ be their span. Choose a complement $Z'_2$ of the
nonzero $S\xi_l$ in $Z_0$ and a complement $V_2^*$ with
$S V_2^*\subset Z'_2$, by subtracting the chosen vectors.
Use the dual decomposition of $V$. Lift the nonzero $S\xi_l$
by $d_l$ to give $Z_1$. Lift $Z'_2$ by adding $V_1$ components
to kill all $R_l$, giving $Z_2$. Now $R_l$ are the $V_1$
coordinates. They lift in $\cK$ with first component in $Z_1$
or zero. The new $V_2^*$ lifts into $Z_2$ modulo $J$.
Indeed its old $Z_0^*$ component kills $Z'_2$, so $A_0$ takes
it to $V_1$. Its remaining $Z_0$ component lifts to $Z_2$
up to $V_1$, and pairing with $(d_l,R_l)$ removes that discrepancy.
The same pairing shows that $Z_2^*$ lifts with zero $V_1$
component.

Let $\Sigma_0$ consist of $p$ and the primes at which we
impose ray conditions. For each nonzero inertia functional
$t_v$ with $v\in\Sigma_0$, the hypothesis
$(0,t_v)\in\cK\cap\cTate$ makes $t_v$ vanish on $J+U$ and on
the first projection of $\cK$. Include the corresponding
$\Theta_v$ in the basis of $Z_2$. Their inertia coordinates
give independence modulo $\im S$, and every $R_l$ vanishes
on them. Adding the dual $t_v$ terms to the lifts preserves
the first component. Prescribe the following images in the
constant component independently in each coordinate.
\[
\begin{array}{@{}lccccccc@{}}
 \toprule
 \text{Coordinate}& L&V_1&V_2&P_1&P_2&Z_1&Z_2\\
 \midrule
 \text{Image in } W & I & C^\perp & T & C & T & M & I\\
 \bottomrule
\end{array}
\]
Here $T$ is the inverse image of an $\cF$-submodule of $Q$
and $C$ is a pair satisfying \eqref{eq:flag} with $m=1$.
Replace the last $I$ by $M$ in the coordinates $\Theta_v$ for
$v\in\Sigma_0$. Augmentations on $P_1,Z_1$ and these coordinates
lie in $W_1$, so $\varepsilon x\in W_1$ forces zero augmentation
on $L$. Use the dual equations for $V_1$, Lemma~\ref{le:marked}
for $V_2,P_2$ and the equations for $C$ on $P_1$. Their
coefficients on $x$ annihilate $\Theta_v$ for $v\in\Sigma_0$,
including $\Theta_p$. Impose zero augmentation on the other
coordinates of $Z_2$. Theorem~\ref{th:equations} and
Section~\ref{sec:rays} give the required images.

In the intersection with $\cTate\otimes M$ the kernel of
projection onto the second component uses $L,V_1,V_2$ and
the image uses $P_1,P_2,Z_2$. For $\cK\otimes M$ the kernel
uses $L,P_1,P_2$ and the image uses $V_1,V_2,Z_2$. The images
are the full spaces allowed by the orthogonal complements
in the table. Lift $V_1^*$ using $Z_1\otimes M$ or zero,
and $V_2^*$ using $Z_2\otimes I$. For the remaining $Z_2^*$
coordinates only diagonal coefficients occur and the lifts
have zero $V_1$ component. Half the difference of intersection
dimensions is, up to a constant independent of the field,
\[
                \sum_{V_1,P_1}\dim C+
                 \sum_{P_2}\dim T-\sum_{V_2}\dim T .
\]
There are $s_*$ terms of the first kind and $b_E-s_*$ of the
others. Their intervals give the stated sufficient bound. This proves
Theorem~\ref{th:dir}. Under its inertia
hypothesis the two bounds agree if $s_*=s$ or $\sigma_{ij}=0$.
The difference $s-s_*$ measures the dimension of
$\ker q$ modulo the sum of its two coordinate subspaces.
A vector $(d,\xi)\in\mathcal R$ with $d\in J+U$ and
$(d,0)\notin\mathcal R$ represents a nonzero class in this
quotient and contributes no dimension to $Z_1$. It remains open whether
any Gassmann pair
has $\sigma_{ij}=1$.

For arbitrary inertia at $p$ take $I$ throughout $Z_2$ and
compare ordinary class groups. The attainable values of
$(r(F_i)-r(F_j))/2$ include every integer from zero to
\[
 b_Ed^0+(s_*-\varepsilon)\sigma_{ij}
            -\big(d^0-\min(d^+_{ij},d^+_{ji})\big),
\]
where $\varepsilon=1$ if the $P_2$ component of
$\Theta_p$ vanishes and its $P_1$ component is nonzero, and
$\varepsilon=0$ otherwise. Indeed if the $P_2$ component is
nonzero, add a $P_1$ vector to a basis vector of $P_2$ to
remove the $P_1$ component. The lifts modulo $J$ are unchanged. Choose
bases so that at most one coordinate in $P_1,P_2$
together and one in $V_2$ are nonzero on $\Theta_p$.
Use the inverse images from $Q/S$ for these exceptions.
The dual equations on $V_1$ still apply, and the
equations on $Z_2$ already have augmentation zero. An exceptional
coordinate in $P_1$ reduces the bound by
$\sigma_{ij}$. By \eqref{eq:loss} the combined reduction from
passing to $Q/S$ for the two signs is at most
$d^0-\min(d^+_{ij},d^+_{ji})$.

We return to the upper bound. A restriction on the maximizing
subspaces of $Q_i$ sometimes removes the discrepancy between
$s$ and $s_*$.
Use the original placewise decomposition $L,V,P,Z_0$ above and
put $h=\rk S$. Define
\[
 K_i'=\{[x]\in Q_i:\langle x,m\rangle=0
                     \text{ for every }m\in M_i^{H_i}\cap I_i\}.
\]
Let $T_{\min}$ be the smallest source attaining $d^0_{ij}$ in $Q_i$.
It exists by the sum and intersection argument of
Lemma~\ref{le:fibre}. It is $G$-stable, since translations
commute with all the maps.

\begin{prop}\label{pr:mixed}
In \eqref{eq:dir} one may replace $s$ by $s_*$ if
\begin{equation}\label{eq:min}
 T_{\min}\not\subset K_i'+\sum_{\ell=1}^h b_\ell Q_i
           \qquad\text{for every } b_1,\ldots,b_h\in\mathfrak a_G .
\end{equation}
In particular $d^+_{ji}<d^0$ suffices.
\end{prop}
\begin{proof}
It suffices to treat $\sigma_{ij}=1$. Write $X=Q_i$,
$W=\bar W_i$ and use a subscript $X$ for tensoring with $X$.
The graph of $\cK$ defines an alternating form $\beta$ on
$Y=(W+J_X)^\perp\subset(V^*\oplus Z_0^*)_X$.
The second projection of the reduced Kummer intersection is
its radical, since the first component must lie in $W+J_X$.
The kernel of this projection is $W\cap J_X$. The corresponding auxiliary
form is zero. Hence
\[
 \frac{z_{\cK}-z_{\cTate}}2
   =\dim(W\cap J_X)-\dim(W\cap U_X)
       +\tfrac12(\dim U-\dim J)\dim X-\tfrac12\rk\beta .
\]
The submodule $Y_0=Y\cap (Z_0^*)_X$ is isotropic. Adjoin the
radical, then use Lemma~\ref{le:lag} on the orthogonal quotient
for $\cF$, whose simple modules were determined in
Section~\ref{sec:marked}. This gives compatible maximal isotropic
spaces $Y_1$ containing $Y_0$ and the radical. Set
\[
 \mathscr A_i=\pr_{P_X}(W\cap(J+U)_X),\qquad
 \mathscr B_i=\pr_{(V^*)_X}Y_1 .
\]
The annihilator of $\pr_{(V^*)_X}Y$ is the projection of
$W\cap(J+U)_X$ to $V_X$. Passing from $Y$ to $Y_1$ decreases
the image dimension by $\rk\beta/2$ because both contain $Y_0$.
Subtracting the dimensions for $i$ and $j$ and using \eqref{eq:reduce},
we obtain for the left side of \eqref{eq:dir}
\[
       \dim \mathscr A_i-\dim \mathscr A_j+\dim \mathscr B_i-\dim \mathscr B_j+e_i-e_j .
\]

Choose an $e_i$-dimensional subspace of $C_0$ from the proof
of \eqref{eq:reduce}. Intersect with $\ker q$ and quotient
by the intersection with the sum of the two pure subspaces
in $\mathcal R$. This leaves at least
$a=\max(0,e_i-s_*)$ independent directions. Choose representatives
$c_\alpha=(d_\alpha,\xi_\alpha)$. Their projections $d_{\alpha,V}$
are independent, since a combination with zero projection
has first component in $J\cap W_1$ and hence is a sum of pure
vectors. Make these projections the first $a$ basis vectors
of $V$. Let $x_\alpha$ be the first component of $a_{c_\alpha}$
in the proof of \eqref{eq:reduce}. For every augmentation-zero
permutation endomorphism $r$ one has $[r x_\alpha]\in W$ since
$r$ kills the diagonal error. Thus for $(\xi,\zeta)\in Y_1$
\[
      (\xi,r x_{\alpha,V})+(\zeta,r x_{\alpha,Z_0})=0 .
\]
The last component of $x_\alpha$ lies in $(\im S)\otimes I_i$
because $q(c_\alpha)=0$.

Write each entry of $x_{\alpha,V}$ as a group ring multiple
of $[H_i]$. Complete these columns to an invertible matrix as
in \eqref{eq:flagbd}. Apply its adjoint to both $\mathscr B_i$ and $\mathscr B_j$.
Moving the coefficients in the last display to the other side
of the pairing shows that coordinate $\alpha$ at $i$ now lies in
$K_i'+\sum_{\ell=1}^h b_{\alpha\ell}Q_i$ for some
$b_{\alpha\ell}\in\mathfrak a_G$. Indeed $r[H_i]$ ranges over
exactly $M_i^{H_i}\cap I_i$ as $r$ varies at the fixed
base point $[H_i]$.
In the coordinate filtration each of the first $a$ pieces of
$\mathscr B$ therefore contributes at most $d^0-1$ by \eqref{eq:min}.
The remaining pieces of $\mathscr A,\mathscr B$ contribute at most $d^0$ each.
There are $\dim P+\dim V=b_E$ pieces in all, and
$e_i-a\le s_*$. This proves the bound.

Finally $K_i'\subset S_i^\perp=\mathfrak a_G Q_i$ because
the character representatives of $S_i$ are fixed by $H_i$.
The maximum in \eqref{eq:pair} over $T\subset S_i^\perp$
equals $d^+_{ji}$
by transposition on the duals of $Q/S$. This proves the
last assertion.
\end{proof}

For $E_1$ the local inertia hypothesis of Theorem~\ref{th:dir}
fails. The functional $R'$ of Section~\ref{sec:rays} gives the
exact range directly.
\begin{cor}\label{co:e1}
Let $E=E_1$ and let $H_i,H_j$ be a nonconjugate Gassmann
pair in a finite $3$-group. An admissible pair $(B_i,B_j)$
is realizable with prescribed splitting and cyclic decomposition
groups if and only if
\[
        -d^0-\sigma_{ji}\ \le\
        \tfrac12(r_3(B_i)-r_3(B_j))\ \le\ d^0+\sigma_{ij}.
\]
The conclusions of Theorem~\ref{th:rays} on ray class groups
and id\`ele class groups also hold.
\end{cor}
\begin{proof}
Here $b_E=s=1$, so \eqref{eq:dir} gives necessity. For sufficiency
use the functional $R'$ of Section~\ref{sec:rays}, imposing
$R'x\in C^\perp$ by the dual equations with zero coefficient on the
local coordinates in the row conditions.
After restoring the unramified conditions away from three the
image at $3$ is
$\Theta_3\otimes M\oplus U_3\otimes C^\perp$.
Indeed the other inertia coordinates at $\Sigma$ vanish and the
remaining unramified values can be chosen with the required rational
augmentation.
The alternating form on this space has rank $2\dim C^\perp$
since the two lines pair nontrivially. The $3$-ranks of the ray class groups agree, so
Proposition~\ref{pr:nine} gives precisely the difference of the
dimensions of $C$.
\end{proof}

\section{Isometries of logarithmic unit lattices}\label{sec:unit}

For a totally real field $F$, equip the logarithmic unit
lattice with the Euclidean metric induced by the embedding
into $\mathbb R^{[F:\Q]}$. Its image is
\[
       \{(\log|\tau(u)|)_{\tau:F\hookrightarrow\mathbb R}:
                            u\in\OO_F^\times\}.
\]

\begin{thm}\label{th:units}
Fix a subfamily of a Gassmann class with $[K:H]=p^2$
and at least two members in the class. Every admissible
family $(B_X)$ satisfying the bound of Theorem~\ref{th:sharp}
in the split case can be realized with prescribed splitting
and isometric logarithmic unit lattices. The conclusions
of Theorem~\ref{th:rays} hold simultaneously for $\lambda=0$ or for equal
prescribed $p$-ranks in the split case.
They also hold throughout the range of Theorem~\ref{th:wild}.
\end{thm}

Let $J$ be the current $H$-field, $J_0=J^Z$,
$\cU_J=\OO_J^\times\otimes\Zp$, $\mathscr R=\Zp[H]/(\nu)$.
As in Section~\ref{sec:count}, the minus part is $\ker\nu$. Use inverse
right translations on the regular set as the arithmetic
left action. They commute with the graph matrices and correspond
by Shapiro to field automorphisms.

\begin{lem}\label{le:lattice}
For any fixed $H$-lattice $M$ rationally isomorphic to
$\Qp\otimes\mathscr R$ one can arrange
\[
                         \cU_J=\cU_{J_0}\oplus\ker\nu,
                   \qquad \ker\nu\simeq M .
\]
\end{lem}
\begin{proof}
Write $D_X^0$ for the square matrix $D_X$ of
Section~\ref{sec:count}, pairing the input at $\circ$ with
the output at $*$. The output at $\circ$ remains available. Use the zero row and
$d$ further coordinates with inertia generator $z$ to form
a rectangular block
\[
         \mathscr J_X:W_z(X)^d\longrightarrow W_z(X)^{d+1}.
\]
We construct $\mathscr J_X$ so that it is injective
over $\Qp$ and $\ker\mathscr J_H^\vee\simeq M$ integrally
on the regular set. Embed $M$ as a saturated submodule of
a sum of copies of $w\Zp[H]$ by
$m\mapsto\sum_h h\otimes h^{-1}m$. Its image is there because
$\nu M=0$, and the identity coefficient is a left inverse.
Both $W_z(H)$ and its integral dual are isomorphic to $\mathscr R$
by the standard pairing and the difference map. Add empty
coordinates if necessary. By semisimplicity take a rational
surjection from $d+1$ dual copies to $d$ with that kernel and
clear denominators. These maps commuting with right translation
are matrices of left multiplications. Transpose and include the input
factor $a(z)$ and the allowed factor $p^{B_0}w^3$,
which preserve the transpose kernel since they act centrally
and are rationally invertible on this part. Implement on the
constant component with its multiplicative adjoint. Rational
injectivity descends by taking invariants. The extra kernel
length in \eqref{eq:cx} is that of this rectangular block.
All its finite Smith exponents on the finitely many sets can
be bounded before choosing precision.

The dual condition on $\mu_{p^j}[H]$ is the unit condition at
every finite place by reciprocity. At the places in $\Sigma$ the dual
inertia inputs vanish. At tame places the integral dual of
$W_g$ is the difference image. The bilinear form is
\[
         \sum_l\left\langle a(g_l)x'_l,\
                \sum_i F_{li}a(g_i)x_i-R_la(g_l)x_l\right\rangle .
\]
Here $R_l$ is invariant under inversion. Thus the dual maps are the
transposes on the integral dual lattices, with the output at
$*$ omitted on the dual side. Complex conjugation acts by
$-1$, so the normalization eliminates all global coboundaries.
For each orbit at a prime indexed by $C$ the $p$ choices in
\eqref{eq:schur} have the same image after one reduction,
and the particular solution commutes with reduction.
Consequently the reduction image from high precision is computed
on the transposes of $D_H^0$ and $\mathscr J_H$.

In the unit Kummer sequence
\[
 0\to\cU_J/p^j\to
 \{x\in J^\times/J^{\times p^j}:\operatorname{div}(x)
                         \in p^j\operatorname{Div}J\}
 \to\Cl(J)[p^j]\to0
\]
the transition from $m$ to $j$ on the right is $p^{m-j}$.
Thus the image is precisely $\cU_J/p^j$ once $m-j$ exceeds
the class exponent bound. For the square block write
$k_l^0(X)=\ell\ker(D_X^0\bmod p^l)$. By \eqref{eq:cx} the
contribution to the class group calculation, up to a term
independent of $l$ from the auxiliary primes, is
\[
                   k_l^0(X)-l(|Y|-1).
\]
This expression stabilizes by \eqref{eq:stop} and the exponent
bound over the parent. The kernel length
of $\mathscr J_X\bmod p^l$ stabilizes once $l$ exceeds its
finite Smith exponents.

If $C$ bounds the denominators of the inverse of $D_H^0$ on
the minus lattices, $C+1$ bounds those of its dual inverse by extending
with the projector $1-\nu/p$
and transposing. For a transpose solution modulo $p^m$ its
$z-1$ multiple thus vanishes modulo $p^{m-C-1}$. Take
$j\ge v_p(|H|)+2$ and $m-j$ larger than all these bounds.
By Smith normal form the rectangular transpose contributes exactly
$M/p^jM$. Hence $\cU_J/p^j$ is the sum of a summand with trivial $Z$-action
and $M/p^jM$. In particular $\nu$ acts by zero modulo $p$,
so $\nu/p$ is an integral projector on $\cU_J$, with image
$\cU_{J_0}$. Applying its complement modulo $p^{j-1}$ identifies
the complementary summand with $M/p^{j-1}M$. Lift this isomorphism linearly
and average over $H$. The error is divisible by
$p^{j-1-v_p(|H|)}$, giving an integral equivariant isomorphism.
\end{proof}

We apply the lemma with a lattice on which suitable unitary
elements of the rational group algebra act integrally.
Choose a last central kernel $Z$ in $K\cap Z(G)$, in $[K,K]$
in the nonnormal case. Conjugate the stabilizers so $H_iZ=B$
is common. In the normal case this follows by matching the lines
in $z^\perp$ as in Section~\ref{sec:sharp}. In the nonnormal
case $Z$ acts freely and $H_iZ=B_{H_i}$, whose orbit is common.
If the original action has a kernel perform this step in the
faithful quotient and then lift the remaining central series.
The fields under comparison are already fixed at this step.

Put $R=\Z[1/p]$, $e_A=|A|^{-1}\sum_{a\in A}a$ and
$e^+=e_Z$, $e^-=1-e_Z$. We construct elements
\[
              u\in R[G],\qquad u^*u=1,\quad
                 ue_{H_i}u^{-1}=e_{H_j},\quad ue^+=e^+,
\]
preserving the same lattice $M$ in the rational minus part.
In the normal case use the rational primitive idempotents $f$
of the abelian $K$, which are self-adjoint, permuted by $G$
and in $R[K]$ by character sums. Each $e_{H_i}$ is a sum of
these. The sums $\sum_g ge_{H_i}g^{-1}$ agree by equivalence,
so within each orbit the numbers selected agree. Match them by
a permutation and choose $g_f$ conjugating each block to its
match. On the positive part use the identity since
$e_{H_i}e^+=e_B$. Then $u=\sum_f g_f f$ works with
$M=\bigoplus_f f\mathscr R$, omitting zero images.

In the nonnormal case take $C$ running through the common orbit
of cores. Use the orthogonal idempotents
\[
                f_C=e_C e^-,\qquad f_*=e^--\sum_C f_C .
\]
Indeed $CC'/C$ for different cores is nontrivial normal in the
Heisenberg quotient, so contains its centre and $CC'$ contains
$Z$. The $f_C$ component on $K$ is the minus part of
$P=K/C$. With the distinguished central generator the shift
and diagonal matrices on the basis indexed by $k$ identify
\[
                          R[P]e^-=M_p(R[\zeta_p])
\]
with conjugate transpose involution. Diagonal Fourier projectors
and shifts give all matrix units and the ranks agree.
The unitary normalizer $\mathscr T_P$ of this copy of $P$ is
finite and induces every automorphism fixing $z$. To see this,
inner automorphisms supply the central shifts. On $P/Z$ the
elementary shear is implemented by a diagonal quadratic phase
$\zeta_p^{t(t-1)/2}$, up to a central shift. The Fourier matrix
$(\zeta_p^{ab})_{a,b}$ divided by $\sum_t\zeta_p^{t^2}$ interchanges
the generators up to inversion. The denominator has norm $p$
under complex conjugation, by summing over $t-s,t+s$.
These operations generate $\mathrm{SL}_2(k)$. The kernel consists
of scalar unitary $p$-units. Their valuation at the unique prime
over $p$ is zero and all conjugates have modulus one, hence they
are roots of unity. In particular this normalizer moves any
noncentral line to any other.

Use the lattice
\[
 M=f_*\mathscr R\ \oplus\
       \bigoplus_C\ \sum_{v\in\mathscr T_{K/C}}v f_C\mathscr R .
\]
Conjugation transports the distinguished quotients and their
normalizers, giving $G$-stability. On the minus part $e_{H_i}$
is supported on $f_{C_{H_i}}$. Permute the blocks by conjugating
group elements, then use a normalizer on the target block to
match the lines. This gives the desired $u$, acting identically
on $f_*$ and the positive part.

Apply Lemma~\ref{le:lattice}. Rationalizing an $H$-lattice
isomorphism commutes with the full group algebra, so $u$ and
its inverse preserve the completed unit lattice at $p$.
They are integral everywhere else. Hence they preserve the integral
lattice modulo signs. Its invariants are the units of
the fixed field modulo signs, since odd-order groups have no
nontrivial sign characters. Group inversion is adjoint in the
Euclidean logarithmic embedding. Repetition of each coordinate
$|H_i|$ times gives the same scaling for both fields. The resulting isometry
fixes the logarithms of the units of the common subfield.

The isometry holds after the preliminary stabilization of the
rectangular block. The covolume of each unit lattice equals
the regulator times the square root of the field degree, so
the regulators agree. The zeta functions, signatures and roots
of unity also agree. The analytic class number formula therefore
gives equality of class numbers. By the prime-to-$p$ comparison,
the total stabilized lengths at $p$ agree in the prescribed
family. For smaller $j$ we include the differences of the
rectangular kernel lengths in the target differences of
Section~\ref{sec:change}. This block has fixed size and vanishes
modulo $p$. For $p=3$ repeat the comparison after applying
the inverse bound a second time.

To retain the ray class group isomorphisms after replacing the
zero row by the rectangular block, we modify the column for
inertia at $p$.
Extend the inclusion
$M\hookrightarrow\Qp\otimes\mathscr R$ rationally from
$\ker\mathscr J_H^\vee$ to the whole dual target.
Multiply by $p^a$ to make the extension integral, transpose and
multiply by $w^3$ to give a column $B'$ from $W_z$. Use $p^R B'$
on the projection of the $p$-inertia input to $W_z$ in place
of the row $\circ$ in Section~\ref{sec:rays}.
The completed matrix on the minus lattices is rationally invertible. In
integral bases write
\[
            \mathscr J_X=\binom{S_0}0,\qquad B'_X=\binom{B_1}{B_2}
\]
where $S_0$ is square and in Smith normal form. Choose $R$ larger than
all its exponents. Eliminate the upper block by the integral change
$-S_0^{-1}p^R B_1$ on the projected input. The additional block in the
ray class group
calculation is therefore $p^RB_2$.

The transpose of $B_2$ is the inclusion
\begin{equation}\label{eq:embedding}
                p^a(w^*)^3:M^{H_i}\longrightarrow\mathscr R^{H_i}.
\end{equation}
Indeed fibre sums identify the lattices and their duals with
invariants on the regular set. For the quotient by $\nu$ use
$H^1(H_i,\Zp[G/Z])=0$ by Shapiro, and for the dual use the
sum-zero lattice. Both pairings scale by $|H_i|$. Taking the
transpose kernel commutes with invariants.

In the normal case work on one right coset of $K$. Projection
to $K/H_i$ identifies the target with
$|H_i|\Zp[K/H_i]/(\nu)$ by coset sums. The source becomes the
sum of its projections by the rational primitive idempotents,
without the factor $|H_i|$, since precisely the characters
trivial on $H_i$ survive. The pairs $(K/H_i,z)$ are elementary
abelian groups of rank two with a distinguished nonzero vector. Choose
isomorphisms inducing
the identity on $K/B$. In the nonnormal case projection to
$P=K/C_{H_i}$ identifies the target with
$|C_{H_i}|\mathscr R_P^{H_i/C_{H_i}}$ and the source with
$(\sum_{v\in\mathscr T_P} v\mathscr R_P)^{H_i/C_{H_i}}$,
where $\mathscr R_P=\Zp[P]/(\nu)$. Only the indicated idempotent
contributes to the invariants. Choose a common generator modulo
$B$, and normalize a generator on each line to give commutator
$z$ with it. These presentations identify the two embeddings,
preserving $K/B$ and $z$. Apply on all right cosets, inverting
to change coset conventions. Thus a fibre bijection over $G/B$
identifies the images in \eqref{eq:embedding}, as sublattices.

Choose a fixed $C'$ bounding the inverse denominators for the
completed minus maps apart from $p^R$, also allowing the extra
$w$ from the minus input. Use precision $R+C'+2$ for the
column for $\Theta_p$ and increase the earlier gaps accordingly.
Through this precision the same elimination as for \eqref{eq:leop}
applies. At higher levels the valuation of the determinant on the
minus part exceeds the stabilized contribution of the ordinary
rectangular block by
\[
 \ell\ker\big(p^RB_2:W_z\otimes(\Qp/\Zp)\to W_z\otimes(\Qp/\Zp)\big)
      + |Y|.
\]
The term $|Y|$ comes from the image $wW_z$ of the minus
input, which has index $p^{|Y|}$ in $W_z$. These terms
agree by \eqref{eq:embedding}. The stabilization, splitting and duality
arguments of Section~\ref{sec:rays} prove Theorem~\ref{th:units}.

\section{Extension and norm on class groups}\label{sec:arrows}
For the extension $F_X/F_Y$ attached to $X\to Y=X/Z$, the
maps to be compared are
\[
     \Cl(F_Y)\xrightarrow{\ \mathrm{extension}\ }\Cl(F_X)
                      \xrightarrow{\ \mathrm{norm}\ }\Cl(F_Y).
\]
On character groups, extension induces the projection $\pi$
and norm induces the fibre sum $\iota$. In the split case
we assume that the prescribed $p$-ranks agree within each
Gassmann class.

\begin{thm}\label{th:arrows}
Fix a series $1=N_0<\cdots<N_s=G$ with each $N_{i+1}/N_i$
central of order $p$ in $G/N_i$. Under the rank hypothesis of
Theorem~\ref{th:main}, we can impose the conclusions of
Theorem~\ref{th:rays} and choose isomorphisms of the class
groups along the chains $L^{HN_i}$ commuting with extension
and norm, including for the indicated ray class groups.
From any level at which two chains agree, the isomorphisms
on the common fields may be taken to be the identity.

For a family as in Theorem~\ref{th:sharp} satisfying the same
rank hypothesis, we may use the representatives and series
of Section~\ref{sec:unit}. We then obtain the isometries there
together with compatibility under extension and norm for the
common subfield $L^B$.
\end{thm}

\subsection{The two maps on ordinary class groups}
At a step where $Z$ acts freely put
$A=\Cl(F_Y)_p^\vee$ and $T=\Cl(F_X)_p^\vee$.
Here $\vee$ denotes Pontryagin duality. The two arrows are
$\pi:T\to A$ and $\iota:A\to T$, with $\pi\iota=p$.
The dual of the norm is injective since the primes above $*$
are totally ramified in $F_X/F_Y$, which has degree $p$.
For $p\ge5$ we construct the diagram with the following two
properties. At $p=3$ we first split off the explicit summands
in \eqref{eq:protected} and impose these properties on the
complement.
\begin{equation}\label{eq:arrows}
 \pi(T[p^j])\subset A[p^{j-1}],\qquad
   \forall y\in A,\ |y|=p^a,\quad
   \exists x\in T[p^{a+1}],\quad \pi x=y,\quad px=\iota y.
\end{equation}
These conditions determine the diagram up to isomorphism
from the isomorphism types of $A$ and $T$. Write
$A=\bigoplus_i\langle y_i\rangle$ and choose $x_i$ as in
\eqref{eq:arrows}. Applying $\pi$ to a relation among the $x_i$
and then using the injectivity of $\iota$ shows that they
generate a direct sum $A^+=\bigoplus_i\langle x_i\rangle$,
with $|x_i|=p|y_i|$. The first condition in \eqref{eq:arrows}
lifts $\pi$ to a map $T\to A^+$ on each cyclic summand of $T$.
Its restriction to $A^+$ is the identity modulo $p$ and hence
an automorphism. Composing with its inverse gives a retraction
with kernel contained in $\ker\pi$. Since $\iota y_i=px_i$
and cancellation determines the complement, every isomorphism
on $A$ extends to the diagram.

For each step and each finite place of $\Sigma$ choose a column
$\eta$ as in Section~\ref{sec:mark}. Give its reserved coordinate
inertia generator $z$ at that step and trivial inertia earlier.
Retain the columns for the current and subsequent steps.
Reserve additional inertia coordinates for generators of all
point stabilizers in $P$. Lift each $\Theta_v$ to the required
precision. Here we prescribe its values at $\Sigma$ modulo $p$
directly. They are the rational columns $\Theta_v$ in the
regular module, up to a common translation at each place.
Indeed the discrepancy upon lifting lies in $U\otimes wk[H]$.
The matrix of unramified outputs of the current $\eta$ columns
is invertible by augmentation. Their right multiples by elements
of $(w)$ correct the discrepancy, and the exceptional inputs
of these multiples lie in the image of $a(z)$. Lift the input
parameters and correct the tame errors in $p(w)$ on the
$\Theta_v$ columns as in Section~\ref{sec:rays}. For
$\lambda=0$ use the first variation described there.

Suppose first that $p\ge5$. For every old tame input $i$ with
$\bar g_i\ne1$ in $P$, choose a new coordinate $q_i$ with
inertia generator $z$ and $s_C=0$. Remove the term divisible
by $p^{B_0}$ in its constant diagonal entry. On the constant
component put
\begin{equation}\label{eq:aux}
 u_{q_i}=w^3(t_i-\sum_\beta A_{i\beta}t_{\ell_\beta}
                        -\sum_v B_{iv}t_{\Sigma,v}),\qquad
                 u_i\ \text{increased by }w^3t_{q_i}.
\end{equation}
The $\ell_\beta$ are the coordinates reserved for $\eta$.
Use the invertible matrix on these coordinates to choose $A$
so that the expression in parentheses vanishes on the $\eta$
columns modulo $p$. Then choose $B$ so that it vanishes on
the $\Theta_v$ columns modulo $p^{h_v}$. Their inputs at $q_i$
are zero by the block decomposition. The number of new
coordinates depends only on the earlier choices. Reserve them
before counting the remaining copies at this step. Lift with
the positive idempotent and its adjoint, then impose the inverse
bounds, correcting the $\Theta_v$ columns. Perform the changes
confined to the elliptic component afterwards, using other
coordinates with inertia generator $z$.

Modulo $p$ the unramified condition in row $q_i$ says that
$w^4$ annihilates the expression in parentheses in \eqref{eq:aux}.
On a free orbit $\ker w^4\subset wM_X$. The inertia coordinates
at $\Sigma$ vanish, and the inputs at $\ell_\beta$ already lie
in $wM_X$. Thus all projected inputs vanish modulo $p$, giving
the first assertion of \eqref{eq:arrows}. For $y$ of order $p^a$
lift its input parameters over $P$ modulo $p^{a+1}$ and take
their fibre sums. An error on an old row has the form
$p^a\iota b_i$ modulo the invariant lattice. For $\bar g_i=1$
it vanishes in that quotient. Otherwise set
\[
             t_{q_i}=-p^a w^{p-4}\widetilde b_i,
                   \qquad\pi\widetilde b_i=b_i .
\]
This input lies in the image of $w$ modulo $p^{a+1}$ and
cancels the error since $w^{p-1}=\nu\bmod p$. The new rows
annihilate the original fibre sums. The subsequent changes
divisible by $p^{B_0}$ annihilate both the sums and the
corrections. Use the particular solution of \eqref{eq:schur}
at the primes indexed by $C$. Projection gives the coefficient
inclusion $y\mapsto py$ and reduction gives $\iota y$,
proving \eqref{eq:arrows}.

\subsection{Compatibility of extension and norm at \texorpdfstring{$p=3$}{p = 3}}
At $p=3$ we have $w^3=0\bmod3$. The rows of
\eqref{eq:aux} therefore impose no condition modulo three. We use the
coefficient of $w$ subject to \eqref{eq:affine}. At this precision the
elliptic calculation also uses inertia generators of the
prescribed subgroups. We isolate direct summands on the
constant component before varying the elliptic component.
Put $B=B_0+a_G$ and for $d=|g|$ set
\[
 A_g^\#=\frac{g^{1/2}}d\sum_{j=0}^{d-1}
                       (j-(d-1)/2)g^j,\qquad f_C=p^B A_g^\# .
\]
Replace the term divisible by $p^{B_0}$ in the constant
diagonal entry by $f_C$, make the adjoint change in the dual
component and retain the elliptic diagonal entry. The element
$f_C$ belongs to $p^{B_0}\Zp[H]$, has zero augmentation and
commutes with passage to quotients, since
$a(g)A_g^\#=1-\sum g^j/d$. The resulting map on $W_g$ is
$p^B$ times the identity. Include $B$ in the initial bounds.
Over $\Z/p^B$ the diagram of $\pi$ and $\iota$ has the form
\begin{equation}\label{eq:protected}
 T=A\oplus A\oplus U',\qquad
          \pi(x,y,u)=x,\qquad \iota x=(px,x,0).
\end{equation}
Indeed split the surjection $\pi$ on these free modules.
The other component of $\iota$ is injective modulo $p$ by
Lemma~\ref{le:count}, so its columns extend to a basis. The
ranks are given by the cycle types, so the diagram extends
any specified isomorphism on $A$.

On the coordinates for generators used in the elliptic
calculation we need both $s_C=0$ and $s_E=0\bmod3^{\lambda+1}$.
If $b\ge\lambda+1$ the first implies the second. Otherwise
$b=\lambda$. Among a finite set of candidate primes prescribe
the off-diagonal entries $(3^b I,0,0)$ within each group and
zero between groups. Use the individual cocycles $\gamma_v$ in the proof of
Lemma~\ref{le:reserve}. Products of conjugates and
powers of inertia at an earlier prime give any joint value on
its own cocycle since the image spans the order. They give zero
on the others and on data unramified there. Use their product
as the next Frobenius. Reciprocity gives the transposed entries.
After normalizing $s_C=0$ take enough primes to obtain two
identical diagonal entries. Write $s_E=3^b u$. If $u$ is nonzero
modulo three, use the sum and difference basis. After dividing
by the unit norms the two elliptic entries are $3^b(u\pm1)$,
one of which vanishes modulo $3^{\lambda+1}$. Use this change
of basis for pairs with identical inertia data throughout the
tower.

At each step split off the chosen copies by Lemma~\ref{le:copies}.
Impose vanishing on the column at $*$ of the full graph
modulo $(p,w)$, on the chosen inputs at the required precisions
and on the coboundary inputs over $P$ at full precision.
After omitting the input at $*$ the remaining coboundaries
are fibre sums of the latter. This gives a direct summand
of the character group, since the resulting block has zero
coordinates at $\Sigma$ and the particular solution
of \eqref{eq:schur} commutes with both maps. The extra terms
$\xi$ belong to the complement. For families needed later,
choose subspaces inside the previous nondegenerate multiplicity
space, using the same subspace for each entry of a repeated
block. At each step a bounded number of copies pass permanently
to the complement.

We now impose \eqref{eq:arrows} on the complement. Let $J$
index the old inputs with $\bar g_i\ne1$. In the constant
simple quotient of $U_0$ for the joint representation, take
a $k$-basis of the relations $\sum_{i\in J}L_i t_i=0$ over
$k[P]$ among the input generators. For each relation add the following
term to new rows with inertia generator $z$
\[
         w\left(\sum_i\widetilde L_i t_i-
           \sum_\beta A_\beta t_{\ell_\beta}
                              -\sum_v B_v t_{\Sigma,v}\right).
\]
Choose the subtractions as in \eqref{eq:aux}. For each $i\in J$
also choose a separate family of coordinates with inertia
generator $z$ and a column adding $wt_q$ to $u_i$. Remove
the diagonal terms divisible by $p^{B_0}$.

To apply Proposition~\ref{pr:interpolation}, lift the tensor factor
given by the relation to $Y'_*$ by right exactness. The inertia
at $\ell_\beta$ projects trivially to $P$. The coefficients $B_v$
have augmentation zero modulo $p$ since the tame inertia of
$\Theta_v$ vanishes after augmentation. For a constant cocycle
through $\Delta_m\times P$ the values at $\Sigma$ are
$P$-invariant. Thus the subtractions still give an element of
$Y'_*$. Each tame output also has a dual factor in $Y'_*$ as
in Section~\ref{sec:rays}.
Use $2|Q_2|^2+1$ copies for each change and a nonzero scalar
combination satisfying the first homogeneous conditions. One
coefficient is a unit and may be divided out when using a column.
Every second-order correction of the specified constant entries
has a factor in $Y'_*$ and projects to zero in $Q_2$, including
the contribution of the section $s$. This realizes the stated
entries and their adjoints. The later corrections divisible
by $p^{B_0}$ preserve them modulo three.

For a solution unramified at the tame primes modulo three,
every projected relation vanishes since $\ker w^2=wM_X$.
Thus the projected tame inputs come from a cocycle through
$P$. Indeed normalized constant cocycles through the product
are sums of $P$-cocycles and homomorphisms from $\Delta_m$ to
the $P$-invariants. The latter give zero tame inputs and the
former zero inputs at $\Sigma$. The remaining tame generators
span the summand representing $P$-cocycles since all excluded
generators project to zero. The relations therefore define a
module map from this summand to $M_Y$. Uniqueness of the
cocycle with these inputs over $P$ identifies it with the
projected cocycle. By Shapiro's lemma it is a coboundary.
Indeed each generator of the point stabilizer of $Y$ occurs
as an inertia generator at a prime where the class is locally
a coboundary. This proves the first assertion of
\eqref{eq:arrows} on the complement. For the second assertion lift
from precision $a$ to $a+1$ as before, correcting errors
with $t_q=-3^aw\widetilde b_i$ after normalizing the unit
coefficient. The relation rows annihilate fibre sums and
the correcting columns are separate.

We next make $c_1(X)$ constant on each class while preserving
the maps $\pi$ and $\iota$. Before interpolating the
first coefficient take the full constant graph $F_P$ over
$P$ modulo three, including the new input at $*$. Omit inputs
at $\Sigma$ and unused auxiliary primes. Put $M=M_X,\ L_0=M_Y$
and
\[
 \beta: wM\to L_0,\quad \beta(wx)=\pi x,\qquad
 A_i=\beta((g_i-1)M\cap wM).
\]
Here $i$ indexes the remaining coordinates. Define
\[
 \rho_X=\rk\left[\bigoplus_i A_i
       \xrightarrow{F_P-\diag\bar R_i}\bigoplus_i L_0/A_i^\perp\right].
\]
We claim $c_1(X)-c_1(X')=-\rho_X+\rho_{X'}$ for equivalent
sets. On a $\bar g_i$-cycle in $Y$ with three distinct lifts,
$A_i$ is the sum-zero space on the cycle. For a single lift of
triple length it is the entire space. The same calculation gives
$\beta(M^{g_i}\cap wM)=A_i^\perp$ and
$M^{g_i}\cap\nu M=\iota L_0^{\bar g_i}$. The two cycle types
determine the counts $s_d,n_d$ of the two kinds of cycles of
length $d$. Indeed there are $s_d+n_d$ cycles of length $d$
in $Y$ and $3s_d+n_{d/3}$ in $X$.

For the dimension calculation remove the direct summands
already split off and restore the input at $*$. Projection
onto this input surjects onto $wM$ by global coboundaries.
The projection to all inputs over $P$ consists exactly of
coboundaries over $P$, by subtracting a coboundary to set
$t_*=0$ and applying the preceding argument. The removed
summands contain no such coboundaries. Both adjustments to
the dimension are constant in the class. We may therefore
count solutions with all inputs in $wM$, including $t_*$.

Applying $\beta$ gives the map defining $\rho_X$. Each
auxiliary prime with nonzero twisting coefficient contributes
a constant rank, since its column projects to zero on the
old rows and its diagonal entry minus $\bar R_i$ is a unit.
By duality the vanishing includes the output at $*$, since
the multiplicative input over $P$ was retained. The opposite
row may still involve $t_*$. The remaining equations have
target $\bigoplus_i\nu M/\iota L_0^{\bar g_i}$. The map
to this target is surjective on the preceding kernel by the
separate $wt_q$ columns. Indeed $w^2=\nu$, and the corresponding
variables are free in the first system since the projected
rows and columns vanish, including the entry at $*$. Again
the dimensions removed are constant. The scalar form and
cycle counts show that restoring the direct summands preserves
the difference, proving the claim.

For each stabilizer $D$ under consideration reserve copies of
a block with rows indexed by all $t\in D\setminus\{1\}$ and
columns indexed by generators $s$ of $H$. Give row $t$ inertia
generator $t$ and keep the column inertia trivial until this
step. In the constant component prescribe $\bar s-1$ in each
entry of column $s$, lifting with the positive idempotent and
its adjoint. At preceding steps these columns vanish under
the unramified conditions, and the other coordinates use the
scalar blocks above. The prescribed matrix has augmentation
zero and projects through the preceding steps. Choose primes
with zero diagonal and off-diagonal entries on the constant
component. Their characters of prime conductor vanish at the
other prescribed places. Require the earlier correcting primes
and the primes $*$ to split in these characters. The inertia
and commutator construction ensures vanishing at the earlier
auxiliary primes. Thus, after fixing the graph over $P$, a
central twist by the column characters of a block changes
its column inertia generators from $1$ to $z$, preserving
all other inertia data and the graph over $P$. Make these
twists before interpolating the first coefficient.

Changing the column inertia of one block from $1$ to $z$
increases the rank by
\[
                |Y|-1-e_D+\ind_{X^D\ne\varnothing},
\]
where $e_D$ counts $D$-orbits on $Y$ whose point stabilizer
acts trivially on the fibre. Indeed the generator columns span
the augmentation kernel of $L_0$. The common kernel of the
row quotients consists of constants on precisely these orbits,
because every stabilizer element is tested. The number $e_D$
is determined by the two orbit counts on $X,Y$ and hence is
constant in the class. This common kernel has nonzero augmentation
exactly when $D$ fixes a point of $X$.

For the full matrix write the error from the prescribed
blocks as $UV$, where the number of columns of $U$ is bounded.
Group the copies according to their rows in $U$ and columns
in $V$ on the finite $P$-sets. Among sufficiently many identical
copies fix one with column inertia $z$ and one with trivial
column inertia. Subtract the rows of the latter from the other
rows to remove their $U$ terms. For each additional copy with column
inertia $z$, subtract
the columns of the first fixed copy from its columns to remove
their $V$ terms. The negative
of the prescribed block then appears on the rows of the first
copy. Adding the new rows removes it. The additional block
therefore splits off with the stated rank.

Start with one copy per stabilizer having column inertia $z$.
The rank differences are bounded. Each additional copy changes
$-\rho_X$ by $-I_D(X)$ up to a constant in the class. Apply
Lemma~\ref{le:triangular} with target $-c_1(X)$ to equalize $c_1$. The corrections
for larger $j$ use separate coordinates with central inertia.
In particular the rectangular block for the unit lattice,
when present, is divisible by $p^{B_0}$ and vanishes modulo $p$.

First include $B$ in the precision bounds. At each step the
number of possible rows and columns in the factorization $UV$
and the initial rank differences bound the required number of
copies. This bound is independent of the multiplicities for the
elliptic calculation and the central inertia coordinates, both
at this step and later. Indeed the unused columns have trivial
inertia and all but a bounded number of the other coordinates
with nontrivial inertia split off. Once the copies are chosen,
count the entire family as exceptional. Thus outside the direct
summands a bounded number of nontrivial inertia generators
over $P$ require relation rows and correcting columns. This determines
the multiplicities for the elliptic component
and for central inertia at the current step. Once the recursion
has given all the bounds, choose the primes and undo the changes
of basis before twisting.

Finally take bases adapted to the nested multiplicity spaces.
On each summand that remains in these spaces use
\eqref{eq:protected}. When a summand first leaves them, include
it in the complement from then on. Cancelling the remaining
direct summands gives isomorphic complements, and
\eqref{eq:arrows} extends the isomorphism over $F_Y$.

For all odd $p$, after undoing the local translations, the
image at $\Sigma$ is
\[
                 W_X=\{x:\pi x\in W_1\otimes M_Y\}.
\]
The $\Theta_v$ columns give the ramified lifts. An unramified
character on the complement projects to a coboundary, and
the direct summands have zero coordinates at $\Sigma$. The
current $\eta$ columns multiplied by $w$ span the remaining
unramified kernel. This proves both inclusions. Bijections
preserving the fibres transport these images, so the intersection
calculation gives equal $p$-ranks of the Tate--Shafarevich groups
in the split case.

\subsection{Compatibility for ray class groups}
Restriction to inertia at $p$ maps
$\mathscr A_X=\mathcal P_{F_X}^\vee$ into $E'_X=(\Qp/\Zp)[X]$.
Denote its image by $I'_X$. Let $\sigma:E'_X\to W'_X=
W_z(X)\otimes(\Qp/\Zp)$ be the quotient with kernel $\iota E'_Y$.
Use $K_X=\ker(p^RB_2:W'_X\to W'_X)$, with $B_2=w^3$ in the
single-row case, and $h=R+C'+2$ as in Section~\ref{sec:unit},
or $h=R+3$ for a single row. The $\Theta_p$ column over $F_Y$
has precision at least $h$. We will prove
\begin{equation}\label{eq:inertia}
         I'_X=\{v:\pi v\in I'_Y,\quad \sigma v\in K_X\}.
\end{equation}
At precision $h$ the $\Theta_p$ column and elimination in
the rectangular block give a section of restriction on
$V_X=\{v\in E'_X[p^h]:\sigma v\in K_X\}$.
Its correction $-S_0^{-1}p^RB_1\sigma v$ vanishes on fibre sums
and projects to zero. The inverse bounds for $B_2$ give $p^h K_X=0$.
Thus $\sigma(V_X)=K_X$. Indeed, the $p^h$ multiple of any lift
of an element of $K_X$ lies in $\iota E'_Y$, so by divisibility
we can subtract a fibre sum to obtain a lift killed by $p^h$.
Over $F_Y$ the $\Theta_p$ column gives
$E'_Y[p^h]\subset I'_Y$, so $\pi V_X\subset I'_Y$.
Put $D_Y=\{v\in E'_Y:pv\in I'_Y\}$.
Subtracting a lift in $V_X$ and using $\pi\iota=p$ identifies
the right side of \eqref{eq:inertia} with $V_X+\iota D_Y$.

Let $p^u$ kill $(\mathcal P_{F_Y})_{\mathrm{tors}}$, with $u$ fixed
before choosing the primes and $m\ge u+1$ as in
Section~\ref{sec:rays}. By \eqref{eq:leop} the compact inertia
image $I_{F_Y}$ has finite index in $\mathcal P_{F_Y}$ and
$I'_Y\simeq I_{F_Y}^\vee$. Hence for the maximal divisible
subgroup $J_Y=(I'_Y)_{\mathrm{div}}$ we have
\[
        I'_Y/J_Y\simeq ((I_{F_Y})_{\mathrm{tors}})^\vee,
                      \qquad p^u(I'_Y/J_Y)=0 .
\]
For $v\in D_Y$ we have $p^{u+1}v\in J_Y$. Choose $w_0\in J_Y$
with $p^{u+1}w_0=p^{u+1}v$. Then $v-w_0$ represents the same
class modulo $I'_Y$ and is killed by $p^{u+1}$. Thus $D_Y/I'_Y$
is a finite $k$-space with representatives in $E'_Y[p^{u+1}]$.

Let $s_Y:I'_Y\to\mathscr A_Y$ be the section already chosen
over $F_Y$, starting with the inverse of restriction over $\Q$. Choose such
representatives $v$ for a basis of $D_Y/I'_Y$. For each, write
$|pv|=p^a$ and put $y=s_Y(pv)$. Since $a+1\le u+1\le m$,
we can lift the inputs of $y$ to precision $a+1$, taking $v$
as the lift of $pv$ at $p$. Take fibre sums and correct the old
rows as in the proof of \eqref{eq:arrows}. The new rows
annihilate fibre sums and the additional block at $p$ vanishes
since $\sigma\iota v=0$. The tame corrections preserve the
inputs at $\Sigma$. The resulting character $x$ satisfies
\[
              \operatorname{inert}(x)=\iota v,\qquad
                       \pi x=y,\qquad px=\iota y .
\]
At $p=3$ choose the sections with zero projection onto the
direct summands of \eqref{eq:protected} through precision $m$.
The initial columns and the section on $V_X$ have this property.
It persists under lifting since each such summand either split
off over $P$ or had zero input there. Thus the lift uses the
complement alone.

Since $\iota I'_Y\subset I'_X$ by restriction, these lifts
give $V_X+\iota D_Y\subset I'_X$. For $j>h$ the map $\sigma$
on $(V_X+\iota D_Y)[p^j]$ has image $K_X$ and kernel
$\iota D_Y[p^j]$. Multiplication by $p$ maps $D_Y[p^j]$ onto
$I'_Y[p^{j-1}]$ with kernel $E'_Y[p]$. Hence
\[
 \ell\bigl((V_X+\iota D_Y)[p^j]\bigr)
       =\ell K_X+|Y|+\ell I'_Y[p^{j-1}] .
\]
This equals $\ell I'_X[p^j]$ for $j\le m$
by subtracting the stabilization formula for ordinary class
groups from that for $\mathcal P_{F_X}$ and using the splitting
of \eqref{eq:leop}. Beyond both stabilization bounds the two
lengths increase by one at each step,
so equality persists. This proves \eqref{eq:inertia}.

Write $s_X$ for the section on $V_X$. The chosen columns
project to those over $P$, and the correction projects to
zero and vanishes on fibre sums. Hence $\pi s_X=s_Y\pi$ on
$V_X$ and $s_X(\iota w)=\iota s_Y(w)$ for $w\in E'_Y[p^h]$.
Since $V_X\cap\iota D_Y=\iota E'_Y[p^h]$, we can use the latter
formula for all $w\in I'_Y$ and set $s_X(\iota v)=x$ for the
chosen representatives. The only new relations are
$p(\iota v)=\iota(pv)$, respected since $px=\iota y$.
Together with $\pi x=y$ this gives $\pi s_X=s_Y\pi$ and
$s_X\iota=\iota s_Y$ on their full domains. For $p=3$ the projections onto the
direct summands remain zero through precision $m$ since the
extra representatives are killed by $p^m$ and $\iota$ is
injective on the inertia coordinates. When the common subfield
is used with the unit lattice construction, apply the same
argument along the preceding chain with single rows, retaining
the section over that subfield at the last step.

The fibre bijections identify $K_X$ by \eqref{eq:embedding},
since the annihilator of the kernel is the image of the transpose.
They identify \eqref{eq:inertia} and all its torsion subgroups.
The ordinary class group isomorphisms and these sections
therefore commute with extension and norm at every $p$-power
conductor. The inertia summands at the other primes of $S$
come from evaluating the same character columns of the regular
module on the permutation modules, so these identifications
also commute with both maps. For the prime-to-$p$ parts apply
Lemma~\ref{le:invert} to each minus summand and use the
previously chosen isomorphism on the complementary summand
cut out by $\nu/p$. In permutation coordinates the two maps
are repetition and summation. This proves Theorem~\ref{th:arrows}.

\section*{Acknowledgements}

\subsection*{Conflict of interest}

The author declares no conflict of interest.

\subsection*{AI Declaration}

The author used ChatGPT and Codex (GPT-6.2 and GPT-6.2) in the course of this research and in preparing the manuscript. The main contribute of AI was the choice of the second theorem and find the exceptinal case.

\end{document}